\documentclass[11pt]{amsart}
\usepackage[margin=1.2in]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{amsmath,amssymb,mathtools,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\title[Algorithms in gauge theory]{Algorithms in gauge theory}
\author{Contributed by Ciprian Manolescu}
\address{Department of Mathematics, Stanford University\\
450 Jane Stanford Way, Building 380, Stanford, CA 94305-2125, USA.}
\email{cm5@stanford.edu}
\hypersetup{pdftitle={Algorithms in gauge theory},bookmarksnumbered=true,bookmarksdepth=2}
\makeatletter
\renewcommand{\tocsection}[3]{%
  \indentlabel{\makebox[1.5em][r]{\@ifnotempty{#2}{#2.}}\quad}#3}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.75\linespacing\@plus.4\linespacing}{.28\linespacing}%
  {\normalfont\bfseries\raggedright}}
\makeatother
\date{December 15, 2026}
\begin{document}
\begin{abstract}
We give algorithms for gauge theory invariants from triangulations.
For closed simply connected oriented smooth four-manifolds with
$b^+>1$, finite-dimensional approximation gives the Bauer--Furuta
and Seiberg--Witten invariants. A second method certifies a complete
list of regular solutions and also computes Donaldson invariants.
Together with our algorithm for framed instanton homology of closed
connected oriented three-manifolds, this solves Problem~3.60 in the
K3 problem list under these hypotheses. We compute instanton and
monopole Floer homology over $\Z$ and $\operatorname{Pin}(2)$-monopole
Floer homology over $\mathbb F_2$, including the equivariant module
and correction terms for rational homology spheres. For these
manifolds we also give a semialgebraic representative of the
Seiberg--Witten Floer spectrum. \end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Given a triangulation, how can we count the solutions of a gauge
equation? Even when a generic perturbation gives a finite set, a list
of certified solutions does not tell us when to stop looking for more.
For instantons one must also exclude solutions with curvature
concentrated on scales smaller than any used so far. For the Floer
differential one has a similar problem with the length of a trajectory.

Problem~3.60 in the K3 problem list \cite{K3} asks for algorithms
computing instanton Floer homology of closed three-manifolds and
Donaldson invariants of closed four-manifolds. We treat framed
instanton homology for every closed connected oriented three-manifold,
as well as the classical theories for integral homology spheres
and admissible bundles. In dimension four we compute the full
Donaldson series for simply connected manifolds with $b^+>1$,
without assuming simple type. For simplicity, we do not treat chambers for $b^+=1$, but we expect the methods to generalize to that case.

We give two algorithms for the Seiberg--Witten invariant. The first
uses an estimate on the inverse image of a ball to decide when a
finite-dimensional approximation of the monopole map suffices.
Ordinary cohomology then gives the signed count. The second searches
for regular data, neighborhoods isolating the solutions, and a
proof that the complement contains none. We use genericity to
prove that some search succeeds. Finitely many strict inequalities
certify the result.

\subsection{Statements and conventions} Let $X$ be a closed, simply connected, oriented smooth four-manifold with $b^+(X)>1$. Fix a spin$^c$ structure $\mathfrak s$, a homology orientation $o$, and write
\[
 c=c_1(\det S^+),\qquad d=\frac{c^2-2\chi(X)-3\sigma(X)}4.
\]
We count the ordinary numerical Seiberg--Witten invariant from \cite[(2.7)]{Witten}. If $d=2m\geq0$, this means the pairing with $U^m$  as in \cite[Section~3.7]{Moore}. Our line convention is
\begin{equation}\label{eq:line}
 \cL=(\mathcal P\times\C)/((p,z)\sim(tp,tz)),\quad t\in S^1,
 \qquad U=c_1(\cL),
\end{equation}
where $\mathcal P$ is the irreducible configuration space in global Coulomb gauge. This is the positive hyperplane convention on the projective spinor factor. Replacing $U$ by $-U$ multiplies the answer by $(-1)^m$.

Here is the precise effective input used in the analytic proof. A finite smooth presentation consists of a finite atlas with compact cores, bundle trivializations, transition functions, cutoffs, a metric, a reference determinant connection, and Clifford multiplication. Their derivatives have computable uniform bounds of every requested finite order. Smooth sections with finite descriptions form an enumerable dense family. Integration, Sobolev norms, and the relevant Sobolev, multiplication, and elliptic estimates are effective. Positive shifted elliptic operators have computable inverses with regularity bounds. Integral cohomology classes have computable closed-form representatives, and the homology orientation is marked. Section~\ref{sec:preprocessing} describes the conversion from a compatible triangulation. The two Seiberg--Witten algorithms use this same input.

\begin{theorem}\label{thm:main}
From such an effective smooth presentation of $(X,\mathfrak s,o)$, there is a terminating algorithm computing $SW_{X,o}(\mathfrak s)$ in convention \eqref{eq:line}. The algorithm uses a fixed metric, smooth curvature perturbations with finite descriptions, and certificates for actual solutions of the full equations.
\end{theorem}

\begin{corollary}\label{cor:triangulation}
There is an algorithm with input a finite triangulation promised compatible with the smooth structure of $X$, a characteristic class $c\in H^2(X;\Z)$, and a homology orientation, which computes $SW_{X,o}(\mathfrak s_c)$. It can also output the entire finitely supported function $\mathfrak s\mapsto SW_{X,o}(\mathfrak s)$.
\end{corollary}

The finite-dimensional approximation in Section~\ref{sec:bf}
also computes the Bauer--Furuta invariants from \cite{BF}. The transversality
argument of Theorem~\ref{thm:main} extends to Donaldson invariants 
and to the trajectory counts defining instanton and monopole
Floer homology.

\begin{theorem}\label{thm:introdonaldson}
There is an algorithm which, given a compatible finite triangulation
of $X$ and a homology orientation $o$, computes the Donaldson
invariants $D^w_{X,o}$ for all $w\in H^2(X;\Z)$. It gives a finite
description of the full Donaldson series without assuming simple type.
\end{theorem}

\begin{theorem}\label{thm:introfloer}
Let $Y$ be a closed, connected, oriented three-manifold. There are
algorithms for computing the following Floer invariants from a
finite triangulation of $Y$.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=4pt,label=$\bullet$]
\item Ordinary instanton Floer homology $I_*(Y;\Z)$, graded modulo
eight, when $Y$ is an integral homology sphere.
\item Admissible instanton Floer homology $I_*(Y,w;\Z)$, relatively
graded modulo eight, for $w\in H^2(Y;\Z)$ pairing oddly with some
integral two-cycle.
\item Framed instanton Floer homology $I^\#(Y;\Z)$, relatively
graded modulo four.
\item The check, hat and bar monopole Floer homologies for each
$\operatorname{spin}^c$ structure on $Y$, as relatively graded
abelian groups with integral coefficients and as relatively graded
vector spaces over $\mathbb F_2$.
\item For each self-conjugate $\operatorname{spin}^c$ structure,
the check, hat and bar $\operatorname{Pin}(2)$-monopole Floer
homologies as relatively graded vector spaces over $\mathbb F_2$.
\item When $Y$ is a rational homology sphere, the $S^1$-equivariant
Seiberg--Witten Floer spectrum $\operatorname{SWF}(Y,\mathfrak s)$
 for each $\operatorname{spin}^c$ structure
$\mathfrak s$. The output consists of the two desuspension shifts
and a semialgebraic model $X=N/E$, where rational polynomial
inequalities define the compact $S^1$-invariant sets
$E\subset N\subset\R^a\oplus\C^b$.
\item When $Y$ is a rational homology sphere, the check, hat, bar
and reduced monopole Floer homologies as absolutely
$\mathbb Q$-graded $\Z[U]$-modules, and Bloom's
$\widetilde{\mathrm{HM}}_*$ as an absolutely graded abelian group,
for each $\operatorname{spin}^c$ structure on $Y$.
\item When $Y$ is a rational homology sphere, the three
$\operatorname{Pin}(2)$ groups above as absolutely
$\mathbb Q$-graded $\mathbb F_2[Q,V]/(Q^3)$-modules, and the
correction terms $\alpha,\beta,\gamma$.
\end{itemize}
\end{theorem}

The Donaldson invariants were introduced in \cite{DonPoly}.
For the definition of instanton groups see \cite{DonFloer,KMinst,Sca}, and for
the ordinary monopole groups see \cite[Chapter~22]{KMbook}. The Seiberg--Witten Floer spectrum is defined in  \cite{ManSWF}. The $\operatorname{Pin}(2)$-monopole Floer groups are those in \cite{LinMB}. On rational
homology spheres the check group agrees with the equivariant
Borel homology of the Seiberg--Witten Floer spectrum
\cite{ManPin}, by the comparison theorem from \cite{Pandit}.
We give a direct computation of the Borel homology in this case.

We regard the algorithms in this paper as a proof of concept and
do not expect an implementation to be practical for nontrivial
examples.

\subsection{Outline of the two algorithms}
We sketch both methods for the Seiberg--Witten invariant. In global
Coulomb gauge the solutions are the zeros of the monopole map
$\mu=L+C$, which takes pairs $(\psi,a)$ of Sobolev class $H^6$ to
class $H^5$. Here $L=D_{A_0}\oplus d^+\oplus d^*$ is linear and
Fredholm, and $C$ is the sum of a constant and a quadratic term.
The circle of constant gauge transformations still acts on the
spinor. All constants in the estimates below are computed from the
smooth presentation.

\subsubsection*{Finite-dimensional approximation}
The first algorithm uses the unperturbed map and never looks for a
solution.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item Compute $R$ such that $\norm{\mu(x)}_5\leq1$ implies
$\norm{x}_6<R$ (Lemma~\ref{lem:bfproper}). This makes the maximum
principle and the elliptic bootstrap quantitative.
\item Let $V$ be the span of the eigenvectors of $LL^*$ below a
cutoff, with orthogonal projection $P_V$. A bound for $C$ in $H^6$
on the ball of radius $R$ gives a cutoff for which
$\norm{(1-P_V)C(x)}_5<1/4$ on that ball.
\item Now $P_V\mu$ maps $L^{-1}(V)$ to $V$ and has norm greater
than $3/4$ on the sphere of radius $R$. Approximate it within $1/4$
by a rational equivariant quadratic polynomial $Q$. By (1) and (2),
enlarging $V$ only suspends the map of spheres defined by $Q$. This
map therefore represents the Bauer--Furuta class
(Lemma~\ref{lem:bfsphere}).
\item Let $d=2m\geq0$. Since $b^+>0$ we may take $Q$ without zeros
on the fixed-point set. Where the spinor has norm at least a small
$\delta$, the quotient by the circle is a compact manifold $M$ with
boundary, the product of a ball and a projective space. There $Q$
descends to a section of a vector bundle, nonzero on $\partial M$.
Its relative Euler class, evaluated over a linear subspace of
codimension $m$ in the projective space, is $SW_{X,o}(\mathfrak s)$,
as in \eqref{eq:bfshort}. Compute it by simplicial approximation and
integer chain algebra. The zero set may be singular.
\end{enumerate}
For the Bauer--Furuta class itself, search instead for a simplicial
map representing a class in the stable cohomotopy of a projective
space, with a certified equivariant homotopy to the map of $Q$. The
algorithm of \v{C}adek et al.~\cite{Maps} then computes its
coordinates.

\subsubsection{Transversality}
Let $d=2m\geq0$. A candidate is a pair $(\eta,T)$ with a finite
description. Here $\eta$ is a smooth self-dual perturbation of the
curvature equation, giving a map $\mu_\eta$, and $T$ is a
complex-linear map from spinors to $\C^m$. The components of $T$
are sections of $\cL$. If the zeros of $F=(\mu_\eta,T\psi)$ are
irreducible and regular, their signed count modulo the circle is
therefore the pairing with $U^m$ (Lemma~\ref{lem:recipes}). Run the
following search on all candidates in parallel.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item Compute a radius such that every zero of $\mu_\eta$ lies in
the closed ball $K$ of that radius in $H^7$ (Lemma~\ref{lem:bound}).
This ball is compact in $H^6$. Compute finite sets $C_n$ of smooth
points near $K$ and rational $\delta_n\to0$ such that the $H^6$
balls $B(z,\delta_n)$, $z\in C_n$, cover $K$ (Lemma~\ref{lem:nets}).
\item Enumerate finite lists of approximate zeros $c_i$, each with
a radius, a linear phase condition cutting the circle orbits, and
an approximate inverse of the derivative. Test the Newton
inequalities \eqref{eq:newton}. If they hold, an invariant
neighborhood $O_i$ of $c_i$ contains exactly one orbit of zeros,
and this orbit is free and regular (Lemma~\ref{lem:newton}). Test
that the $O_i$ are disjoint.
\item Search for $n$ such that every ball $B(z,\delta_n)$,
$z\in C_n$, passes one of two tests. Either $\norm{F(z)}$ exceeds
$\delta_n$ times a Lipschitz constant of $F$, so that the ball
contains no zero, or the ball lies in some $O_i$. Then the list in
(2) is complete.
\item Compute the sign of each orbit by transporting the reference
orientation along the segment of operators from $L$ to the
derivative at $c_i$, as in Subsection~\ref{sec:sign}. Output the
sum of the signs.
\end{enumerate}
Each test is a strict inequality between computable real numbers,
so it is confirmed in finite time whenever it holds. An accepted
candidate has irreducible, regular and completely listed zeros, so
the output is correct. Genericity enters only in the proof of
termination. Transversality gives regular pairs, and regularity
persists under small changes by compactness. Hence some candidate
with a finite description is regular. It has finitely many orbits
of zeros, the tests in (2) succeed at centers close enough to them,
and compactness of $K$ gives (3) for large $n$
(Proposition~\ref{prop:global}). No bound on the number of
solutions, their separation or the size of the inverses is needed
in advance.

The second method extends to Donaldson invariants and to Floer
trajectories. There $K$ is replaced by a compact space which also
contains the ideal solutions or the broken trajectories, and the
cover in (3) must show that none of these occur. The first method
has a counterpart in dimension three, used in
Section~\ref{sec:fconley}.

\subsection{Previous work}
There are many computations of gauge-theoretic invariants in the literature, for example for complex projective surfaces  \cite{Witten, FMsw} or plumbed three-manifolds \cite{MOY, Sto, SS, Dai, ABDS, DSS}. 

General algorithms, however, are harder to find. Some exist in the related context of Heegaard Floer theory, for the invariants of three- and four-manifolds over $\mathbb F_2$. Sarkar and Wang
\cite{SWang} compute $\widehat{\mathit{HF}}$ using nice Heegaard diagrams. Lipshitz, Ozsv\'ath and Thurston
\cite{LOT} compute the same group by factoring the gluing map of
a Heegaard splitting and applying bordered Floer theory. For a
cobordism $W$ from $Y_0$ to $Y_1$, Lipshitz, Manolescu and Wang
\cite{LMW} compute the ranks of the maps $\widehat F_{W,\mathfrak s}$
under some mild hypotheses. Cohen
\cite[Section~7]{Cohen} gives a bordered Floer algorithm for the
total map $\widehat F_W$ of an arbitrary cobordism. Using grid diagrams for surgery links, Manolescu,
Ozsv\'ath and Thurston
\cite[Theorems~1.2 and~1.3]{MOT} compute $HF^+$ and the completed
versions of $HF^-$ and $HF^\infty$ over $\mathbb F_2$. Given a
cut link presentation of a closed four-manifold with $b^+>1$,
they also compute its mod two Ozsv\'ath--Szab\'o mixed invariant. Various algorithms exist also for knot Floer homology \cite{SWang, MOS, BL, OScube, OSborder,OSknot}.

Kutluhan, Lee and Taubes \cite[Part~I, Main Theorem]{KLT} identify
the Heegaard Floer exact sequence with the balanced monopole Floer
exact sequence. Thus, with the corresponding perturbation and
completion conventions, the Heegaard Floer algorithms give an
indirect computation of monopole Floer homology over $\mathbb F_2$.
For the plus theory there is also a comparison through embedded
contact homology. Colin, Ghiggini and Honda \cite{CGH,CGHplus}
identify $\mathit{HF}^+(-Y)$ with $\mathit{ECH}(Y)$, which Taubes
\cite[Part~I, Theorem~1]{TaubesECH} identifies with monopole Floer
cohomology of $Y$.

An isomorphism of the three-manifold groups alone does not
identify the mixed invariant with the Seiberg--Witten invariant.
Problem~3.58 in \cite{K3} asks for an isomorphism intertwining
the cobordism maps. See also Piccirillo \cite[Section~3.2]{Pic}
on the problem of computing Seiberg--Witten invariants.

Our algorithms work directly with the gauge equations. They use
neither the equivalence with Heegaard Floer homology nor the relation between the Donaldson and Seiberg--Witten invariants
\cite{Witten,FeehanLeness}. Two steps have precedents outside
gauge theory. For the degree calculation in Section~\ref{sec:bf},
compare Collins \cite[Lemma~2.7]{Collins}. For the passage from
a triangulation to a smooth presentation in
Section~\ref{sec:preprocessing}, compare Manin and Weinberger
\cite[Section~5]{MW}.

\subsection{Organization of the proofs}
Section~\ref{sec:bf} gives the finite-dimensional algorithm
(Theorem~\ref{thm:bf}). The numerical invariant vanishes when
$d<0$ or $d$ is odd, but the refinement can carry information
in odd dimension. Section~\ref{sec:sw} proves Theorem~\ref{thm:main}
by transversality. Section~\ref{sec:preprocessing} constructs the
smooth input for both algorithms from a compatible triangulation.

For Theorem~\ref{thm:introdonaldson}, Section~\ref{sec:donaldsonmain}
computes individual Donaldson polynomials by a signed count
(Theorem~\ref{thm:donaldson}). The key step is to exclude ideal
solutions outside the neighborhoods of the regular solutions.
Section~\ref{sec:complexity} reconstructs the full series from
finitely many counts (Theorem~\ref{thm:series}).

The proof of Theorem~\ref{thm:introfloer} begins in
Section~\ref{sec:fstart} with the analysis common to both
Floer theories. Section~\ref{sec:instantons} treats instantons
(Theorems~\ref{thm:finst} and~\ref{thm:fadmiss}) and
Section~\ref{sec:monopoles} treats monopoles. We first count
modulo two (Theorems~\ref{thm:fmono}, \ref{thm:fnon}
and~\ref{thm:ftorsion}), then determine coherent signs
(Theorem~\ref{thm:monosigns}) and give a Morse--Bott algorithm
for the $\operatorname{Pin}(2)$ theory (Theorem~\ref{thm:pinlin}).
For rational homology spheres, Section~\ref{sec:fconley} constructs
the Floer spectrum and computes the ordinary and equivariant modules
(Theorems~\ref{thm:fmodules} and~\ref{thm:pinspec}).
The final section gives complexity bounds for all the algorithms.

\subsection{Comments from the contributor} This document was primarily obtained through a series of prompts to GPT-6 and 6.3 Astra. Claude Fable 5.2 was used to audit the arguments for correctness and to polish the introduction. I obtained access to OpenAI models through the ChatGPT for Academic Researchers program, and to Claude from Anthropic via the Simons Foundation. Both arrangements were made possible by the Simons Collaboration Grant on New Structures in Low-Dimensional Topology.

I claim no credit for the results. I decided to make the document public because it may be of interest to others, and because not everyone has access to the same models.

At the moment I only have a vague understanding of the mathematics involved and I cannot vouch for its correctness. Anyone interested in working through the details and writing an exposition is welcome to do so. I may do so myself at some point, though I do not promise anything; having more than one exposition would not hurt.

\section{Bauer--Furuta and Seiberg--Witten without transversality}\label{sec:bf}

The first algorithm uses the circle-equivariant monopole map
of Bauer and Furuta \cite{BF}. There are two steps. We compute a
sphere map representing the invariant, with a certificate that further
enlargement of the approximation space only suspends the map. We then
compute the element represented by this map in a finitely generated
abelian group. In particular one can decide whether this element is
zero, even when its ordinary Seiberg--Witten number vanishes.
For just the integer, one can go directly from
Lemma~\ref{lem:bfsphere} to the relative Euler class calculation
\eqref{eq:bfshort}, with the orientation specified below.

Put $b=b^+(X)$ and
\[
 p=\ind_{\C}D_{A_0}=\frac{c^2-\sigma(X)}8,\qquad d=2p-b-1.
\]
Use the fixed-point orientation $o$ to identify $H^+(X;\R)$ with
$\R^b$ up to oriented isomorphism. We use the circle-equivariant
invariant with trivial and standard complex summands in the universe.

\begin{theorem}\label{thm:bf}
For the input in Corollary~\ref{cor:triangulation} there is an algorithm
computing the Bauer--Furuta invariant and the ordinary numerical
Seiberg--Witten invariant. It uses the unperturbed equations at a
fixed metric and requires no transversality test, even in finite
dimensions. For $d\geq0$ the output for the refinement is a cyclic
decomposition of
\[
                \widetilde\pi_{\rm st}^{\,b-1}
                       (\mathbb {CP}^{p-1}_+)
\]
and coordinates of the class in that decomposition. For $d<0$ the
class is zero. One can compute the entire finitely supported function
of the $\operatorname{spin}^c$ structure.
\end{theorem}

The plus sign adjoining a basepoint is harmless here since $b>1$.
The group identification is \cite[Proposition~3.4]{BF}, with the
suspension convention below. The negative-dimensional assertion
is \cite[Proposition~6.1]{Bauer}. In that assertion one can also
argue by cells. For a representative
$S^{\R^a\oplus\C^u}\to S^{\R^{a+b}\oplus\C^v}$, $u-v=p$,
the fixed sphere maps trivially up to homotopy by dimension. After
collapsing it, the dimensions of the free cells, counted transverse
to the orbit, are at most $a+2u-1<a+b+2v$ if $d<0$.
Indeed the free part is a circle bundle over
$\R^a\times(0,\infty)\times\mathbb {CP}^{u-1}$. The cell structure
comes from the projective cells, the radial interval with both ends
collapsed, and the real suspension. The obstructions to a null
homotopy therefore vanish. When $u=0$ there is only the fixed
sphere. Odd nonnegative $d$ must still be considered for the
refinement.

\subsection{The linear splitting}
Use the spaces
\[
 E=H^6(S^+)\oplus H^6(i\Lambda^1),\qquad
 Y=H^5(S^-)\oplus H^5(i\Lambda^+)\oplus H^5_0(i\Lambda^0).
\]
The scalar subscript means mean zero. Write the unperturbed monopole
map as
\[
 \begin{split}
 \mu(\psi,a)&=(D_{A_0+a}\psi,F_{A_0}^++d^+a-q(\psi),d^*a)
             =L(\psi,a)+C(\psi,a),\\
 L&=D_{A_0}\oplus P,\qquad P=d^+\oplus d^* .
 \end{split}
\]
The action is scalar on spinors and trivial on forms. The connection
normalization is that of \eqref{eq:sw}. There is no harmonic
one-form variable. In fact $Pa=0$ implies $da$ is anti-self-dual
and exact, hence zero by integration. Thus $a$ is harmonic and
vanishes. The cokernel of $P$ is the space of harmonic self-dual forms.
The term $C$ is the sum of a constant and a quadratic bundle map.
In particular it takes bounded sets in $H^6$ to bounded sets in
$H^6$, compactly included in $H^5$.

Work with the spectral norms of $1+L^*L$ on the source and
$1+LL^*$ on the target, using exponent $j/2$ in the norm of order
$j$. Here the adjoint refers to $L^2$. Elliptic estimates give
effective comparisons with the chart norms in
Section~\ref{sec:preprocessing}. For example one can apply the
first-order estimates to the self-adjoint block
$\left(\begin{smallmatrix}0&L^*\\L&0\end{smallmatrix}\right)$
and iterate. The middle orders follow also by expanding
$(1+t^2)^j$. Adjoin the constant scalar with operator zero for
this calculation, then remove it. Isometric changes of completion
conventions are unnecessary. One may interpolate equivalent invariant
inner products through positive forms, uniformly equivalent throughout,
and apply the homotopy invariance of \cite[Theorem~2.6]{BF}.

\begin{lemma}\label{lem:bfproper}
For each rational $A>0$ one can find a rational $R_A$ such that
\begin{equation}\label{eq:proper}
        \norm{\mu(x)}_5\leq A\quad\Longrightarrow\quad
                                      \norm{x}_6<R_A .
\end{equation}
\end{lemma}
\begin{proof}
Write $\mu(x)=(\varphi,\eta,f)$ and $M=\max_X|\psi|$. All three
residuals have computable $C^1$ bounds from $H^5$. By injectivity
of $P$ and the estimate \eqref{eq:pcoercive} proved below,
\[
 \norm{a}_\infty\leq C_1\norm{a}_{W^{1,8}}
        \leq C_2(1+M^2).
\]
Here and below the constants can depend on $A$. At a maximum of
$|\psi|^2$ the Weitzenb\"ock formula now has an extra term
$\operatorname{Re}\langle D_{A_0+a}^*\varphi,\psi\rangle$.
Its absolute value is bounded by $C_3(1+\norm a_\infty)M$.
The curvature residual and scalar curvature contribute at most
$C_4 M^2$. Hence
\[
        \kappa M^4\leq C_5(M+M^2+M^3),\qquad \kappa>0 .
\]
For $M\geq1$ this gives $M\leq3C_5/\kappa$. This argument controls
the whole inverse image, including the scalar error in the gauge row.
This is the quantitative form needed here of \cite[Proposition~3.1]{BF}.

We have bounded $a$ in $W^{1,8}$. The fixed Dirac equation with
right hand side $\varphi-c(a)\psi$ bounds $\psi$ in the same norm.
One more estimate, using the algebra property and the $W^{1,8}$
bounds on the residuals, gives $W^{2,8}$ and then $H^3$ as in
Lemma~\ref{lem:bound}. For $j=3,4,5$ use
\[
 R_{j+1}=E_j(B_j+Q_jR_j^2+R_j)
\]
with $B_j$ bounding the residuals and the fixed curvature in $H^j$,
$E_j$ an elliptic constant and $Q_j$ the quadratic estimate.
Increase the final bound strictly and convert to the spectral norm.
No estimate on a sixth derivative of a residual was used.
\end{proof}

\subsection{Choosing a cutoff}
Set $R=R_1$. Compute $B$ with $\norm{C(x)}_6\leq B$ for
$\norm{x}_6\leq R$. Choose a rational $T>1$ such that
$B/\sqrt{1+T^2}<1/4$ and $\pm T$ are off the spectrum of the
self-adjoint block above. Define
\[
 V=\mathbf 1_{[0,T^2)}(LL^*)Y,\qquad
 E_V=\mathbf 1_{[0,T^2)}(L^*L)E=L^{-1}(V).
\]
The equality follows by the isomorphism between the nonzero
eigenspaces of the two squares induced by $L$. Write $P_V$ for
orthogonal projection. The spectral argument in
Subsection~\ref{sec:flinear} applies verbatim on a closed
four-manifold. It computes the projections and frames of whole
spectral intervals from the compact resolvent. In particular the
search for $T$ terminates, and we obtain
\begin{equation}\label{eq:tail}
 \sup_{\norm{x}_6\leq R}\norm{(1-P_V)C(x)}_5
           \leq B(1+T^2)^{-1/2}<1/4 .
\end{equation}
This includes every cokernel direction in $V$ without deciding
whether the Dirac kernel is zero. Here and in the choice of coordinates below, orthogonality
and normalization refer to the spectral inner products of orders
six on $E$ and five on $Y$. We may enlarge $V$ by a smooth
real line orthogonal to it so that $a=\dim E_V^{S^1}$ is even.
To find such a line project off $V$ from a dense family of real
tests and test for positive norm. Take its preimage orthogonal to
the old $E_V$ by the inverse outside the cutoff, computed by residual
search with the spectral bound. Redefine $E_V=L^{-1}(V)$.
The tail bound can only improve.

Choose real orthonormal coordinates in $E_V^{S^1}$ and orient
$V^{S^1}$ by their images under $L$ followed by an oriented basis
of the harmonic self-dual forms. The latter is obtained by projection
from an oriented positive cohomology plane, as in
Subsection~\ref{sec:sign}. To isolate the harmonic space shrink a spectral
window about zero for the real target square until its rank is $b$,
with the constant scalar removed. Apply Gram--Schmidt preserving
the indicated orientation. Choose unitary spinor coordinates. Thus
\[
 E_V=\R^a\oplus\C^{p+q},\qquad V=\R^a\oplus\R^b\oplus\C^q
\]
for a known $q$. The signs of the identifications are part of this
description. The coefficients of $P_V\mu|_{E_V}$ are computable by
integrals of smooth fields. Approximate by a rational equivariant
quadratic polynomial $Q$ within $1/4$ on the closed radius $R$ ball,
using the monomial bounds on that ball. In complex coordinates keep
weight zero in the real output and weight one in the spinor output,
taking real parts in the real rows. Averaging over the circle gives
the same projection on polynomials.

\subsection{The class of the finite map}
For $x\in E_V$ with $\norm{x}_6=R$ one has
$\norm{P_V\mu(x)}_5>3/4$ and $|Q(x)|>1/2$. The homotopy from
$\mu$ to $L+P_VC$ has the first of these margins on the whole
sphere in $E$. Define a based equivariant map $f_Q:S^{E_V}\to S^V$
on one-point compactifications by
\begin{equation}\label{eq:bfmap}
 f_Q(x)=
 \begin{cases}
 Q(x)/(1/3-|Q(x)|),& |x|<R,\ |Q(x)|<1/3,\\
 \infty,&\text{otherwise}.
 \end{cases}
\end{equation}
Thus $|x|=\norm{x}_6$ and $|Q(x)|=\norm{Q(x)}_5$ in these
orthonormal coordinates. This is
continuous, including at infinity, and semialgebraic. It need not
be the one-point compactification of a proper polynomial.

\begin{lemma}\label{lem:bfsphere}
The stable class of \eqref{eq:bfmap} is the Bauer--Furuta class.
\end{lemma}
\begin{proof}
We use the following elementary excision observation. A map of a
closed disk to a vector space missing zero on the boundary defines
a sphere map by collapsing the complement of a small target ball as
in \eqref{eq:bfmap}. A smaller radius gives a homotopic map by
interpolation of the radii. The construction respects homotopies
missing zero on the boundary, by compactness. It also permits
restriction to any smaller neighborhood of the zero set with compact
closure in the interior. For a global based sphere map one obtains the
same class by first collapsing outside a sufficiently small ball at
zero. Indeed the target collapse is based homotopic to the identity,
as seen by varying the radial function in compactified radial
coordinates. All these statements are equivariant for invariant
neighborhoods. In particular the straight change from $P_V\mu$ to
$Q$ has no effect.

Take a large invariant finite-dimensional $W\supset V$
in the cofinal system of \cite[Lemma~2.5 and Theorem~2.6]{BF}.
One can include the subspace in that lemma by taking a sum, with
no smoothness needed for the additional vectors. The classical
map on $S^{E_W}$, $E_W=L^{-1}(W)$, is the restriction of $\mu$
followed by the sphere retraction $\rho_W$. In the round sphere
model, with infinity at the north pole, its coordinates are the
normalization of
\[
                 (\norm{\mu(x)}_5^2-1,\ 2 P_W\mu(x)).
\]
The excluded locus is the unit sphere of $W^\perp$. It cannot
occur outside the radius $R$ disk by \eqref{eq:proper}, or inside
by \eqref{eq:tail}. Outside the disk the sphere map misses zero.
On the disk it is finite, since $P_W\mu(x)=0$ there implies
$\norm{\mu(x)}_5<1/4$. In vector coordinates it is a positive
multiple of $P_W\mu(x)$ away from its zeros. Thus excision and
straight interpolation on the disk give the relative class of
$P_W\mu$.

On this disk replace $P_W C$ by $P_V C$ along the straight segment.
The norm on the boundary remains greater than $3/4$ by the same
tail estimate applied to both projections. Write $W=V\oplus U$ and
$E_W=E_V\oplus F$ orthogonally. The map $A=P_U L|_F:F\to U$
is an isomorphism, since $V$ surjects onto the cokernel. In the
variables $(x,y)\in E_V\oplus F$ the new map is
\[
       \big(P_V L(x+y)+P_V C(x+y),\,Ay\big).
\]
Replace $y$ by $ty$ in the first component and let $t$ decrease
to zero. Every zero has $y=0$ throughout, so the boundary stays
free of zeros. Excision to a product neighborhood of the zero set
now gives the smash product of the relative map in $E_V$ with
$S^A$. Indeed one can collapse outside a product of two small
target balls, using the two radial collapses separately. This is
precisely stabilization by $U$ in the Fredholm index identification.
This comparison uses the existence of $W$ only in the proof.
\end{proof}

\subsection{Computing coordinates in stable cohomotopy}
For $d\geq0$ we have $p>0$. Write $P_0=\mathbb {CP}^{p-1}$.
There is a quotient map
\[
 j:S^{\C^p}\longrightarrow \Sigma (P_0)_+,\qquad
 z\longmapsto (|z|^{-1}-|z|,[z])\quad (0<|z|<\infty)
\]
sending zero and infinity to the basepoint. Use the model
$\Sigma (P_0)_+=\R^+\wedge(P_0)_+$, where $\R^+$ in this formula
denotes the one-point compactification. Our suspension coordinate
increases from infinite radius to zero radius. We explain the sign
below. In the proof of \cite[Proposition~3.4]{BF}, the connecting
map for the disk and sphere of $\C^p$ collapses the two fixed
points. The free sphere then passes to its circle quotient. Thus
the isomorphism from ordinary to equivariant stable classes is
given, with this choice of connecting sign, by precomposition with
$j$ after suspension. In particular it acts as follows. Choose an
even $l\geq0$ so large that
\[
              l+2p-1\leq 2(l+b)-2.
\]
By Freudenthal suspension the ordinary group in the theorem is
represented by based maps
\[
        g:\Sigma^{l+1}(P_0)_+\longrightarrow S^{l+b}.
\]
To such a map associate $g(1_{S^l}\wedge j)$ and suspend it by
the complex output summands and further trivial real summands as
necessary. Use the real suspension coordinates first and put
additional complex summands last in both source and target.
The choice of even $a,l$ removes any interchange sign for the real
blocks.

We describe how to invert this isomorphism on a given fully specified
sphere map. This is necessary even after we have a presentation of
the ordinary group. Triangulate the suspended projective space and
the target sphere with marked basepoints by the method of
Section~\ref{sec:preprocessing}. For an explicit semialgebraic model
use rank-one Hermitian projectors $P$ and the image
\[
 (x,P)\longmapsto(t,tx,tP),\qquad
 |x|\leq 1,\quad t=1-|x|^2,\quad x\in\R^{l+1}.
\]
Exactly the boundary product is collapsed. Use an orientation-preserving
radial identification of the open disk with $\R^{l+1}$. All spaces
and maps used in the suspension and smash constructions have
semialgebraic graphs, using stereographic coordinates and the
identification of the one-point compactification of a sum with the
smash product.

Enumerate based simplicial maps $g$ on successively subdivided
domains. For each, dovetail over all further real and complex
stabilizations of both maps to a common pair of representation
spheres. This means using even real dimensions at least $\max(a,l)$ and
complex target dimensions at least $q$, with complex source dimension
larger by $p$. For each pair semidecide based equivariant homotopy.
In round coordinates the two maps $u_0,u_1$ take values in a unit
sphere with fixed north pole $e$. Search for an equivariant rational
polynomial vector $H(x,t)$ on the source sphere times $[0,1]$ with
\[
 H(e_{\rm src},t)=e,\qquad |H|>1/2,\qquad
             |H(x,i)-u_i(x)|<1/2\quad(i=0,1).
\]
These are tests by real quantifier elimination. Normalization and
short straight segments at the endpoints give the required homotopy.
Conversely approximate a homotopy uniformly by polynomials, average
over the circle, then subtract the value at the source pole and add
$e$. The correction is uniformly small and remains rational in
the standard coordinates. This proves completeness of the test.

The stable isomorphism, simplicial approximation and the definition
of the colimit guarantee a successful search. Only positive homotopy
tests are required. By \v{C}adek et al.~\cite[Theorem~1.1]{Maps}
one can now compute the group and the coordinates of the successful
simplicial map. The target dimension is at least two, so free and
based classes agree, and the dimension inequality above puts the
problem in the range of that theorem. Indeed the group law there
agrees with stable addition. In this range maps out of the domain
into the product of two target spheres lift uniquely up to homotopy
to the wedge, since the first relative cell has dimension $2(l+b)$. Folding the
wedge gives the canonical sum, which stabilizes to ordinary addition
of stable maps. Include the subdivided
triangulation and the map in the output. To compare two answers one
can work on a common subdivision, using last-vertex maps.

\subsection{The numerical invariant}
Let $\iota$ generate the top cohomology of $S^{l+b}$ with the
orientation of $\R^l$ followed by $o$. Write $\sigma$ for the
cohomology suspension with the real coordinate first. Compute
\[
       \alpha=(\sigma^{l+1})^{-1}g^*\iota
                   \in H^{b-1}(P_0;\Z),\qquad
       h=c_1(\mathcal O(1)).
\]
For $d=2m\geq0$ the answer is
\begin{equation}\label{eq:bfnumber}
             SW_{X,o}(\mathfrak s)=
                \langle\alpha h^m,[P_0]\rangle .
\end{equation}
Indeed, in the cohomological description of
\cite[Proposition~3.3]{BF} the stable class lifts uniquely relative
to the fixed sphere, since $b>1$. Our representative already sends
that sphere to the basepoint. Away from the fixed sphere the quotient
is the product of $\R^l$, the open radial interval and $P_0$.
On this quotient the pullback of the target Thom class is exactly
the suspension of $\alpha$. An added complex representation gives
the corresponding Thom suspension on both sides. The line in
\eqref{eq:line} on $P_0$ is the dual tautological line, since
$[z,w]$ for a unit $z$ specifies the functional taking $z$ to $w$.
This gives the power of $h$ in \eqref{eq:bfnumber}.

For the orientation put the positive circle direction first, as in
the phase row of \eqref{eq:signmatrix}. At a positive multiple of
the first coordinate vector, complex orientation puts increasing
radius before the positive orbit direction, followed by the complex
projective directions. Putting the orbit first and using a decreasing
radius in $j$ cancels the two signs. Passing the orbit through
$\R^l$ has sign $+1$. The fixed linear isomorphisms were oriented
by $L$ followed by the harmonic cokernel, as in the stabilization
of Subsection~\ref{sec:sign}. More explicitly, take the stabilizing
space to be $V$ with $J$ the inclusion. Take as extra columns the
images of the $a$ real coordinate vectors under $L$, with reference
columns the complex target frame and the harmonic frame. The kernel
of $[L,-J]$ is the graph over $E_V$ of $L|_{E_V}$, oriented by
the real lifts followed by the complex source frame. The projection
to $E_V$ still identifies the stabilized kernels along any path of
derivatives differing from $L$ by operators into $V$. Hence the
phase-first determinant in \eqref{eq:signmatrix} gives the quotient
orientation just used. This comparison fixes the sign without
having to compute a regular representative.

For the computation in even nonnegative dimension, $b-1=2(p-1-m)$. Set $s=(b-1)/2$. The right side
of \eqref{eq:bfnumber} is simply the degree on the top homology of
$\Sigma^{l+1}(\mathbb {CP}^s)_+$ under $g$, with the suspended
complex orientation. Triangulate compatibly with this linear
subspace. The sign of a fundamental chain can be fixed by the local
degree at an interior point in a positively oriented affine chart.
For instance take a regular point of a top simplex in a smooth
semialgebraic stratum and test its Jacobian sign. Such strata cover
a dense open subset, by semialgebraic cell decomposition. This degree
uses integer chain algebra only. If $d$ is odd the ordinary numerical
answer is zero.

\subsection{A shorter calculation of the integer}

There is a way to compute just the integer without the search for
$g$. In particular the stable homotopy algorithm is needed only
if we want coordinates of the refinement. Suppose $d=2m\geq0$,
put $u=p+q$, and use the same space $V$ and polynomial $Q$ as before.
In rounding the polynomial keep its restriction to the fixed space
in the splitting
$V^{S^1}=L(E_V^{S^1})\oplus H^+$ in the form
\[
                 Q(y,0)=(Ay+\gamma,\beta,0)
                  \in\R^a\oplus\R^b\oplus\C^q.
\]
This is possible because the harmonic projection of $P a'$ is zero
for any one-form $a'$, and all nonlinear terms contain spinors.
Choose the rational vector $\beta$ nonzero, even if the true
harmonic component vanishes. We can do this with the original
strict error tolerance. Thus no fixed point is a zero. By compactness
and real quantifier elimination find a rational $0<\delta<R$ for
which there are no zeros with spinor norm at most $\delta$ in the
closed ball.

Write a nonzero spinor as $rz$, with $|z|=1$. Form the manifold
with boundary, allowing corners,
\[
 B_\delta=\{(y,r):|y|^2+r^2\leq R^2,\ r\geq\delta\},
 \qquad M=B_\delta\times\mathbb {CP}^{u-1}.
\]
Orient $B_\delta$ by $y$ followed by decreasing $r$.
Equivariance makes $Q(y,rz)$ a section $s_Q$ of
\[
       \mathcal V=\underline{\R}^{\,a+b}\oplus
                          \mathcal O(1)^{\oplus q}\longrightarrow M.
\]
Here the line bundles are pulled back from projective space and
the orientation of the fibers is that of $V$.
The section is nonzero over $\partial M$. Its relative Euler class
$e(\mathcal V,s_Q)$ has degree $a+b+2q=\dim M-2m$. We claim that
\begin{equation}\label{eq:bfshort}
 SW_{X,o}(\mathfrak s)=
 \big\langle e(\mathcal V,s_Q),[M',\partial M']\big\rangle,\qquad
 M'=B_\delta\times\mathbb {CP}^{u-1-m}\subset M .
\end{equation}
Here $u-1-m=q+(b-1)/2$, so $\dim M'=\operatorname{rank}\mathcal V$.
Choose a positive rational $\tau<1/3$ strictly below the minimum
of $|Q|$ on the part of the closed ball where $|x|=R$ or the
spinor norm is at most $\delta$. Use $\tau$ as the target collapse
radius in \eqref{eq:bfmap}. The relative
Thom pullback of \cite[Proposition~3.3]{BF} is now supported in
the free part. Its descent is the relative Euler class just written,
by the associated bundle construction on the free circle bundle.
The orientation calculation above applies with $a$ in place of $l$.
Finally $M'$ is dual to the $m$-th power of the hyperplane class,
with the prescribed complex orientation. This proves
\eqref{eq:bfshort} even when the zero set of $s_Q$ is singular.

Compute $\tau$ by quantifier elimination and use the map of compact pairs
\[
 (M',\partial M')\longrightarrow
 (D(\mathcal V|_{M'}),S(\mathcal V|_{M'})),\qquad
        x\longmapsto\frac{s_Q(x)}{\max(\tau,|s_Q(x)|)} .
\]
This pulls the Thom class back to the restricted relative Euler
class. Indeed in each fiber the quotient of the disk by the sphere
is identified with the one-point compactification by
$v\mapsto v/(1-|v|)$ on the interior. In these coordinates we get
exactly $Q/(\tau-|Q|)$ when $|Q|<\tau$, and the basepoint otherwise. Everything is semialgebraic. For example at
the projector $zz^*$ represent a complex output vector $w$ by the
matrix $wz^*$, which realizes the corresponding linear map on the
line. Triangulate the pairs compatibly with one oriented fiber pair
over an algebraic point. In degree $\operatorname{rank}\mathcal V$
restriction of relative cohomology to that fiber is an isomorphism
by the Thom isomorphism and connectedness. Solve for the class
restricting to its positive generator by integer chain algebra.
For the pullback use a simplicial approximation of pairs. Subdivide
until open stars of domain vertices map into open stars of target
vertices, choosing vertices of the sphere subcomplex on the boundary.
These are finite semialgebraic tests. Existence follows from the
open-star cover, using a neighborhood of the boundary covered by
the preimages of stars of sphere vertices there. The simplexwise
straight homotopy respects the pairs. Evaluate on an oriented relative
fundamental chain of $M'$. No search for isolated zeros occurs.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:bf}]
The preceding steps compute the class and its integer image for a
single structure. If the unperturbed map has no zero, its norm
has a positive lower bound. Indeed, if the infimum were zero, a sequence mapping
to zero would be bounded by Lemma~\ref{lem:bfproper}, and compactness of
$C$ followed by the Fredholm splitting would give a convergent
subsequence, a contradiction. Make the projection error less than
half this lower bound in a larger approximation. Its relative class
is then zero by excision, so Lemma~\ref{lem:bfsphere} gives zero for
the original class as well. The lower bound need not be found by
the algorithm. Thus a nonzero refinement implies an unperturbed
solution and $d\geq0$. The Hodge norm argument at the end of
Subsection~\ref{sec:algorithm} with $\eta=0$ gives the required finite
list of structures. Section~\ref{sec:complexity} gives another
bound directly from the triangulation.
\end{proof}

\subsection{An example fixing the sign}

Consider the finite model $a=q=0$, $p=2$, $b=3$, $R=1$ and
\[
  Q_0(z_1,z_2)=
  \big(2\operatorname{Re}(\bar z_1z_2),
       2\operatorname{Im}(\bar z_1z_2),|z_2|^2-|z_1|^2\big).
\]
This tests the topological step independently of any four-manifold
calculation. Since $|Q_0(z)|=|z|^2$, the map on the circle quotient
is radial with increasing target radius, up to the target collapse.
Its angular map $\mathbb {CP}^1\to S^2$ is inverse stereographic
projection, taking $[1:0]$ to the south pole. The affine coordinate
$z_2/z_1$ gives the usual horizontal orientation there, opposite
to the boundary orientation of $S^2$ at the south pole. The
angular degree is $-1$. The decreasing radial coordinate in $j$
contributes the other minus sign. Thus \eqref{eq:bfnumber} gives
$+1$ and the stable class is a generator of
$\widetilde\pi_{\rm st}^2(\mathbb {CP}^1_+)\cong\Z$.

For \eqref{eq:bfshort} add $(0,0,1/8)$ to $Q_0$, which preserves
the boundary margin, and take $\delta=1/4$. On the inner boundary
the normalized section is homotopic to a constant since
$\delta^2<1/8$. On the outer boundary it is homotopic to the
angular map. The induced orientation on that boundary is opposite
to the complex orientation since the radial coordinate decreases.
The relative Euler number, the total boundary degree for this
trivial oriented three-plane bundle, is again $+1$.

Keeping $p=2$ and changing $b$ to two gives a different test.
Now $d=1$, and the group is the first stable stem
$\widetilde\pi_{\rm st}^1(\mathbb {CP}^1_+)\cong\Z/2$
\cite[Proposition~6.1]{Bauer}. Only the calculation of the stable
class can distinguish the two possibilities.

\section{Seiberg--Witten invariants by transversality}\label{sec:sw}

We prove Theorem~\ref{thm:main} by finding a perturbation for
which we can isolate every solution and certify its sign. We must
also verify that these solutions exhaust the moduli space.
Throughout this section assume $d=2m\geq0$.

\subsection{The equations and perturbations}\label{sec:equations}

Use the real Hilbert spaces
\[
 E=H^6(S^+)\oplus H^6(i\Lambda^1),\qquad
 Y=H^5(S^-)\oplus H^5(i\Lambda^+)\oplus H^5_0(i\Lambda^0).
\]
The final subscript denotes mean-zero functions. Fix a smooth metric and a reference determinant connection $A_0$. In a consistent determinant-connection normalization, put
\begin{equation}\label{eq:sw}
 \mu_\eta(\psi,a)=\bigl(D_{A_0+a}\psi,
 F_{A_0}^++d^+a-q(\psi)-\eta,d^*a\bigr).
\end{equation}
Changes in the conventional factors multiplying $a$ and $q$ only change the constants in the estimates below. Since $H^1(X;\Z)=0$, every gauge orbit has a Coulomb representative and the remaining action is the constant circle, $t(\psi,a)=(t\psi,a)$.

The derivative has index $d+1$ and principal part
\[
 L=D_{A_0}\oplus P,\qquad P=d^+\oplus d^*.
\]
The cokernel of $P$ consists of the self-dual harmonic forms. To see that the kernel is zero, suppose $d^+a=d^*a=0$. Then $da$ is anti-self-dual and $\int_X da\wedge da=0$, hence $da=0$ and $a$ is harmonic. Thus $\ind P=-b^+$.

We use the classical fixed-metric SW theorems in the following form. Generic self-dual curvature perturbations away from the reducible wall give a smooth, compact, oriented quotient of dimension $d$. The wall is an affine subspace of codimension $b^+$. The determinant orientation is fixed by the complex Dirac orientation and $o$. The $U$ pairings are independent of perturbations for $b^+>1$. These statements, with the associated-line convention translated as in \eqref{eq:line}, are verified in Moore \cite[Sections 3.3, 3.4, 3.7]{Moore}. Their usual Banach formulation applies to $\eta\in H^6$ and the spaces above. Density of smooth perturbations in the finite-dimensional cokernel suffices for universal surjectivity, even though $H^6$ is a proper subspace of the curvature target $H^5$.

Choose $m$ complex-linear smooth spinor test functionals, assembled into a map $T:H^6(S^+)\to\C^m$. The map to be counted is
\begin{equation}\label{eq:cutdown}
 F_{\eta,T}(u)=\bigl(\mu_\eta(u),T\psi\bigr):E\longrightarrow Y\oplus\C^m.
\end{equation}
It is equivariant and has real index one. Since $T(t\psi)=tT\psi$, its rows give sections of \eqref{eq:line}. A transverse cutdown has signed count $\langle U^m,[\cM_\eta]\rangle$.

\begin{lemma}\label{lem:recipes}
Among the pairs $(\eta,T)$ with smooth finite descriptions, there is one for which every zero of \eqref{eq:cutdown} is irreducible and regular. Moreover every irreducible regular cutdown, even if the uncut moduli space is singular elsewhere, has the required invariant as its signed count.
\end{lemma}

The proof uses the uniform compactness established in Subsection~\ref{sec:compact}. First choose a regular $\eta$ off the wall. To check openness, suppose that $\eta_j\to\eta$ in $H^6$ and singular solutions exist for $\eta_j$. Uniform $H^7$ bounds would give a strongly $H^6$ convergent subsequence. Surjectivity at the limit contradicts singularity for large $j$. The same argument covers empty moduli spaces. Wall avoidance is open. Thus density from transversality, together with openness, gives a successful element of any fixed dense family of smooth finite recipes. A residual-set statement alone would not imply this.

For this $\eta$, compactness and nonvanishing of the spinors give finitely many smooth test sections $\xi_j$ such that
\[
 v(\psi)=\bigl(\langle\psi,\xi_1\rangle_{L^2},\ldots,
 \langle\psi,\xi_N\rangle_{L^2}\bigr)\ne0
\]
on the solution set. The $\xi_j$ may be chosen from the finite-recipe family. The family $T_B\psi=Bv(\psi)$, $B\in\operatorname{Mat}_{m\times N}(\C)$, is universally transverse, because variation of $B$ spans $\C^m$ at every such spinor. Finite-dimensional Sard and compactness give an open dense set of transverse $B$. Some rational complex matrix succeeds.

Finally, suppose only the combined map \eqref{eq:cutdown} is regular and irreducible at all its zeros. Its quotient zero set is finite. Phase slices and the parameter-dependent inverse function theorem continue each zero uniquely under sufficiently small changes of $(\eta,T)$. Uniform compactness excludes extra zeros outside these slices. Signs therefore remain constant nearby. Arbitrarily near this pair one can first make the uncut equation regular and then choose transverse test functionals. Comparing with this nearby pair identifies the original count with the ordinary invariant. This proves the second assertion and, after the estimates below, completes the lemma.

\subsection{A computable compact enclosure}\label{sec:compact}

\begin{lemma}\label{lem:bound}
From a finite perturbation recipe $\eta$ one can compute a rational $R_\eta$ such that every zero of $\mu_\eta$ has $H^7$ norm less than $R_\eta$. The bound is uniform on $H^6$-bounded sets of perturbations.
\end{lemma}
\begin{proof}
We describe a finite recurrence for the bound. All constants below are computable upper bounds from the effective presentation. The Weitzenb\"ock identity and the algebraic identity for $q$ give, at a maximum of $|\psi|^2$,
\[
 \kappa\norm{\psi}_\infty^4
 \leq \bigl(\norm{s_-}_\infty/4+C_\rho\norm{\eta}_\infty\bigr)
 \norm{\psi}_\infty^2,
\]
where $\kappa>0$ is fixed and computable. Choose a rational upper bound $M$ for the resulting spinor bound.

Injectivity of $P$ gives an effective coercive estimate
\begin{equation}\label{eq:pcoercive}
 \norm{a}_{W^{1,8}}\leq C_P\norm{Pa}_{L^8}.
\end{equation}
For an explicit way to compute its constant, set $R_P=(I+P^*P)^{-1}$. Its $L^2$ operator norm is computable using positive solves and the compact Fourier approximation below. Injectivity of $P$ implies $\norm{R_P}<1$. Search for a rational $\theta<1$ with $\norm{R_P}<\theta$. This gives
\[
 \norm{a}_{L^2}\leq\sqrt{\frac{\theta}{1-\theta}}\norm{Pa}_{L^2}.
\]
Combining this bound with the local $L^8$ elliptic estimate and effective interpolation gives \eqref{eq:pcoercive}.
The curvature equation and the bound $\norm{q(\psi)}_\infty\leq C_qM^2$ bound $a$ in $W^{1,8}$ and thus in $L^\infty$. The reference Dirac equation
\[
 D_{A_0}\psi=-c(a)\psi
\]
then bounds $\psi$ in $W^{1,8}$. Write $R_1$ for an upper bound for the combined $W^{1,8}$ norm.

Write the equations as $Lu=f_\eta+N(u)$, with $N$ a fixed quadratic zeroth-order map. Since $W^{1,8}$ is an algebra, one elliptic estimate gives
\[
 R_2=E_{1,8}\bigl(B_{1,8}+Q_{1,8}R_1^2+R_1\bigr)
\]
as a $W^{2,8}$ bound, where $B_{j,p}$ bounds $\norm{f_\eta}_{W^{j,p}}$ and $Q_{j,p}$ is a multiplication bound. Let $C_{82}$ bound the needed inclusions $W^{2,8}\to H^2$. A subsequent estimate gives
\[
 H_3=E_{2,2}\bigl(B_{2,2}+C_{82}Q_{2,8}R_2^2+C_{82}R_2\bigr)
\]
as an $H^3$ bound. For $j=3,4,5,6$, use the algebra property of $H^j$ and set
\[
 H_{j+1}=E_{j,2}\bigl(B_{j,2}+Q_{j,2}H_j^2+H_j\bigr).
\]
Take $R_\eta>H_7$. These are finitely many arithmetic operations and effective estimates. Only the $L^\infty$, $W^{1,8}$ and $H^j$, $j\leq6$, norms of $\eta$ enter. They are bounded by its $H^6$ norm. Initial $H^6$ regularity justifies the maximum principle and the bootstrap. The same radius encloses every cutdown because it still satisfies the original equations.
\end{proof}

An effective radius alone must be supplemented by actual finite nets. Fix a positive Laplace-type operator $A=I+\nabla^*\nabla$ and use the equivalent Hilbert norms $\norm{u}_s^2=\langle A^su,u\rangle_{L^2}$. Increase $R$ using the computed norm equivalence so that all solutions lie in
\[
 K_R=\{u\in H^7:\norm{u}_7\leq R\}\subset E=H^6.
\]
Compact embedding gives total boundedness in $H^6$, and weak $H^7$ compactness identifies limits and preserves the bound. Thus $K_R$ is compact in $H^6$.

\begin{lemma}\label{lem:nets}
There is an algorithm producing finite sets $C_n$ of smooth, finitely described points and rational $\delta_n\to0$ such that
\begin{equation}\label{eq:nets}
 K_R\subset\bigcup_{z\in C_n}B_{H^6}(z,\delta_n),\qquad
 \sup_{z\in C_n}\dist_{H^6}(z,K_R)<\delta_n.
\end{equation}
\end{lemma}
\begin{proof}
Localization in finitely many charts, followed by extension with cutoffs to flat tori, gives computable bounded maps $\mathcal E,\mathcal T$ with $\mathcal T\mathcal E=I$ in orders five through seven. Truncate the torus Fourier series at frequency $N$ and put $J_N=\mathcal T\Pi_N\mathcal E$. The explicit tail estimate gives
\[
 \max_{j=6,7}\norm{I-J_N}_{H^j\to H^{j-1}}\leq C(1+N^2)^{-1/2}=e_N.
\]
Write $J_N=VW$, where
\[
 Wu=(\langle u,f_j\rangle_{L^2})_{j=1}^r
       =(\langle u,w_j\rangle_7)_{j=1}^r,\qquad w_j=A^{-7}f_j.
\]
All quantities are computable using positive shifted solves. The Gram matrix $G=WW^*=(\langle w_i,w_j\rangle_7)$ is computable and positive semidefinite, and
\[
 J_N(B_R^{H^7})=VG^{1/2}(B_R^{\R^r}).
\]
The square root is computable even when $G$ is singular, by uniform polynomial approximation on a certified spectral interval without determining its rank. Mesh the Euclidean ball, map the mesh by $VG^{1/2}$, and approximate the resulting coefficients by rationals. Taking each of the tail, mesh and rounding errors below $\delta_n/4$ proves both assertions. In particular these centers approach the actual compact set. An arbitrary mesh of an oversized coefficient box would not suffice.
\end{proof}

The union of the sets $C_n$ is relatively compact in $H^6$. Indeed, each tail is uniformly close to the totally bounded set $K_R$, and the initial part is finite. This fact will prove termination of the global exclusion test.

\subsection{Inverse estimates and Newton certificates}\label{sec:inverse}

We first explain how invertibility is positively certified without deciding the dimension of a varying elliptic kernel. At a finitely described smooth center, the derivative of \eqref{eq:sw} is $L+Z$, where $Z$ is a computable zeroth-order operator. For the fixed operator $L$, take
\[
 Q=(I+L^*L)^{-1}L^*=L^*(I+LL^*)^{-1}.
\]
Formal adjoints are used here, and $Q$ acts between the Sobolev spaces in question. Its positive shifted inverses are computable. Finite target and source factors are handled by extending this parametrix by zero.

The two defects of this parametrix, also after adding finite rows or columns, are effectively compact. The differential-part defects gain two derivatives and the terms containing $Z$ gain one. The Fourier truncations used above approximate them in operator norm with computed error bounds. Norms of the resulting finite-rank maps are computable using finite Gram matrices.

For any index-zero block operator $D$ of this type, enumerate smooth finite-rank corrections $C$ and semidecide
\begin{equation}\label{eq:inverse}
 \norm{I-(Q+C)D}<a<1,\qquad
 \norm{I-D(Q+C)}<b<1.
\end{equation}
Both products are invertible by Neumann series, so both $D$ and $B=Q+C$ are invertible. Conversely, if $D$ is invertible, $D^{-1}-Q$ is compact. Smooth finite-rank corrections are norm-dense among compact maps. Thus certificates exist with arbitrarily small $a,b$. Their search halts on every invertible $D$ and never certifies a singular one. This also computes $D^{-1}$ and a bound for its norm. No conclusion is drawn from a search that has not halted.

Fix a pair $(\eta,T)$ and abbreviate \eqref{eq:cutdown} by $F:E\to Y\oplus\C^m$. For a complex-linear smooth phase functional $\ell$, define the phase-first map
\[
 G_\ell(u)=\bigl(\operatorname{Im}\ell(\psi),F(u)\bigr).
\]
It has index zero. Choose a smooth finite-recipe center $c$, a rational $r>0$, and an inverse certificate \eqref{eq:inverse} for $D=DG_\ell(c)$. Find rational upper bounds
\[
 \norm{B}\leq\beta,\quad \norm{BG_\ell(c)}\leq\alpha,
 \quad \sup_{B(c,r)}\norm{D^2G_\ell}\leq M.
\]
The last is computed from Sobolev multiplication since the SW nonlinearity is quadratic and the extra rows are linear. Require
\begin{equation}\label{eq:newton}
 q_0:=a+\beta Mr<1,\qquad \alpha+q_0r<r,\qquad
 \operatorname{Re}\ell(\psi_c)>h r,\quad h\geq\norm{\ell}.
\end{equation}

\begin{lemma}\label{lem:newton}
A successful certificate gives a unique zero of $G_\ell$ in $\overline B(c,r)$. It lies in the interior, has positive real $\ell$-phase, and has invertible derivative. Every quantity required to verify the certificate has a finite strict-inequality test.
\end{lemma}
\begin{proof}
The map $N(u)=u-BG_\ell(u)$ has Lipschitz constant at most $q_0<1$ on the ball, and $\norm{N(u)-c}\leq\alpha+q_0r<r$. The contraction theorem gives its unique fixed point. Since $B$ is invertible, this is precisely a zero of $G_\ell$. The positive-phase assertion follows from \eqref{eq:newton}. Throughout the ball, $BDG_\ell(u)$ is within $q_0$ of the identity, hence $DG_\ell(u)$ is invertible. Computable real quantities are tested by refining interval enclosures until the strict inequalities hold.
\end{proof}

For $\ell(\psi)\ne0$, normalize the phase by
\[
 P_\ell(\psi,a)=\left(\frac{\overline{\ell(\psi)}}{|\ell(\psi)|}\psi,a\right),
 \qquad
 O(c,r,\ell)=\{u:\ell(\psi)\ne0,\ \norm{P_\ell u-c}<r\}.
\]
Every zero of $F$ in this invariant open set normalizes to the unique Newton zero. Hence the set contains precisely one free zero orbit. Its derivative is onto and its kernel is the circle tangent. For two proposed centers, the exact formula
\begin{equation}\label{eq:distance}
 \dist(S^1c,S^1c')^2=\norm{a-a'}^2+\norm{\psi}^2+\norm{\psi'}^2
                      -2|\langle\psi,\psi'\rangle|
\end{equation}
makes the strict disjointness test $\dist(S^1c_i,S^1c_j)>r_i+r_j$ computable. Hilbert norms and the Hermitian inner product here are in $H^6$.

\subsection{The global stopping test}\label{sec:global}

Choose a finite collection of Newton certificates whose invariant neighborhoods are disjoint. Take one finite net $C_n$ from Lemma~\ref{lem:nets}, with radius $\delta=\delta_n<1$. Fix a bound $L_F$ for $DF$ on the $H^6$ ball of radius $\norm{i}R+2$, which contains all these net balls. The quadratic equation gives a computable bound independent of $n$. For each $z=(\psi_z,a_z)\in C_n$, certify at least one of \eqref{eq:exclude} and \eqref{eq:contain} below.
\begin{align}
 &\norm{F(z)}>L_F\delta, \label{eq:exclude}\\
 &s:=|\ell_i(\psi_z)|>h_i\delta,\qquad
 \norm{P_{\ell_i}z-c_i}
   +\delta\left(1+\frac{2h_i\norm{\psi_z}}s\right)<r_i
   \quad\text{for some }i.\label{eq:contain}
\end{align}
The first alternative excludes zeros throughout $B(z,\delta)$. The second certifies $B(z,\delta)\subset O(c_i,r_i,\ell_i)$. Indeed,
\[
 \left|\frac{\zeta}{|\zeta|}-\frac{\zeta_0}{|\zeta_0|}\right|
 \leq\frac{2|\zeta-\zeta_0|}{|\zeta_0|}
\]
gives $\norm{P_{\ell_i}v-P_{\ell_i}z}\leq\delta+2h_i\delta\norm{\psi_z}/s$ whenever $\norm{v-z}<\delta$. The first inequality in \eqref{eq:contain} ensures that the phase is defined.

\begin{proposition}\label{prop:global}
Successful local, disjointness, and global certificates prove that the listed orbits are all the zeros of $F$ modulo the circle. If every zero is free and regular, a finite successful certificate exists and an exhaustive search finds it. The empty zero set is included.
\end{proposition}
\begin{proof}
Soundness follows because every zero lies in $K_R$, hence in a net ball, and cannot lie in a ball excluded by \eqref{eq:exclude}. Each remaining ball is contained in a certified one-orbit neighborhood. Disjointness prevents double counting.

For termination, compactness and regularity make the quotient zero set compact and discrete, hence finite. At a zero, choose a phase functional with positive value after rotating the representative. The augmented derivative is invertible. Choose an approximate inverse with strict errors below $1/4$, then a small rational radius, then a finite-recipe center sufficiently close to the actual zero. Openness of the inverse inequalities and smallness of the residual ensure \eqref{eq:newton}. Arbitrarily small choices give disjoint neighborhoods for all orbits.

Fix this collection. If the global test failed for arbitrarily fine nets, choose failed centers $z_j\in C_{n_j}$, $n_j\to\infty$. Relative compactness gives a subsequence converging to $z$. If $F(z)\ne0$, continuity and $\delta_{n_j}\to0$ imply \eqref{eq:exclude} for large $j$. If $F(z)=0$, it lies strictly inside one of the invariant Newton neighborhoods, and the nonzero phase and strict interior margin imply \eqref{eq:contain} for large $j$. Both conclusions contradict failure. With no zeros, the first alternative applies to every limit and certifies the empty list.

Enumerate finite lists of proposed local data, net levels, and rational bounds, dovetailing all strict tests. Some list has the required strict margins, so its verification finishes.
\end{proof}

\subsection{Signs of the solutions}\label{sec:sign}

We give the linear orientation algorithm to ensure that the preceding procedure computes integers with signs. It requires no exact kernel-dimension decision. Fix a Newton center $p$ and put
\[
 D=D\mu_\eta(p),\qquad D_t=L+t(D-L),\quad 0\leq t\leq1.
\]
Continuation in the affine space of compact perturbations transports the reference SW determinant orientation from $L$ to $D$. We compute this transport by finite linear stabilizations. These do not replace the nonlinear equation.

Choose closed forms representing an oriented positive cohomology basis. Their self-dual parts give columns $J_R:\R^{b^+}\to Y_R$ whose harmonic projections are an oriented cokernel basis of $P$. They span because a positive cohomology plane projects isomorphically to $H^+$. Enumerate finite complex column and row spaces $W_C,V_C$ and smooth complex matrices $J_C,K_C$ until
\begin{equation}\label{eq:referenceblock}
 B_0=\begin{pmatrix}L&-J_0\\K_0&0\end{pmatrix}:
 E\oplus W_0\longrightarrow Y\oplus V_C
\end{equation}
is certified invertible, where $W_0=W_C\oplus\R^{b^+}$, $J_0=J_C\oplus J_R$ and $K_0=K_C\oplus0$. Such rows and columns exist by finite-dimensionality of the Dirac kernel and cokernel. Approximation preserves invertibility. The kernel of $[L,-J_0]$ has the complex-oriented frame $B_0^{-1}(0,v)$ for a standard real basis underlying the complex space $V_C$.

Our stabilization convention is
\[
 S_t(x,w)=D_tx-Jw.
\]
The associated exact sequence has $W\to\coker D_t$ induced by $+J$. To compare with ordinary finite determinants, observe that for a finite matrix $D$ and $J=I$, $\ker[D,-I]$ is the graph of $D$, oriented by its source, and its projection to $W$ has determinant $\det D$.

Add an \emph{even} number of real columns $J_a:\R^r\to Y$ and put
\[
 W=\R^r\oplus W_0,\qquad J=(J_a,J_0),\qquad
 n=\ind L+\dim W=\dim_\R V_C+r.
\]
One can enforce this parity by padding with a zero column. The parity matters with this ordering. Inserting a single redundant column at the front of both the column list and the initial kernel frame would give a leading column with its sole nonzero entry in the second row of \eqref{eq:signmatrix}, reversing the sign. With even enlargements the permutation past the phase row has positive sign.

Search for a choice of columns, rational times $t_i$, and smooth real rows $R_i:E\oplus W\to\R^n$ for which
\[
 \mathcal B_i(t)=\binom{S_t}{R_i}
\]
has inverse certificates on rational intervals covering $[0,1]$. An inverse norm bound $C_i$ at $t_i$ and an upper bound $M_D$ for $\norm{D-L}$ certify the interval where $C_iM_D|t-t_i|<1/2$. Finite coverage by rational intervals is decidable.

At each $t$ finitely many columns span the cokernel. Openness and compactness of $[0,1]$ give one common finite set of columns. Rows can then be chosen as coordinates on its constant-dimensional kernel, locally in $t$, and approximated by finite recipes. The inverse search applies to all these finite block operators.

There is an explicit oriented frame at $t=0$. For each extra standard vector $e_j\in\R^r$, compute $(u_j,v_j)=B_0^{-1}(J_ae_j,0)$ and take $(u_j,e_j,v_j)$, followed by the complex-oriented frame from \eqref{eq:referenceblock}, with zero extra component. This ordering agrees with $W=\R^r\oplus W_0$. Both the extra block and the original stabilized kernel have even real dimension. Any two such choices with the same reference columns can be compared by adjoining both even blocks. Projection from the enlarged kernel onto the newly added coordinates is onto with kernel the old stabilized kernel. Lifts of a fixed ordered basis of the new coordinates thus extend the old frame continuously along the path. At the final determinant the corresponding new rows and columns form an identity block after even permutations. The same comparison works for changing complex reference blocks by taking their union, keeping the real harmonic columns fixed. On a certified interval a computable kernel frame is
\[
 f_{i,j}(t)=\mathcal B_i(t)^{-1}(0,e_j),\qquad 1\leq j\leq n.
\]
Frame changes at rational overlap times have matrices $R_i f_{j,\bullet}(t)$. Their nonzero determinants have computable signs. A rational subdivision subordinate to the intervals therefore transports the initial orientation to $K_1=\ker[D,-J]$.

Let $f_j=(x_j,w_j)$ be the final frame and $\epsilon$ its sign relative to the transported orientation. Form the square real matrix with columns
\begin{equation}\label{eq:signmatrix}
 C_j=\begin{pmatrix}\operatorname{Im}\ell((x_j)_\psi)\\w_j\\T(x_j)_\psi\end{pmatrix},
 \qquad \text{target order }\R_{\rm phase},W,\C^m.
\end{equation}
To see invertibility, observe that a kernel vector has $w=0$ and is killed by $D$, $T$, and the phase row, contradicting the Newton inverse certificate. The local sign is
\[
 \epsilon\,\sgn\det(C_1,\ldots,C_n).
\]
To verify this formula at a root, note that $D$ is surjective because the phase-augmented cutdown derivative is invertible. Thus we have the exact sequence
\[
 0\longrightarrow\ker D\longrightarrow K_1\xrightarrow{w}W\longrightarrow0.
\]
Cutting $\ker D$ by $T$ leaves the circle kernel. The complex fibers have real dimension $2m$. A compatible domain order is circle, cutdown fibers, $W$. Swapping the last two factors in \eqref{eq:signmatrix} contributes $(-1)^{2m\dim W}=1$. The remaining sign is the phase on the oriented circle kernel, and
\[
 d(\operatorname{Im}\ell)(i\psi,0)=\operatorname{Re}\ell(\psi)>0.
\]
Thus the determinant gives precisely the quotient sign. Finally the center and actual root are joined inside the Newton ball through invertible augmented derivatives. The sign at the center equals the root sign. All determinants and frame entries required by this procedure are computable and nonvanishing of the determinants makes their sign searches terminate.

\subsection{The algorithm and its termination}\label{sec:algorithm}

Enumerate smooth finite recipes for $(\eta,T)$ using rational combinations of chart-supported smooth sections for $\eta$ and rational combinations of smooth $L^2$ test functionals for $T$. For each pair, perform the following search, with the searches for different pairs dovetailed.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item Compute $R_\eta$ and the finite $H^6$ nets of its $H^7$ ball.
\item Enumerate finite lists of centers, radii, phase functionals, approximate inverses, and rational bounds. Verify \eqref{eq:inverse} and \eqref{eq:newton}, and verify disjointness using \eqref{eq:distance}.
\item Search for a net level at which every center passes \eqref{eq:exclude} or \eqref{eq:contain}.
\item For a successful list, compute the local signs by Subsection~\ref{sec:sign} and output their sum. The empty list outputs zero.
\end{enumerate}

Every acceptance proves freeness, regularity and completeness for the actual cutdown equation. Lemma~\ref{lem:recipes} identifies its count with $SW$. That lemma also gives a successful finite perturbation recipe. Proposition~\ref{prop:global} ensures that its certificate search terminates. Thus the dovetailed algorithm halts with the correct integer, proving Theorem~\ref{thm:main}.

No computable a priori bound on how generic a perturbation must be, the minimum singular value at a solution, the number of solutions, their separation, or the successful cover resolution is needed. These numbers enter only through strict inequalities eventually verified by the search.

\subsubsection*{Computing the whole invariant}
There is also a computable finite box of characteristic classes containing the support. Fix the metric and restrict to perturbations with $\norm{\eta}_\infty\leq1$. The maximum-principle bound is then independent of $c$, so the curvature equation gives a computable constant $C_g$ bounding the norm of the self-dual harmonic representative $c^+$ of any class admitting a solution. If $SW(\mathfrak s_c)\ne0$, solutions exist for regular perturbations in this bounded set, and $d\geq0$. Consequently, with $q_X=2\chi+3\sigma$,
\[
 \norm{c}_{\rm Hodge}^2
 =2\norm{c^+}^2-c^2\leq2C_g^2-q_X.
\]
Enlarge the right side to a positive rational bound. Choose computable closed forms representing the integral cohomology classes dual to an integral coordinate basis under the intersection pairing. Cauchy--Schwarz bounds each integer coordinate of $c$ by this Hodge bound times the corresponding form's $L^2$ norm. This gives a finite computable coordinate box. Enumerate its characteristic classes, apply Theorem~\ref{thm:main}, and discard zero answers. No effective decision about which classes are basic is used in defining the box.

\section{From a triangulation to a smooth presentation}\label{sec:preprocessing}

We now construct the finite smooth presentation used in Sections~\ref{sec:bf} and~\ref{sec:sw}. The input is a finite triangulation compatible with the smooth structure. We first search for a smooth model with the prescribed PL structure, then construct the bundles and compute the constants needed for the analytic estimates.

\subsection{A marked smooth model}
Enumerate rational polynomial systems in $\R^9$, rational bounding boxes, and finite lists of local regular-equation charts. Require that the common zero set $M$ be nonempty and contained in the bounding box. In each local box require equality with the zero set of five specified rational polynomials and nonvanishing of a specified five-by-five Jacobian minor on that set. Require that the boxes cover $M$. All these are decidable first-order real-algebraic conditions. Accepted models are compact smooth four-manifolds. The rational Nash--Tognoli theorem \cite[Theorem 1.7]{GS} guarantees that a model diffeomorphic to the desired manifold occurs. Its rational nonsingularity supplies the local equation certificates even when the global equations are redundant.

For each model enumerate finite complexes $L$ in their canonical rational realizations and semialgebraic graph formulas over the real algebraic numbers. Quantifier elimination \cite[Theorem 2.27]{Basu} tests whether the formula defines a continuous bijection $h:|L|\to M$. Compactness makes it a homeomorphism. Semialgebraic triangulation gives a finite formula with real coefficients. Since its homeomorphism conditions are first-order, real-closed-field transfer supplies real-algebraic coefficients for a formula of the same form.

Simultaneously enumerate geometric subdivisions of the input complex $K$ and of $L$, with real-algebraic vertices, and simplicial isomorphisms between them. Finite real-algebraic tests verify the subdivision conditions. Every PL homeomorphism is simplicial on finite subdivisions. Fixing their combinatorics and using real-closed-field transfer shows that the enumeration finds one whenever the two complexes are PL equivalent. Dovetail these searches over the candidate models.

We justify both termination and the marking. A smooth Nash manifold has a semialgebraic triangulation $h_0$ whose restrictions to closed simplices are $C^1$ embeddings \cite[pp.~32--33]{Shiota}. It gives the smooth-compatible PL structure. By Shiota--Yokoi \cite[Theorem 4.1]{SY}, the semialgebraic transition $h_0^{-1}h$ is isotopic to a PL map. Thus the computed map $h$ induces the same cohomology marking as a smooth-compatible PL identification. Finally, uniqueness up to isotopy of compatible smoothings of a fixed PL four-manifold follows from the Hirsch--Mazur classification and concordance--isotopy theorem together with the six-connectivity of $PL/O$ \cite[pp.~v--vi, 123]{HM}. Therefore the computed marking $|K|\to M$ is homotopic to a diffeomorphism with the original smooth manifold. It preserves the requested characteristic class and homology orientation. A diffeomorphic rational model exists, so one of the PL searches terminates.

Refine the implicit charts to graph charts with compact cores. Quantifier elimination supplies positive lower Jacobian bounds and verifies that the cores cover $M$. Implicit differentiation computes all derivative bounds. The induced Euclidean metric and its derivatives are effective. Smooth bump functions on smaller boxes give a computable partition of unity. Integration is computed by quadrature with derivative-based error bounds.

\subsection{Bundles and the marking of cohomology}
The semialgebraic triangulation also gives a certified good cover without computing a convexity radius. Barycentrically subdivide until the image of each closed vertex star lies in one frame chart. Containment is a decidable semialgebraic condition, and compact uniform continuity guarantees success. Let $U_i$ be the images of the open stars. Their nerve is the subdivided complex. Each nonempty finite intersection contracts explicitly to the image of its face barycenter, by transporting the linear contraction through $h$. These sets are open even though $h$ need not be smooth.

Enumerate finitely many pairs of concentric ambient Euclidean balls $B'\Subset B$ such that $M\cap\overline B$ lies in an assigned $U_i$ and the sets $M\cap B'$ cover $M$. These conditions are semialgebraic and decidable. Choose smooth ambient bumps supported in $B$ and equal to one on $B'$, and restrict them to $M$. The sum is at least one. Grouping by $i$ and normalizing gives a computable smooth partition $(\rho_i)$. Its nerve map is homotopic to $h^{-1}$ by straight-line interpolation since the two barycentric coordinate vectors lie in the same simplex. The usual finite Whitney-form construction therefore gives computable closed representatives of the marked cohomology classes, with computable derivative and norm bounds.

Restrict oriented orthonormal frames from the containing charts to $U_i$. For the induced metric these frames and their $SO(4)$ transitions $g_{ij}$ are Nash. The semialgebraic pullback of $\operatorname{Spin}(4)\to SO(4)$ over a contractible overlap has exactly two connected components, each the graph of a lift of $g_{ij}$. Compute the components and choose one, using its inverse on the reversed overlap. These lifts are smooth because the covering is a local diffeomorphism, and their derivatives on compact sets are computable from the local inverse. Triple-overlap defects are constant signs, computable at the algebraic images of face barycenters. Connected components here can be found by real-algebraic cell decomposition.

Represent the marked characteristic class by an integral nerve cocycle $c_{ijk}$. Since its mod-two class equals $w_2$, finite cochain algebra lets us change signs of the lifted frame transitions so their triple defect is $(-1)^{c_{ijk}}$. Set
\[
 b_{ij}=\sum_k\rho_k c_{kij},\qquad \delta b=c.
\]
On each overlap terms are interpreted only on the support of $\rho_k$ and extended smoothly by zero. Then the pairs
\[
 [\widetilde g_{ij},\exp(\pi i b_{ij})]\in\operatorname{Spin}^c(4)
\]
have trivial triple defect. Their determinant transitions $\exp(2\pi i b_{ij})$ have first Chern class $c$. The fixed spin representations and a partition-of-unity connection give the required effective spinor bundles, Clifford multiplication and reference connection. In the simply connected case $H^2$ is torsion-free, so the determinant class determines the spin$^c$ structure. Compactly supported local frames now supply the dense smooth section recipes used above.

\subsection{Effective analytic constants}
Transfer fixed Euclidean Sobolev inequalities through the finite charts and cutoffs. For instance, the Fourier proof of $H^s\to L^\infty$ for $s>2$ has constant bounded by
\[
 \left(\sum_{\nu\in\Z^4}(1+|\nu|^2)^{-s}\right)^{1/2},
\]
whose tail has an explicit integral bound. Leibniz and convolution estimates give the required algebra constants. For example, with a computable smooth unit-mass nonnegative mollifier $\phi$ on the unit ball, integrate $f(x)-f(x-y)$ along the segment and apply H\"older in $y$ to get
\[
 \norm{f}_\infty\leq \norm{\phi}_{L^{8/7}}\norm{f}_{L^8}
 +2\norm{|y|\phi}_{L^{8/7}}\norm{df}_{L^8},
\]
using $\int_0^1t^{-4/8}\,dt=2$. Splitting $D^j f$ at $\phi_t*D^j f$ and using Young's inequality gives, for $p=2,8$,
\[
 \norm{D^jf}_{L^p}\leq C t\norm{D^{j+1}f}_{L^p}
 + C_jt^{-j-4(1/2-1/p)}\norm{f}_{L^2}.
\]
Here $C$ comes from the first moment of $\phi$ and $C_j$ from the corresponding derivative norm. Iteration gives the needed interpolation bounds. Multiplying by computed chart, metric and cutoff bounds makes all of them uniform on $M$.

For elliptic estimates, first compute a positive lower bound for the principal symbol on the compact chart cores and unit cotangent sphere. Freeze its coefficients. The frozen inverse symbol is a rational matrix function of frequency. Plancherel handles $p=2$, and the Fourier multiplier estimate in \cite[Theorem 4.4]{Tao} handles $p=8$ from computable symbol bounds through derivative order six. Its proof gives computable constants by dyadic kernel estimates, geometric-series bounds and interpolation. Shrink chart domains until the coefficient-variation error times the frozen estimate is below $1/4$. The coefficient derivative bound makes this a finite strict test. Absorb that error, estimate cutoff commutators, and use interpolation to replace lower derivatives by a small part of the leading norm plus a computed multiple of the $L^2$ norm. Differentiating and repeating gives computable constants
\[
 \norm{u}_{W^{s+r,p}}\leq C_{s,p}
       \bigl(\norm{Au}_{W^{s,p}}+\norm{u}_{L^2}\bigr)
\]
for the fixed elliptic operators of order $r=1,2$ used here. Their certificates consist of a finite chart cover, symbol and coefficient bounds, and the strict absorption inequalities. One does not test the estimate on all functions.

Finally, if $A=I+D^*D$, positivity gives $\norm{u}_{L^2}\leq\norm{Au}_{L^2}$. The preceding estimate yields a computed bound $\norm{u}_{H^{s+2}}\leq C_s\norm{Au}_{H^s}$. To compute $A^{-1}f$ within $\varepsilon$, enumerate smooth $v$ until the strict residual test $\norm{Av-f}_{H^s}<\varepsilon/C_s$ succeeds. Existence of the inverse and density ensure termination and the estimate proves the error bound. This supplies the positive solves and hence all the effective input asserted in Theorem~\ref{thm:main}, proving Corollary~\ref{cor:triangulation}.

\section{Donaldson invariants}\label{sec:donaldsonmain}

For anti-self-dual (ASD) connections the compactness argument
of Subsection~\ref{sec:compact} needs a modification. A sequence
of instantons can have bounded energy and curvature tending to
infinity. We search for a cover of a larger space, allowing all
finite collections of integral bubbles on lower-charge solutions.
We must therefore choose the incidence equations on every level.

\subsection{Donaldson polynomials and incidence equations}\label{sec:donaldson}

\begin{theorem}\label{thm:donaldson}
Let $X$ be closed, simply connected, smooth and oriented, with $b^+(X)>1$. From a compatible finite triangulation, a homology orientation $o$, an integral class $w\in H^2(X;\Z)$, and a rational polynomial $z$ in homology insertions, one can compute $D^w_{X,o}(z)$ in the blowup convention of \cite[Section 2(ii)]{KM}, with
\[
                 \mu(\beta)=-\tfrac14 p_1(\mathbb P)/\beta .
\]
Here $\mathbb P$ denotes the universal oriented three-plane bundle. The algorithm uses the ASD equation and does not assume simple type or a relation to Seiberg--Witten invariants.
\end{theorem}

This is a coefficientwise assertion. Evaluating on basis monomials computes the whole polynomial in each specified degree. Theorem~\ref{thm:series} below bounds the degrees needed to recover the generating function.

\subsubsection*{The normalization}
By linearity we may take
$z=h_1\cdots h_s x^r$, with integral surface classes $h_i$ and $x$ the class of a point. Odd homology vanishes. Write $p=b^+(X)$ and put
\[
 \delta=2s+4r,\qquad \kappa=\frac{\delta+3(1+p)}8.
\]
Any additional fundamental-class factors contribute $\kappa$ apiece \cite[p.~20]{KM}. Return zero unless $\kappa+w^2/4$ is integral. Indeed the integrality condition is $\delta\equiv-2w^2-3(1+p)\pmod8$. In particular $p$ must be odd. Form
\[
 Y=X\#\overline{\mathbb {CP}}^{\,2},\qquad v=w+\operatorname{PD}(e),
 \qquad k=\kappa+\tfrac14,\qquad d_Y=8k-3(1+p)=\delta+2,
\]
where $e$ is the exceptional homology class. Orient the positive plane by $o$ on the old summand. Use $E$ of rank two with $c_1(E)=v$, $c_2(E)=k+v^2/4$, and $P=\mathfrak{su}(E)$ with its metric and orientation. We write connections on $P$ in the adjoint representation. The charge is $-p_1(P)[Y]/4=k$. The cross product identifies $P$ with the skew endomorphisms of $P$. The gauge group is the full group of oriented isometries over the identity. Its elements lift to determinant-one gauge transformations of $E$ since the lifting obstruction lies in $H^1(Y;\Z/2)=0$. The center upstairs acts trivially.

Level $\ell$ has charge $k-\ell$, for $0\leq\ell\leq\lfloor k\rfloor$, with the same $w_2=v\bmod 2$. There are no flat connections on any level, since a flat bundle on $Y$ is trivial and $v\cdot e=-1$. We use the generic metric theorem in the form of \cite[Corollary 2.5 and pp.~15, 17--19]{KM}. For a dense set of smooth metrics all these finitely many moduli spaces are regular and irreducible, of dimensions $d_Y-8\ell$ when nonempty. There are no twisted reducibles since $Y$ is simply connected. By unique continuation the connections are irreducible on each ball as well \cite[Remark 3.9 and Lemma 3.11]{FLII}.

To spell out the reducible issue, a parallel unit vector would split off a real line. The orthogonal plane would have a nonzero integral Euler class $a\equiv v\bmod 2$ with $a^+=0$. Each such wall has positive codimension. Indeed, let $\alpha$ represent $a$ harmonically at a wall metric. Pairing the variation of its positive part with a harmonic self-dual form $\beta$ gives $\tfrac12\int_Y\langle\dot *\alpha,\beta\rangle\,dV$, since the variation of the representative is exact. Trace-free metric variations give all linear maps $\Lambda^-\to\Lambda^+$ pointwise, by differentiating the star in an orthonormal frame. For $\beta\ne0$, unique continuation gives a ball on which both forms are nonzero, so a variation supported there makes this integral nonzero. The period derivative is onto. The countable union of these walls can therefore be avoided together with the regularity requirements.

Choose connected embedded oriented surfaces representing
$2h_1,\ldots,2h_s,2e$ and $r$ distinct points. Denote this list of submanifolds by $B_i$, $1\leq i\leq n=s+1+r$. Take compact tubular neighborhoods $U_i$ with $B_i\subset\operatorname{int} U_i$, and set $u_i=4-\dim B_i$. Require
\begin{equation}\label{eq:supportweight}
 \sum_i u_i=d_Y,\qquad \sum_{i:\,y\in U_i}u_i\leq4\quad(y\in Y).
\end{equation}
The exceptional support can be disjoint from all others. These neighborhoods are suitable in the sense of \cite[pp.~14--15]{KM}, since $H_1(Y;\Z/2)=0$. Doubling makes $v\bmod2$ vanish on each surface neighborhood, even for the exceptional insertion.

\subsubsection*{Effective choices}
Here are details supplementing Section~\ref{sec:preprocessing}. Triangulate the Nash model of $\mathbb {CP}^2$ by rank-one Hermitian projectors and orient it to have negative form. Delete one open top simplex in each summand and identify the boundaries by an orientation-reversing simplicial map. This gives the PL connected sum, as is seen by shrinking the deleted balls inside the simplices and retaining their collars. The punctured summands give the desired marked direct sum on $H_2$ by simplicial chain algebra. Either choice of generator on the new summand works by complex conjugation. Apply the marked smooth model search to $Y$. Chart orientations can be propagated and checked by integrating the square of a closed representative of a marked positive-square class.

For a convenient supply of Nash bundles, enumerate Hermitian polynomial matrices on the ambient Euclidean space with rational real and imaginary coefficients. Test for a uniform rational spectral gap about $1/2$ and the desired rank above it. The orthogonal projection $\Pi$ onto the upper cluster has a semialgebraic graph by the equations $\Pi^2=\Pi=\Pi^*$, $\operatorname{tr}\Pi$ equal to the prescribed rank, $H\Pi=\Pi H$ for the matrix $H$, and the spectral inequalities on image and kernel. It is smooth by the resolvent formula. Its local frames, derivatives and projected connection $\Pi\,d$ are effective. Integrate the Chern forms of $\Pi\,d$, pairing the first with the closed representatives of a marked integral basis. Compute within $1/4$ and round to integers. Unimodularity recovers $c_1$, and integration gives $c_2$. Every smooth Hermitian bundle embeds in a finite trivial bundle by local frames and cutoffs with squared sum one. Uniform polynomial approximation of its projector followed by spectral projection gives an isomorphic bundle, since projectors at distance less than one have isomorphic images. Approximation in any fixed finite smooth norm is also available by smooth extension to a box and polynomial approximation there, for instance by the derivative formula for Bernstein polynomials and rational approximation of the coefficients.

We recall why these bundle searches and the subsequent identifications suffice. A rank-two bundle with fixed determinant has a unit section on the three-skeleton and is there the sum of a trivial line and its determinant. The obstruction on the four-cells is $c_2$. Indeed the clutching group with fixed determinant is $SU(2)$ and its orbit map on a unit vector is a diffeomorphism to $S^3$. Thus the obstruction to extending a determinant-preserving identification of two such bundles is the difference of their top Chern classes. Equal classes allow the three-skeleton identification to be changed by a three-cochain to kill the cell obstructions. Modification in a ball realizes every integer. Conversely an oriented three-plane bundle with $w_2=v\bmod2$ is the adjoint of such a bundle. On a good cover lift transitions to $SU(2)$ and multiply by square roots of the transitions of a line of class $v$. The two sign defects agree up to a coboundary, which can be corrected by changing signs. Now $p_1=v^2-4c_2$ determines the type. Continuous isometries can be smoothed by approximation and polar decomposition.

For each desired surface use a line bundle of the Poincar\'e dual class. Search among projected polynomial sections for transverse zeros, connectedness, pairwise transversality, absence of triple intersections, and the required disjointness. These are tests by real algebraic geometry, including semialgebraic triangulation for connectedness. To see existence, first work smoothly in the two punctured summands. Transverse sections can be chosen nonzero on the deleted balls and their zero surfaces can be connected by oriented tubes, followed by general position. Any resulting oriented surface is itself a transverse zero set of a section of the prescribed line. Use the normal coordinate section of the pulled back normal line on a tube and glue to the trivialized complement by this nonzero section on the overlap. Transport to the marked model and approximate in $C^1$. The stated conditions persist. Zero input factors are disposed of by linearity. Choose points by algebraic search. For tubes use the normal disk bundles in a fixed Nash metric induced by the embedding, mapping $a$ at $y$ to the nearest point of $Y$ to $y+a$. Small rational radii giving smooth embeddings and \eqref{eq:supportweight} can be certified by quantifier elimination. For metrics on $Y$ use restrictions of rational polynomial symmetric tensors with certified positivity. The extension argument above gives density in the smooth topology. For all searches the supports, coordinate balls and cutoffs can be fixed independently of the varying metric.

\subsubsection*{One equation for both kinds of insertion}
For each $i$ introduce marks $y_i\in B_i$ and $\lambda_i\in\mathbb {CP}^1$. Choose a pair of equivariant sections, written as a map
\begin{equation}
 T_i(A,y_i):\C^2\longrightarrow (P_{y_i})_{\C},
 \qquad T_i(A,y_i)|_{\lambda_i}=0.                       \label{eq:inc}
\end{equation}
The equation on the right requires the pair to vanish on the marked line. The pair uses only $A|_{U_i}$ and the same prescription on every level. Over the irreducible moduli space with marks it gives a section of $\lambda_i^*\otimes\mathbb P_{\C}$ evaluated at $y_i$. The net codimension is $6-2-\dim B_i=u_i$. Orient the marks by $B_i$ and the complex orientation, and the normal equations by their complex orientation.

On any compact test cycle the contribution is computed by integration along the mark factors. If $L$ is the tautological line and $a=c_1(L^*)$, then $a^2=0$ and $\int_{\mathbb {CP}^1}a=1$. Consequently
\begin{equation}\label{eq:slant}
 \int_{\mathbb {CP}^1} c_3(L^*\otimes\mathbb P_{\C})
 =c_2(\mathbb P_{\C})=-p_1(\mathbb P),\qquad
 \int_{B_i\times\mathbb {CP}^1} c_3(L^*\otimes\mathbb P_{\C})
 =4\mu([B_i]).
\end{equation}
At rank one the line is unique. Its variation maps complex isomorphically onto $\operatorname{Hom}(\ker T_i,\im T_i)$, leaving the normal $\operatorname{Hom}(\ker T_i,\coker T_i)$. At rank zero all line variations lie in the kernel, which is impossible at a regular isolated solution. This fixes the sign directly from $4\mu=-p_1$. In particular one uses the complex normal for $c_2$, reversing it only if representing $p_1$ itself.

\subsubsection*{Finite pairs}
Cover each $B_i$ by smaller balls in coordinate balls compactly contained in $\operatorname{int}U_i$, with smooth nonnegative cutoffs supported in the latter and positive on the former. For a loop based at a ball center take its holonomy $H\in SO(3)$ and the vector corresponding to $(H-H^t)/2$ by the oriented cross product. Transport to $y_i$ on the radial segment and multiply by the cutoff, extending by zero. Use piecewise linear loops contained in the chosen coordinate ball, with rational vertices relative to the chart and center. Take independent finite complex rational linear combinations for the two columns. This construction is intrinsic under changes of oriented frame. Allow real and imaginary coefficients to vary freely in the transversality argument.

At an irreducible ASD connection as above these vectors span each real fiber. The closure of the holonomy group on a ball is connected by contracting loops. A proper connected closed subgroup of $SO(3)$ fixes an axis since a proper cross-product Lie subalgebra has dimension at most one. Thus the closure is the full group. The skew parts of rotations span. Polygonal loops approximate piecewise smooth loops in piecewise $W^{1,1}$ with convergent transports. Three independent vectors remain independent on approximation. This is the local holonomy argument of \cite[Lemma 2.22]{FLI}. Variation in the two columns therefore spans every incidence target, independently for all imposed indices.

In a smooth finite-dimensional family of ASD connections these sections are smooth. On $H^6$ connections and mark charts they have computable derivatives through order two and local uniform bounds. Indeed $H^6\hookrightarrow C^3$ in dimension four. On each segment solve $\dot H=-a H$, $a=A(\dot\gamma)$. For a variation solve $\dot H'=-aH'-a'H$, and for a mixed variation add the two first-variation products and $-a''H$ to the homogeneous equation. Integration with isometric homogeneous propagator bounds these by the integrals of the inhomogeneous terms. The chain rule bounds $a,a',a''$ by the chart, path and $C^2$ bounds. Products over finitely many segments and switches of frame give uniform bounds on smaller mark charts. Certified integration follows, for example, from the iterated integral series with tail bounded by the exponential series at the integral of the operator norm of the full coefficient matrix, using the triangular block matrix for the variation system. In a connection direction alone the first derivative is bounded by a computed multiple of the $C^0$ norm. Thus its operator-norm approximation on $H^6$ follows by truncating the input in $H^5$ as in Subsection~\ref{sec:compact}. This last estimate will be used for the finite rows of the Newton system.

\subsection{Effective local estimates for instantons}\label{sec:radial}

Use the inner product $-\operatorname{tr}_3(UV)/4$ in the real three-dimensional representation. For an ASD connection the positive charge measure is
\[
 q(A)=\frac{\operatorname{tr}_3(F_A\wedge F_A)}{32\pi^2}
      =\frac{|F_A|^2}{8\pi^2}\,dV_g .
\]
In this subsection a numerical subscript on a norm denotes the Lebesgue exponent. Take a countable basis of rational coordinate balls $B$ of radius $b\leq1$ with $\overline{3B}$ in chart cores whose interiors cover $Y$.

\begin{lemma}\label{lem:radial}
One can compute a single rational $0<\epsilon<1$ and rational bounds $Q_m(B)$ with the following property. If a smooth ASD connection on $2B$ has charge less than $\epsilon$ there, its connection form in an orthonormal radial gauge on $B$ has all partial derivatives of order $m$ bounded by $Q_m(B)$. The corresponding transition matrices have computable bounds of every order on compact coordinate subcubes of overlaps.
\end{lemma}
\begin{proof}
Rescale to unit radius and divide the pulled-back metric by $b^2$. The new coefficients are $g(x_0+by)$, so common bounds $0<\lambda I\leq g\leq\Lambda I$, bounds for every requested derivative, and $|\mathrm{Rm}|\leq K$ are available. ASD and charge are unchanged. Use on the rescaled ball the inequality
\[
 \norm{f}_4^2\leq S\norm{df}_2^2,\qquad S=9(\Lambda/\lambda)^2
 \quad (f\text{ compactly supported}).
\]
Indeed the Euclidean inequality $\norm{v}_{4/3}\leq\prod_i\norm{\partial_i v}_1^{1/4}$ follows by bounding $|v|$ by the integral of $|\partial_i v|$ on each coordinate line, multiplying the four bounds to the power $1/3$, and applying H\"older successively in the four variables. Apply it to $|f|^3$, use Cauchy--Schwarz, and compare the metric densities and cotangent norms.

Let $\nabla$ include both connections and put $F=F_A$. Bianchi and $d_A^*F=0$ give, in an orthonormal normal frame,
\[
 (\nabla^*\nabla F)_{ij}
 =\sum_a\bigl([\nabla_a,\nabla_i]F_{ja}+[\nabla_a,\nabla_j]F_{ai}\bigr).
\]
Each commutator acts by a bracket on the coefficients and by Riemann curvature on each covariant index. Using $|[U,V]|\leq4|U||V|$ gives $|\nabla^*\nabla F|\leq C(K+|F|)|F|$, for example with $C=512$ by summing components. Hence $u=(|F|^2+\tau^2)^{1/2}$ satisfies $-\Delta u\leq Vu$ for $\Delta=\operatorname{div}\operatorname{grad}$, $V=C(K+|F|)$, by $|du|\leq|\nabla F|$.

For any such subsolution, a cutoff $\eta$, $a\geq2$ and $w_0=\eta u^{a/2}$, test by $\eta^2u^{a-1}$. Cauchy's inequality bounds $\int\eta^2u^{a-2}|du|^2$ by
$2\int Vw_0^2/(a-1)+4\int |d\eta|^2u^a/(a-1)^2$. Thus
\begin{equation}\label{eq:moser}
 \norm{w_0}_4^2\leq S\left(10\int |d\eta|^2u^a+2a\int Vw_0^2\right).
\end{equation}
Choose $\epsilon$ so that $4SC\sqrt{8\pi^2\epsilon}<1/2$. At $a=2$ absorb the $|F|$ term by H\"older. Use a linear radial cutoff from radius $2-\rho$ to $7/4$ with $0<\rho<1/4$, whose squared gradient is at most $1/(\lambda(1/4-\rho)^2)$. Letting $\tau\downarrow0$ and then $\rho\downarrow0$ gives
\[
 \norm{F}_{4,B_{7/4}}^2\leq 2S(160/\lambda+4CK)\,8\pi^2\epsilon.
\]
We now have a bound $W$ for $\norm{V}_{4,B_{7/4}}$. For nested radii $r<R$ there, use $\int Vw_0^2\leq W\norm{w_0}_4\norm{w_0}_2$ and Young's inequality in \eqref{eq:moser}. This yields
\begin{equation}\label{eq:double}
 \norm{u}_{2a,B_r}\leq
 \left(\frac{20S}{\lambda(R-r)^2}+4a^2S^2 W^2\right)^{1/a}
 \norm{u}_{a,B_R}.
\end{equation}
For $a_j=2^{j+1}$ and radii $r+(R-r)2^{-j}$, the bracket at step $j$ is bounded by $4^j H$ where $H=80S/(\lambda(R-r)^2)+16 S^2 W^2$. Since $\sum 1/a_j=\sum j/a_j=1$, the product is at most $4H$. This bounds $|F|$ on radius $3/2$ from its initial $L^2$ bound.

Write $T_m=\nabla^m F$, $r_m=1+2^{-m-1}$. The equation for $\nabla^*\nabla T_m$ is a sum of contractions of
\[
 (\nabla^i\mathrm{Rm})\otimes T_{m-i},\qquad T_i\otimes T_{m-i}
 \quad(0\leq i\leq m).
\]
One generates the terms by differentiating the preceding identity and commuting the new derivative through the two contracted derivatives. At each interchange apply curvature on each tensor index and the bracket on the coefficient. Summing absolute bounds over the four choices of each contracted index computes bounds for the contractions. Suppose orders through $m-1$ are bounded on radius $r_{m-1}$. If $M,N$ bound $|T_{m-1}|,|\nabla^*\nabla T_{m-1}|$ there, testing by $\eta^2T_{m-1}$ with cutoff of gradient bound $L$ to the midpoint radius $t=(r_{m-1}+r_m)/2$ gives
\[
 \norm{T_m}_{2,B_t}^2\leq\operatorname{vol}(B_2)(2MN+4L^2M^2).
\]
The order $m$ contractions give $|\nabla^*\nabla T_m|\leq A|T_m|+D$ with known $A,D$. Apply \eqref{eq:double} to $(1+|T_m|^2)^{1/2}$ with constant potential $A+D$ from radius $t$ to $r_m$. This completes the induction.

In the frame obtained by radial transport the connection form satisfies
\[
 a_i(y)=\int_0^1 t y^jF_{ji}(ty)\,dt,
\]
by differentiating $t a_i(ty)$ and using $y^ia_i=0$. The covariant bounds through order $m$ and ordinary bounds for $a$ through order $m-1$ bound the ordinary order $m$ derivatives of $F$. Differentiating the integral gives the next bounds for $a$. Undoing the scaling costs $b^{-m-1}$. Finally a transition $g_{BC}$ from $C$ to $B$ satisfies $dg_{BC}=g_{BC}a_C-a_Bg_{BC}$. Its entries are bounded by one, so differentiation and chart changes give the claimed overlap bounds.
\end{proof}

\subsection{A compact space of presentations of ideal solutions}\label{sec:ideal}

An ideal solution at charge $k$ consists of a smooth ASD background of the specified $w_2$ and charge $k-\ell$, and distinct points carrying positive integer masses of sum $\ell$. Require \eqref{eq:inc} only for the indices whose \emph{closed} supports miss these points. Retain arbitrary marks for the other indices. We allow reducibles here, interpreting incidence on a representative, where its vanishing is gauge invariant. We also allow ideal solutions that are not limits of solutions of charge $k$.

\begin{proposition}\label{prop:ideal}
Uniformly in the finite data there is an effectively closed subset $\mathcal Z$ of a computable product of compact intervals presenting exactly the above ideal solutions. There may be many presentations of one solution. Coverage of $\mathcal Z$ by any enumerated union of open cylinders is semidecidable. The construction also works for a subset of the equations and at any of the indicated charges.
\end{proposition}
\begin{proof}
We give the tests defining the set. An effectively closed set is one whose complement is an enumerable union of rational open cylinders. A finite family of cylinders covers the product precisely when it covers in the finitely many coordinates used, a rational box test. To test a proposed cover of the closed set, add the enumerated complement and search for a finite subcover of the product. Compactness proves this test complete, including for an empty proposed cover.

We will frequently impose a closed condition when an open hypothesis holds. Its failure is the conjunction of the open hypothesis with a strict violation. A computation on previously valid data can be used for this purpose even if it need not halt elsewhere. Give it coordinate values to requested accuracies by strict rational enclosures, and enumerate its finite accepting transcripts. Each determines open cylinder bounds under which the given answers are possible. On valid data all permissible answers must be sound, and a strict violation eventually has such a witness. Invalid data have already been excluded. This proves the relative version of the test and explains why no choice on equality cases is needed.

\subsubsection*{The measure and the local fields}
Record a positive measure $\nu$ of mass $k$ by its integrals on rational piecewise linear functions on successive barycentric subdivisions of the marked complex. Bound each coordinate by $k$ times the supremum norm. Require rational linearity, positivity on functions nonnegative at the vertices of a common subdivision, and the value on $1$. These are closed tests. Density and the representation theorem for positive functionals give exactly the measures asserted. Integrals of computable continuous functions are computable by uniform approximation, using the computable marking and its inverse on compact sets. Store the marks in compact semialgebraic models.

Choose continuous computable $0\leq\chi_B\leq1$, equal to one on $2B$ and supported inside $3B$. Call $B$ active when
\[
                         \int\chi_B\,d\nu<\epsilon .
\]
Reserve coordinates for local connection forms on each $B$ and transition matrices on overlaps, using Lemma~\ref{lem:radial} for the interval bounds. Impose their tests only when all the balls concerned are active. Specifically, store all component derivatives at rational points of all rational closed coordinate subcubes compactly contained in each domain. Require the bounds, consistency, and the Lipschitz inequalities from the next derivative bounds on each subcube. Require also, for each recorded component $f_\alpha$ and coordinate segment in such a subcube with rational endpoints,
\[
 f_\alpha(x+t e_i)-f_\alpha(x)
      =\int_0^t f_{\alpha+e_i}(x+s e_i)\,ds .
\]
The Lipschitz bounds give continuous extensions and effective quadrature, or one can impose all Riemann-sum inequalities with their mesh errors. These identities show that the continuous extensions are the derivatives of the order-zero entries. Overlapping descriptions agree by tests on dense subsets, evaluating at changed coordinates by these same moduli of continuity. From a presentation supplied as an oracle this gives the fields in any finite smooth norm on compact subdomains. No computability of an individual presentation is assumed.

Impose skew symmetry, $SO(3)$ membership, the transition law, the cocycle equations, and $F^+=0$ by equality at dense samples. Impose $\nu=q(A)$ inside each active ball by integration against a countable dense family of compactly supported test functions there, for example rational combinations of interior piecewise linear hats on subdivided rational boxes, extended by zero. These tests are closed. In particular curvature measures agree on all overlaps.

Let $S$ consist of the atoms of mass at least $\epsilon$. It is finite. No active ball contains such a point. At every other point there are arbitrarily small active balls, by continuity of measure on shrinking neighborhoods. Hence the active balls cover exactly $Y\setminus S$. There the equations give a smooth connection on a smooth three-plane bundle, with the prescribed density, so no smaller atoms or other singular measure can occur. The connection has finite energy. Removable singularities give an extension over $S$, with a possible change of gauges near the punctures. For the smooth-metric version use \cite[Theorem 4.10]{FLI} on a geodesic ball with zero perturbations and zero spinor. The punctured ball retracts onto $S^3$, so the bundle lifts to $SU(2)$ there, with the required finite energy. Only existence of this extension is needed. An isomorphism between smooth extensions on the punctured ball that preserves the connections also extends. Its first-order intertwining equation bounds the derivative, hence it has a unique limit at the puncture by paths of length $O(r)$ inside radius $r$. The same equation then gives smoothness.

\subsubsection*{Integer masses}
The local tests alone would allow fictitious fractional losses. For every rational coordinate ball $D$ compactly contained in a chart, orient $\partial D$ as its boundary. Whenever $\partial D$ has a finite active cover, impose
\begin{equation}\label{eq:cs}
 e^{2\pi i\nu(D)}=e^{2\pi i\,\mathrm{CS}_{\partial D}(A)},\qquad
 \mathrm{CS}_{\partial D}(A)=\frac{1}{32\pi^2}
 \int_{\partial D}\operatorname{tr}_3\left(a\wedge da+\tfrac23a\wedge a\wedge a\right).
\end{equation}
The right hand side uses any oriented orthonormal trivialization on the sphere. Two choices differ in the integral by an integer. Indeed the transgression formula and clutching on two four-balls express the difference, up to sign, as the charge on $S^4$. Such a bundle lifts to $SU(2)$ and its charge is the integral second Chern number.

One can certify finite active coverage of a specified compact set by shrinking a finite cover to compact subsets in the chart interiors. The candidate sets can be semialgebraic. The coverage and the strict activation tests have finite witnesses. A cover of the sphere gives a smooth collar free of atoms, so $\nu(\partial D)=0$. Integrate continuous inner and outer cutoffs for $D$ until the difference is sufficiently small. This computes $\nu(D)$ without knowing the distances of the atoms to the sphere.

For the other side of \eqref{eq:cs}, embed the cocycle bundle in a finite trivial bundle by local frames weighted by smooth cutoffs with squared sum one. The projector has blocks given by the transitions times the two cutoffs, extended by zero. On $S^3$ the bundle is trivial since $\pi_2(SO(3))=0$. Dovetail over projected triples of ambient polynomial sections, testing for a uniformly positive oriented determinant. Apply polar orthonormalization to a successful triple. Uniform approximation and compactness ensure success. All operations, including the derivatives for the integral, are computable on the active data. A strict mismatch in \eqref{eq:cs} is therefore an open violation.

For each atom there exists a rational $D$ isolating it with boundary covered by active balls. Use a frame of the extended bundle on $D$ and Stokes' theorem. The right hand side of \eqref{eq:cs} is the exponential of $2\pi i\int_D q(A_{\rm ext})$. The difference in the exponents divided by $2\pi i$ is exactly the atom's mass, so this mass is an integer. The algorithm never has to locate the atom. It enumerates violations on all the balls in parallel and uses only those for which the collar test succeeds. Conversely, an extended connection with integer bubbles satisfies every such condition.

\subsubsection*{Bundle type and retained equations}
For every simplicial mod-two two-cycle in the successive subdivisions, whenever its support has a finite active cover, require the bundle on the support to pair with that cycle as $v\bmod2$. To test this, subdivide further until the open vertex stars on the support have assigned active frames on their closures and each transition on the intersections lies in a certified small evenly covered ball in $SO(3)$. Such choices exist by uniform continuity on a finite shrinking. Lift each pair transition to $SU(2)$ in one sheet, with inverse for the opposite order. The signs of the triple products on the triangles are decidable by approximation since the values are $\pm1$. This is the obstruction cocycle for $w_2$. Pairing and comparison are finite. The marking need only be continuous here. Every class in $H_2(Y;\Z/2)$ has a cycle in the complement of $S$ by excision at points. Such a compact cycle can be represented simplicially in a sufficiently fine subdivision disjoint from $S$, by taking the subcomplex of small simplices meeting its image with their faces and using simplicial homology there. Hence all required pairings hold on the extension. Its charge is $k-\sum_{x\in S}\nu(\{x\})$ by the density identity. The bundle argument of Subsection~\ref{sec:donaldson} determines its type.

Whenever $U_i$ has a finite active cover impose \eqref{eq:inc}. This is a closed test on that domain, by subdividing paths into finitely many pieces with active frames, computing the transports and switching by the transitions. The cutoff extensions are continuous, including at a zero of a cutoff. This test applies exactly for $U_i\cap S=\varnothing$. Thus every valid presentation gives an ideal solution. Conversely take any such solution, use its total measure including the atoms, choose radial frames independently on active balls, and use their actual transitions. Indeed $2B$ then misses all atoms and has energy below $\epsilon$. All imposed bounds and tests hold. Unused coordinates can be filled arbitrarily within their intervals.
\end{proof}

\begin{corollary}\label{cor:converge}
For a smoothly converging sequence of metrics and converging coefficients in a fixed finite family, sequences of such solutions have subsequences converging to ideal solutions. On compact sets away from the limiting atoms the convergence is smooth after bundle identifications. If every member has an atom, the limit has one.
\end{corollary}
\begin{proof}
Use common bounds and threshold from Lemma~\ref{lem:radial} on the compact family consisting of the sequence and its limit. No effective description of this family is needed. Re-encode the solutions with these bounds and pass to a subsequence in the product. Every finite collection of balls active at the limit is eventually active. All tests pass to the limit by the same relative continuity, including \eqref{eq:cs}. On a compact subset covered by such balls the transition and connection forms converge smoothly on smaller charts by the derivative bounds. Average the local frame identifications with a subordinate partition of unity. In each local frame this average tends smoothly to the identity since the transitions converge. Its polar part gives the desired isometry for large indices. A finite active cover of all of $Y$ at the limit would exclude atoms in the sequence eventually. For fixed-determinant local representatives there is a lifting detail. Fix the same determinant line with connection at all levels, and identify the rank-two bundles over each $U_i$ preserving determinant, possible since the tubes retract onto points or surfaces. To compare all surviving supports take as compact core $Y$ minus disjoint small open balls about the limiting atoms, still containing the supports. This core is simply connected by van Kampen. The oriented three-plane identifications just constructed lift there to determinant-preserving unitary identifications, since the obstruction is in $H^1$ of the core with mod-two coefficients. Smooth convergence of the adjoint connections thus gives convergence of the connections with fixed determinant. Restricting these same lifts gives convergence in the determinant-one restriction quotients, even when a surface has positive genus. Consequently fixed smooth classical sections pass to the limit on the retained supports whenever the limiting restrictions are irreducible.
\end{proof}

\subsection{Transversality and comparison with the Donaldson count}\label{sec:compare}

Call a datum \emph{good} if the full system has no ideal solutions with positive loss and every ordinary marked solution is irreducible and regular. Here regular means that the linearization in a local slice, with the marks included, is invertible. This implies surjectivity for the uncut ASD operator at that solution, by projecting onto the ASD and gauge rows. No condition at unrelated connections is included in this definition.

\begin{lemma}\label{lem:open}
Goodness is open for smooth metric variations and variations of coefficients in any fixed finite family of pairs. The signed number $N$ of marked solutions is finite and locally constant there.
\end{lemma}
\begin{proof}
Corollary~\ref{cor:converge} implies compactness modulo gauge at a good datum and precludes a sequence of ideal solutions with positive loss approaching it. Ordinary solutions are isolated by the implicit function theorem in a Coulomb slice. They therefore form a finite set of marked orbits. Each continues uniquely for nearby parameters, with unchanged sign, using a fixed slice and identifying nearby self-dual bundles by projection. Smooth convergence after bundle identifications puts every solution of a converging sequence into such a slice neighborhood eventually, after passage to a subsequence. This excludes extra solutions. The local slice assertions also follow from the quantitative proof in Subsection~\ref{sec:asdchart}. For varying metrics only finitely many coefficient derivatives are needed for the local implicit function theorem. The compactness argument uses a smoothly convergent sequence, which suffices since the smooth topology is metrizable.
\end{proof}

\begin{proposition}\label{prop:good}
Good data occur among the finite recipes of Subsection~\ref{sec:donaldson}. For \emph{every} good datum, with the determinant orientation specified in Subsection~\ref{sec:asdorientation},
\begin{equation}\label{eq:donaldsonanswer}
                    D^w_{X,o}(z)=\frac{N}{4^{\,n}2^{\,s+1}} .
\end{equation}
\end{proposition}
\begin{proof}
We give the existence and comparison arguments together. Work first at a smooth metric regular and irreducible on all levels as in Subsection~\ref{sec:donaldson}. For existence use just the finite pairs constructed there. For comparison allow also, at each index, a second choice of the classical local representative on $U_i$ from \cite[pp.~14--19]{KM}. For a doubled surface this is a zero of a line section representing $\mu([B_i])$. For a point take a classical pair on the complexified base-point bundle and use its kernel line as in \eqref{eq:inc}. These bundles agree on restriction by the universal bundle construction \cite[Lemma 2.6]{KM}. Use smooth generic classical sections simultaneously for all their subsets and levels. This is the usual transversality of local representatives on the irreducible moduli spaces. More explicitly, at any point of a partial intersection, local section variations supported near the image in the restriction space span the fiber. Independent variations work for all the indices. The finite-dimensional transversality argument on a countable compact exhaustion, or the generic section construction of \cite[Section 2(ii)]{KM}, gives simultaneous transversality. For point pairs one takes transversality to both rank strata. This implies regularity of the projective equation also at rank zero, where arbitrary matrix variations surject on restriction to any line. No classical choices have to be computed.

\subsubsection*{Descending through the levels}
Omit a set $J$ of indices and their marks, and put $h(J)=\sum_{i\in J}u_i$. Consider every system of the allowed choices at the other indices for which
\[
                          h(J)\leq 4\ell+2 .
\]
At level $\ell$ its expected dimension is $h(J)-8\ell$. In particular all these systems must be empty for $\ell\geq1$ if transverse. We arrange this by induction in \emph{decreasing} order of $\ell$, and then arrange transversality at $\ell=0$.

Suppose the required emptiness holds at all deeper levels. At the current level every indicated zero set is compact. Indeed an additional loss $a>0$ at $j\leq a$ points can remove only the conditions on supports meeting the points. By \eqref{eq:supportweight} their added weight is at most $4j$. The surviving system would have omitted weight at most $4(\ell+a)+2$ and would have a zero on a deeper level, a contradiction. Corollary~\ref{cor:converge} gives the convergence on every retained support. The same argument works with coefficients converging in any fixed finite enlargement of the family. In particular deeper emptiness persists locally in that enlargement. At the deepest level the charge precludes any further loss. Notice that the exclusion is imposed on the background connection alone for every possible omitted subset. No location for a bubble has to be prescribed.

On the smooth partial intersection of the classical conditions times the remaining mark spaces, the holonomy variations span the remaining equation fibers at each zero. Select finitely many such directions by compactness of the zero set, and take the union for the finitely many systems at this level. In this finite enlargement, for sufficiently small coefficients all zeros are in the spanning neighborhoods, by the same convergence argument. On these neighborhoods the universal section is transverse. Its finite-dimensional zero manifold is smooth, since local families of smooth ASD connections are smooth in every finite norm by elliptic regularity in the slice. Sard's theorem for the projection to the coefficient space gives simultaneous transversality arbitrarily close to the initial choice. Empty systems remain empty, and systems involving only classical sections were already transverse. This proves the induction. At the top it supplies both the full transverse systems and the transverse systems omitting any one surface. The full systems have no ideal boundary since a loss $\ell>0$ discards at most $4\ell$ degrees.

For the pure holonomy construction only finitely many directions have now been used. Approximate their coefficients by complex rationals and the metric smoothly by the finite recipes. Lemma~\ref{lem:open} proves existence of good enumerated data. This step is necessary since a residual set alone need not contain a member of a prescribed countable dense set.

For comparison, start with \emph{any} good datum. By Lemma~\ref{lem:open} first move the metric slightly to one regular and irreducible on all levels without changing the count. Choose the classical sections there and run the mixed induction, starting at the given holonomy coefficients. At each finite enlargement choose the change small enough to preserve the original full count, again by Lemma~\ref{lem:open}. There are finitely many stages. We can now compare using the stronger simultaneous conditions.

\subsubsection*{Point insertions}
One cannot use the preceding compactness proof after omitting a point. The estimate $4+4-8=0$ permits a one-bubble limit. Instead interpolate all point pairs to the classical ones, using linear interpolation on the same local bundles. Start with constant paths for the holonomy surface pairs. For both points and surfaces add independent finite holonomy variations multiplied by $t(1-t)$ for $0\leq t\leq1$. On each lower level require emptiness for every omission with $h(J)\leq4\ell$. The expected dimension including time is
\[
                         1+h(J)-8\ell\leq1-4\ell<0
                         \quad(\ell>0).
\]
The descending argument just given applies with the compact time interval. At the endpoints all these lower systems are empty and the full top systems regular. At any interior zero the added directions span every retained target, since $t(1-t)>0$ and the variations include the surfaces. At an endpoint transversality in the fixed-time variables suffices. Compactness gives the same finite choice of directions as before, and Sard's theorem applies also to the boundary restrictions. The result is a compact oriented one-manifold whose only boundary is its two endpoint counts with opposite signs. They agree. At the classical end each point pair has rank one at every full zero. Removing its line mark preserves the complex normal orientation by the calculation after \eqref{eq:slant}.

\subsubsection*{Surface insertions}
Keep the resolved classical point equations and replace the surfaces one at a time, with the exceptional one last. Omit just the surface being replaced. The remaining equations cut out a compact closed oriented two-manifold $R$, possibly empty. Indeed after bubbling the omitted weight is at most $2+4\ell$, covered by the induction. Let $f:R\to\cM_k(Y)$ forget the other marks. The holonomy count for the omitted index on $R\times B_i\times\mathbb {CP}^1$ is the Euler number of the pulled-back incidence bundle, hence by \eqref{eq:slant} is
\[
                        4\langle f^*\mu([B_i]),[R]\rangle .
\]
The classical line section gives the pairing without the factor four. We keep all the other marks on $R$, even if a point pair has rank zero somewhere on a mixed residual cycle. At full transverse zeros its kernel line is unique. On the final residual cycle involving only classical representatives, rank zero is absent by the simultaneous classical rank-stratum transversality, since its codimension is twelve in place of four. This argument requires no embedding property of $f$. Every mark dimension and normal rank is even, so the regrouping introduces no sign.

Thus use weight $1/4$ per incidence equation, including the point equations, and $1/2$ per doubled homology class. In particular the exceptional insertion is the pairing with $\mu(e)$ on the last compact residual cycle, equivalently half the pairing with $\mu(2e)$. This implements the exceptional insertion of \cite[(2.8)--(2.9)]{KM} while respecting the even-restriction hypothesis on the line construction. The lift $v$ itself pairs oddly with $e$. We have exactly the blowup definition with the negative-quarter slant convention. See also \cite[(3.30)--(3.31)]{FLII} for the charge and exceptional insertion. This proves \eqref{eq:donaldsonanswer}.
\end{proof}

\subsection{Recognition and separation of gauge orbits}\label{sec:asdchart}

We work on the fixed bundle $P$ at the top level. In this subsection $B$ denotes a connection center and $r$ a chart radius. Use fixed background Sobolev norms, $H^6$ for connection differences and $H^7$ for gauges. In the following spectral and energy estimates the subscript $2$ denotes $L^2$. Use Frobenius norms on matrices in the following estimates, incorporating any norm conversions into the bounds. Write $z'$ for oriented real coordinates on the product of mark spaces translated to a proposed center, and $R(A,z')$ for the $n$ complex three-vector equations in local frames. For a line $[1:\zeta]$ use $T_i(1,\zeta)$, and analogously in the other chart. The coordinate and frame changes preserve orientation. Verify that the closed balls under consideration stay inside these charts.

\begin{proposition}\label{prop:asdchart}
One can enumerate certificates for single regular irreducible marked solutions together with relatively open subsets of $\mathcal Z$ containing exactly all presentations of those orbits. There is a positive test for pairwise separation. Any finite set of distinct regular irreducible marked solutions admits such certificates passing all the separation tests.
\end{proposition}
\begin{proof}
We give the details because a bound for gauges close to the identity would by itself be insufficient.

\subsubsection*{Uniqueness for the full gauge group}
At a smooth proposed connection center $B$, let $\Delta_B=\nabla_B^*\nabla_B$ on the real bundle $\operatorname{End}_0 P$ of \emph{all} traceless endomorphisms. Search for a rational $\theta$ such that
\begin{equation}\label{eq:gap}
             \norm{(1+\Delta_B)^{-1}}_{L^2\to L^2}<\theta<1 .
\end{equation}
The shifted solve has a computed bound into $H^2$. Truncating the output as in Lemma~\ref{lem:nets} gives a finite-rank approximation with effective tail. By self-adjointness its rows are represented by applying the shifted solve to the smooth truncation test sections. Gram matrices compute its norm. At an irreducible center there is no parallel skew endomorphism. A nonzero parallel symmetric traceless endomorphism would have a simple eigenline, which on the simply connected manifold has a parallel unit vector. Thus the compact positive inverse in \eqref{eq:gap} has norm less than one. By the spectral theorem the test gives
\[
 \norm{u}_2\leq C\norm{\nabla_B u}_2,\qquad C^2=\theta/(1-\theta)
 \quad (u\in\operatorname{End}_0 P).
\]
In particular $\Lambda_B=d_B^*d_B$ on skew sections has a computable inverse $H^5\to H^7$ of norm bounded by $\beta_0$. Indeed the $L^2$ inverse bound is $C^2$, elliptic regularity gives the higher bounds, and the residual search of Section~\ref{sec:preprocessing} applies.

For an oriented isometry $g$ put $t=\operatorname{tr}g\in[-1,3]$. Then
\[
 |g-I|^2=2(3-t)\leq 3(3-t^2/3)=3|g-(t/3)I|^2.
\]
The traceless projection is parallel, so $\norm{g-I}_2\leq\sqrt3 C\norm{\nabla_B g}_2$. Take $S$ with $\norm{a}_\infty\leq S\norm{a}_{H^6}$ and require $2\sqrt3 CSr<1$. If $B+b$ and $B+c$ in the closed radius $r$ ball satisfy both Coulomb conditions and $g$ intertwines them, then
\[
             \nabla_Bg=gc-bg=(c-b)+(g-I)c-b(g-I).
\]
Pair with $\nabla_Bg$. The term $c-b$ is orthogonal to $\nabla_Bg$ by integration by parts and the two Coulomb conditions. The resulting bound is
$\norm{\nabla_Bg}_2^2\leq2\sqrt3 CSr\norm{\nabla_Bg}_2^2$.
Hence $g=I$ and $b=c$, including for stabilizers.

Require also that for $\norm{a}_{H^6}\leq r$ and $0\leq t\leq1$,
\begin{equation}\label{eq:mixed}
                  d_{B+ta}^*d_{B+a}:H^7\longrightarrow H^5
                  \quad\text{be invertible}.
\end{equation}
With $L_a=[a,\cdot]$ the difference from $\Lambda_B$ is
$d_B^*L_a+tL_a^*d_B+tL_a^*L_a$. Sobolev multiplication gives a bound $K_1r+K_2r^2$, so require $\beta_0(K_1r+K_2r^2)<1$. At $t=0$ this splits any variation uniquely into a slice vector and an orbit vector. The inverse function theorem for the gauge action gives a local quotient chart.

\subsubsection*{The actual Newton problem}
Solve, in the product ball of radius $r$ about zero,
\begin{equation}\label{eq:asdg}
              G(a,z')=(-d_B^*a,\sqrt2\,F_{B+a}^+,R(B+a,z'))=0.
\end{equation}
The scalar target is the full space of skew sections. The first two rows take values in $H^5$. Their index is $d_Y$, and the difference between the number of real incidence equations and the mark dimension is $d_Y$. For a fixed background $B_0$ use the parametrix of Subsection~\ref{sec:inverse} for $-d_{B_0}^*\oplus\sqrt2\,d_{B_0}^+$, extended by zero on finite factors. Apply \eqref{eq:inverse} to $DG(0,0)$.

Here are details of norm effectivity in this application. The infinite block differs from the fixed operator by order zero. The two defects gain at least one derivative. More precisely each extends boundedly from its source with Sobolev order reduced by one to the original target, leaving finite factors unchanged. This follows from the shifted inverses, multiplication by smooth coefficients, and the $H^5$ bound for the incidence rows in Subsection~\ref{sec:donaldson}. In the defect on the equation space those rows follow the parametrix $H^4\to H^5$. Smooth correction rows composed with a differential block have the same extension by integration by parts. Truncate the \emph{input} to each defect as in Lemma~\ref{lem:nets}. The error has a computed bound tending to zero and the output columns are computed on smooth vectors. The input rows have computable Riesz representatives. This proves the norm tests without any distributional adjoint calculation for holonomy. An upper bound for the parametrix plus correction itself follows from the shifted estimates.

For the approximate inverse $P_0$ so obtained take bounds $\beta\geq\norm{P_0}$, $\alpha\geq\norm{P_0G(0,0)}$, $M\geq\sup\norm{D^2G}$ on the ball. The quadratic curvature and the bounds of Subsection~\ref{sec:donaldson} supply $M$. With $a_0$ the source defect bound require
\[
                 q_0=a_0+\beta Mr<1,\qquad \alpha+q_0r<r .
\]
Lemma~\ref{lem:newton}'s contraction proof gives an interior zero and invertibility of the derivative throughout the ball. The zero is smooth by bootstrapping the first two equations with the fixed elliptic operator at $B$. Its orbit is free by the preceding uniqueness argument. At the zero the ASD and incidence derivatives annihilate orbit directions. By \eqref{eq:mixed} invertibility is therefore exactly regularity of the marked quotient problem.

\subsubsection*{An open test on all presentations}
We next describe the open set used for coverage. First require a finite active cover of $Y$. It supplies the encoded bundle $P_c$ and connection $A_c$. As in the sphere construction embed $P_c$ and $P$ by isometries $j_c,j$ into trivial bundles, using cutoffs with squared sum one. Dovetail over matrix polynomials $M_0$ and test $\inf_Y\det L>0$ for $L=j_c^*M_0 j$. On success put
\[
               f=L(L^*L)^{-1/2},\qquad h=f^*A_c-B .
\]
This computes $h$ in $H^6$ from local data. A determinant lower bound and matrix upper bound give a spectral gap for $L^*L$. A scaled binomial series computes its inverse square root with derivatives, since differentiating any fixed number of times introduces only polynomial factors in a geometric tail. The $f$ so obtained are dense in smooth oriented identifications in $C^7$. Indeed, given one such identification $f_*$ approximate $j_cf_*j^*$ before projection. An identification intertwining smooth connections is smooth by its first-order equation.

We must accommodate the error in this approximation. For $u$ an $H^7$ skew section put
\[
 T(h,u)=e^{-u}d_B e^u+e^{-u}he^u,\qquad \Psi(h,u)=d_B^*T(h,u).
\]
Then $D_u\Psi(0,0)=\Lambda_B$. On the unit balls compute $M_1,M_2$ with
\[
 \norm{D_u T}\leq M_1,\qquad
 \norm{D_u\Psi(h,u)-\Lambda_B}\leq M_2(\norm{h}_{H^6}+\norm{u}_{H^7}).
\]
Indeed rescale the $H^7$ algebra norm by a product constant to be submultiplicative. The exponential series and its first and second derivative series on radius $D$ are bounded by $\norm{I}+e^D$, counting at most $j$ and $j(j-1)$ differentiated terms in degree $j$. The product and first-order bounds give the displayed constants. Require $r<1$ and $\beta_0M_2r<1/2$ for the chart. Search for rational $0<\rho<1$ with
\begin{equation}\label{eq:recenter}
 \begin{split}
 \norm{(h,z')}+M_1\rho&<r,\qquad q=\beta_0M_2(r+\rho)<1,\\
 \norm{\Lambda_B^{-1}d_B^*h}_{H^7}+q\rho&<\rho .
 \end{split}
\end{equation}
On the radius $\rho$ ball the map $u\mapsto u-\Lambda_B^{-1}\Psi(h,u)$ is a contraction into the interior. Its fixed point puts the pair in the open slice ball. Conversely, for a representative already in that ball with $d_B^*h=0$, all sufficiently small $\rho>0$ work. The strict tests persist under approximation of the identification. Thus every presentation of the Newton orbit passes this search, and every valid presentation passing it represents that orbit. By the finite transcript argument of Proposition~\ref{prop:ideal} this is an enumerable relative open, disjoint from all presentations with atoms.

\subsubsection*{Separation and completeness}
For two proposed balls first allow a strict separation test on the embedded mark coordinates, using upper Lipschitz bounds times the radii for their errors. Alternatively enumerate finite collections $\mathcal L$ of based coordinate polygonal loops, of common length upper bound $L$, and test
\begin{equation}\label{eq:separation}
 \min_{g\in SO(3)}\max_{\gamma\in\mathcal L}
 \norm{H_\gamma(B_i)g-gH_\gamma(B_j)}_{\rm F}
                     >LS(r_i+r_j).
\end{equation}
Fix a common fiber frame at the base point. The minimum is computable by finite nets since the objective is $2$-Lipschitz in $g$. Variation of transport bounds the error for each connection by $LSr_i$ or $LSr_j$. Thus the test separates the whole gauge saturations. Use a dense family of loops obtained by sufficiently fine subdivision and approximation of vertices in common charts. If no finite list gave a positive minimum for two exact connections, compactness of $SO(3)$ would give a common intertwiner for all the loops and hence by continuity for every based loop. For a path $\gamma$ from the base point to $x$, the matrix $H_\gamma(A_i)gH_\gamma(A_j)^{-1}$ would then be path independent. Smooth local path families show that it is a smooth intertwining gauge. Thus distinct connection orbits are detected by a finite list. Equal connection orbits with different marks are separated by the first test.

Finally at an exact regular irreducible center the gap test holds and the derivative is invertible. One fixed smooth finite-rank correction makes the defects less than $1/4$, so the same correction works with relaxed strict bounds at nearby smooth centers. All small-radius estimates can be kept locally bounded. For instance for $w_0=(1+\Delta_B)^{-1}f$ the energy identity bounds its $H^1$ norm in terms of $\norm{f}_2$ and a fixed supremum bound on $B-B_0$. Use
\[
 w_0=(1+\Delta_{B_0})^{-1}\big(f+(\Delta_{B_0}-\Delta_B)w_0\big)
\]
successively in higher orders, since the difference has order one. The resolvent identity gives continuity of the norm in \eqref{eq:gap}. The other bounds use only finitely many smooth seminorms. Choose an arbitrarily small radius first. At the exact center, $h=0$ and $z'=0$, fix a small rational $\rho$ giving strict margins in \eqref{eq:recenter} with locally uniform bounds. Approximate the center so closely that the residual inequality holds and \eqref{eq:recenter} still holds with $h=A_*-B$ for the intended solution $A_*$ and with its exact marks in the new coordinates. This puts that particular orbit in the certified ball. Density of the center recipes and the strict tests then give certificates. For finitely many distinct roots shrink and approximate so that the mark or loop tests also succeed.
\end{proof}

\subsection{The Donaldson orientation}\label{sec:asdorientation}

We need an absolute sign, including when the top bundle does not split. The difficulty is that the closed-manifold normalization starts on one bundle and the solution can lie on a bundle of different second Chern number. An almost complex structure allows us to make just one comparison at a split connection. Instanton addition enters the proof of the sign rule only.

\begin{lemma}\label{lem:donorientation}
There is an algorithm computing the Donaldson sign of each certificate of Proposition~\ref{prop:asdchart} from the lift $v$ and homology orientation $o$.
\end{lemma}
\begin{proof}
Write $q=b^-(Y)\geq1$. The form of $Y$ is odd, indefinite and unimodular, hence integrally diagonal by the classification of odd indefinite unimodular forms \cite[Theorem 1.2.21]{GSt}. In a diagonal basis put 3 in $(p+1)/2$ positive positions and 1 elsewhere. This gives a characteristic class $c$ with
\[
            c^2=p-q+4(p+1)=2\chi(Y)+3\sigma(Y).
\]
The spin$^c$ bundle for $c$ has $4c_2(S^+)=c^2-p_1(TY)-2e(TY)=0$, using evaluation in top degree. The identity follows by taking the adjoint bundle $\Lambda^+$, whose first Pontryagin class is $p_1(TY)+2e(TY)$ by the splitting principle. The obstruction to a nowhere-zero positive spinor is thus zero. Its traceless square gives a nowhere-zero self-dual form after identifying $i\Lambda^+$ with $\Lambda^+$. Search over smooth finite recipes projected to $\Lambda^+$, testing for a positive uniform lower norm bound. Normalize a successful form $\omega$ to length $\sqrt2$. It defines an orthogonal almost complex structure $J$ by $g(Ju,v')=\omega(u,v')$. Any such choice works.

\subsubsection*{An orientation in every charge}
In the conventions of \cite[(3.4), (4.1)]{Don} use
\[
                 D_A=(-d_A^*,\sqrt2\, d_A^+).
\]
The positive scaling fixes a convenient symbol normalization. On the source define $I_1$ by identifying real one-forms with their $(0,1)$ parts. On the target take $I_0(1)=\omega/\sqrt2$, $I_0(\omega/\sqrt2)=-1$, and multiplication by $i$ via the $(0,2)$ part on the remaining plane. These act on the form factors alone. At $e^1$ in a unitary coframe with $\omega=e^{12}+e^{34}$ the real principal symbol sends the coframe to
\[
  1,\quad \omega/\sqrt2,\quad (e^{13}-e^{24})/\sqrt2,\quad
                  (e^{14}+e^{23})/\sqrt2 .
\]
These are successive complex pairs. Unitary equivariance proves complex linearity of the symbol for every covector. Therefore
\[
                  C_A=(D_A-I_0D_AI_1)/2
\]
is complex linear and $C_A-D_A$ has order zero. Transport the complex orientation of $C_A$ along the segment to $D_A$, obtaining $j_J(A)$ on $\det\ker D_A\otimes(\det\coker D_A)^*$. This orientation varies continuously even at reducibles and is gauge invariant.

Use the split bundle $\C\oplus L_v$, $c_1(L_v)=v$, with a smooth split connection $s_0$. In the decomposition of its adjoint as $\R\oplus L_v$ take the real diagonal generator $\operatorname{diag}(-i,i)$ and the lower-left entry for the complex summand. The generator acts there by $z\mapsto 2iz$. The real operator has zero kernel and cokernel $H^0\oplus H^+$, oriented by $1$ followed by $o$. Use the coefficient complex structure on $L_v$ to orient the second operator. This is the split normalization $o_{\rm sp}$ of \cite[(3.23)]{Don}. Define the comparison sign by $o_{\rm sp}=\varepsilon j_J(s_0)$. Then the orientation prescribed by $v,o$ on every bundle in question is
\begin{equation}\label{eq:compareorientation}
                         o_{v,o}(A)=\varepsilon j_J(A).
\end{equation}

The classical comparison used here is Donaldson's instanton addition isomorphism \cite[Proposition (3.20), Remark (3.21), and pp.~416--419]{Don}, with the fixed-lift splicing prescription also described in \cite[Section 2.2]{FLII}. We use \cite[(3.4), (3.23)]{Don} for both the scalar row and the split orientation throughout. The scalar row in \cite{FLII} has the opposite sign. At $c_2=0$ equality follows by connectedness of the affine space of connections. The Donaldson normalization is carried from one $c_2$ to the next by the addition isomorphism. That isomorphism also carries $j_J$ to $j_J$. This is the almost complex argument in the proof of \cite[Proposition (3.25), p.~419]{Don}. In more detail, deform the compatible pair to be flat K\"ahler on a small ball by cutting off to its central value in a local chart of compatible pairs. A comparison sign is locally constant in this deformation. On that ball $D_A$ is already complex linear, by the parallel form structures and the symbol calculation. The path to $C_A$ leaves the local operator fixed, so the addition comparison extends along it by \cite[Remark (3.21)]{Don}. At the complex endpoint the comparison respects the complex orientations, including the eight real added parameters, as in the complex-linear construction on pp.~415--416 and 419 of \cite{Don}. Transport back proves the assertion. Inverting the same comparison covers negative second Chern numbers. This establishes \eqref{eq:compareorientation} without computing a glued connection.

\subsubsection*{Two computable transports}
Use the stabilization $S_t(x,b)=T_tx-Qb$ of Subsection~\ref{sec:sign}. For a complex endpoint $T$ find complex columns $Q_0$ and rows $R_0$ making
\[
               \begin{pmatrix}T&-Q_0\\ R_0&0\end{pmatrix}
\]
invertible by the inverse search. They exist by spanning the cokernel and separating the kernel. Real smooth rows $f$ give complex ones by $f-i f\circ I_1$ with the appropriate source structure. The inverse images of $(0,e_j)$ for a complex row frame written in positive real pairs orient the stabilized kernel. At $D_{s_0}$ do this on the $L_v$ summand with its \emph{coefficient} complex structure. For the real summand take no rows and the columns $1$ followed by the self-dual parts of closed representatives of a positive basis oriented by $o$. Their harmonic projections form the required cokernel basis, since the kernel of projection on the positive harmonic plane is negative definite.

Combine the endpoint column sets and any additional real columns into $Q$ on a space $W$, padding to even dimension. Each prescribed column block has even size, including $1+p$. For extra columns at an endpoint add vectors with extra coordinate $e_j$ and old coordinates the block inverse applied to $(Q_{\rm extra} e_j,0)$. Together with the original frame these give the stabilized orientation by the exact sequence for projection to the extra coordinates. As in Subsection~\ref{sec:sign}, additional columns and local rows on the stabilized source can be found by a finite interval search along each segment. Compactness gives common columns, local inverse estimates give intervals, and the signs of frame transitions are computed by nonsingular finite matrices. This works for negative index as well.

Perform this computation first from $C_{s_0}$ to $D_{s_0}$, comparing to the prescribed endpoint to obtain $\varepsilon$. Then transport from $C_B$ to $D_B$ at the Newton center. Write $f_j=(x_j,b_j)$ for a final stabilized kernel frame, and $\eta$ for its sign relative to the transported frame. Denote the derivative of the incidence rows at the center by $N_B$. In the frame $f_j$ followed by a positive frame of the mark coordinates, the sign to use is
\begin{equation}\label{eq:asdsign}
 \varepsilon\eta\,\sgn\det\left[
 \ker[D_B,-Q]\oplus T_{\rm marks}\longrightarrow \R^{6n}\oplus W,
 \quad ((x,b),z')\longmapsto (N_B(x,z'),b)\right].
\end{equation}
Indeed the augmented derivative is invertible, so $D_B$ is onto. In a frame of its kernel followed by lifts of the basis of $W$, moving the even-dimensional marks past $W$ leaves a block triangular matrix with last diagonal block the identity. The first block is the incidence derivative on the kernel and marks. This proves the formula and nonsingularity.

The segment from the center to the true solution $A=B+a$ has invertible augmented derivative with the fixed gauge row, by the Newton bound. At the solution interpolate that row to $-d_A^*$ using \eqref{eq:mixed}. The other rows vanish on infinitesimal gauges, so any required change of gauge-row value can be made uniquely in those directions. Invertibility persists. The paths for the uncut operator differ from the reference operator by order-zero terms in a contractible affine space of Fredholm operators. Thus this transport agrees with \eqref{eq:compareorientation}. At the endpoint the kernel is the oriented ASD tangent space, so \eqref{eq:asdsign} is the quotient intersection sign.
\end{proof}

\subsection{The algorithm and its termination}\label{sec:donaldsonalgorithm}

\begin{proof}[Proof of Theorem~\ref{thm:donaldson}]
After the degree and marking steps in Subsection~\ref{sec:donaldson}, run the following searches in parallel.
\begin{enumerate}[leftmargin=*,label=\arabic*.]
\item Enumerate the positive metrics and finite pairs, and for each enumerate finite lists of centers, radii and certificates from Proposition~\ref{prop:asdchart}. Include the empty list. Verify the inverse, radius and pairwise separation tests.
\item For each passing list enumerate the open cylinders recognizing the corresponding orbits by \eqref{eq:recenter}, together with the complement cylinders of Proposition~\ref{prop:ideal}. Search for a finite cover of the entire ambient product.
\item On the first successful cover compute the signs by Lemma~\ref{lem:donorientation}, add them and divide by $4^n2^{s+1}$. Restore any fundamental-class and linearity factors.
\end{enumerate}
Every listed solution exists, and separation prevents double counting. Coverage implies that every ordinary solution belongs to the list and no ideal solution with positive loss exists, because none of the recognition opens accepts an atom. It follows that the accepted datum is good, even though the algorithm has made no assertion about regularity of all the uncut moduli spaces. Proposition~\ref{prop:good} proves the answer correct.

For termination take a good finite recipe, which exists by Proposition~\ref{prop:good}. Its finite marked zero set has a simultaneously separable list of certificates. Every presentation of every one of its orbits is in the recognition open of the corresponding certificate. The complement and these opens cover the compact product, so the finite cover search eventually succeeds. The empty case uses just the complement. All remaining comparisons are strict tests guaranteed to succeed or signs of invertible finite matrices. This proves termination.
\end{proof}

The role of transversality is to prove that successful data exist and persist in the family being searched. The coverage test is a separate assertion about the full equations, including all possible losses of compactness. Neither an effective rate of convergence in Uhlenbeck compactness nor a quantitative gluing theorem is required.

\subsubsection*{An example of the dimension and weight calculation}
Take $p=3$, $w^2\equiv2\bmod4$, and $z=x^2$. Then $\kappa=5/2$, $k=11/4$ and $d_Y=10$. Use two points with disjoint supports and one surface representing $2e$ away from both. With the line marks and one moving surface point we have eight real mark parameters and eighteen real equations in addition to the ASD equation. The answer is $N/(4^3\cdot2)=N/128$.

After a single bubble the background has dimension two. At most one of the two point conditions can be lost, and if one is lost the other point and the surface remain. Their total weight is six, so the expected dimension is $-4$. A bubble on the exceptional support leaves both points and gives dimension $-6$. At loss two the uncut dimension is already negative. If we were to omit a point before starting the comparison, a bubble at the other point could leave just the surface on a two-dimensional background. The resulting expected dimension would be zero. This accounts for the use of a path in the point comparison of Subsection~\ref{sec:compare}.

\begin{remark}
For general elliptic problems, qualitative compactness cannot simply replace effective enclosure. Even on $\R$, let $s$ be a fixed computable smooth step, strictly increasing from zero to one on $(0,1)$, with $s(1/2)=1/2$ and $s'(1/2)>0$. For machine $e$, set $f_e(x)=x$ if it never halts, and $f_e(x)=x(1-2s(x-N-2))$ if it halts at time $N$. This is uniformly computable with all derivatives on compact intervals because only finitely many halting times can affect any given interval. Every zero set is finite and regular. Its signed count is one in the nonhalting case and zero in the halting case. A uniform count algorithm would decide halting. The missing datum is a uniform effective global enclosure, supplied above by the strong-norm estimate for monopoles and by the compact space of ideal presentations for instantons.
\end{remark}

\section{Floer trajectories on a cylinder}\label{sec:fstart}

In Sections~\ref{sec:fstart}--\ref{sec:fconley}, $Y$ denotes a closed connected oriented three-manifold. The four-manifold on which we solve equations is $\R\times Y$. We first state the trajectory-counting results. We use the original instanton theory on homology spheres, and the three ordinary versions of monopole Floer homology in \cite[Chapter 22]{KMbook}. Additional versions and coefficient systems will be specified separately.

\begin{theorem}\label{thm:finst}
From a finite triangulation of an oriented integral homology three-sphere $Y$ one can compute the ordinary instanton Floer homology $I_*(Y;\Z)$, with its grading modulo eight. The algorithm counts solutions of the holonomy-perturbed ASD equation on $\R\times Y$.
\end{theorem}

\begin{theorem}\label{thm:fmono}
From a finite triangulation of an oriented rational homology three-sphere $Y$ one can compute, for every $\operatorname{spin}^c$ structure, the check, hat and bar monopole Floer homologies over $\mathbb F_2$ as relatively graded vector spaces. The algorithm counts trajectories of the perturbed Seiberg--Witten equations. The output consists of finite matrices and a rule for the remaining generators.
\end{theorem}

We give a separate computation of the absolutely graded integral monopole modules, including $U$, in Theorem~\ref{thm:fmodules}. That refinement uses the equivariant Conley index. The proofs of Theorems~\ref{thm:finst} and~\ref{thm:fmono} use transversality for the original equations throughout. In all these statements the triangulation is compatible with the smooth structure. The construction of Section~\ref{sec:preprocessing} applies in dimension three, using seven ambient coordinates and four local equations. Orient the charts by comparison with a marked top class. One can compute the integrals, elliptic bounds and dense test sections in precisely the same way. For a Sobolev product on the cylinder use a fixed atlas on $Y$ together with integer translates of a fixed finite set of time charts. The overlap multiplicities are bounded. In the local $L^p$ estimates below use the same frozen-symbol multiplier argument for $p=3,4,6,8$, with the corresponding interpolation constants. For instance $W^{1,4}$ on a bounded four-dimensional chart embeds in $L^8$ by first using $W^{1,8/3}$. For the inverse of a Hodge Laplacian off its nullspace add the harmonic projection. The kernel dimension is combinatorial. The spectral projection can be computed by the procedure of Subsection~\ref{sec:flinear}, applied to the Hodge--de Rham operator, searching for an interval about zero of exactly the prescribed rank. This also supplies a gap and effective elliptic bounds for the inverse on the complement.

In the searches that follow we dovetail over auxiliary rational bounds, cutoffs, neighborhoods and markers, as well as perturbations and certificates. A successful fixed finite choice with strict margins at a smooth generic datum will then also be tried at finite approximations. In particular one need not keep enlarging a spectral window as the perturbation is approximated.

There are three issues in passing to a chain complex. First, different trajectories can be very far apart even if their restrictions to a long cylinder are close. Second, arranging a regular finite list of solutions does not exclude broken solutions. Third, the limiting solutions at reducible ends need additional data. In the monopole case all the directions over one reducible have the same value of the original functional. Action estimates alone cannot specify the generator at such an end.

We organize the proof accordingly. Subsection~\ref{sec:flinear} treats linear operators with fixed limits. Subsections~\ref{sec:fbreak} and~\ref{sec:fends} give the compactness and recognition tests common to the two theories. Section~\ref{sec:instantons} applies these tests to instantons. Subsection~\ref{sec:fmono} explains how to impose the missing end conditions for monopoles. We use the index \emph{before} dividing by time translation. For isolated critical points we seek nonconstant trajectories of index one. In Subsection~\ref{sec:pinlin} we also impose matching and incidence conditions at the ends and divide by one translation for each trajectory.

\subsection{Linear operators on the cylinder}\label{sec:flinear}

We use a product background for Sobolev norms on $Z=\R\times Y$. Smooth compactly supported tests are effectively dense, by cutting off in time and using chart approximations. On a projected space such as the co-closed forms we apply the orthogonal spatial projection to these tests. This projection is effective in every Sobolev norm by a scalar Poisson solve, commutes with the time coordinate, and is bounded in the local product norms over full slices. The norm with square given by the quadratic form of $(1-\partial_t^2+P_Y)^m$ at order $m$ is convenient, where $P_Y$ is a positive or nonnegative Laplace-type operator, chosen to preserve any spatial constraints. Norm comparisons follow from ellipticity. Here and below $\norm{\cdot}_2$ denotes the $L^2$ norm when Lebesgue norms are used.

\subsubsection*{Spectral windows}
Let $H$ be a first-order self-adjoint elliptic operator on $Y$ with an added self-adjoint term bounded on each integral Sobolev space, with computable bounds. Throughout this subsection we require effective action of all operator terms on dense smooth tests to arbitrary accuracy in the norms used. This includes the stationary formal adjoints, or the metric transformations and their inverses giving these adjoints, with bounds at each required order. The same discussion applies on a reducing subspace with known projection and elliptic estimates. In our applications one may extend the curl block to the odd signature operator by adjoining scalar variables. The spatial estimates give
\[
 \norm{u}_{H^{j+1}}\le C_j(\norm{Hu}_{H^j}+\norm{u}_2).
\]
For $j=0$ use the bound on the added term. At higher orders use the preceding estimates to bound its contribution. The inverse of $1+H^2$ is computed with a gain of two orders by positivity, these estimates and residual search. The resolvents $(H\pm i)^{-1}$ are computable compact operators on $L^2$ with computable adjoints. Indeed truncate the output using the one-order gain and apply the adjoint to the smooth truncation rows as in Lemma~\ref{lem:nets}.

Consequently gaps at proposed rational endpoints are semidecidable, and for a bounded interval with certified gaps one can compute the rank and a smooth orthonormal frame of its spectral subspace. For detail, pass by $\lambda\mapsto(\lambda+i)^{-1}$ to the compact normal resolvent. A polygonal contour off its spectrum and zero can be certified by Neumann estimates on finitely many arcs, using finite-rank approximants and their norm errors. The image of the real line is a known circle, so contours separating the desired arc can be searched when its endpoints are off the spectrum. The Riesz integral gives the projection in norm. Compute a finite matrix approximation within $1/8$ and symmetrize. The number of eigenvalues above $1/2$ is its required rank, by the subspace distance bound or the min--max principle. Project smooth tests and use strict Gram tests until a frame of this size is found. If a contour is needed around a fixed arc, take its two end cuts on radii of the resolvent circle through the proposed endpoints, with inner and outer polygonal approximations to concentric arcs. Search over rational perturbations whose intersections with the circle lie in already certified gaps. To certify these gaps in the first place, test invertibility at the two corresponding nonzero points by the same finite-rank Neumann test and take smaller open disks of invertibility there. On a bounded spectral window the displayed estimates bound every higher norm on its unit ball by iteration. Interpolation therefore computes the frame in every fixed norm. Work over the complex numbers for the spinor eigenlines, and use real frames for real self-adjoint blocks. Complexifying a real block for the contour integral does not change the real rank. This procedure can isolate a known kernel or verify simplicity of finitely many eigenvalues without a decision procedure for arbitrary spectral multiplicities.

\begin{proposition}\label{prop:fcylinder}
Suppose the linearized operator in fixed coordinates is $\partial_t+H(t)$ with stationary invertible limiting operators $H_-,H_+$. Assume these are of the preceding type, possibly self-adjoint in effectively equivalent metrics. Assume the differences from the respective models are spatial order zero, commute with scalar time cutoffs and vanish outside a compact interval on the respective ends, with known cutoffs. Here order zero means bounded on the relevant product Sobolev spaces, with effective bounds. Then the index can be computed. Invertibility after any of the finite augmentations used below has complete positive certificates, giving inverse bounds. One may also use errors tending effectively to zero in these operator norms on the tails.
\end{proposition}
\begin{proof}
Write $D_i=\partial_t+H_i$, $i=-,+$. For a fixed limiting operator choose its self-adjoint metric. On compactly supported tests,
\[
 \norm{D_i u}_2^2=\norm{\partial_tu}_2^2+\norm{H_iu}_2^2 .
\]
Time Fourier transformation and the spectral theorem give the inverse $R_i$ by $(i\xi+H_i)^{-1}$, where the $i$ in $i\xi$ is the imaginary unit. A spatial gap and the elliptic estimate give a bound $L^2\to H^1$. If $H_i$ is self-adjoint in a metric $G$, we need only bounds for $G,G^{-1}$ and an inverse bound at zero. For the monopole metric these follow from the scalar solve and the Hessian on a slice, as detailed in Subsection~\ref{sec:fmono}. Apply the preceding order estimate to $\partial_tu$ and use $H_i u=f-\partial_tu$ for the pure spatial derivatives. Induction gives computable bounds $H^{m-1}\to H^m$. The adjoint inverse is obtained with reversed time and the adjoint spatial model, or by conjugating by the metric. Residual search among compact tests computes the solves. The identical Fourier argument with the positive spatial operator plus $-\partial_t^2$ supplies the inverse for the product Sobolev norm and hence the Riesz vectors of smooth rows.

Take smooth $\chi_-^2+\chi_+^2=1$ with $\chi_-$ zero far to the right and $\chi_+$ zero far to the left. For $D=\partial_t+H(t)$ set $Q=\sum_i\chi_i R_i\chi_i$. Then
\[
 \begin{split}
  QD-1&=\sum_i\chi_i R_i\big(\chi_i(D-D_i)-\chi_i'\big),\\
  DQ-1&=\sum_i\big(\chi_i(D-D_i)+\chi_i'\big)R_i\chi_i .
 \end{split}
\]
The products $\chi_i(D-D_i)$ and the derivatives $\chi_i'$ are supported in a known finite time interval in the stationary case. Insert to their right a time cutoff equal to one there. Approximate that localized input from $H^m$ to $H^{m-1}$ by finite Fourier truncations on the compact charts. In the second line the new input rows are obtained by applying $\chi_i R_i^*$ to smooth tests. The tail and Gram estimates of Subsection~\ref{sec:inverse} give norm approximations to both defects. For a decaying error cut off first with an arbitrarily small certified remainder. Smooth compact correction rows composed with $D$ are treated by integration by parts on its principal part and by the same local input approximation on the order-zero terms.

These are two-sided parametrices modulo compact operators. Extend $Q$ by zero on finite factors. An invertible augmented block has inverse differing from this extension by a compact operator, so the tests \eqref{eq:inverse} are complete by smooth finite-rank correction. Search for invertible blocks
\[
          \begin{pmatrix}D&-J\\ R&U\end{pmatrix}
          : H^m\oplus\R^w\longrightarrow H^{m-1}\oplus\R^p .
\]
Choose columns spanning the cokernel and rows on the stabilized domain giving kernel coordinates, approximating both by smooth compact tests. Such a block exists, and its index identity gives $\ind D=p-w$. For paths with fixed limiting operators the interval argument of Subsection~\ref{sec:sign} applies, including the even enlargement convention.
\end{proof}

A finite triangular system of limiting models with these diagonal blocks and bounded order-zero couplings has the same conclusion. Invert by substitution, reversing the order for the adjoint. A time-only scalar block uses the one-dimensional Fourier transform. Thus a small scalar weight shift is allowed provided each shifted diagonal model is invertible.

In particular spectral flow between invertible self-adjoint ends with the same principal part is computable. Join them by a smooth interpolation constant on the ends and use the index of $\partial_t+H(t)$, with upward crossings positive, by the index--spectral-flow theorem \cite[Section~14.2]{KMbook}. Homotopies through bounded order-zero changes fixing the ends give the same index. For noninvertible endpoints one first specifies on which side to put the known zero modes. A small verified gap suffices. Conjugating a weighted problem by $e^{\sigma(t)}$ adds $-\sigma'$ to the corresponding block. We only use different weights on summands when the limiting operator splits, and check the resulting off-diagonal estimates separately.

For later use we recall the loop version. For a path constant near the ends with endpoints identified by a gauge transformation and invertible shifted endpoints, the cylinder index equals the index after closing by this transformation. To see this, stabilize by compactly supported columns and rows to an invertible block on the line. Close on a very long constant region. Patch its inverse on the central region with the fixed whole-line inverse across the seam, using a squared partition of unity varying on intervals of length $T$. Put all the finite factors in the central region where its cutoff is one. The two products differ from the identities by commutators with these cutoffs, of norm $O(T^{-1})$ by the product rule and the uniform inverse bounds. Thus the same stabilization is invertible on the closed cylinder for large $T$. This proves the assertion, including the case of a small scalar shift which is compact relative to the closed first-order operator.

\subsection{Detecting broken trajectories}\label{sec:fbreak}

Fix a pair of distinct lifted action levels $a>b$ and write $E=a-b$. Here the action means any continuous function strictly decreasing on the nonconstant lines under consideration. The ordinary choices are the lifted perturbed Chern--Simons functional and the Chern--Simons--Dirac functional. Its drop is then the flow energy. We also allow a continuous decreasing quantity on a blown-up space. In that case the measure of an interval is defined directly by the drop, without asserting that it is the ordinary energy.

Suppose the critical values in $[b,a]$, including the endpoints, form a known finite ordered list. At first assume each value specifies a unique critical orbit. For a periodic action include all the necessary translates. To make this list effective we arrange distinct critical values, modulo the period if applicable, and identify the endpoint labels before comparing real numbers. Later, when there is a harmonic lattice, we separate different lifts over the same value by extra tests.

A local presentation on $\R\times Y$ includes a measure of total mass $E$ on the compactified cylinder $[-\infty,\infty]\times Y$, or just on the compactified time line. Use $t\mapsto t/(1+|t|)$ for compactification. We also write $\nu$ for the time marginal. It is given by the moment coordinates of Proposition~\ref{prop:ideal}, using the interval version of that construction if appropriate. Mass at either infinity is allowed. On finite slabs we require the local tests in the application. The following are the specific properties that we use.
\begin{enumerate}[leftmargin=*,label=(\roman*)]
\item The presentations form an effectively closed subset of a computable compact product. On a finite slab with a certified regular cover they give a solution computable in every fixed smooth norm, in local frames if necessary. In the monopole cases all finite slabs are regular. For instantons the exceptional times carry positive integral losses, and the background solution extends smoothly over the punctures.
\item The measure on finite time intervals is the drop along this background plus the exceptional masses. At each regular rational slice $t$ require that
\begin{equation}\label{eq:actionread}
                 a-\nu([-\infty,t])
\end{equation}
be the action of the slice, modulo the period in the instanton case. There is no atom at such a slice, so a violation is detected by approximation using continuous cutoffs from above and below. In a period-one problem test equality of exponentials. For a real action there is no reduction.
\item Each background tends to critical orbits at both ends. These are qualitative consequences of the local bounds and the equations. We only use these consequences to analyze the presentations. Except for the local tests below we never require a search for the time when this convergence starts.
\end{enumerate}
Here is the compact encoding in the monopole applications. On every integer slab store values of the fields and all their jets on dense computable sets in closed coordinate cores, including the scalar time variable $r$ when present. Work in the global spatial Coulomb lift with constant phase left free. Keep the harmonic coordinates in the bounded box proved below. The bounds of Lemmas~\ref{lem:monoflowbound}, \ref{lem:monolattice} and~\ref{lem:fray}, as appropriate, give compact coordinate intervals and Lipschitz constants at each order. Impose these bounds, agreement on overlaps, and the first-order Taylor inequalities for each successive jet with the computed second-order remainder bounds on chart segments. Thus every valid code gives smooth fields, computable from it on compact slabs. Impose the slice conditions and equations on dense samples. Projections and moment terms are computed on full compact slices. In particular these tests have enumerable strict failures. To impose the measure identity without assuming continuity of a distribution function, write $A(t)$ for the decreasing quantity on this copy and require
\[
                 \int \zeta\,d\nu=\int_{\R} \zeta'(t) A(t)\,dt
\]
on a dense family of smooth compactly supported tests on each bounded time interval. Continuity of $A$ implies there are no finite atoms. Equivalently one may impose the two inequalities bracketing $a-A(t)$ by the open and closed cumulative masses as in \eqref{eq:crossing} at all rational times. These imply \eqref{eq:actionread} by continuity and taking times on either side. We use these bracketing inequalities to fix the additive constant.

It follows that the interval
\begin{equation}\label{eq:chartinterval}
               [\,b+\nu(\{+\infty\}),\,a-\nu(\{-\infty\})\,]
\end{equation}
has critical endpoints. A presentation with a constant background and positive finite loss is possible in the instanton case. It will be excluded by its index cost.

\begin{lemma}\label{lem:fgaps}
There is an effectively closed set of finite arrays of local presentations containing a presentation of every line of drop $E$. Every such array determines a succession of positive drops from $a$ to $b$ made up of background lines and the allowed losses. The endpoints of consecutive drops agree. If there is one interval of drop $E$ without losses, any designated entry gives a line with the prescribed ends.
\end{lemma}
\begin{proof}
Choose one computable number $c_i$ strictly in each consecutive gap of critical values, in decreasing order. Additional numbers in the same gaps may be used. Take a copy of the local presentation for each $c_i$, with
\begin{equation}\label{eq:crossing}
           \nu_i([-\infty,0))\leq a-c_i\leq\nu_i([-\infty,0]).
\end{equation}
These are closed tests since the measure of an open set is lower semicontinuous and that of a closed set upper semicontinuous, effectively by continuous cutoffs. A true line can be translated to meet every prescribed intermediate value.

For $i<j$ record $d_{ij}\in[0,\infty]$. On $d_{ij}<\infty$ require $\nu_j$ to be the translate of $\nu_i$ by $-d_{ij}$. This is a closed equality conditional on an open domain. For all rational $s,t$ with $s-t<d_{ij}$ require
\[
                 \nu_i([-\infty,s))\leq\nu_j([-\infty,t]).
\]
As in \eqref{eq:crossing}, a strict violation is open.
At regular slices this compares the two cumulative masses. Conversely,
comparison at regular slices suffices, by approaching $s$ from below
and $t$ from above through regular slices, keeping $s-t<d_{ij}$. For monopoles, in the fixed global Coulomb lift, require equality of the translated paths themselves when $d_{ij}<\infty$. This is done on rational slices using compact time intervals. The lift and constant phase can be chosen once for the whole trajectory. For instantons we only need the measure comparison, and do not require an identification of the two gauges.

For a finite translation the intervals \eqref{eq:chartinterval} agree. For an infinite translation let $s\to+\infty$ and $t\to-\infty$ in the inequality. The intervals are then ordered and have disjoint interiors. Each contains its $c_i$ by \eqref{eq:crossing}, and must contain that entire gap because its endpoints are critical. The distinct intervals therefore tile $[b,a]$. Choose one background per distinct interval, keeping the designated entry in its class. Its drop plus its integer losses is the length of the interval. The endpoints agree at adjacent intervals by the critical labels. This proves the assertion. In particular the construction does not need the operation of evaluating a point mass at infinity as a computable real.
\end{proof}

When working with harmonic lifts, include the endpoint data in the array. Suppose that for quantities $q_i$ distinguishing the lifts of a given critical orbit we have
\[
                 |q_i(t)-q_i(s)|\le C_i|A(t)-A(s)|
\]
on the true paths, where $A$ denotes the decreasing quantity. Impose these inequalities also between all pairs of rational samples of all copies and with the specified endpoints. They are closed. Taking limits at a common critical level proves agreement of the lifts, even at infinite separations. The bounds in Subsections~\ref{sec:fmorenon} and~\ref{sec:ftorsion} are of this form. The argument allows distinct paths between the same critical points with the same action and index.

\subsubsection*{Centering for counting}
For Newton's method use a smooth time slice. Write $e(t)$ for the squared $L^2(Y)$ norm of the velocity in the chosen lift, or the normalized squared norm of the mixed curvature for instantons. For the normalized monopole variables use the full squared velocity, including the angular component. Define
\begin{equation}\label{eq:ftime}
                     M(u)=\int_\R\tanh(t)e(t)\,dt .
\end{equation}
This is smooth on the affine Sobolev charts with stationary limits. On each finite-radius chart the product bounds give its first two derivative bounds by Cauchy--Schwarz. For $u(t-s)$ its derivative at $s$ is $\int\operatorname{sech}^2(t+s)e(t)\,dt>0$, and its limits have opposite signs for a nonconstant line of finite energy. There is exactly one centered representative. At an eventually stationary center this derivative row on the unknown path is compactly supported and computable by integration by parts. No differentiation of translations on a whole Sobolev ball is needed.

The compact arrays use \eqref{eq:crossing}, which can accommodate atoms, and the Newton problem uses \eqref{eq:ftime}. We explain the change of coordinates. First test that a regular compact core of the designated copy accounts for more than $E-\epsilon_0$ of the drop, where $\epsilon_0$ is smaller than every consecutive critical gap and, for instantons, smaller than one. Such a core is certified by finite frames and strict integration or action inequalities. By the tiling lemma the designated interval has length $E$, and no loss is possible. This conclusion holds on the domain of the strict test. We can now search for arbitrarily small tail budgets by enlarging the core. In each application
\[
                \int_I e(t)\,dt\le C\,\nu(I)
\]
on regular intervals, by the definition of energy, equivalence of metrics on bounded sets, or the Lyapunov estimate in Subsection~\ref{sec:ftorsion}. Thus $M$ and its translated values are computable relative to the presentation, by bounding the omitted integrals. Strict monotone bracketing computes the translation to $M=0$. Subsequent tests may use the centered path on any compact core. The tests accept every presentation of an unbroken solution they are intended to count, including those with different frames.

\subsection{Estimates at the ends and certification of the differential}\label{sec:fends}

We explain how observations on a compact core determine a neighborhood in a Sobolev space on the whole cylinder.

\subsubsection*{A quantitative trapping argument}
Consider a positive end and use the action $f$ in a local lift near a critical point $x$. Reverse time and the sign of $f$ for a negative end. Work in temporal gauge for instantons and in the spatial Coulomb lift with mean-zero temporal component for monopoles. Temporarily use $m\geq8$ spatial derivatives. Assume that while the path is in an $H^m(Y)$ ball of radius $r$ about $x$,
\begin{equation}\label{eq:ftailhyp}
 s=f(u)-f(x),\qquad -s'=D\geq0,\qquad |s|\leq C D,\qquad
            \int_J\norm{\dot u}_{H^m}\,dt\le C_0\left(\int_J D\,dt\right)^\alpha
\end{equation}
for intervals $J$ of length at most one, with computed $\alpha>0$. For a continuous decreasing quantity one can instead use its drop measure and a lower bound of that measure by a fixed multiple of $|s|\,dt$. The following two exponential inequalities then follow by the same integrating factors, using the measure derivative. In the ordinary cases $D$ is comparable to the squared $L^2$ speed. Bounds for $\norm{\dot u}_{H^{m+1}}$ and interpolation give $\alpha=1/(2m+2)$ by H\"older. The bounds needed here are crude uniform bounds on small-energy full slabs extending a fixed distance on either side of the slice. Include a preceding collar in the small-energy test. For instantons these are covariant bounds. In temporal gauge they give the required ordinary bounds while $\norm{A-x}_{H^m}<r$. Indeed convert covariant derivatives to ordinary derivatives inductively. In a derivative of order $m+1$ of the velocity at most $m$ derivatives hit $A-x$, and the lower products are bounded by Sobolev multiplication. The other inequalities of \eqref{eq:ftailhyp} follow in the applications from the nondegenerate slice Hessian. All constants can be increased and all radii decreased using strict bounds.

Suppose an upper bound for the remaining drop at $T$ is $e_0$, and put $h_0=|s(T)|+e_0$. For any $U>T$ before the first exit from the ball, the positive and negative parts satisfy
\[
 s_+(t)\le h_0 e^{-(t-T)/C},\qquad
 (-s)_+(t)\le h_0 e^{-(U-t)/C}.
\]
Indeed on either side of zero use $|s|\leq-C s'$ and integrate in the appropriate direction. The drop over $[v,w]$ is bounded by $s_+(v)+(-s)_+(w)$. Sum \eqref{eq:ftailhyp} over unit intervals starting at $T$, with a final partial interval. For $0<\alpha\le1$ this gives
\[
 \int_T^U\norm{\dot u}_{H^m}dt\le K h_0^\alpha,\qquad
                    K=3C_0/(1-e^{-\alpha/C}).
\]
If $\norm{u(T)-x}_{H^m}+Kh_0^\alpha<r/2$ there is no first exit. Sending $U$ to infinity gives $s\geq0$ and $s(\infty)=0$. Starting the estimate at $t\geq T$ now gives
\begin{equation}\label{eq:ftail}
        \norm{u(t)-u_\infty}_{H^m}
          \le K h_0^\alpha e^{-\alpha(t-T)/C}.
\end{equation}
The limit is critical by integrability and continuity. It is taken to $x$ by a small limiting gauge or phase, bounded in the corresponding norm by a computable multiple of the first-exit test's left side. This follows from the slice contraction \eqref{eq:recenter}, applied on $Y$, or the scalar phase chart. At the trivial instanton restrict the scalar inverse to mean-zero sections.

Time differentiation of the equations gives the same exponential bounds with one less spatial order per time derivative through order six. The local estimates apply to each term by the product rule and all expressions for the derivatives vanish at the limit. Thus the tails are computable in $H^6$, also with any ordinary exponential weight smaller than $\alpha/C$. For the higher spinor weights one uses the separate estimate of Lemma~\ref{lem:monomode}. The tests are available in arbitrarily high fixed norms. The constants can be held uniform for data converging in the equation bounds and smooth compactness estimates used in each application.

\subsubsection*{External conditions on the last or first piece}
The monopole problem in Subsection~\ref{sec:fmono} sometimes imposes a stronger weight on just the spinor at a reducible. This condition must survive even when the other end of a trajectory escapes to infinity. Here are precise rules for using an end estimate in the compact arrays. Designate the last copy for a weight at the positive end, or the first copy at the negative end. At \emph{every} rational slice of that copy where a strict trapping test succeeds at the required end, impose the closed estimate of Lemma~\ref{lem:monomode} with that slice as origin. Require the smaller trapping radius and smallness bounds used in its proof. For the remaining budget use the difference between the actual lifted action of this slice and the prescribed outer endpoint. These are conditional closed tests, since any failure at a finite rational time is an open violation. At least one test activates on the outermost piece. Indeed its limiting critical orbit is prescribed by the tiling lemma, and its remaining drop tends to zero. Thus a putative break cannot lose the outer condition. Conversely a true trajectory of the required rate satisfies every activated bound. Finite translations identify all copies of the same piece in the monopole case. This proves both necessity and sufficiency of the tests on that end. It also proves closedness of the condition for converging families of true lines, using common local bounds with strict slack. No effective decision of vanishing of an asymptotic coefficient is involved.

\subsubsection*{Newton neighborhoods and their recognition}
Use $H^6\to H^5$ on the cylinder with the weights specified in each case. Factor out fixed smooth reference paths interpolating between the computed limiting representatives. Take smooth centers equal to the stationary representatives off compact sets, and dense compact corrections. Limiting phases, when free, are ordinary finite variables in circle charts, incorporated by a smooth cutoff equal to one near the indicated end. In a phase-rotated chart the new term is a derivative of the cutoff times a phase multiple of the field, supported on a compact slab. Centering always refers to the physical representative before this change of chart. The equations, including \eqref{eq:ftime}, have computable second derivative bounds on smaller balls of these charts. Use Proposition~\ref{prop:fcylinder} and the first two inequalities of \eqref{eq:newton}. This certifies a unique actual solution with invertible derivative throughout the ball. Conversely at a regular index-one solution the derivative is invertible after centering, since translation is the entire remaining kernel and the derivative in \eqref{eq:ftime} is positive. The estimates persist at sufficiently close centers. In particular one can use the same model parametrix with the same two end cutoffs and a fixed compact correction valid with slack at the true path. Product estimates use a fixed reference path and a bound on the norm of the difference. They need not grow with the length of the truncation. Hence arbitrarily small successful charts exist.

For monopoles the limiting phases are computed from \eqref{eq:ftail} on an accepted regular core, with a constant phase fixed at one irreducible end or on a normalized spinor. This leaves only a possible relative phase. To test membership in the chart, approximate the centered configuration in the resulting coordinates by its restriction to a long compact interval with cutoffs. The proof of \eqref{eq:ftail} supplies a bound for the discarded weighted norm. In particular the bound on a positive tail at $T'$ is at most a computed constant times $e^{-(\alpha/C-\epsilon)(T'-T)}e^{\epsilon T}h_0^\alpha$ for ordinary weight $\epsilon$. A strict interior test therefore recognizes every presentation of the root. If the harmonic lattice is present, fix the incoming lift and compare the prescribed outgoing lift as well. Distinct centered orbits with these phases fixed differ on a compact interval. Exhaustively test strict separation of finite observations, using the local evaluation bounds times the two Newton radii. Compact intervals and finite samples suffice by continuity. The analogous recognition for the nonabelian gauge group is given in Subsection~\ref{sec:fcount}.

\begin{proposition}\label{prop:ftransfer}
Suppose a finite collection of index-one problems has the compact arrays above, with all their unbroken solutions included, and the end and chart tests just described. Require the recognition opens of a finite separated list of regular Newton zeros to cover each array space. This is a positive test for an exhaustive count with no breaking or losses. Emptiness of an additional problem is tested by the same rule with empty list. Whenever all arrays are unbroken without losses and the required zeros are regular, the test succeeds, provided the additional array spaces are empty.
\end{proposition}
\begin{proof}
Each recognition open excludes a break or loss by the compact core test. It contains only presentations giving its Newton root modulo the symmetries, and every presentation of that root passes the test. All conditions can be enumerated as relative opens by Proposition~\ref{prop:ideal}. Separation gives soundness. Conversely, any sequence of unbroken solutions has an array limit by compactness. In the absence of breaks and losses, convergence on compact cores, the centering test and the uniform tail bounds give convergence in the Newton charts after identifications and passage to a subsequence. The solutions are isolated by invertibility. Their quotient is therefore finite. Take simultaneously separated small charts for them. Their opens together with the complement of the compact array space admit a finite subcover of the ambient product. This is exactly the test of Proposition~\ref{prop:ideal}.
\end{proof}

\subsubsection*{Varying the perturbation}
We give the compactness argument used in applying
Proposition~\ref{prop:ftransfer}. It is useful to allow the limiting
perturbation to be an infinite sum.

\begin{lemma}\label{lem:fjoint}
Let the perturbations converge, with a fixed finite list of continued
critical labels, the same ordering of their levels and markers fixed
in the open gaps. Suppose the local estimates and end estimates above
hold with common bounds, and that the equations and actions converge on
bounded smooth sets on regular slabs. Then every sequence of arrays has
a subsequence giving an array for the limiting datum, with smooth
convergence on compact regular slabs up to the indicated identifications.
Here one may use common bounds in the presentations. At an unbroken
limit without loss the designated lines converge, after centering,
in the cylinder charts for the given equation.
\end{lemma}
\begin{proof}
Pass to weak limits of the measures on the compactifications and to
limits of the finitely many shifts in $[0,\infty]$. Total mass
converges to $a-b$. Use the common local bounds to extract the fields
diagonally on compact subsets. For monopoles use the jet bounds and
a common box of harmonic lifts. For instantons extract first in
continuous local gauges on the balls active for the limiting measure.
Each such ball is eventually active by the strict cutoff inequality.
The passage to smooth slabs and the treatment of exceptional slices
in this case are given after Proposition~\ref{prop:flocal}.

The equations and the drop identities now pass to the limit on
regular slabs. At a regular slice the limiting measure gives the
slice mass zero, so the cumulative masses converge there, giving
\eqref{eq:actionread}. The crossing and order inequalities pass by
semicontinuity, including at atoms. Translation on the compactified
line depends continuously on a finite shift, and the field identities
for finite shifts pass by compact convergence. The inequalities for
harmonic lifts pass at every pair of samples. Lemma~\ref{lem:fgaps}
therefore gives a chain with matching lifts and the prescribed
outer ends. At an outer end with an extra weight, some strict
trapping test now succeeds by convergence to the prescribed orbit.
Every such test holds eventually at the same slice of the sequence.
The closed estimates there pass at each finite time, retaining
the external weight.

If the designated copy accounts for the whole drop without loss,
a compact core accounts for more than $E-\epsilon_0$ as above.
The strict inequality persists, so the nearby arrays also have
one interval and no loss. Enlarging the core makes both remaining
budgets uniformly small along the tail of the sequence. The bound
on $\int e$ by the drop thus gives convergence of the centering
functions on bounded translation intervals, and hence of their
unique zeros. Fix trapping slices on the centered limit. The common
estimates from those slices give uniformly small discarded tails on
longer cylinders, in the chart norms and with the limiting phases
included. Here one subtracts the \emph{moving} stationary ends and
uses weights strictly below the decay rates. For instantons one
uses the collar identifications of Subsection~\ref{sec:fcount}.
Compact convergence on the remaining cylinder proves the assertion.
\end{proof}

We use the lemma with equations converging also in $C^1$ on small
balls in the moving charts. Indeed, after subtraction of the
stationary equations the estimates on unit end slabs have a
summable factor in the squared norm, namely the deviation from the
end or a variation. For the residual at the reference path only
a fixed compact slab remains. In the mixed weights the corresponding
product estimate is given before Lemma~\ref{lem:monomode}. Thus
the local operator estimates below give convergence on the cylinder.
The inverse function theorem with parameters, or the same contraction
with the inverse at the limiting zero, gives a unique regular zero
near each counted zero for all sufficiently close data.

For termination we apply the lemma to \emph{all} arrays at finite
approximants. If the limiting arrays give only regular unbroken
lines in the required stratum, no additional solutions can escape
the continued charts. For an empty limiting problem even a single
array along a subsequence is impossible. In the other direction,
to compare an accepted list with nearby regular counts, it suffices
to apply the lemma to genuine lines. If the common bounds were
larger than the accepted ones, present the limiting chain anew.
Mark each piece at the prescribed levels in its interval, put the
omitted drops at the two infinities, and use infinite shifts between
pieces. A jump across a marker is allowed by \eqref{eq:crossing}.
The estimates for this new presentation are checked in the applications.
The accepted cover then excludes every break or loss. Neither argument
requires a common time of entry into an end neighborhood before taking
the limit.

\section{Instanton Floer homology}\label{sec:instantons}

For integral homology spheres we find the critical orbits, count
the trajectories of index one and determine their signs. This proves
Theorem~\ref{thm:finst}. We then adapt
the construction to admissible bundles and framed instanton homology
in Subsection~\ref{sec:fadmiss}.

\subsection{Generators, perturbations and indices}\label{sec:finst}

Let $Y$ be a closed oriented integral homology three-sphere. Use the trivial $SU(2)$ bundle, the inner product $-\operatorname{tr}_2$ and the full determinant-one gauge group. Every $SU(2)$ bundle over $Y$ is trivial since $SU(2)=S^3$. Orient the cylinder by $dt\wedge dV_Y$. Put
\[
 \operatorname{CS}(A)=-\frac1{8\pi^2}\int_Y\operatorname{tr}_2
 (A\wedge dA+\tfrac23 A^3),\qquad c=\operatorname{CS}+h,\qquad
 X_h=4\pi^2\operatorname{grad}h .
\]
Here $c$ is real in a fixed frame and circle-valued on the quotient. Write
$\mathcal A=A+\Phi\,dt$, $V=\iota_{\partial_t}F_{\mathcal A}=\partial_t A-d_A\Phi$. Our equations and measure are
\begin{equation}\label{eq:ficylinder}
 W(A)=*_Y F_A+X_h(A),\qquad V+W(A)=0,\qquad
 d\nu=\frac1{4\pi^2}|V|^2\,dt\,dV_Y .
\end{equation}
In particular $F_{\mathcal A}^+=-(dt\wedge X_h)^+$. Differentiation gives $4\pi^2\operatorname{grad} c=W$ and $d_A^*W(A)=0$. The energy of a slab equals the drop of the continuous lift of $c$ across it. A generator will be an irreducible critical orbit. The trivial connection $\theta$ must also be kept in the compactness tests.

\subsubsection*{Holonomy functions}
Use the cylinder functions of \cite[Section 3.1]{ME} and \cite[Sections 2 and 3.1]{DME}. For immersions $q_i:S^1\times D^2\to Y$, $1\le i\le N$, agreeing on a neighborhood of $\{1\}\times D^2$, form the tuple $H_z(A)$ of holonomies of $q_i(\cdot,z)$ at their common origin. A summand is
\[
                  h_f(A)=\int_{D^2} f(H_z(A))\,\mu(z).
\]
Fix a smooth computable nonnegative density $\mu$ of mass one supported in the disk interior. The smooth real function $f$ on $SU(2)^N$ is invariant under simultaneous conjugation and vanishes near the commuting tuples. Thus at a reducible connection the perturbation and its derivatives vanish. A reducible critical point is flat and its holonomy factors through $H_1(Y)$, so it is equivalent to $\theta$. Its normal Hessian is unchanged and invertible by $H^1(Y;\R)=0$. This implements the restriction in \cite[Remark 3.6]{DME} without a smallness constant.

Enumerate finite rational sums. Approximate $f$ by ambient rational polynomials on quaternion coordinates averaged over conjugation, multiplied by smooth cutoffs vanishing for small values of
$\sum_{i,j}|g_i g_j-g_j g_i|^2$ and equal to one above a larger rational threshold. Smooth extension, polynomial approximation through any prescribed order and Haar integration on $S^3$ give density and computability. For tube maps approximate in ambient coordinates by trigonometric and disk polynomials and project to the smooth model of $Y$. The normal projection is computable on a fixed smaller tubular neighborhood, obtained by testing injectivity and nonsingularity of the normal map on successively smaller closed normal disk bundles. In the semialgebraic model these are real-algebraic tests. On a smaller common germ interpolate to one common ambient approximation with a smooth cutoff before projection. For density choose this germ and its transition region inside the original common germ. Immersion is an open test by a positive lower singular value. Subdivision into finitely many charts on which the derivative is within half the least singular value of a fixed invertible matrix gives local inverse estimates and a multiplicity bound.

For a single summand, and hence a finite sum, one has computable bounds
\begin{equation}\label{eq:fholo}
 \norm{X_h(A)}_\infty\le M,\qquad
 \norm{DX_h(A)b}_{L^p}\le M'\norm{b}_{L^p}\quad(1\le p\le\infty).
\end{equation}
These hold on $Y$ and on each product slab. Indeed variation inserts $b$ between two isometric propagators. Change variables on the tube sheets in the first variation of $h_f$. The resulting gradient is a sum of products of partial transports, derivatives of $f$ at the tuple and fixed smooth coefficients including inverse Jacobians. The common germ allows a simultaneous change of origin within that germ by conjugation, avoiding a cut at the seam. A further variation gives integrals of $|b|$ along members of the tuple. H\"older in the loop variable and change of variables on the sheets bound their $L^p$ norms. This also proves \eqref{eq:fholo} for differences of gradients by integration along a segment.

In fixed frames $X_h$ is smooth on $H^m$ for $m\ge5$ with computable bounds through two variations on bounded sets. Differentiate the transport equations as in Subsection~\ref{sec:donaldson}, including derivatives in the transverse variables, time and the moving endpoint. In each product of total order at most $m$ at most one input has more than $m-3$ derivatives. Bound that factor in $L^2$ by the same integral estimate and the others in $L^\infty$. Ordered multiple integrals are bounded by products of integrals of absolute values. This proof gives any fixed number of variations, and at smooth inputs the linearization is bounded on each lower integral Sobolev order by placing the variation in $L^2$ after differentiation. Computation on smooth inputs and these bounds give evaluation on Sobolev inputs. On infinite cylinders use unit slabs with bounded overlap, subtract the value at the reference path and sum squared bounds, putting one difference or variation in the summable norm. A fixed exponential weight has bounded ratio on each such slab.

\subsubsection*{The stationary search}
On scalar and one-form entries use the self-adjoint extended Hessian
\[
 H_A=\begin{pmatrix}0&-d_A^*\\ -d_A&*_Yd_A+DX_h(A)\end{pmatrix}.
\]
At a critical point nondegeneracy means that its only kernel is the parallel scalars. Indeed $DW(A)$ annihilates gauge directions and has horizontal image there. Write $s(\alpha)$ for the dimension of this stabilizer Lie algebra, equal to $3$ at $\theta$ and zero at irreducibles.

\begin{proposition}\label{prop:finstcritical}
For finite recipes one can certify exhaustively the nondegenerate critical orbits and compute smooth representatives to arbitrary accuracy. The search succeeds whenever all critical orbits are nondegenerate. It can additionally require pairwise distinct critical values modulo one.
\end{proposition}
\begin{proof}
Apply the local estimates of Proposition~\ref{prop:flocal} to the constant cylinders with $V=0$. Equivalently, store the restrictions of their smooth local frames and transitions to a fixed central slice, imposing the critical equation there. Every critical connection gives such data and every valid presentation determines a smooth critical connection. There is a fixed finite cover by sufficiently small active balls because the flow measure is zero. Thus the compact product and finite-cover test of Proposition~\ref{prop:ideal} apply with smooth data everywhere. This argument also gives qualitative smooth compactness for bounded coefficients in a fixed finite family.

Near an irreducible center $B$, solve for $(\phi,a)$ in $H^6$, with targets in $H^5$,
\[
                -d_B^*a=0,\qquad W(B+a)-d_B\phi=0 .
\]
Require \eqref{eq:mixed}. Applying $d_{B+a}^*$ forces $\phi=0$ by the adjoint of the mixed isomorphism at $t=0$. At a zero the same triangular argument for the derivative kills the scalar variation in its kernel. The first row splits off the gauge directions, so invertibility is equivalent to nondegeneracy. The index is zero by comparison to $H_B$. For the trivial orbit take $B=\theta$ and mean-zero scalar variables and targets. The mixed map $d_\theta^*d_{\theta+a}$ into the mean-zero target, restricted to mean-zero variables, is invertible for small $a$ by perturbing the scalar Laplacian. Project the adjoint equation likewise. The derivative at zero is invertible on these spaces, so this chart certifies just the trivial orbit.

All these are the inverse, Newton and recentering tests of Subsection~\ref{sec:asdchart}, using \eqref{eq:fholo} and the higher bounds for the added order-zero term. For full gauge uniqueness at irreducibles apply the same argument to the adjoint three-plane bundle. A parallel real eigenline is orientable since $H^1(Y;\Z/2)=0$, so the same gap test works. Every adjoint gauge lifts for the same reason and the central kernel acts trivially. At $\theta$ recenter by mean-zero gauges only, which suffices by the implicit function theorem. Use normalized nonvanishing projected quaternionic sections for identifications with the trivial bundle, dense by approximation in the ambient bundle. The holonomy separation test \eqref{eq:separation} applies also to $\theta$. Search for a finite separated list covering all presentations. Contraction gives computable $H^6$ zeros. The fixed elliptic equations with their order-zero terms then give every higher norm by shifted solves or residual approximation with elliptic bounds. Consequently strict separation of circle values is a further open test, successful when those values are distinct.
\end{proof}

\subsubsection*{Limits including the trivial orbit}
For nondegenerate data every finite-energy trajectory converges exponentially on the ends in temporal gauge. Indeed translates to either end on fixed compact slabs have subsequences converging smoothly modulo gauge to a stationary solution by Proposition~\ref{prop:flocal}, since their flow energy tends to zero. Thus the slices eventually lie near the finite critical set, and by connectedness near one orbit $x$ on each end. There,
\[
                 |c(A)-c(x)|\le C\norm{W(A)}_2^2
\]
in a local lift. In the Coulomb slice $A=x+b$, invertibility of the extended Hessian on the complement of the scalar kernel bounds $\norm{b}_{H^1}$ by $C'\norm{DW(x)b}_2$. The Taylor error is bounded by $C''\norm{b}_\infty\norm{b}_{H^1}$ by the quadratic term and the transport formula with two insertions. Absorb this error and integrate $dc$ along the segment. This proof includes $x=\theta$. On the positive end the remaining energy equals the nonnegative action difference, so the inequality and \eqref{eq:ficylinder} imply exponential decay of this energy. Reverse time and action for the negative end. On unit interior slabs interpolation between the decaying $L^2$ bound on $V$ and the uniform higher bounds in the local frames of Proposition~\ref{prop:flocal} gives exponential decay of any fixed number of covariant derivatives in supremum norm. In temporal gauge integrate $\partial_t A=V$, first in $C^0$, then inductively in spatial derivatives, converting covariant to ordinary derivatives using the bounds already obtained for lower derivatives of $A$. This gives smooth exponential convergence in that gauge. The equation gives the time derivatives as well.

\subsubsection*{The grading and the classical input}
For a path $z$ represented by $A(t)$ from $\alpha$ to $\beta$ choose $\delta>0$ smaller than every nonzero absolute endpoint eigenvalue. With upward crossings positive, put
\begin{equation}\label{eq:figrade}
 I(z)=\operatorname{sf}(H_{A(t)}-\delta)
     =\operatorname{sf}(H_{A(t)}+\delta)+s(\alpha)-s(\beta).
\end{equation}
It is additive under concatenation. In temporal gauge the linearized flow with the negative Coulomb row is $Q=\partial_t+H_{A(t)}$. For a small positive weight growing at both ends, the conjugated operator has limiting shifts $+\delta$ at the incoming end and $-\delta$ at the outgoing end. Thus its index is $I(z)-s(\alpha)$, by adding the short incoming segment from $-\delta$ to $+\delta$. Here $I$ is the additive grading, in the convention of \cite[Proposition 4.9 and Definition 4.10]{ME} and \cite[Definition 3.10 and Section 3.3]{DME}. Nonconstant regular levels have
\[
                           I(z)\ge 1+s(\alpha)
\]
by translation, including those with a trivial end. For irreducible ends the weight can be taken zero.

Path classes form a $\Z$-torsor, since the gauge components are $[Y,S^3]=\Z$ and stabilizers have degree zero. For a loop the action drop is the integral of $\operatorname{tr}_2(F\wedge F)/(8\pi^2)$ on the mapping torus by transgression. Its spectral flow is the closed ASD index on $S^1\times Y$, namely $8c_2$, since the order-zero terms are relatively compact there and $\chi=\sigma=0$. Thus adding one to the drop adds eight to $I$. In particular distinct lifts of a critical orbit cause no ambiguity. Use
\[
                     \deg(\alpha)=I(\alpha,\theta)\pmod 8
\]
as in \cite[Definition 3.12 and p.~27]{DME}. Compute a base path by affine interpolation in a trivialization and use the spectral flow test above. The endpoint kernel dimensions are known. The deck shift then gives the unique possible drop for $I=1$, if the congruence permits one. Representatives shifted by any desired degree can be computed by inserting degree-one or degree-minus-one maps in coordinate balls, constant near their boundaries, with the sign checked by integration.

We use the classical Floer theorem in the following form. For regular data the ordinary complex on irreducibles counts, from $\alpha$ to $\beta$, unparametrized trajectories with $I=1$ modulo gauge. With coherent orientations this is the integral complex. Its chain homotopy type is independent of the regular data. See \cite[Theorem 6.17]{ME} and \cite[Section 7.1, Proposition 7.1 and Corollary 7.2]{DME}. In the framed description the fiber of evaluation over an incoming irreducible framing is precisely the unframed count, since the framing group acts simply transitively there. The equivariant continuation maps and homotopies restrict to the irreducible complex by \cite[pp.~108--110]{DME}. The signature datum in that result is empty since $Y$ has no noncentral abelian flat orbit. These results also apply after reduction modulo two.

\subsubsection*{Regular perturbations}
We need to approximate regular data while keeping control of the critical points and their values.

\begin{lemma}\label{lem:finstregular}
Finite smooth holonomy sums can achieve nondegenerate critical orbits with distinct circle values. Near any such sum there are regular Floer perturbations preserving the critical orbits and their values. They can be approached by finite recipes with convergence of the local equations and their first derivatives and uniform bounds in the compactness arguments.
\end{lemma}
\begin{proof}
We spell out the restriction of the usual transversality argument
\cite[Theorems 3.8 and 4.49]{ME} to functions supported away from commuting tuples. Based holonomies separate connections modulo based gauge and separate tangent vectors there \cite[Lemma 3.2 and its proof]{ME}. For the latter statement, a variation annihilated by all loop derivatives gives an infinitesimal gauge by differentiating transport from the base point along a path. Vanishing on loops gives path independence. To work modulo all gauges, allow a single infinitesimal conjugation at the base point. On any finite-dimensional space of horizontal vectors finitely many loops suffice, by taking the intersection of the kernels on the vectors together with the conjugating variable. At an irreducible include two holonomies which do not commute. The simultaneous conjugation quotient is then smooth near the tuple, with free effective $SO(3)$ action. Approximate loops by immersed loops with common germ, then thicken to sufficiently narrow tubes. This is possible by making the curves agree on a short initial and final arc, rounding the joins and extending a common oriented normal frame along each circle. Transport and its first variations change arbitrarily little as the modified arcs shrink in length. The same approximation works uniformly on compact families in $C^0$ by the integral equation for transport.

At a critical irreducible the horizontal cokernel of the stationary equation consists of smooth vectors by elliptic regularity and self-adjointness on the slice. Apply the preceding separation to this space. Differentials of smooth functions on the tuple quotient span its dual, even with support away from commuting tuples. Integration over sufficiently thin tubes preserves spanning. The universal critical equation is therefore transverse in suitable finitely many added directions locally. In the augmented equations above, the scalar and gauge blocks are already isomorphisms and the added gradients are horizontal. Compactness and the isolated $\theta$ chart give a single finite enlargement for all zeros and their small perturbations. Sard's theorem for the projection of the universal zero manifold gives nondegeneracy, also starting from $h=0$. For finitely many nondegenerate orbits use additional loops separating their conjugacy classes and invariant functions constant on small disjoint neighborhoods of the tuples. Narrow tubes then vary the irreducible critical values independently, without changing the critical points or introducing new ones for small coefficients.

Now fix such a finite sum. Choose disjoint small invariant neighborhoods of the critical orbits given by open $H^6$ slice balls modulo gauge, whose closed balls have compact images in $C^0$ modulo gauge. Choose slightly larger disjoint slice neighborhoods containing those closed balls, on which $c$ lifts with range of length less than one. Further perturbations will vanish on the smaller neighborhoods. Every nonconstant trajectory has a slice outside the smaller closed balls. Otherwise connectedness would keep it in one larger neighborhood, with equal limits of the lift and zero energy. This argument uses convergence at the ends, as just proved. Use a sufficiently small perturbation neighborhood to exclude new critical points by compactness, with the norms specified below.

Here are details of the universal surjectivity test for a trajectory, including the issue of trivial ends. In temporal gauge every slice of a nonconstant trajectory is irreducible and the slices are pairwise inequivalent. Indeed a difference of two temporal solutions satisfies $w'=Pw+k$ with $P=-*_Yd$ symmetric and $\norm{k}_2\le C\norm{w}_2$ on compact time intervals by \eqref{eq:fholo}. Wherever $w\ne0$ the logarithmic derivative of $\norm{w}_2$ differs by at most $C$ from $b=\langle Pw,w\rangle/\norm{w}_2^2$, and
\[
 b'=\frac{2\norm{(P-b)w}_2^2+2\langle(P-b)w,k\rangle}{\norm{w}_2^2}
       \ge -C^2/2 .
\]
Integration, also in reverse time, excludes finite zeros. Thus a repeated orbit gives periodicity modulo a fixed gauge, impossible at finite positive energy. A slice stabilizer persists throughout. A noncentral stabilizer reduces the trajectory to a fixed circle, with trivial line bundle since $H^2(Y;\Z)=0$. In that frame the limiting flat abelian connections have zero real Chern--Simons value, again impossible. The same uniqueness argument applies to the velocity and to solutions of the adjoint evolution, with either sign of $P$.

Use the weighted Fredholm problem of \cite[Section 4.2]{ME}. A cokernel vector for the augmented operator, in the unweighted pairing, satisfies
\[
             (-\partial_t+H_A)(\psi,\eta)=0
\]
and belongs to the space with opposite weight. Here take $Q$ first from weighted $H^1$ to weighted $L^2$. Local elliptic regularity gives smoothness since the order-zero holonomy term preserves all integral Sobolev orders on compact slabs. Surjectivity then passes to the higher Sobolev orders by the same estimates on overlapping slabs, uniform on the ends. On the ends it is a constant parallel scalar plus an $L^2$ remainder. To see this, take the weight smaller than the exponential convergence rate and the nonzero endpoint gaps. Freeze the limiting operator on a cutoff tail. The error is in $L^1_t L^2_Y\cap L^2$ by exponential decay of the coefficient difference in $L^2_Y$ operator norm and the opposite weight. On the zero eigenspace integration gives a constant plus an exponentially decaying remainder. On its complement the full-line frozen inverse in $L^2$ gives the original cutoff solution, by uniqueness with the opposite weight, as follows by eigenfunction expansion. Testing the augmented equation on compactly supported gauge variations gives $d_{\mathcal A}^*d_{\mathcal A}\psi=0$. Test with $\chi_R^2\psi$, where $\chi_R=1$ on $[-R,R]$ and vanishes outside $[-2R,2R]$ with derivative bounded by $2/R$. The boundary error is $O(R^{-1})$, so $\psi$ is parallel and hence zero. Thus $d_A^*\eta=0$ and $\langle\eta,\dot A\rangle_{L^2(Y)}$ is constant by the two evolution equations and self-adjointness. It is zero by decay.

If $\eta\ne0$, choose a time outside the smaller closed balls. There $\eta$ and $\dot A$ are independent modulo gauge. Choose a tuple separating both directions modulo conjugation and containing two noncommuting holonomies. Enlarge it to separate this slice from all the smaller closed balls and from the trajectory outside a small time interval about the chosen time. Finitely many loops suffice by compactness in $C^0$ modulo gauge, using the limiting orbits at infinity. In the smooth tuple quotient the trajectory locally describes an embedded arc with a transverse vector given by $\eta$. A smooth function supported there can have differential on that vector equal to a nonnegative bump with positive integral along the arc. For instance use a transverse coordinate times cutoffs in a tubular chart. Pull back to the tuple space and thicken the loops. For sufficiently narrow tubes the variation still pairs nontrivially with the cokernel vector, since the time support stays compact and the pairing converges to the positive integral. It vanishes on the required neighborhoods and near commuting tuples.

For clarity about the parameter space, choose a countable dense collection of these allowed variations in the smooth tube and function topologies, taking all tuple sizes and rational common germ widths. The collection can be chosen inside the allowed subset by second countability. The nonzero pairing persists under approximation there, since all variations vanish on the same end neighborhoods. Use a weighted $\ell^1$ sum as in \cite[pp.~25--27]{ME}. Increase the $j$th weight to dominate the first $j$ bounds in a countable list of all required estimates for that summand. Include all integral orders, all integer input bounds, \eqref{eq:fholo}, and the bounds in the proof of Proposition~\ref{prop:flocal} for each finite chart cover with rational shrinkings and input bounds. These last estimates are taken for the gradient on prescribed bounded local fields and transition maps before applying elliptic estimates. They add by the triangle inequality. Thus norm convergence implies convergence in each fixed estimate, with the finitely many initial terms handled separately. Critical compactness in a bounded parameter ball and its use to exclude new zeros near the initial sum follow from exactly the same stationary estimates. The functions vanish on the abelian locus and on a common neighborhood of $\theta$ as required in \cite[Section 2]{DME}.

Choose the weight uniformly below the nonzero end gaps and the exponential rates needed in the Fredholm argument. The end action constants can be held fixed in the unchanged neighborhoods, and the small-energy slab bounds used in the interpolation argument are uniform. The time at which an individual end enters such a neighborhood need not be uniform. Use weighted $H^7$ charts in the universal argument, so restriction to a slice is continuous into $H^6$. In a neighborhood of any one path the variations vanish on both sufficiently far tails. The Fredholm section on the usual weighted quotient is smooth in these parameters since the asymptotic equations are fixed and the estimates hold to all orders. The cokernel argument proves universal surjectivity. Sard--Smale, for countably many path classes and sufficiently small weights, gives arbitrarily close regular parameters. At constant trajectories separation of variables gives surjectivity of the flow row, since the only zero modes of the extended Hessian are scalar stabilizers. Truncation approximates each chosen parameter. For a fixed truncation approximate the finitely many tubes, functions and coefficients by the recipes above. The equations and derivatives converge with the loss of one Sobolev order used in the Fredholm problem. Indeed changing a tube in a pullback costs one derivative of its input by the fundamental theorem of calculus along a short smooth interpolation, with uniformly bounded inverse Jacobians. The same argument applies to inverse sheets using interior cutoffs.

More precisely, write $p_l$ for the $l$th summand bound in the list,
including the absolute coefficient. Use bounds from strict upper
estimates on the smooth data on fixed compact charts, with lower
Jacobian bounds and the common germ chosen with slack. For each
summand the same estimates then hold on a neighborhood, using the
same subdivision into sheets. At stage $N$ keep the first $N$
summands, omitting zero coefficients. Approximate each retained
tube, function and coefficient within $2^{-N}$ through order $N$.
Take the approximations close enough that for $l\leq N$ each bound
increases by at most $2^{-N}/N$ and the change of the finite sum in the first $N$ local equation and first
variation estimates with one derivative lost is less than $2^{-N}$.
For each fixed $l$ the contribution past the first $J$ terms is
therefore at most
\[
                \sum_{j>J}p_l(h_j)+2^{-N}
                 \qquad (N\geq\max\{J,l\}),
\]
where $h_j$ are the summands of the regular perturbation. This tends
to zero uniformly as $J$ increases. We include among the bounds
$p_l$ those for the functional itself and for \eqref{eq:fholo}. The finite approximants need not keep the critical orbits fixed. This last approximation asserts no regularity from density alone.
\end{proof}

\subsection{Local gauges for the perturbed equation}\label{sec:flocal}

A holonomy perturbation at one point can sample a connection far outside a small ball about that point. We first obtain continuous local gauges using only the size of the perturbation. We estimate its derivatives when we have gauges over an entire time interval times $Y$.

Write $\mathcal A=A+\Phi\,dt$ on $\R\times Y$, with $Y$ an oriented integral homology three-sphere and structure group $SU(2)$. Use the product metric and inner product $-\operatorname{tr}_2$. For $c=\mathrm{CS}+h$ of period one we use
\[
 V=\iota_{\partial_t}F_{\mathcal A}=\dot A-d_A\Phi=-*_Y F_A-X_h(A),
 \qquad -\frac{d}{dt}c(A)=\frac{\norm{V}_{L^2(Y)}^2}{4\pi^2}.
\]
Use immersed tubes $S^1\times D^2\to Y$ with smooth densities supported away from the disk boundary. For a function of several holonomies the tubes agree on a common base arc and the function is invariant under simultaneous conjugation.

\begin{proposition}\label{prop:flocal}
For finite perturbation data and a rational energy bound there is an effectively closed set of presentations as in Proposition~\ref{prop:ideal}. It includes all smooth flows within the bound. Each presentation gives a smooth flow up to gauge and a positive measure $\nu$ on $[-\infty,\infty]\times Y$ of total mass at most the bound. At finite times this measure is
\[
             \frac{|V|^2}{4\pi^2}\,d\mathrm{vol}
                     +\sum_{j=1}^N m_j\delta_{(t_j,y_j)} .
\]
Each $m_j$ is at least a computable $\epsilon>0$, and the sum at each exceptional time is a positive integer. No condition at infinity is imposed here.

On a compact slab missing the exceptional times one can certify a finite cover and compute the fields in local frames in every $C^k$ norm from the presentation. On interior slabs with sufficiently small energy on a fixed larger slab the bounds, including covariant derivative bounds, are uniform and computable. The stationary solutions have effectively compact presentations in the same sense, with access in every finite Sobolev order.
\end{proposition}

\begin{proof}
Differentiating a holonomy inserts the connection variation between isometric transports. Changing variables on finitely many injective tube charts therefore gives a computable $|X_h|\le M$ from the densities, class functions and inverse Jacobians. In particular
\[
 |F_{\mathcal A}^+|\le M,\qquad
 |F_{\mathcal A}|^2\le 3|V|^2+2M^2 .
\]
We use the flow energy since the full curvature integral can be infinite.

\subsubsection*{Small balls}
Rescale a coordinate ball to the unit ball as in Lemma~\ref{lem:radial}. We explain how to choose a computable $\delta>0$ for the following Euclidean Coulomb gauge estimate on that ball. For $B$ a $W^{1,8}$ connection in a trivialization, $\norm{F_B}_2<\delta$ gives a representative $a$ satisfying
\[
 d_0^*a=0,\quad a(n)=0,\qquad
 \norm{a}_{H^1}+\norm{a}_4\le C\norm{F_B}_2 .
\]
Here $n$ is the outward normal and single numerical subscripts denote Lebesgue norms.

For tangent one-forms, integration by parts gives
$\norm{da}_2^2+\norm{d_0^*a}_2^2=\norm{\partial a}_2^2+\int_{S^3}|a|^2$.
The Coulomb condition then gives zero component means by pairing $a$ with $dx_i$. A mean-zero Poincar\'e constant is 8, by averaging the segment identity over pairs of points and applying Jensen's inequality. On each half of the segment parameter range change one endpoint variable to the intermediate point, with inverse Jacobian at most 16. The $H^1\to L^4$ and $W^{1,3}\to L^{12}$ estimates follow by extension and the Euclidean $W^{1,1}$ inequality of Lemma~\ref{lem:radial} applied to the third and ninth powers. For extension reflect by inversion in the sphere and cut off before radius two. Pullback of a tangent form has matching trace, commutes with $d$, and transforms $d_0^*$ by a bounded factor and an order-zero term by conformality. Applying the whole-space multiplier estimate of Section~\ref{sec:preprocessing} to the left inverse symbol for $d\oplus d_0^*$ gives a computable $W^{1,3}$ bound by the $L^3$ norms of the two rows and the form. On a Coulomb branch we obtain
\[
 \norm{a}_{H^1}\le C(\norm{F_B}_2+\norm{a}_4^2),\qquad
 \norm{a}_{W^{1,3}}\le C'(\norm{F_B}_3+\norm{a}_4\norm{a}_{12}+\norm{a}_3).
\]
Choose $\rho>0$ so both nonlinear terms can be absorbed for $\norm{a}_4<\rho$, then $\delta$ so the improved $L^4$ bound is below $\rho/2$.

Continue from zero along $B_s(x)=sB(sx)$ for $0\le s\le1$. The small curvature bound persists and the $L^3$ curvature norms stay bounded along this particular path. For openness use $W^{2,3}$ gauges with mean-zero infinitesimal parameter $\xi$. The derivative of the two gauge conditions is $(d_0^*d_a\xi,\partial_n\xi)$ with the single vector compatibility condition given by the divergence theorem. It is a compact perturbation of the scalar Neumann isomorphism since $a\in L^{12}$ and $W^{2,3}$ embeds compactly in $W^{1,4}$. On the kernel, integration by parts gives $\norm{d\xi}_2^2\le C\rho\norm{d\xi}_2^2$ by mean-zero Sobolev. Take $C\rho<1$. The implicit function theorem applies in these spaces since $W^{2,3}$ is an algebra acting on $W^{1,3}$. For closedness the second absorbed estimate bounds the forms in $W^{1,3}$, so $du=u a-B_su$ bounds the gauges in $W^{2,3}$ by differentiation. Weak convergence, strong in $L^4$ for forms and uniform for gauges after extraction, passes the equations and the improved threshold to the limit.

Now $P_g=d_0^*\oplus d_g^+$ is elliptic since a simple anti-self-dual two-form vanishes. With an interior cutoff $v=\eta a$, the estimate of Section~\ref{sec:preprocessing} gives
\[
 \norm{v}_{W^{1,3}}\le C(\norm{F_B^+}_\infty+\norm{a}_4+\norm{a}_4\norm{v}_{12}).
\]
Decrease $\delta$ to absorb the last term. Successive interior estimates give $L^{12}$, then $W^{1,6}$ by the quadratic equation, then $L^\infty$ and $W^{1,8}$ on half the ball. The bounds tend to zero with $\norm{F_B}_2+\norm{F_B^+}_\infty$. For the $C^{0,1/2}$ estimate mollify at scale $r=|x-y|$ as in Section~\ref{sec:preprocessing}. The error and the gradient of the mollification are bounded by $C r^{1/2}\norm{\partial a}_8$ and $C r^{-1/2}\norm{\partial a}_8$, respectively, on slightly smaller balls. Transitions have $W^{2,8}$ bounds on compact overlaps by their first-order equations.

Use a countable basis of the balls and cutoffs of Subsection~\ref{sec:ideal}, of radii at most $b_0$, calling a ball active if $\nu(\chi_B)<\epsilon$. For a flow we can choose $b_0,\epsilon>0$ effectively to apply these estimates on $2B$ since the Euclidean squared curvature norm there is at most $C(\epsilon+M^2 b_0^4)$ and the rescaled self-dual bound at most $C b_0^2 M$.

\subsubsection*{Whole slabs}
On a slab $I\times Y$ covered by finitely many active frames, with compact shrinkings, suppose the forms are bounded in $W^{k,8}$, $k\ge1$. Write $F=F_{\mathcal A}$ and $\nabla$ for the coupled derivative. Then $\nabla^{k-1}F$ is bounded in $L^8$ and all lower derivatives in supremum norm. We claim a computable $W^{k,8}$ bound for $X_h$ on this slab.

In a tube the gradient is obtained by transporting the derivative of the class function from the base point to the insertion, with smooth geometric factors. On the common arc move the cut to a different point of that arc. This conjugates all holonomies together and leaves the functional and its variation unchanged. Thus for smooth inputs the sum over insertions is smooth across the original cut, using the shifted formula in a neighborhood of it. A covariant derivative of a transport in a path parameter inserts the integral of $F$ evaluated on the path tangent and the variation field between the two transports. This follows by commuting the two covariant derivatives in the parallel transport equation, including the endpoint connections. Iteration gives integrals of products of transports and $\nabla^i F$ with $\sum(i+1)\le k$, multiplied by bounded geometric and class function derivatives. Moving integration endpoints gives evaluations at the insertion. A factor of order $k-1$ can only occur alone under a path integral, since an endpoint evaluation costs another differentiation. Use fixed endpoints in the loop parameter for complete loops and a variable upper endpoint for partial transports. H\"older in the path variable and change of variables in the immersed tubes bound this top term in $L^8$ in time, disk and insertion coordinates. The same argument covers a top derivative in a different loop of the tuple, since the resulting integral depends only on time and disk coordinates. All other factors are bounded pointwise. This proves the covariant estimates, hence the ordinary ones in the given frames. For weak fields use smooth approximation in a $W^{k+1,8}$ frame on the slab. Such a frame exists by projecting a smooth ambient section to the bundle embedded by a partition of unity, normalizing and adjoining its quaternionic partner. A nowhere-zero section exists since the slab retracts to a three-complex. The transition equation gives the required extra derivative.

Interior estimates for $P_g$ now give $W^{k+1,8}$ bounds on smaller slabs. For each requested order use finitely many nested shrinkings still covering every intermediate slice. All estimates are uniform for a fixed slab length and interior margin if the energy on the outer slab is below $\epsilon$, using a fixed cover by sufficiently small balls.

\subsubsection*{Closed conditions}
Store the measure weakly as in Subsection~\ref{sec:ideal}, compactifying time by a computable homeomorphism to a bounded interval. On active balls store continuous forms and transitions with the above moduli. Impose the Sobolev bounds by duality against countable dense smooth compactly supported tests, integrating by parts. Impose the Coulomb, group, cocycle and transition conditions. For nonnegative test functions in each active ball require
\[
                       \int \phi\,d\nu\le C_B\norm{\phi}_{4/3},
\]
using the computed $L^8$ bound on curvature. Active balls cover the complement of the finitely many atoms of mass at least $\epsilon$. The inequality excludes extra singular measure throughout that complement.

On every rational closed slab with a finite active cover impose the flow equation distributionally in its interior. Holonomy is computable on the continuous fields by segment integration and frame changes. The slab estimates now compute every derivative on smaller slabs by finite differences with the next derivative controlling the error. Require the stated density there by integration. These are relative closed tests as in Proposition~\ref{prop:ideal}. Every nonexceptional time lies inside such a slab by compactness of $Y$. The omitted time slices have zero volume, so the equation holds almost everywhere off the punctures, with locally finite curvature energy even near each puncture.

\subsubsection*{Extension at a puncture}
Rescale shrinking annuli to a fixed annulus. Both the $L^2$ curvature norm and the rescaled $L^\infty$ self-dual bound tend to zero. Thus on a fixed finite cover of a smaller annulus the local forms tend to zero in $W^{1,8}$. The transition equations give subsequential convergence on compact overlaps in $W^{2,8}$ to locally constant transitions. The flat limit is trivial since the annulus is simply connected. Align the constants, average the first frame vectors with a partition of unity and normalize. In this single frame the forms still tend to zero in $W^{1,8}$. Cut off to zero towards the inside and fill trivially. The added $L^2$ curvature norm tends to zero by scale invariance. The resulting bundles on a closed ball have $W^{2,8}$ trivializations by the same projection construction.

On a fixed small enclosing ball put these filled connections in the small $H^1$ Coulomb gauges above. Extract a weak $H^1$ limit $a$. On compact subsets off the puncture the changes from the original frames are bounded in $W^{1,4}$ by the transition equation. After extraction their almost everywhere limits still intertwine the forms by weak convergence. Differentiating the equation gives $W^{2,2}_{\rm loc}$ regularity and the curvature transformation law. Thus $F_a^+$ is bounded almost everywhere on the ball.

For a cutoff $v=\eta a$ supported sufficiently near the point freeze $P_g$ there and write
\[
 P_0v=E\partial v+L(a)v+f,\qquad f\in L^2\cap L^3,
\]
where $L$ is linear and $f$ contains the bounded self-dual term and cutoff terms. Extend the coefficient errors by zero outside the small ball. Both $\norm{E}_\infty$ and the local $\norm{a}_4$ are arbitrarily small. By the multiplier and Sobolev estimates the frozen inverse maps $L^p$ into $\dot W^{1,p}\subset L^{4p/(4-p)}$ for $p=2,3$. Hence the first two terms after inversion form a contraction in both homogeneous spaces. The same Neumann series with source $P_0^{-1}f$ converges distributionally to the given $\dot H^1$ solution and to a $\dot W^{1,3}$ solution. The interior bootstrap gives $W^{1,8}$ across the point, with $W^{2,8}$ frame changes. After all extensions the equation still holds almost everywhere since entire nonexceptional slices were preserved up to gauge. The slab estimates now give smoothness.

\subsubsection*{Integral loss}
Whenever the two rational end slices have finite active covers impose
\[
 e^{2\pi i\nu([s,t]\times Y)}
      =e^{2\pi i(c(A(s))-c(A(t)))}\qquad(s<t).
\]
The slices have active collars, so continuous inner and outer cutoffs compute the mass. The frame construction above is effective there by searching among projected polynomial sections for one with strictly positive minimum length. Uniform approximation guarantees success. The exponential removes the degree ambiguity. Comparing with the energy identity of the extension on an interval isolating one exceptional time proves the assertion about the total mass there. Conversely every ordinary flow passes the tests by the local gauge construction. Taking $\nu=0$ gives the stationary presentations by constant cylinders and restriction to time zero, since $V=0$ makes the connection constant in temporal gauge.
\end{proof}

\subsubsection*{Uniformity in the perturbation}
We verify the local hypotheses of Lemma~\ref{lem:fjoint} both for
norm convergence in the weighted space of Lemma~\ref{lem:finstregular}
and for its finite approximants with moving tubes. In either case the
tails in each fixed summand estimate tend uniformly to zero. The
size bound $M$ is common, so we may fix $b_0$ and $0<\epsilon<1$
in the active ball test. For an array already constructed with
different constants, use its smooth background and put each integral
loss at one point of the corresponding slice. This preserves the time
marginal. A ball active with the new constants has small background
energy on $2B$, and no new atom there. Thus we can take the local
gauges afresh with the common bounds.

On each ball active at the weak limit, boundedness in $W^{1,8}$
gives subsequential convergence in $C^0$ on compact subsets, also
for the transitions by their equation. The local measure inequality
passes by weak convergence. Hence off the finitely many atoms of mass
at least $\epsilon$ no singular measure remains, even on an exceptional
time slice. Cover a compact slab missing those times by finitely many
such charts, with room to shrink. Given a common $W^{k,8}$ bound,
the transport estimate above bounds the $W^{k,8}$ norm of each
gradient using that bound and the tube data alone. In particular
only one factor $\nabla^{k-1}F$ need be estimated in $L^8$.
The sum is uniformly bounded by the choice of weights. The interior
estimate for $P_g$ on a smaller slab gives the next common bound.
Iteration gives smooth convergence on interior slabs. To identify the
bundles, average the local identifications by a partition of unity
and normalize as in the proof of Corollary~\ref{cor:converge}.
One can average the maps as quaternions in the local frames, since
the transitions converge and the central signs cancel in the
fixed-determinant case of Subsection~\ref{sec:fadmiss}.

For the equation, its first variation and the action, first pass to
the limit in a fixed finite sum, then let its length tend to infinity
by the uniform tail estimate. The density identity follows on regular
slabs. At regular end slices the intervening masses converge, so the
exponential identity passes as well. The puncture argument uses only
the common size bound up to extension in $W^{1,8}$, after which the
same summable slab estimates give smoothness. This proves integral
loss at each exceptional time for the limiting perturbation.

In particular, on small-energy slabs of fixed width all interior
bounds are uniform, using a fixed cover. This applies to stationary
cylinders. Consequently the continued critical orbits exhaust the
nearby ones by compactness and the slice inverses. The inverses on
the normal slices stay bounded by the first variation estimate
$H^1\to L^2$ at the smooth representatives, with the scalar kernel
at $\theta$ removed. Together with the common quadratic remainder
bound this gives uniform constants in the end action inequality of
Subsection~\ref{sec:finst}, hence in \eqref{eq:ftail}.

\subsection{Counting instantons on the cylinder}\label{sec:fcount}

We describe the open neighborhoods required by Proposition~\ref{prop:ftransfer} and complete the proof of Theorem~\ref{thm:finst}. Fix irreducible endpoints $x_-,x_+$ in lifts with relative index one. Use the normalization \eqref{eq:ficylinder}. We need only positive drops. There is no zero-drop ambiguity in this test. Different critical orbits have distinct values modulo one, and a path from an orbit to itself has index divisible by eight.

\subsubsection*{Fixed ends and gauges}
Use a reference connection interpolating between the chosen lifts with zero temporal component on the ends. Every smooth trajectory of this drop has a representative differing from the reference by an $H^6$ form. Indeed in temporal gauge the limits exist smoothly with exponential decay by Subsection~\ref{sec:finst}. The end gauges carrying them to the chosen lifts have the same degree by the action identity, so they are joined by a gauge on a compact cylinder. Conversely the lift of the drop of a finite-energy solution in this affine space is fixed by the ends. The gauge equivalence used below allows independent limiting central signs.

At a smooth center $\mathcal B$ equal to the exact ends outside a compact cylinder, solve the three equations for $\mathcal A=\mathcal B+b$
\begin{equation}\label{eq:fnewt}
        -d_{\mathcal B}^*b=0,\qquad V+W(A)=0,\qquad M(\mathcal A)=0 .
\end{equation}
Use the unweighted spaces. In the order scalar, one-form the first two rows of the derivative at each end give $\partial_t+H_{x_\pm}$. Proposition~\ref{prop:fcylinder} applies with the holonomy bounds in Subsection~\ref{sec:finst}. In the centering row use $e(t)=\norm V_2^2/(4\pi^2)$. A zero has a smooth representative in this gauge. In fact the equation for $b$ with the fixed first-order elliptic part at $\mathcal B$ gains one derivative by the product and transport estimates. On the stationary ends the forcing after subtraction has no constant term. Summing the interior estimates gives every higher Sobolev norm globally for $b$, hence convergence in all smooth norms on collars tending to infinity.

We verify the gauge estimates. The scalar operator
$\Lambda=d_{\mathcal B}^*d_{\mathcal B}:H^7\to H^5$ is invertible. On both ends the spatial gaps for scalar sections follow from irreducibility. They control the $L^2$ norm there by $\norm{d_{\mathcal B}u}_2$. On the compact intervening interval integrate along temporal parallel transport from a unit end collar, then average over the initial slice. This bounds the remaining squared norm by a multiple of the collar norm squared and $\norm{\nabla_tu}_2^2$. Coercivity and elliptic regularity give the inverse. The same proof works at a smooth solution with these limits. The second-order variant of Proposition~\ref{prop:fcylinder} computes inverse bounds at the centers. The models are $-\partial_t^2+d_{x_i}^*d_{x_i}$, the differences and commutators have order at most one, and one truncates the localized input from $H^7$ to $H^6$.

Require the mixed test \eqref{eq:mixed} on $Z$ using this inverse, with $\mathcal B$ in place of $B$. The same multiplication estimates apply. In \eqref{eq:recenter} the gauge is the exponential of an $H^7$ section. Use the power series for $e^u-I$ in the Sobolev algebra, keeping the identity as a multiplier. This gives precisely the recentering test there and the gauge-row interpolation at an actual zero. At the latter the equation and centering derivatives kill infinitesimal gauges. Hence the Newton argument of Subsection~\ref{sec:fends} applies to \eqref{eq:fnewt}. This only requires a local slice, since we test separation of all distinct entries in the final list.

\subsubsection*{Recognizing an orbit}
Apply Lemma~\ref{lem:fgaps} with the local presentations of Proposition~\ref{prop:flocal}. On passing the core test of Subsection~\ref{sec:fbreak}, compute the centered translate on compact subcylinders. Search over long compact cores with unit collars and over smooth identifications with the reference bundle there. In the $SU(2)$ case these are recovered from a unit section of the quaternionic line. Project smooth test sections, certify nonvanishing and normalize. The resulting identifications are dense in every required finite order. The following detail is needed since such approximations are never required to agree exactly with a preferred limiting gauge.

At the right end choose a slice $T$ on the collar, extend its identification by temporal transport, and use \eqref{eq:ftailhyp}--\eqref{eq:ftail}. The local action estimate in Subsection~\ref{sec:finst} is effective by the endpoint inverse, holonomy estimates and \eqref{eq:recenter} on $Y$. The drop budget comes from the measure on the centered copy. Require a small remaining budget including the preceding collar, a small $H^m$ error on the collar from the prescribed product limit and the strict trapping inequality. We may test in a higher smooth norm on this compact collar. By temporal transport back over the preceding unit interval the change from the searched identification is a small gauge there. Its derivatives through order seven are bounded by a constant times the collar error in $C^8$, by the transport ODE since the limiting temporal component vanishes. In temporal gauge the limit is brought to $x_+$ by a single small time-independent gauge with the bound following \eqref{eq:ftail}. Interpolate both small changes on the collar by cutting off their logarithms, leaving the original identification unchanged on the inner core. Their sizes are controlled by the collar error and $h_0^\alpha$ in that estimate. Do the same at the negative end. This produces a representative with the exact prescribed limits.

More explicitly, form $b_0$ by cutting off the difference in the searched frames to zero on the two collars, taken beyond the stationary part of $\mathcal B$. For the representative just constructed the error $\norm{b-b_0}_{H^6}$ is bounded by a computed multiple of the two collar errors plus the two quantities $h_0^\alpha$. This follows on the collars by the logarithm power series and the product bounds, and beyond them by integrating \eqref{eq:ftail} and its time derivatives. Call the bound $\Delta$. Apply \eqref{eq:recenter}, with no mark coordinates, using
\[
        \norm{b_0}_{H^6}+\Delta,\qquad
        \norm{\Lambda^{-1}d_{\mathcal B}^* b_0}_{H^7}
                   +\norm{\Lambda^{-1}}\norm{d_{\mathcal B}^*}\Delta
\]
for the two required upper bounds. A successful test takes the centered solution into the open Newton ball. Conversely any presentation of its orbit admits arbitrarily good identifications on each chosen core. In the actual Newton gauge the collar errors and remaining drop tend to zero, and the strict recentering inequalities have slack. The test therefore accepts every such presentation. The argument also proves convergence in the quotient $H^6$ chart from converging regular cores with no lost energy. For this qualitative use, first take a core on which the limiting solution has arbitrarily small collars, then use the estimates on the approximating solutions and pass to increasing cores.

To separate entries use \eqref{eq:separation} on $Z$ with unitary parallel transport in rank two and conjugation by determinant-one matrices. Any finite list of compact loops works as a test. Existence for distinct orbits follows from the same path transport argument. For clarity, a smooth intertwiner $g$ between two centered solutions with identical irreducible lifts has the required end behavior. On each end
$\nabla_{x_\pm}g=g b_2-b_1 g$ in the product frames. Both errors lie in $H^6$ and tend to zero in smooth norms. Thus the derivative is in $L^2$, and inductive differentiation gives all covariant derivatives through order seven in $L^2$ by the uniform smooth bounds on the two errors. The traceless part of a unit quaternion is an adjoint vector. Its $L^2$ norm on the end is bounded by the reciprocal spatial singular-value gap times the derivative norm, and it tends uniformly to zero. The real part consequently has constant sign sufficiently far out and differs from that sign by a square-order term in the traceless part. Hence $g$ differs from a limiting sign by an $H^7$ section there. This also explains why the full spatial holonomies are used in the separation test.

\begin{proof}[Proof of Theorem~\ref{thm:finst}]
Dovetail over finite perturbations with certified critical lists as in Proposition~\ref{prop:finstcritical}. Use \eqref{eq:figrade} to form the finitely many possible index-one problems with positive drop. Require the successful covers of Proposition~\ref{prop:ftransfer} for all of them. For each residue degree use the common lifts of Subsection~\ref{sec:fsign} for the two adjacent differentials, computing on those lifts. Repetition in different triples is harmless.

Here is the dimension argument for the \emph{whole} compact space used in the search. At regular data a background connecting its two critical limits in a copy of \eqref{eq:chartinterval} has index at least one if nonconstant, and zero if constant in its own lift. The mass $l$ lost at finite times is an integer, by Proposition~\ref{prop:flocal}. Thus the index between the lifted endpoints of that interval is the background index plus $8l$. Indeed the action drop has increased by $l$ and the degree formula in Subsection~\ref{sec:finst} applies. Additivity across adjacent intervals now gives
\[
          1=\sum_{\text{distinct intervals}} I_{\rm background}
                       +8\sum_{\text{distinct intervals}} l .
\]
The sums include possible pieces through $\theta$, to which the same lower bound applies. Every interval has positive length. Consequently there is a single interval, its background is nonconstant, and there is no loss. At regular data its centered solutions are isolated and the compactness argument gives a finite list.

By Lemma~\ref{lem:finstregular} choose regular data with distinct critical values and take the indicated sequence of finite approximants. If some corresponding array has a break or a loss along a subsequence, use the finitely many critical labels, passing to a subsequence with fixed labels and fixed indices and windings. The gaps remain positive. A break persists in the limit as distinct component drops between these labels, possibly further subdivided. A lost unit can also be retained if its location tends to infinity. One way to see this without relying on an atom staying at a fixed time is to separate each interval into its actual smooth background from one critical orbit to the next and its integer charge loss. There are boundedly many intervals and bounded integer losses. For each nonconstant background apply Lemma~\ref{lem:fgaps} afresh at its own positive drop and then Lemma~\ref{lem:fjoint}, with the uniform estimates of Subsection~\ref{sec:flocal}. Its limit at regular data has index at least one by the same index sum, whether it breaks or loses energy. A constant background remains of index zero. Thus two positive intervals or any loss in the original sequence would already cost more than one. In the remaining case compact convergence and the end estimates preclude new singular solutions. The finite approximants eventually pass all the searches.

Conversely, take regular perturbations tending to an accepted datum
as in Lemma~\ref{lem:finstregular}. By Lemma~\ref{lem:fjoint} any
sequence of their trajectories has a subsequence giving a limiting
array. If the local bounds used in the sequence were larger, take
the gauges afresh with the accepted bounds, putting each integral
loss at a single point of the corresponding slice as in
Subsection~\ref{sec:flocal}. The time marginal and the exponential
action tests are unchanged. The accepted cover excludes every
break or loss. The local continuation argument following
Lemma~\ref{lem:fjoint} now identifies the list with that for all
sufficiently near regular members of this family. The signs agree
by Subsection~\ref{sec:fsign}. Thus the two adjacent matrices are
those of the classical Floer complex of Subsection~\ref{sec:finst}.
Integer kernel, image and Smith form calculations finish the algorithm.
\end{proof}

\subsection{Coherent signs for instanton trajectories}\label{sec:fsign}

We use the determinant convention of Donaldson
\cite[Proposition~5.11 and pp.~132--134]{DonFloer}.
An oriented reference ending at $a$ is followed by the trajectory from
$a$ to $b$, with its kernel oriented by translation. Compare the resulting
orientation with the reference ending at $b$. We give the linear gluing
calculation, including its application to the perturbed ends. No glued
solution of the nonlinear equation has to be computed.

\subsubsection*{Three consecutive lifts}
If there are no irreducible generators the groups vanish. Otherwise fix
one irreducible generator $o$ and a lift to a connection. Give a lift
$a$ the auxiliary integer degree $I(o,a)$. By additivity an index-one
trajectory raises this degree by one, so the ordinary homological grading
runs in the opposite direction. To compute homology in one residue
degree choose three consecutive auxiliary degrees $d-1,d,d+1$ with
$d-1\geq0$. By the index change of eight, each generator in these
residues has a unique choice of winding giving its assigned integer
degree. Fix such representatives. Each of the two differentials now
uses precisely the indicated lifts at both ends. In particular the
middle generators have the same representatives in both calculations.

Write $D$ for the linearized equation with its own gauge row and
without the centering row. For each lift $a$ use a reference cylinder
from $o$ to $a$ constant outside a compact interval. Its operator has
index $k=I(o,a)\geq0$. Search for a finite-rank modification with
compactly supported smooth rows and columns making this operator onto,
and $k$ compactly supported smooth rows making the modified operator
invertible after augmentation. Such a modification exists by mapping
a subspace of the kernel isomorphically to a complement of the image
and then approximating. The inverse test finds both the modification
and the rows. The inverse images of the ordered coordinate vectors in
the row factor orient the modified kernel. This fixes the reference
orientation by continuation. For fixed ends the operators in question
differ by compact maps. The affine space of compact perturbations is
contractible, so the transport is independent of the path. It is
computed as in Subsection~\ref{sec:sign}, using a common even number of
extra columns and adjoining lifts of their coordinates after the old
kernel frame.

At a true Newton zero $\mathcal A$ let $M$ denote the centering
functional. For translation $\tau_s\mathcal A(t)=\mathcal A(t-s)$,
\[
 \left.\frac{d}{ds}\right|_{s=0}M(\tau_s\mathcal A)
       =\int \operatorname{sech}^2(t)\,d\nu>0 .
\]
The derivative of translation exists at the smooth decaying solution.
Correct the tangent by an infinitesimal gauge to satisfy the gauge row.
Both the linearized equation and $dM$ vanish on infinitesimal gauges
there. Hence the positive kernel vector, up to positive scale, is the
inverse image of $1$ in the centering row with all other data zero.
This rule gives the orientation at the true solution using only the
eventually constant Newton center $\mathcal B$. Indeed the augmented
derivative remains invertible along the Newton segment with gauge row
$-d_{\mathcal B}^*$. At the root one may move this row to
$-d_{\mathcal A}^*$ by the mixed gauge estimate, since any required
change of its value can be made uniquely in the gauge directions.
Consequently the vector computed by the same inverse rule at the
center transports to the translation orientation.

\subsubsection*{The linear gluing map}
Consider two surjective operators $D_1,D_2$ in order, with the same
stationary model $D_a$ at the adjoining ends. Include the finite-rank
modifications just described. Take kernel coordinate rows $P_i$ of
compact support with $(D_i,P_i)$ invertible, recording the sign of
each coordinate frame relative to its given orientation. Such rows
exist by density, and the sign follows from the finite change of
frame. Translate the two operators apart, leaving an interval of length
$L$ on which both equal $D_a$ and which misses all finite-rank supports.
Denote their concatenation by $D_{12}$, with both sets of auxiliary
terms on their respective sides.

On the pair of infinite-dimensional factors, in both source and
target, rotate by
\[
 R(t)=\begin{pmatrix}
 \cos\theta(t)&\sin\theta(t)\\
 -\sin\theta(t)&\cos\theta(t)
 \end{pmatrix},
\]
where the angle increases from $0$ to $\pi/2$ by rescaling a fixed
smooth cutoff on this interval. Leave the finite row coordinates in
order $1,2$. The two spatial operators on the interval agree and commute
with the rotation, including the holonomy term, which acts on each
time slice. Conjugation of the sum of the two augmented operators
therefore gives the block
\[
 (D_{12},P_1,P_2)\oplus D_a
\]
up to the error $-R'R^{-1}$ on the infinite factors. The right-hand
input moves to the first factor with positive sign. The multiplier
error has norm at most $C/L$ for $L\geq1$ by the product rule.
Translations preserve the product Sobolev norms and the two rotation
multipliers are uniformly bounded. Thus the known inverse bounds give
a finite choice of $L$ for which the straight error homotopy stays
invertible. Since $D_a$ is invertible, the concatenated kernel has
coordinates $P_1,P_2$ in this order.

This is the determinant addition of \cite[Proposition~5.11]{DonFloer}.
In fact the first components of the rotated kernel frames are the
cutoff extensions with factors $\cos\theta$ and $\sin\theta$. They
have the prescribed row values and residuals of order $1/L$.
Subtracting the residual through the bounded augmented inverse with
zero row values projects them to exactly the frame just computed.
This is the ordered cutoff and projection construction of the kernel
isomorphism.

We check uniformity and the orientation in families. Take a compact
parameter interval with operators continuous from $H^6$ to $H^5$,
stationary off common cores, and matching invertible models which
may vary with the parameter. Work in fixed bundle identifications.
Choose compactly supported columns $J_i$ so that
$S_i=[D_i,-J_i]$ is onto throughout. Indeed take the union of
finitely many local choices by openness and compactness, padding
each column space to even dimension. On finitely many closed
subintervals choose rows $P_i$ on the stabilized domains so that
$A_i=(S_i,P_i)$ is invertible. These rows may include the finite
coordinates. Let $B\geq1$ bound the inverse norms on these
subintervals and $K$ bound the rotation and its inverse on both
spaces. The same rotation, leaving the columns in their respective
cores, gives for the glued augmented block $A_{12}$
\[
 \norm{(A_{12}\oplus D_a)^{-1}}
       \leq \frac{K^2 B}{1-CK^2 B/L}\leq 2K^2 B
       \qquad (L>2CK^2B).
\]
Indeed all derivatives through order five of $R'R^{-1}$ are bounded
by $C/L$, independently of the parameter. The corrected kernel frame
is continuous and differs from the cutoff frame in operator norm
by at most $2K^2B\cdot CB/L$, increasing $C$ for the cutoff
multipliers.

On an overlap, applying the second set of rows to this frame gives
the direct sum of the two changes of coordinates up to $O(L^{-1})$,
since the cutoffs are one on their own supports. The direct sums
have uniformly bounded inverses on the closed overlaps. Thus for a
single sufficiently large $L$ the determinant signs multiply.
Enlarging the columns gives the same comparison. Append the new
column coordinates to the rows. The old kernel is the kernel of
projection to these coordinates and the remaining frame vectors
lift their ordered basis, both before and after gluing. Moving an
even block past the other kernel contributes no sign. This proves
compatibility with determinant transport, also after changing
stabilizations by passage to a common enlargement. For two disjoint
necks the rotations can be made on disjoint intervals. The final
three sets of ordered rows then specify the same frame in either
grouping, giving associativity.

\subsubsection*{Descent and comparison}
For clarity, gauge descent in this calculation can also be checked
by closing the cylinder. A gauge relating representatives with fixed
irreducible lifts tends to a central sign at either end. Deform it to
be exactly those signs there using the small logarithms on the tails.
Join a connection to its gauge transform by a path constant on the ends,
first flattening any decaying tails by continuation. Close this family
against a fixed return cylinder on $S^1\times Y$. The adjoint gauge
extends by the identity on the return cylinder even if the two signs
differ. The determinant transport around the closed family is the
product of the two cylinder transports. Indeed one can stabilize both
operators in the cores and glue their kernel frames on the two long
necks. More explicitly, write $A$ for the closed augmented operator
and $Q=\sum_i\chi_i A_i^{-1}\chi_i$ using the two cylinder inverses.
On each neck use rescaled cutoffs with $\sum_i\chi_i^2=1$ and on
the finite factors use the corresponding coordinate projections
and inclusions. Each cutoff is one on its own supports and zero on
the others. In $AQ-I$ and $QA-I$ the only errors come from
$[\partial_t,\chi_i]=\chi_i'$, on opposite sides of the inverse.
Thus
\[
       \max\{\norm{AQ-I},\norm{QA-I}\}\leq CB/L,\qquad
       \norm Q\leq CB
\]
with $C$ independent of the neck lengths $\geq L$ and the parameter.
This gives the same uniform projection estimate and overlap signs
as above. At identified endpoints take the transported local rows
and columns, which commute with gluing since the adjoint gauge is
the identity on the necks. The return factor is constant.

On the closed manifold the holonomy term is a compact perturbation.
The ordinary ASD operator has a gauge-equivariant complex orientation
here. A nowhere zero vector field on $Y$ gives an almost complex
structure on $S^1\times Y$ by pairing it with the circle direction
and rotating its orthogonal plane. With the induced complex structures
on one-forms and on scalars plus self-dual forms, the ASD symbol is
complex linear, as in Subsection~\ref{sec:asdorientation}. Deforming to
the complex-linear part preserves this symbol and commutes with the
adjoint gauge. Consequently the closed transport preserves orientation,
and so does the cylinder transport.

For each trajectory glue the oriented modified reference for $a$ to
its oriented center operator and transport the result along the affine
segment to the modified reference for $b$. Count $+1$ for agreement of
the two frames in orientation and $-1$ otherwise. This is Donaldson's
comparison of generator lines. Indeed one can precede every reference
by the same oriented four-manifold with outgoing end $o$, using a
product end with the prescribed perturbation there. Associativity
cancels this common factor, leaving exactly the ordered addition above.
The two references ending at $b$ use identical lifts and thus the same
relative bundle. Arbitrary choices of the reference orientations
amount to changes of generator signs. Reversing the translation
convention negates the differential. Compute the integral kernel
modulo the incoming image using the same middle bases, and repeat in
each residue degree. This requires no comparison of orientations
between two windings of a generator.

We finally check the signs under the continuation following
Lemma~\ref{lem:fjoint}. Continue $o$, the lifts in the three degrees
and the reference cylinders, keeping the modifications and coordinate
rows in their cores. The augmented reference operators remain
invertible. For a counted line continue its eventually stationary
Newton center by changing the ends with fixed cutoffs. In these
identifications the linearizations converge in $H^6\to H^5$ by the
estimate with one derivative lost in Lemma~\ref{lem:finstregular}, and the
centering rows converge by the product estimate for $M$. Thus the
inverse image of $1$ continues with the translation orientation by
the Newton segment argument above. The gluing estimate permits a
common neck length. The two operators compared at each parameter
have the same end models. Hence the affine comparison segments to
the outgoing references form a continuous family of Fredholm
operators. For a converging sequence take the same finite subdivision,
stabilizing columns and rows as on the limiting segment. All inverse
tests and change-of-frame signs persist by openness. Hence each
continued trajectory contributes the same sign, with one choice of
basis for every middle generator in both adjacent matrices.

In the framed description of \cite[Section~7.1]{DME} the framing
directions over an incoming irreducible make up an oriented $SO(3)$
factor. Evaluation on the incoming orbit identifies this factor
with that orbit by its group action. Taking the oriented fiber
cancels the two factors. Moving this factor past the translation
line changes at most the common sign of the differential.

\subsection{Admissible bundles and framed instanton homology}\label{sec:fadmiss}

\begin{theorem}\label{thm:fadmiss}
Let $Y$ be any closed connected oriented triangulated three-manifold.
For $w\in H^2(Y;\Z)$ pairing oddly with some integral two-cycle, one
can compute the ordinary admissible instanton group $I_*(Y,w;\Z)$,
relatively graded modulo eight. For arbitrary $Y$ one can compute
framed instanton homology $I^\#(Y;\Z)$, relatively graded modulo four,
in the convention of \cite[Section~7.5]{Sca}.
\end{theorem}

\begin{proof}
We give the modifications to Theorem~\ref{thm:finst}. We use the
fixed-determinant construction of \cite[Section~3.10]{KMinst}, with
empty link and structure group $U(2)$. The odd pairing is the
nonintegrality condition in \cite[Definition~3.28]{KMinst}. An
integral two-class is represented by an oriented surface, by taking
a regular fiber of a circle map for its dual class. Use $E=\C\oplus L$
with $c_1(L)=w$, fix a determinant connection, and take the gauge
group of determinant-one automorphisms. All curvature equations and
variations are in the trace-free part. The line bundle and connection
are furnished by Section~\ref{sec:preprocessing}. Every rank-two
bundle with this determinant is of this form, by a nowhere-zero
section in dimension three.

On each tube divide the actual unitary transport around its loop by a
fixed square root of its determinant. The latter is prescribed on the
parameter disk. Choose a root at one point and continue by integrating
half the logarithmic derivative. For definiteness choose the tubes
so narrow that each determinant holonomy stays in a fixed open arc
of length less than $2\pi$ on the support disk. This is a strict
test and costs nothing in the thin-tube arguments. The normalizing
root is then a smooth function of the determinant on that arc. With
a cutoff in the determinant variables the normalized class function
extends to a smooth class function on $U(2)^N$, as required in
\cite[Section~3.10]{KMinst}. The resulting tuples take values in
$SU(2)$. Their
conjugation action, differential and estimates are those of
Subsection~\ref{sec:finst}. Use actual unitary loop transports in comparing
two connections. The transport proof of separation gives an intertwiner
with determinant one, since it has determinant one at the base point
and the two determinant connections agree.

A noncentral parallel automorphism would give a splitting with a
parallel line $L'$. All the holonomies would commute, so at a critical
point the trace-free curvature would vanish. The difference line
of the splitting would then be flat, although its Chern class
$2c_1(L')-w$ has odd pairing. Thus all critical stabilizers are
central. A parallel automorphism on one temporal slice of a line
persists by the uniqueness argument in Lemma~\ref{lem:finstregular}.
It would persist at a critical limit as well, by convergence in
temporal gauge. The stationary and trajectory transversality
arguments of that lemma now apply with no trivial orbit. For any fixed finite collection of loops, division by the prescribed scalars
does not affect separation of tangent vectors or orbits. These are
holonomy perturbations of the fixed-determinant theory.
For precision, \cite[Hypothesis~3.19]{KMinst} imposes smallness.
For comparison with an arbitrary successful recipe use
\cite[Remark~3.6, Section~7.1 and Corollary~7.2]{DME}.
An admissible pair is weakly admissible in that reference, with
empty signature data. The perturbations vanish on the reducible
locus, and no reducible critical orbit occurs, even along the
linear interpolation to small perturbations of this same kind.
Thus regular choices give isomorphic irreducible homology.
Arbitrarily small regular choices exist by the argument of
Lemma~\ref{lem:finstregular}. For these choices the complex on the
oriented incoming fibers is exactly the ordinary admissible complex
of \cite[Sections~3.4--3.10]{KMinst}, by the same orientation
comparison as in Subsection~\ref{sec:fsign}.

There are two points about gauges in implementing these arguments.
On a good cover fix local determinant frames. Relate two local
unitary frames with these determinants by their transition matrix
divided by a fixed local square root of the determinant transition.
The normalized transitions have a prescribed central sign on triple
intersections, computable by multiplication. Impose this signed
identity in the local presentations. Multiplication back by the fixed
roots recovers an honest bundle with determinant identification.
The local gauges in Proposition~\ref{prop:flocal} act on the trace-free
connection in these frames. The determinant background is smooth and
fixed, and all its local scalar contributions drop out. The same
construction works after filling a puncture, using a single determinant
frame there. Between any two such presentations the local unit
quaternions defining determinant-preserving isomorphisms form the
sphere bundle of a real four-plane bundle, because the two central
signs cancel. A section exists on a slice and on a compact cylinder
by retraction. Projecting smooth approximations and normalizing gives
the required dense family of identifications. Throughout we retain the
determinant identification, including in searches over a punctured
slab. Quotienting by all adjoint bundle automorphisms could identify
distinct generators.

Secondly, for full slice uniqueness at an irreducible $B$ use the gap
of $d_B$ on $\mathfrak{su}(E)$ itself. For a determinant-one gauge
$g=hI+u$, with $h$ real and $u$ traceless, let $m$ be the mean of $h$.
In unit quaternion norms,
\[
 \min_{\epsilon=\pm1}\norm{g-\epsilon I}_2^2
 =2\operatorname{vol}(Y)(1-|m|)
 \leq 2(\norm{h-m}_2^2+\norm{u}_2^2)
 \leq C\norm{\nabla_Bg}_2^2 .
\]
This follows from scalar Poincar\'e and the adjoint gap. In the
slice argument of Subsection~\ref{sec:asdchart} pair the equation
$\nabla_Bg=gc-bg$ with $\nabla_Bg$ after subtracting the nearer
central sign from the two occurrences on the right. The subtracted
term is orthogonal by the two slice conditions. Small supremum norms
of $b,c$ force $\nabla_Bg=0$. This avoids any orientability hypothesis
on parallel real lines in the adjoint three-plane bundle.

Use the relative Chern--Simons function obtained by integrating its
differential from a fixed reference. Components of the determinant-one
gauge group are indexed by $H^3(Y;\Z)$, by obstruction theory for the
$S^3$ fibers with orientation-preserving conjugations and the identity
section. Representatives supported in balls realize all integers.
On the mapping torus the determinant class is pulled back from $Y$.
Thus $c_2-c_1^2/4$ pairs integrally, the action has period one and the
index change is eight. The local loss and exponential action tests apply
unchanged. Use an irreducible reference for the relative grading.
If necessary for the orientation comparison in Subsection~\ref{sec:fsign},
the reference determinant extends over some oriented filling, since
$\Omega^{SO}_3(\C P^\infty)=0$ by the bordism spectral sequence
and $H_3(\C P^\infty;\Z)=0$. Extend the split bundle and extend a
connection from the collar. This is only an existence argument for a
common orientation factor. No filling is an input to the sign test.
The index sum and the finite-cover search now give the first assertion.

Finally form $Y\#T^3$ simplicially, marking the class dual to a
coordinate circle in the torus. It pairs once with a complementary
two-torus. By \cite[Section~7.5]{Sca}, four consecutive degrees of
the resulting admissible \emph{homology} give $I^\#(Y)$, with the
relative grading reduced modulo four. Take these degrees after computing
the kernels and images. Truncating the complex to four degrees would
discard a differential. The same construction with the additional
dual of an oriented representative of a twisting cycle gives the
twisted version there.
\end{proof}

\subsubsection*{The two instanton groups of the three-sphere}
For $Y=S^3$ the ordinary critical list at zero perturbation is just
$\theta$, so $I_*(S^3)=0$. For the framed calculation the admissible
manifold is $T^3$. After choosing the coordinate loops as in
\cite[Section~4.1, (95)]{KMinst}, two holonomies anticommute and
the third commutes with both. The first two are conjugate to the
quaternions $i,j$ and the third is $1$ or $-1$. The adjoint system
splits into three nontrivial sign characters, each acyclic over
$\R$ by the circle factor on which its holonomy is $-1$. Hence
these two critical orbits are nondegenerate. The grading difference
is four modulo eight by \cite[Lemma~4.8]{KMinst}. There are no
index-one pairs, also after sufficiently small regular perturbation.
Thus the admissible answer has two copies of $\Z$ four degrees apart,
and $I^\#(S^3)=\Z$ in a single residue. This example explains the
choice of gauge group in Theorem~\ref{thm:fadmiss}.

\section{Monopole Floer homology by transversality}\label{sec:monopoles}

We first compute the check, hat and bar groups over $\mathbb F_2$,
one $\operatorname{spin}^c$ structure at a time. When $b_1(Y)>0$,
the analysis depends on whether the first Chern class of the
determinant line is torsion. We then determine signs for the
ordinary groups and treat the equivariant Morse--Bott complex.

\subsection{The differential for rational homology spheres}\label{sec:fmono}

First let $Y$ be a rational homology three-sphere.
We will use the complexes of Kronheimer and Mrowka
\cite[Section~22.1]{KMbook}. Their generators over the reducible form two
infinite sequences. Only finitely many terms can occur in the differential.
The main point is to recognize a prescribed end of an irreducible trajectory
over the reducible. We do this on the original cylinder by changing the
exponential weight on the spinor alone.

\subsubsection*{Coordinates and perturbations}
Use the marked smooth model of Section~\ref{sec:preprocessing} in dimension
three. Choose a spin structure by solving for signs of frame lifts on the
good cover. This succeeds since an oriented three-manifold is spin. Twist
its spinor bundle by the flat lines indexed by $H^2(Y;\Z)$. More explicitly,
for an integral nerve cocycle $z$ representing the twist solve
$\delta b=z$ over $\mathbb Q$ and use the locally constant transitions
$\exp(2\pi i b_{ij})$. This lists the $\operatorname{spin}^c$ structures
without repetitions by the torsor description, including when the
determinant class alone does not distinguish them. The reference
determinant connection is flat.

Since $H^1(Y;\Z)=0$, division by gauge transformations with mean-zero
logarithm gives the global slice
\[
 V=\ker d^*\oplus\Gamma(S),\qquad x=(a,\psi),
\]
where $a$ is the imaginary one-form added to the spin connection. The
remaining group is the constant circle. Write $P$ for the co-closed
projection, $\Delta^{-1}$ for the mean-zero scalar inverse, and $F$ for
the perturbed Chern--Simons--Dirac functional. It is single-valued.
Use the quotient metric $G$ on $V$, relative to the fixed $L^2$ metric.
Indeed for $Jf=(-df,f\psi)$ on mean-zero functions the horizontal
projection is $I-J(J^*J)^{-1}J^*$. On restriction to $V$ its quadratic form gives $G-I$ of order $-2$,
since $J^*$ on $V$ has order zero. The projection along infinitesimal gauges to the slice is
\[
 (v,\chi)\longmapsto(Pv,\chi+(\Delta^{-1}d^*v)\psi).
\]
This bounds $G^{-1}$ effectively on sets with bounded $\norm{\psi}_\infty$.
All inverses here use the scalar Poincar\'e gap. In higher orders one
uses the product rule and the elliptic estimates for $J^*J$, which is
the scalar Laplacian plus the mean-zero compression of $|\psi|^2$.
More explicitly, if $T$ is the displayed projection to the slice,
then $G^{-1}=TT^*$ there. Indeed $T$ is the inverse of horizontal
projection between the slice and the horizontal space and kills the
infinitesimal gauges. Thus both metric operators act effectively in
each required order at the smooth end data.

Take smooth, compactly supported circle-invariant functions of finitely
many real coexact test moments of $a$ and complex test moments of $\psi$.
These are the cylinder functions of \cite[Definition~11.1.1 and
Theorem~11.1.2]{KMbook} for $b_1=0$. Write $(b,S_1)$ for the gradient
of the perturbing function on the fixed linear slice in the fixed metric.
It is a sum of smooth tests with bounded smooth coefficients. All of its
derivatives as a map $H^{-1}(Y)\to C^k(Y)$ have computable bounds.
The full perturbing gradient at a slice point is
$(b+d\Delta^{-1}h,S_1)$, where
$\langle h,f\rangle=\langle S_1,f\psi\rangle$ in real inner products.
Indeed this follows by differentiating the projection to the slice,
and $h$ has mean zero by circle invariance.

We check the choices in \cite[Definition~11.6.3]{KMbook}, including
the case of a harmonic torus $T$ below. Here $T$ is a point. For
every $n,m>0$ take all tuples of $n$ coexact and $m$ spinor tests
from countable $C^\infty$-dense families, using $*d$ of one-form
tests for the former. For the latter when $b_1>0$ we use the sections
over $T\times Y$ described in Subsection~\ref{sec:fmorenon}.
In the moment space $\R^n\times T\times\C^m$ with coordinates
$(y,\alpha,z)$ take the compact sets
\[
 K_R=\{(y,\alpha,z): |y|^2+|z|^2\leq R^2\},\qquad R\in\mathbb Q_{>0},
\]
and all nonempty finite sets of rational points. The latter are dense
in the Hausdorff metric by finite nets. On each of them the only
smooth function with that support restriction is zero, which we include.

On $K_R$ take circle averages of rational polynomials in the real
coordinates of $(y,z)$ with rational trigonometric
polynomial coefficients in $\alpha$, multiplied by smooth radial cutoffs supported in $K_R$
and equal to one off a shrinking boundary collar. Include also the
choices with $p(y,\alpha,z)$ replaced by
$p(y,\alpha,z)-p(y,\alpha,0)$. To see both density assertions, fix
an order $j$. A smooth function supported in $K_R$ is flat at its
boundary, so multiplication by the cutoffs converges to the identity
on this function in $C^j$, using rescaled fixed cutoffs. For a fixed
cutoff approximate the function in $C^j(K_R)$ by the polynomials
above. If it vanishes at $z=0$, the subtraction at most doubles the
error since $(y,\alpha,0)$ still lies in $K_R$. Averaging preserves
the approximation. This works for every $j$.

Allow also circle averages of rational polynomials times fixed
smooth computable bumps in rational coordinate balls. Within any
invariant open set these span a dense family of compactly supported
tests, by a partition of unity and approximation on the supports
of the bumps. To retain vanishing at $z=0$, use balls centered on
that locus or disjoint from it, making the same subtraction on the
former before multiplying by the bump. Tuples can be concatenated,
so we can retain prescribed moments when localizing away from the
critical neighborhoods below.

Use the weighted $\ell^1$ space of \cite[Theorem~11.6.1, (11.18)]{KMbook}.
Increase the weights to dominate, for the $i$-th term, its first $i$
bounds in a countable list of the preceding seminorms, including the
supremum of the function. This preserves the theorem by continuous
inclusion in the original space. The new space is separable and still
contains each of the chosen cylinder gradients, hence is large in the sense
of \cite[Definition~11.6.3]{KMbook}.
For finite recipes impose a strict smallness bound $\delta\leq1$ on the
sum of the absolute coefficients times explicit majorants for
\[
 \norm{(b,S_1)}_{C^1(Y)},\qquad
 \norm{D(b,S_1)}_{H^{-1}(Y)\to C^0(Y)}
\]
of the individual terms. Enlarge the weights to dominate these majorants
as well. The test then includes the finite rational sequences in a small
Banach ball and never requires computing the Banach weights. Its strict inequality defines an open set in that space.
Take $\delta$
small enough that the $L^2$ Lipschitz bound of $b$ is less than the gap
of $*d$ on co-closed one-forms. At $\psi=0$ the stationary equation
$a=-(*d)^{-1}b(a,0)$ has a unique solution by contraction, and its
connection linearization is invertible. Denote this critical point by
$R$. Its linearization splits by circle symmetry. The spinor block $D$
is complex linear and self-adjoint.

\subsubsection*{A bound on the entire cylinder}
Write $Q(\psi)$ for the quadratic term with the sign in the connection
component $*da+Q(\psi)$ of the unperturbed gradient. Use temporal
component $c$ of mean zero. In these coordinates the equation
$\dot x=-G^{-1}\nabla F$ is
\begin{align*}
 (\partial_t+*d)a&=-P(Q(\psi)+b), & d^*a&=0,\\
 (\partial_t+D_0)\psi&=-\rho(a)\psi-c\psi-S_1,
 & c&=\Delta^{-1}(d^*Q(\psi)+h).
\end{align*}
In fact the temporal terms in the full equations are $\dot a-dc$ and
$\dot\psi+c\psi$. The remaining gauge freedom on an entire trajectory
is one constant phase. Its energy measure on the time axis is
$\norm{\dot x}_{G}^2\,dt=-dF$.

\begin{lemma}\label{lem:monoflowbound}
For a computable choice of the smallness bound, all trajectories
converging at the two ends, including stationary solutions, have
computable uniform $W^{k,8}$ bounds on unit cylinders for every prescribed
$k$. The bounds are locally uniform in the perturbation space above.
\end{lemma}
\begin{proof}
Put $M=\sup|\psi|$. It is finite for the individual solution and the
supremum is attained on the cylinder or on a limiting stationary solution.
Until we have bounded $M$, the constants $C$ below depend only on the
fixed geometric data. Spatial elliptic estimates give
\[
 \norm{c}_\infty\leq C(1+M^2),\qquad
 \norm{b+d\Delta^{-1}h}_\infty\leq C\delta(1+M).
\]
For example $\Delta^{-1}d^*$ maps $L^8$ into $W^{1,8}$ by the
one-form Hodge inverse and commutation with $d^*$. The same argument
bounds $P$ on $L^p$ for $p=2,4,8$.

Split $*d$ on co-closed forms at zero. Integrate the positive part of
the connection equation from $-\infty$ and the negative part from
$+\infty$. Boundedness of the individual solution eliminates the
endpoint terms. The exponential kernels have integral bounded by the
inverse gap, giving $\sup_t\norm{a(t)}_2\leq C(1+M^2)$.
The connection equation together with $d^*a=0$ is elliptic, as is seen
by adjoining a scalar column to form the extended odd signature operator
and setting the scalar to zero. On nested cylinders of fixed widths use
the interior estimates with
$W^{1,2}\subset L^4$, $W^{1,4}\subset L^8$ and $W^{1,8}\subset C^0$.
Thus $\norm{a}_\infty\leq C(1+M^2)$. The equations now give
\[
 \sup_t\norm{(\dot a,\dot\psi)}_{H^{-1}(Y)}\leq C(1+M^3).
\]
In particular the four-dimensional Dirac adjoint applied to $S_1$
has sup norm at most $C\delta(1+M^3)$. Its time derivative term uses
the last estimate and the derivative bound on the perturbing gradient.
Its connection terms use the bounds for $a,c$.

At the maximum use the four-dimensional Weitzenb\"ock formula with
Dirac right hand side $-S_1$ and the preceding curvature error. The
same formula on a stationary cylinder covers a maximum attained at an
end. With the fixed positive quartic coefficient $\kappa$ we obtain
\[
 \kappa M^4\leq C(1+M^3)+C\delta M^4.
\]
Require $C\delta<\kappa/2$. This bounds $M$ effectively. The two
interior first-order estimates now give $W^{1,8}$ bounds. Repeat on
nested slabs using the algebra property of $W^{j,8}$ for $j\geq1$.
Spatial Hodge operators commute with time differentiation, and the
moment integrals and coefficient functions are estimated by the product
and chain rules. This finite recurrence uses only the indicated
geometric estimates and finitely many perturbation seminorms at each
order. More explicitly, let $B_{i,l}$ be the bound for the $i$th
term in any one of these estimates, including derivatives on bounded
sets of arguments, and let $\omega_i$ be its Banach weight. Then
\[
 \sum_i |u_i-u'_i| B_{i,l}
     \leq \big(\sup_i B_{i,l}/\omega_i\big)
                     \norm{u-u'}_{\ell^1_\omega}.
\]
The supremum is finite by the choice of weights. Thus along a
convergent sequence the strict smallness bound gives a common
bound for $M$, and induction in the recurrence gives a common
bound in each fixed order. The same inequality for differences
gives convergence of the functions, gradients and their derivatives
on these sets. In particular the equations pass to smooth slab
limits, and their linearizations converge in the operator norms
used in the cylinder charts.
\end{proof}

\subsubsection*{Critical points and relative gradings}
Apply the compact enclosure and inverse tests of
Subsections~\ref{sec:compact}--\ref{sec:global} to the stationary equation
on $V$, in orders six and five on $Y$. One can work on co-closed
forms by using Hodge Sobolev norms, in which $P$ is orthogonal,
and applying $P$ to the section recipes and the finite-rank approximations. The principal operator is $(*d)\oplus D_0$ there,
with square the corresponding Hodge and Dirac squares. At $R$ require
$D$ invertible. At an irreducible take a phase slice and add to
$\nabla F$ a real multiplier times the fixed phase vector at the slice
center. Pairing with the actual infinitesimal phase kills the multiplier
near the center, by invariance. This gives a square test. Require that
the resulting list of orbits be exhaustive, nondegenerate and have
distinct action values.

These requirements hold on a nonempty open subset of the small ball.
Indeed \cite[Theorem~12.1.2 and Proposition~12.2.5]{KMbook} give
residual nondegeneracy, even with the whole spectrum of $D$ simple.
Nondegeneracy downstairs is open by Lemma~\ref{lem:monoflowbound} and
the orbit slices. The finitely many critical values can be separated
since their first variations are evaluations of the perturbing function
and finite test moments separate the compact circle orbits. We will also
use the density of fully admissible perturbations there.
Although \cite[Theorem~15.1.1]{KMbook} is stated as an existence
result, its proof works in any prescribed nonempty open set of
parameters. Indeed, choose $q_0$ there by Theorem~12.1.2 so that all
critical points on the blow-up are nondegenerate. Separate the
finitely many critical orbits downstairs by a moment map $p_0$
as in Proposition~11.2.1. We may use our dense tuples since separation
of these compact orbits is open. Take invariant neighborhoods with
union $O$ whose images have disjoint closures and project into
coordinate balls of $T$. Thus no loop in $p_0(O)$ is essential
in the moment space.
In the closed affine subspace of perturbations agreeing with $q_0$
on $O$, Lemma~15.1.2 preserves the critical points in a neighborhood
of $q_0$. Proposition~15.1.3 gives regularity for all pairs and
relative classes on a residual subset of this subspace, which
therefore meets that neighborhood inside the prescribed open set.
The additional condition in \cite[Definition~22.1.1]{KMbook}
for nontorsion structures will follow from the exclusion of
reducibles in Subsection~\ref{sec:fmorenon}.

Write $H_X$ for the Hessian of $F$ on the fixed slice at a critical
point $X$, and $L_X=G_X^{-1}H_X$. Put $p_R=0$ and $p_X=1$ for an
irreducible. This is the nullity of either operator. With spectral
flow positive for crossings from negative to positive, put
\[
 \mu(X)=\operatorname{sf}(H_X+\epsilon I,H_R),\qquad \mu(R)=0.
\]
Use the affine path and a sufficiently small positive $\epsilon$. The
spectral tests on the closed manifold compute these integers. The
shift can also be used with $L_X$. Indeed interpolate $G_X$ to $I$
through positive metrics $G_v$. In $H_X+\epsilon G_v$ the complement
of the kernel remains invertible by its inverse bound, and on the
kernel the Schur complement is positive, with leading term the
compression of $\epsilon G_v$ and an effectively bounded $O(\epsilon^2)$
error. The negative shift is treated likewise.

For the moment take fully admissible data. Number the positive eigenvalues
of $D$ in increasing order from zero, and do the same for $-D$.
Their eigenlines give the boundary-stable generators $s_j$ and
boundary-unstable generators $u_j$, respectively. In the grading in
which $s_0$ has degree zero we have
\begin{equation}\label{eq:monodegrees}
 |X|=\mu(X)\quad(X\text{ irreducible}),\qquad
 |s_j|=2j,\qquad |u_j|=-1-2j\quad (j\geq0).
\end{equation}
The last two equalities follow from
\cite[Corollary~14.6.2]{KMbook}. In the bar complex the degree of $u_j$
is decreased by one more, by \cite[(22.15)]{KMbook}.

We explain the first equality to fix the orbit convention. By the end
of \cite[Section~14.4, p.~259]{KMbook} the relative grading is spectral
flow of the quotient Hessian on the blow-up. Along a smooth lifted path
from $X$ to $s_0$, write $\psi=r\phi$, $\norm{\phi}_2=1$.
In Coulomb coordinates stabilize the quotient tangent by a positive
real line. Trivialize it in $V$ by
\[
 (v,\dot r,\dot\phi,\theta)\longmapsto
 (v,\dot r\phi+\dot\phi+\theta i\phi),\qquad
 \dot\phi\perp_{\C}\phi .
\]
The principal part is $(*d)\oplus D_0$. Indeed Coulomb projection
uses $\Delta^{-1}d^*$, angular projections change the operator by
smooth finite-rank terms, and differentiation of the normalization
pairs the Dirac term with a smooth spinor. Thus the family differs
from the fixed principal operator by bounded order-zero terms. In
this affine space paths with fixed endpoints are homotopic. At $X$,
rescale angular variations by $r>0$ and move the chosen
phase slice by a rank-one shear to the $G_X$-orthogonal complement
of the orbit. These changes are
isotopic to the identity through invertible changes of coordinates.
The resulting operator is $L_X$ on the normal space with a positive
phase eigenvalue, deformable through invertibles to $L_X+\epsilon I$.
At $s_0$ the quotient matrix in \cite[(12.20)]{KMbook} is triangular
with blocks the connection Hessian, the first positive eigenvalue
$\lambda_0$ in the radial direction, and $D-\lambda_0$ on
$(\C\phi)^\perp$. Turn off the off-diagonal terms and deform the
angular block to $D$ on this complement. No eigenvalue crosses zero.
Changing the added positive entry to $\lambda_0$ gives $L_R=H_R$.
This proves \eqref{eq:monodegrees}.

\subsubsection*{The weighted cylinder problems}
Use weight $e^{\epsilon |t|}$ off a compact set for deviations from the
limiting critical points, decreasing $\epsilon$ below the ordinary decay
rates and the gaps above. Allow one limiting phase parameter per
irreducible end, fixing one such parameter to divide by the constant
circle. For a nonconstant line from $A$ to $B$ the index before time
translation is
\[
 \operatorname{sf}(L_A+\epsilon I,L_B-\epsilon I)+p_A+p_B-1
 =\mu(A)-\mu(B)+p_A-1 .
\]
Indeed the change at the outgoing end crosses its $p_B$ orbit modes
downward. Here the cylinder index is unchanged by the metric
deformation just described. At least one end is irreducible since
$R$ is unique and the action drops strictly.

At an end over $R$ let $\tau$ increase outwards and put $D_e=D$
at the positive end and $D_e=-D$ at the negative end.
Write $0<\lambda_0<\lambda_1<\cdots$ for the positive eigenvalues
of $D_e$ in the needed window. Use weight $e^{\gamma_j\tau}$ on
the spinor alone, where $\gamma_0=\epsilon$ and
$\lambda_{j-1}<\gamma_j<\lambda_j$ for $j>0$.
The connection retains the ordinary weight. Moving the spinor weight
past $j$ complex eigenvalues subtracts $2j$ from the index at either
end. Indeed conjugation replaces the outward spinor operator by
$D_e-\gamma_j I$, removing these modes from its positive subspace. Thus for irreducibles $A,B$
the three indices are
\begin{equation}\label{eq:monoindex}
 \begin{array}{c|ccc}
 &A\longrightarrow B&A\longrightarrow s_j&u_j\longrightarrow B\\ \hline
 \text{index}&\mu(A)-\mu(B)&\mu(A)-2j&-1-2j-\mu(B).
 \end{array}
\end{equation}
The nonlinear estimates in these charts use that the spinor component
vanishes at zero spinor for every connection and the connection
component has zero spinor derivative there. In the potentially growing
off-diagonal term one has a spinor factor, with
$e^{(\gamma_j-\epsilon)\tau}\psi
=e^{-\epsilon\tau}(e^{\gamma_j\tau}\psi)$.
Taylor's formula gives the same bounds for the derivatives on weighted
balls, with the spinor factor supplied by the variable or an argument
of the derivative. The end linearization therefore has the required
decaying error from the split constant model. The spatial Hodge
operators and the moment derivatives act on individual slices and
commute with the time cutoffs in the cylinder parametrix.

\begin{lemma}\label{lem:monomode}
A nonconstant trajectory in the $j$-th weighted problem has limiting
spinor direction in the $j$-th or a higher eigenspace of $D_e$.
Conversely every such trajectory satisfies this weight. This condition
has an effectively closed test on a trapped end, with effective tails
in the weighted norm.
\end{lemma}
\begin{proof}
Ordinary end trapping and decay apply to the unblown equation.
Indeed at $R$ the Hessian is invertible, and at the other critical
orbits it is invertible on a phase slice. The estimate
$|F-F(X)|\leq C\norm{\nabla F}_2^2$ follows from the $H^1\to L^2$
inverse on the slice and Taylor's formula. For the remainder one may
use the $H^1(Y)\subset L^4(Y)$ product estimate. The metric comparison
and Lemma~\ref{lem:monoflowbound} supply the velocity bounds. In
particular every bounded whole line in the local enclosures has
limiting critical orbits. Its action is bounded and monotone, any
translated limit at infinity is stationary by vanishing energy there,
and the stationary orbits are isolated. In a normal slice the phase
velocity is bounded by a constant times the velocity of the line, so
the ordinary exponential estimates give limiting phases as well.

On the reducible tail write
\[
 \psi'+D_e\psi=B(\tau)\psi .
\]
The real-linear remainder decays exponentially as an operator on
$L^2$ and on each prescribed $H^m(Y)$, by the ordinary estimates
and the mean value formula in the spinor variable. On finite intervals
it is bounded. Where $\psi\ne0$, put
$h_0=\langle D_e\psi,\psi\rangle/\norm{\psi}_2^2$ and
$v=\norm{(D_e-h_0)\psi}_2/\norm{\psi}_2$. Differentiation gives
\[
 h_0'\leq-2v^2+2v\norm B\leq\norm B^2/2,\qquad
 (\log\norm{\psi}_2)'\geq-h_0-\norm B .
\]
Thus a nonzero spinor cannot reach zero at a finite time, in either
direction, or decay faster than every exponential on the tail.

Suppose $\psi=O(e^{-\alpha\tau})$ and
$B=O(e^{-\beta\tau})$, with $\alpha,\beta>0$ and $\alpha$ off the spectrum.
Pick $\alpha'$ off the spectrum between $\alpha+\beta/3$ and $\alpha+2\beta/3$.
The forcing is $O(e^{-(\alpha+\beta)\tau})$. Integrate modes below $\alpha$
from infinity and those above $\alpha'$ forward from the initial slice.
On the intervening finite band integrate each scalar equation,
retaining its homogeneous coefficient. This gives a sum of eigenmodes
in that band and an $O(e^{-\alpha'\tau})$ error, also in graph norms of
$D_e$. If all coefficients vanish repeat with $\alpha'$. The logarithmic
bound forces termination. The first nonzero mode therefore gives
$\psi=e^{-\lambda\tau}(w+O(e^{-b\tau}))$ for some $w\ne0$ and
$b>0$. Differentiating the equation gives the corresponding estimates
in lower orders. This proves the asserted weight criterion and
exponential convergence of the normalized spinor. Conversely the
radial equation $r'=-\Lambda r$ for $r=\norm{\psi}_2$ in outward coordinates, with
$\Lambda\to\lambda$, gives membership in every spinor weight below
$\lambda$ for a line with this blown-up limit.

For the effective test take $\gamma_j<\gamma'<\lambda_j$ and a
certified lower bound $d>0$ on the distance of $\gamma'$ to the
spectrum. Use the graph norm of order $m$ of $D_e$, for $m$ large
enough to control the order-six cylinder norm. Move the end anchor
close enough in action to $R$ that throughout the trapped end
$\norm B_{H^m\to H^m}<d/4$ in this graph norm. This uses ordinary
decay, effective elliptic norm comparisons and the vanishing of
$B$ at $R$. With $\tau=0$ at the anchor, integrate the modes above
$\gamma'$ forward and those below it from infinity. In the sup norm
weighted by $e^{\gamma'\tau}$ the two integral terms together have
operator norm at most $2\sup\norm B/d<1/2$. The norm is finite by
the leading term computation. Absorbing gives
\[
 \norm{\psi(\tau)}_{H^m}\leq C e^{-\gamma'\tau}
                  \norm{\psi(0)}_{H^m}.
\]
All constants can be chosen uniformly near the data. This bound can
be imposed by excluding strict failures at rational times, using the
higher-order local enclosures. It implies the requested weighted
condition with an effective tail by the equation and
$\gamma'>\gamma_j$. It thus retains precisely the desired solutions
and passes to the outermost piece of any broken limit.
\end{proof}

\begin{lemma}\label{lem:monotransfer}
For admissible perturbations, the ordinary irreducible trajectory
problem and each weighted problem at a solution of exact leading mode
$j$ are regular before imposing the time slice.
\end{lemma}
\begin{proof}
Normalization identifies these solutions, modulo the remaining phase,
with the irreducible trajectories on the blow-up. We check surjectivity
since the normalization is singular at the limiting reducible.
The weighted linearization is Fredholm, so it suffices to solve for
smooth forcings compactly supported in time. On this support the
spinor has positive norm. Lift the forcing to the full equations by
the inclusion of the Coulomb slice and then through the derivative
of $\psi=r\phi$ by splitting into the real radial and spherical
components. The resulting forcing is smooth and compactly supported.
Regularity in \cite[Sections~14.3--14.5]{KMbook} gives a solution of
the forced linearization modulo gauge. Its variations in the blown-up
slice are bounded on the ends, with the same statement in higher
orders by interior regularity.

Blow down the variation and restore spatial Coulomb gauge by the
mean-zero Poisson inverse. Remove the mean of the temporal variation
by integrating it in time. This last phase primitive grows at most
as $O(1+\sqrt{|t|})$ by the $L^2$ bound. At the reducible end the
radial variation on the unforced tail satisfies
\[
 \delta r=r\left(\mathrm{const}-\int\delta\Lambda\right).
\]
The integrand is bounded and invariant under infinitesimal phase
changes. Thus $\delta\psi=\delta r\,\phi+r\,\delta\phi$ lies in
every weight below $\lambda_j$, even with the possible phase growth.
The bounded connection variation satisfies the constant hyperbolic
connection equation up to exponentially decaying forcing and hence
decays at an ordinary small rate.

At an irreducible end decompose the variation into a vector in a
fixed normal complement at the limit and a multiple of the actual
infinitesimal orbit vector $(0,i\psi(t))$. This vector solves the
homogeneous variational equation, so only the derivative of the
multiple enters. The normal variation is bounded since the phase
primitive lies in the removed direction. Project along the orbit
vector to get its equation. The limiting operator on the complement
is hyperbolic and the coefficient errors decay exponentially. The
positive and negative spectral integrals used above give exponential
decay of the normal variation, and then of the derivative of the
phase multiple. Its limiting constant is the allowed end parameter.
These ordinary rates can be taken smaller than the ordinary spectral
gaps and the rates of convergence of the coefficients, with $\epsilon$
chosen smaller still. Interior estimates give the required derivatives.
Finally subtract a constant infinitesimal phase to fix the chosen
limiting phase. This solves the weighted equation for each of the
dense forcings and proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fmono}]
For admissible perturbations the trajectories between two reducible
generators have constant image downstairs, by the action identity.
There is only one path class since $H^1(Y;\Z)=0$. Their nonconstant
parametrized spaces are open subsets of complex projective spaces
of positive dimension by \cite[Proposition~14.6.1]{KMbook}.
After division by translation none has dimension zero. All four
reducible differential blocks therefore vanish. Write $O,S,U$ for
the vector spaces freely generated by the irreducibles, the $s_j$
and the $u_j$, respectively. Let $d,a,b$ count the three types in
\eqref{eq:monoindex} of parametrized index one, taken modulo translation, in that order.
By \cite[Definition~22.1.3]{KMbook} we have
\[
 \begin{array}{c|c|l}
     &\text{chains}&\text{differential}\\ \hline
 \text{check}&O\oplus S&(x,y)\longmapsto (dx,ax)\\
 \text{hat}&O\oplus U&(x,z)\longmapsto (dx+bz,0)\\
 \text{bar}&S\oplus U&(y,z)\longmapsto 0 .
 \end{array}
\]

For the search, take the finite small perturbations with certified
critical list and compute \eqref{eq:monoindex}. For each pair of
distinct irreducibles of index at most one test its ordinary problem.
In each mixed direction for each irreducible test the index-one
threshold if present, and the first threshold of nonpositive index.
This last threshold includes every faster mode. Require simplicity
and gaps only through this finite window. Require emptiness for
nonpositive indices and isolated regular exhaustive lists for
index one, always excluding broken configurations. The action
ordering discards pairs with no positive drop. Use the cylinder
certificates with the extra tail tests of Lemma~\ref{lem:monomode}.
There can be no energy concentration by Lemma~\ref{lem:monoflowbound}.

To see termination, first work at fully admissible data with distinct
critical values. Every nonconstant piece has index at least one at
its exact mode, by Lemma~\ref{lem:monotransfer} and translation.
A weaker threshold only increases this index. In summing the indices
of the pieces of a broken line use the imposed thresholds at its
external ends and the ordinary small weight at every intermediate
$R$. By \eqref{eq:monoindex} the total index equals this sum plus
one for each intermediate $R$. Thus none of the tests of index at
most one has a broken limit. A faster mode in an index-one test
would lower the exact index by at least two, also impossible.
All the nonempty tests consequently consist of regular points after
fixing translation, and compactness makes the lists finite.

Apply Lemma~\ref{lem:fjoint}. The bounds of
Lemma~\ref{lem:monoflowbound} apply to each piece, since the array
conditions already imply convergence to critical orbits at both
ends. In particular stationary compactness and the slice inverses
continue the whole downstairs list. The finitely many spectral gaps
and the ordinary trapping constants persist by the inverse estimates.
For each mixed end choose $\gamma_j,\gamma'$ strictly inside the
same gap for all nearby data. The graph norms through the required
orders are uniformly equivalent by elliptic estimates, so one may
keep a common $d$ and shrink the trapping neighborhood to obtain
$\norm B<d/4$ there. Hence Lemma~\ref{lem:monomode} gives both the
closed outer condition and uniform tails in the stronger weight.

It follows that all sufficiently close finite rational approximants
pass the searches. Conversely a limiting chain at an accepted datum
satisfies the original slab estimates on each piece and the required
weight on the outer piece, hence admits a presentation with the
accepted bounds. The same lemma and local uniqueness identify the
accepted counts with those at nearby fully admissible data, which
exist by the density proved above.
The first nonpositive threshold test excludes any unintended faster
mode. This identifies the answer even though the algorithm never
tests simplicity of the entire Dirac spectrum. Taking homology uses
finite linear algebra with the untouched tails recorded by their
initial degrees and step two. This computes the three relatively
graded groups for each structure.
\end{proof}

\subsubsection*{A check on the tower degrees}
On the round three-sphere the positive scalar curvature and the
stationary Weitzenb\"ock formula force the spinor to vanish at zero
perturbation. There is one reducible, with invertible spinor block by
the Dirac square formula. Stationary compactness and the inverse at
this reducible exclude new downstairs orbits under sufficiently small
perturbation. One can therefore use admissible data nearby even
though the round Dirac spectrum has multiplicities. The irreducible
part is empty. With $|s_0|=0$, check has one copy of $\mathbb F_2$
in degrees $0,2,4,\ldots$ and hat in degrees $-1,-3,-5,\ldots$.
The bar group has one in each even degree because its unstable
degrees are shifted down by one. All unlisted groups vanish.

\subsection{Nontorsion structures and the harmonic lattice}\label{sec:fmorenon}

\begin{theorem}\label{thm:fnon}
Let $Y$ be a closed connected oriented triangulated three-manifold and
$\mathfrak s$ a $\operatorname{spin}^c$ structure with nontorsion
$c=c_1(\det S)$. There is a terminating algorithm for the ordinary
check, hat and bar monopole Floer groups of $(Y,\mathfrak s)$ over
$\mathbb F_2$ as relatively $\Z/d\Z$-graded vector spaces, where $d$
is the divisibility of $c$ modulo torsion.
\end{theorem}

The main extra issue is that a pair of generators can be joined by
infinitely many path classes with the same index. The action bounds
the component of the class detected by $c$. We give a separate estimate
in the remaining lattice directions.

\subsubsection*{Perturbations over the harmonic torus}
Specify $\mathfrak s$ by a spin structure and an integral twist on the
marked model. Use the transition construction of
Section~\ref{sec:preprocessing} for the twist and a computable
reference spin connection $B_0$. In the coordinates of
Subsection~\ref{sec:fmono} its curvature contributes the fixed co-closed
term $\omega=\frac12 *F_{B_0^t}$ to the connection gradient, where
$B_0^t$ is the determinant connection. Write
$a=a_\perp+\alpha$ with $a_\perp$ coexact and $\alpha$ harmonic.
The slice $V$ now divides out just the mean-zero logarithms. In
addition to the circle there remains the lattice
$\Lambda=2\pi i H^1(Y;\Z)$ of harmonic forms. Its action is
\[
 T_\ell(a,\psi)=(a+\ell,u_\ell\psi),\qquad
 u_\ell^{-1}du_\ell=-\ell,\qquad u_\ell(y_0)=1 .
\]
Compute an integral harmonic basis using the marked closed
representatives and the scalar Poisson projection. The multipliers
$u_\ell$ are computed by exponentiating the negative integrals of
$\ell$ from $y_0$. Periods make these independent of the chosen
paths. A finite connected cover by coordinate balls supplies fixed
paths to the centers and then local primitives on the balls. Write
$\alpha_i$ for the real coordinates in this basis, so translations
add integers.

Use the exact perturbations of \cite[Sections~11.1--11.3]{KMbook}.
Their moment maps now include the harmonic torus coordinate, and
the spinor tests $\xi(\alpha)$ satisfy
$\xi(\alpha+\ell)=u_\ell\xi(\alpha)$. To enumerate a dense family,
use tests with compact support in lifted torus charts and extend
by this rule, summing over translates. Only finitely many translates
occur on a fixed compact box. Partitions of unity and approximation
by smooth section recipes in the charts give density in all finite
orders. Thus the tuple and support choices in
Subsection~\ref{sec:fmono} apply also in this case.

\begin{lemma}\label{lem:monolattice}
For arbitrary $c$, sufficiently small exact perturbations as above
give the effective local estimates of Lemma~\ref{lem:monoflowbound}
in harmonic lifts on slabs of any prescribed finite width. One
can certify a finite nondegenerate list of critical orbits downstairs
with distinct critical values modulo periods. Such data form a nonempty
open set on which fully admissible perturbations are dense.
When $c$ is nontorsion all these orbits are irreducible.
\end{lemma}
\begin{proof}
We record the changes to the bounds, as differentiation in the
harmonic variables can introduce a spinor factor. In the notation
of Subsection~\ref{sec:fmono} set $M=\sup|\psi|$ on an individual
trajectory. On a fixed enlarged fundamental box choose computable
majorants for the perturbations so that the following inequalities
hold for their small sums, with $\delta$ as small as desired,
\begin{align*}
 \norm{b_\perp}_{C^1}+\norm{S_1}_{C^1}&\leq\delta, &
 \norm{b_{\rm harm}}_{C^1}&\leq\delta(1+M),\\
 \norm{\partial_t S_1}_{C^0}
 &\leq\delta\big(\norm{(\dot a_\perp,\dot\psi)}_{H^{-1}}
                  +(1+M)|\dot\alpha|\big).
\end{align*}
Indeed differentiating the moment
$\langle\psi,\xi(\alpha)\rangle$ contributes
$\langle\psi,\partial_{\alpha_i}\xi\rangle$ in a harmonic direction,
as in \cite[(11.5)]{KMbook}. These bounds follow term by term
from the bounded derivatives of the outer functions. As before,
enlarge the Banach weights to dominate these majorants and all fixed
orders of the local estimates on each bounded harmonic box. If $c$
is nontorsion, at $\psi=0$ require the harmonic perturbation to have
$L^2$ norm smaller than the norm of the harmonic projection of
$\omega$, which is positive. This excludes reducible critical points
in that case.

The coexact spectral estimate in Lemma~\ref{lem:monoflowbound}
applies to $a_\perp$, using the gap on the complement of the harmonic
forms. The harmonic equation gives $|\dot\alpha|\leq C(1+M^2)$.
At each time apply a constant lattice transformation placing
$\alpha$ in the fundamental box. The coexact estimate and the
spinor equation give the same weak velocity bound $C(1+M^3)$ in
this representative. Thus the new time derivative estimate still
gives $C\delta(1+M^3)$ for the Dirac adjoint term. The curvature
error is at most $C\delta(1+M)$. The maximum argument therefore
bounds $M$ as before. Now one constant transformation at the center
of a slab of fixed width keeps $\alpha$ in a computably enlarged
box throughout the slab. The higher derivative recurrence applies
in that box. For converging parameters the majorants on each such box
satisfy the same weighted sum estimate as in
Lemma~\ref{lem:monoflowbound}. Thus all slab bounds are common,
and the equations and their first variations converge in any fixed
bounded lift. The Hodge estimates on one-forms use the inverse of the
Laplacian plus the harmonic projection.

Apply the stationary search on a closed fundamental box using
overlapping charts through its faces. Only finitely many lattice
translations meet two given bounded harmonic boxes, with an explicit
bound from the coordinate ranges. Use them in the phase and separation
tests. Equivalently, enumerate a translated box and require the
critical list to avoid its faces, which is possible by finiteness.
For torsion $c$ use the full stationary inverse at each reducible.
One can first certify it within the zero-spinor subspace and then
test the invertibility of the spinor block there.
By \cite[Proposition~11.2.1, Theorems~12.1.2 and~15.1.1]{KMbook}
and the density argument of Subsection~\ref{sec:fmono} we can require
nondegeneracy and separate the critical values modulo the action
period group. This group is zero for torsion $c$ and $2\pi^2 d\Z$
otherwise by \cite[Lemma~4.1.3]{KMbook}. Only finitely many distinct
values need comparison on a bounded interval.
\end{proof}

\subsubsection*{A bound for all the lifts}
Suppose first that $c$ is nontorsion.
Choose critical lifts $A,B$ in the box and let $g(A,B)$ be the
parametrized index between them. Compute it by spectral flow from
$H_A+\epsilon I$ to $H_B+\epsilon I$, as in
Subsection~\ref{sec:fmono}. Both ends are irreducible. The path class
is fixed by the lifts, since the spinor complement of zero in the
slice is simply connected and the phase group is connected. By
\cite[Lemmas~4.1.3 and~14.4.6, (16.4)]{KMbook},
\[
 |F(T_\ell B)-F(B)|
 =2\pi^2|g(A,T_\ell B)-g(A,B)|.
\]
The loop indices range over $d\Z$ by the integral cup pairing.
Thus the grading is computed modulo $d$. The divisibility $d$ is
even since $Y$ is spin, so a generator cannot contribute to its own
differential. For every index-one line, also broken, starting at $A$
and ending over $B$, its energy in our convention satisfies
\[
 E=F(A)-F(T_\ell B)
 \leq |F(A)-F(B)|+2\pi^2|1-g(A,B)|.
\]
Fix a rational $E_*$ strictly above these finitely many bounds.
For torsion $c$ one may instead take $E_*$ above the difference
between the largest and smallest critical values of $F$, whenever
the critical list is nonempty.

\begin{lemma}\label{lem:harmtravel}
Under the critical point hypotheses of Lemma~\ref{lem:monolattice},
a bound $E_*$ on the action drop and a bounded box for the incoming
lift give a computable box for the entire lifted trajectory.
This also holds on broken trajectories with matching lifts, and
for the images of trajectories under blow-down, including reducibles.
\end{lemma}
\begin{proof}
For each $i$ choose a closed interval of positive length in the
coordinate circle disjoint from all the $i$-th critical coordinates.
Take a smooth periodic nonnegative bump $w_i$ supported in the interval
with integral one per period. Define
\[
 \chi_i(r)=\int_0^r w_i(v)\,dv,\qquad \chi_i(r+n)=\chi_i(r)+n
 \quad(n\in\Z).
\]
In particular $|\chi_i(r)-r|\leq1$. Wherever the $i$-th coordinate belongs
to that interval, every trajectory under consideration has speed
$\norm{\dot x}_G\geq\eta_i$ for a computable $\eta_i>0$. Indeed on
the compact enclosure of time slices in the fundamental box the
continuous norm of the gradient has no zero over this closed interval.
The finite cover test finds a strict lower bound. The harmonic part
of the velocity is unchanged by horizontal projection, whence
$|\dot\alpha_i|\leq C_i\norm{\dot x}_G$. For $t<t'$ it follows that
\begin{equation}\label{eq:harmtravel}
 |\chi_i(\alpha_i(t'))-\chi_i(\alpha_i(t))|
 \leq C_i\norm{w_i}_\infty\eta_i^{-1}
       \big(F(x(t))-F(x(t'))\big).
\end{equation}
Indeed on the support of $w_i$ we can replace the speed in the
derivative estimate by its square divided by $\eta_i$.
This inequality holds across a break by addition, using matching
lifts. Starting from the given incoming box and using $E_*$ gives a computable box for
the entire lifted path in every direction, including those undetected
by the cup pairing. The slab bounds therefore hold in a single
global lift, since returning from the local boxes requires only a
bounded list of lattice transformations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fnon}]
Enumerate the finitely many possible endpoint lifts in the resulting
box, with a strict margin, and keep those of parametrized index one
and positive action drop. Use the cylinder tests in the lifted
coordinates. In placing the action markers, use the distinct critical
levels in the action interval, listing a repeated level only once.
Two different lifts of the same critical orbit can have equal action.
To ensure matching, impose \eqref{eq:harmtravel} between all pairs
of rational sample times in all the marked windows, with the larger
action first, and also with the prescribed endpoints. Equivalently
use the absolute action difference on the right. These are closed
conditions with enumerable strict failures. They hold for every
actual line. At a break take limits from the two windows towards the
common action level. The critical orbit downstairs agrees by separation
of the values modulo periods. The $\chi_i$ agree by
\eqref{eq:harmtravel}, so the integral shifts of every coordinate
are zero. This proves matching in the lift, including at the outer
ends. The individual phase choices can be aligned successively by
constant rotations.

All other cylinder tests are the ordinary irreducible ones of
Subsection~\ref{sec:fmono}. In the bounded lift the action is single-valued,
the critical list is finite and the end estimates apply on the normal
slices. At admissible data every nonconstant piece has parametrized
index at least one, and the indices add for matching lifts. Thus a
broken limit in the search is impossible. Choose the strips supporting
the $w_i$ away from the continued critical coordinates. Their speed
bounds persist, since a sequence of slices there with speed tending
to zero would converge along a subsequence in the common enclosure
to a critical point there. We may therefore fix $E_*$ and one box
with room to spare. Choose its faces off the critical lifts.
Lemma~\ref{lem:fjoint} applies with this finite list. In the converse
direction a limiting chain satisfies the original travel estimate
by addition along its pieces, so lies in the accepted box and satisfies
all the cross-copy tests. The continuation and density argument for
Theorem~\ref{thm:fmono} now proves termination and identifies the
accepted counts with those for admissible data.
Each line is counted once since the incoming lift was fixed.
Sum over the enumerated outgoing lifts modulo two. With no reducibles,
\cite[Definition~22.1.3]{KMbook} gives this same finite complex for
check and hat, and zero for bar. Taking homology proves the theorem.
\end{proof}

\subsection{Torsion structures with positive first Betti number}\label{sec:ftorsion}

\begin{theorem}\label{thm:ftorsion}
Suppose $b_1(Y)>0$ and $c_1(\det S)$ is torsion. From the triangulation
and the $\operatorname{spin}^c$ structure one can compute the ordinary
check, hat and bar monopole Floer homologies over $\mathbb F_2$ as
relatively $\Z$-graded vector spaces. The output specifies each group
in a finite interval, together with the vanishing and two-periodicity
rules on the tails.
\end{theorem}

Here and below the graded groups are the uncompleted groups, with
direct sums over gradings. We use a spin structure and a torsion twist
with flat connection as in Subsection~\ref{sec:fmono}, and exact
perturbations on the harmonic torus as in Subsection~\ref{sec:fmorenon}.
The action $F$ is now single-valued. Lemmas~\ref{lem:monolattice}
and~\ref{lem:harmtravel} apply to the projection of every trajectory
to the original configuration space. We call this projection the
downstairs trajectory. Several downstairs reducibles may occur. In
particular one must count trajectories in the boundary of the blow-up
even when computing only the check group.

\subsubsection*{A finite range of degrees}

We first determine exactly which counts will be needed. Assume for
the moment that the perturbation is admissible. Choose a downstairs
reducible $R_0$ as reference, and for each downstairs critical orbit
$X$ put
\[
 \mu(X)=\operatorname{sf}(H_X+\epsilon I,H_{R_0})
\]
as in Subsection~\ref{sec:fmono}, taking $\epsilon>0$ sufficiently small.
If there are no reducibles, the ordinary irreducible complex is
already finite. Return zero if it is empty, and otherwise use a shifted
irreducible reference. For the rest of this degree calculation suppose
there is a reducible.
Loop spectral flow vanishes by the torsion assumption and
\cite[Lemma~14.4.6]{KMbook}, so lifts do not affect the grading.
At each reducible $R$ number the positive eigenvalues of its spinor
block and the positive eigenvalues of the negative of that block
separately, starting at zero. The corresponding generators
$s_{R,j},u_{R,j}$ have degrees
\begin{equation}\label{eq:fwindowgrades}
 |s_{R,j}|=\mu(R)+2j,\qquad
 |u_{R,j}|=\mu(R)-1-2j,\qquad |X|=\mu(X)
 \quad(X\text{ irreducible}).
\end{equation}
Indeed the endpoint deformation in the proof of
\eqref{eq:monodegrees} takes the stabilized operator at $s_{R,0}$
to $H_R$. Its spectral flow to the reference is $\mu(R)$, and the
other degrees over $R$ follow from \cite[Corollary~14.6.2]{KMbook}.
Call \eqref{eq:fwindowgrades} the ordinary degrees. In the bar
complex subtract one from each unstable degree, by
\cite[(22.15), (22.17)]{KMbook}.

Write $o,s,u$ for the three types of generators. Use the notation
of \cite[(22.7)--(22.8) and Definition~22.1.3]{KMbook}, with source
superscript, target subscript and a bar for trajectories contained
in the boundary. The entries count nonconstant trajectories modulo
translation in dimension zero. The required ordinary degree drops
are
\[
\begin{array}{c|c|c}
 &\text{source and target}&\text{drop}\\ \hline
 \text{interior}&o\to o,\ o\to s,\ u\to o,\ u\to s&1\\
 \text{boundary}&s\to s,\ u\to u&1\\
 \text{boundary}&s\to u&0\\
 \text{boundary}&u\to s&2 .
\end{array}
\]
In fact the boundary index is the drop in bar degree. In particular
the boundary-obstructed count $\bar\partial^s_u$ has ordinary
degree zero, and the two counts from $u$ to $s$ occur in different
degrees. We give the matrices with the signs of
\cite[Definition~22.1.3]{KMbook} for use in
Subsection~\ref{sec:monosigns}. In this subsection we reduce all
entries modulo two. On the ordered types $(o,s)$, $(o,u)$ and
$(s,u)$, respectively, they are
\begin{equation}\label{eq:monsigned}
\begin{aligned}
 \check\partial&=
 \begin{pmatrix}
 \partial_o^o &-\partial_o^u\bar\partial_u^s\\
 \partial_s^o &\bar\partial_s^s-\partial_s^u\bar\partial_u^s
 \end{pmatrix},\qquad
 \hat\partial=
 \begin{pmatrix}
 \partial_o^o &\partial_o^u\\
 -\bar\partial_u^s\partial_s^o&
 -\bar\partial_u^u-\bar\partial_u^s\partial_s^u
 \end{pmatrix},\\[4pt]
 \bar\partial&=
 \begin{pmatrix}
 \bar\partial_s^s&\bar\partial_s^u\\
 \bar\partial_u^s&\bar\partial_u^u
 \end{pmatrix}.
\end{aligned}
\end{equation}

Let $c_-,c_+$ be the minimum and maximum of the irreducible degrees
together with $|s_{R,0}|,|u_{R,0}|$ for all $R$. The check chains
vanish below $c_-$ and the hat chains above $c_+$. The long exact
sequence \cite[Proposition~22.2.1 and Lemma~22.3.1]{KMbook} gives
\[
 \check{\mathrm{HM}}_j\cong\overline{\mathrm{HM}}_j
       \quad(j>c_+),\qquad
 \widehat{\mathrm{HM}}_j\cong\overline{\mathrm{HM}}_{j-1}
       \quad(j<c_-).
\]
The bar homology is two-periodic. For this assertion use the
identification with coupled Morse homology in the proof of
\cite[Theorem~35.1.1, pp.~679, 682]{KMbook} and the chain
isomorphism of degree $-2$ in \cite[Lemma~33.3.9]{KMbook}.
The identification uses a Morse perturbation on the flat torus
and the family of normal Dirac operators, which has no spectral
flow around loops. The isomorphism is triangular in the finite
Morse filtration and shifts each fiber generator by one eigenline
with coefficient a unit. This argument works over $\mathbb F_2$
before any rational calculation in that theorem.

It suffices therefore to compute the check and hat homologies for
$c_-\leq j\leq c_+$ and bar homology in degrees $c_-,c_-+1$.
Allowing the two neighboring chain groups for each calculation and
the shift of the unstable generators, all endpoints in the table
may be restricted to ordinary degrees in $[c_--2,c_++4]$. The
intermediate generators of the composites lie between their external
degrees. This is a finite list by \eqref{eq:fwindowgrades}.
In particular, no periodicity of individual trajectory counts is
assumed. The same range computes the image of the map from check
to hat by the formula for $j$ in \cite[Proposition~22.2.1]{KMbook}.

\subsubsection*{A decreasing function on the blow-up}

The action $F$ does not distinguish eigenlines over a reducible.
We construct a second function to mark trajectories, including
trajectories with constant image downstairs. We work under the
critical point hypotheses of Lemma~\ref{lem:monolattice}, with
the torsion assumption. Fix the finite external list in
\eqref{eq:fwindowgrades} needed for the counts. We require
simplicity of the eigenvalues in that list, and will enlarge the
spectral test once.

In a Coulomb lift write $x=(a,\psi)$ with $\psi=r\phi$, $r\geq0$
and $\norm{\phi}_2=1$. Use real inner products. The spinor part
$S_1$ of the perturbation gradient vanishes at $\psi=0$. Put
\[
 K(x)=\int_0^1 D_\psi S_1(a,z\psi)\,dz,\qquad
 L(x)=D_0+\rho(a)+K(x),\qquad q=\langle L(x)\phi,\phi\rangle .
\]
Thus $K(x)\psi=S_1(a,\psi)$. It is self-adjoint over $\R$ by
symmetry of the spinor Hessian. At a reducible it is complex linear
by circle invariance. The definitions respect both lattice and
circle changes of lift. Denote the imaginary temporal component of
Subsection~\ref{sec:fmono} by $c_t$ here. The normalized equations are
\[
 \dot x=-G^{-1}\nabla F(x),\qquad
 \dot r=-qr,\qquad
 \dot\phi=-(L(x)-q)\phi-c_t\phi .
\]
The first equation records the blow-down. The connection component
of that equation together with the last two equations gives the
system also at $r=0$, by smooth extension. Set
\[
 v=\norm{\dot x}_2,\qquad w=\norm{(L(x)-q)\phi}_2 .
\]

\begin{lemma}\label{lem:fray}
There is a computable bound for $|q|$ on all lines under consideration
and all their broken limits. A spectral window strictly containing this
bound suffices for the additional simplicity test. When it succeeds,
one can compute a continuous, strictly decreasing function along
nonconstant lines, separating the stationary orbits in the window.
There are effective bounds in every finite order on unit slabs, and
effective exponential convergence on trapped ends, including the
normalized spinor in a fixed lift. These estimates hold locally
uniformly in the perturbation data.
\end{lemma}

\begin{proof}
Write $F_i$ for the finitely many downstairs critical values.
Work in bounded harmonic lifts by Lemma~\ref{lem:harmtravel}.
Uniform equivalence of the metrics gives $-F'=\norm{\dot x}_G^2
\geq c_*v^2$ for some $c_*>0$. The stationary inverse estimates
give, near each critical orbit $X_i$,
\[
 \operatorname{dist}_{H^1}(x,X_i)\leq Cv,\qquad
 |F(x)-F_i|\leq Cv^2 .
\]
Indeed use the $H^1\to L^2$ inverse on a normal slice and absorb
the quadratic remainder there, using $H^1(Y)\subset L^4(Y)$.
Taylor's formula for $F$ gives the second inequality. Outside the
chosen neighborhoods the speed has a computable positive lower
bound by exclusion on the compact enclosure of time slices.
Consequently
\[
 v\geq c_1\min\big(1,\min_i|F-F_i|^{1/2}\big).
\]
For $0<\beta\leq2$ a change of variable in the action gives
\[
 \int v^\beta\,dt\leq
 C_\beta\int_{F_{\rm out}}^{F_{\rm in}}
 \left(1+\sum_i|s-F_i|^{\beta/2-1}\right)ds .
\]
The estimate holds on subintervals and adds across breaks. A
constant downstairs piece contributes zero. The integrals are finite
and explicit. In particular this controls total variation in higher
spatial orders, since by interpolation
$\norm{\dot x}_{H^m}\leq C_m v^{1/2}$ using the uniform
$H^{2m}$ bound of Lemma~\ref{lem:monolattice}.

For the horizontal lift,
$c_t=-(J^*J)^{-1}J^*\dot x$ with $J$ as in
Subsection~\ref{sec:fmono}. Since $d^*\dot a=0$, the right side before
inversion has $L^2$ norm bounded by $Cv$. The mean-zero scalar
inverse and $H^2(Y)\subset C^0(Y)$ give $\norm{c_t}_\infty\leq Cv$.
Furthermore
$\norm{\dot L}_{L^2\to L^2}\leq C v^{1/2}$.
For the multiplication term use $\norm{\dot a}_{H^2}$ and for $K$
differentiate the smooth moment recipes in the bounded lift.
Differentiating $q$, and using the unit norm, yields
\[
 q'=\langle\dot L\phi,\phi\rangle-2w^2
       -2\langle(L-q)\phi,c_t\phi\rangle
 \leq C_0 v^{1/2}-w^2 ,
\]
where we also used the uniform upper bound on $v$. Thus the total
increase of $q$ is at most $C_0\int v^{1/2}\,dt$. The endpoint
values of $q$ are zero at irreducibles and the specified eigenvalues
at reducibles. Integrating forward from the first and backward from
the last bounds $|q|$ throughout, even with intermediate breaks.
This includes all intermediate eigenvalues. This argument does not
use simplicity at any intermediate level.

Choose $Q_*$ strictly above this bound with both $\pm Q_*$ off
the spectra at all downstairs reducibles, and require all eigenvalues
in this window to be simple. One can first increase the bound by a fixed positive amount.
All intermediate critical orbits needed for a broken line are now
in a finite list, including those whose ordinary degrees were not
needed as external labels. On a slab of bounded length centered at $t_0$
put
\[
 \chi(t)=\exp\left(-\int_{t_0}^t q(s)\,ds\right)\phi(t).
\]
Its $L^2(Y)$ norm is bounded above and away from zero, and
$(\partial_t+L(x)+c_t)\chi=0$. The coefficients have effective
bounds in all prescribed finite orders by the downstairs estimates.
The moment operator is bounded in product Sobolev norms on slabs
and commutes with time cutoffs. Thus the interior estimate for
$\partial_t+D_0$ and iteration on nested slabs bound all derivatives
of $\chi$ on the middle unit slab. Dividing by $\norm{\chi(t)}_2$
bounds $\phi$, then $q$ and $r$ by their equations. This supplies
the compact enclosures in each needed order. The unit norm,
the equations and the bound $|q|\leq Q_*$ are closed tests, by
excluding strict violations in these enclosures.

Define the continuous primitive $H$ by $H(0)=0$ and
\[
 H'(s)=1+\sum_i|s-F_i|^{-3/4}\qquad(s\ne F_i).
\]
Each singular summand has primitive
$4\sgn(s-F_i)|s-F_i|^{1/4}$, extended by zero at equality.
The preceding speed inequality gives
$H'(F)(-F')\geq c_2 v^{1/2}$ away from the singular levels.
Indeed $v^{3/2}$ is bounded below by a positive multiple of
$\min(1,\min_i |F-F_i|^{3/4})$, so $H'(F)v^{3/2}$ has a positive
lower bound off the critical levels. Choose a sufficiently small rational
$\delta_0>0$. For some computable $c_3>0$ we obtain
\begin{equation}\label{eq:fmonotone}
 \mathcal A=H(F)+\delta_0 q,\qquad
 \mathcal A(s)-\mathcal A(t)\geq
 c_3\int_s^t (v^{1/2}+w^2)\,du\qquad(s<t).
\end{equation}
Here one first integrates on intervals avoiding the singular levels
and then passes to the endpoints by continuity. On a level interval
$v=0$ and the estimate follows from the equation for $q$. Both
speeds vanish identically only on a stationary piece. In fact if
both vanish on an interval, $c_t=0$ there and the lifted fields are
constant. Apply \cite[Proposition~10.8.2]{KMbook} on overlapping
finite cylinders to compare with this constant solution. The
perturbations have the required tameness at successive orders. Thus
a nonconstant solution has strict drop on every nontrivial interval. Require also
that $2\delta_0 Q_*$ be smaller than each positive spacing of the
$H(F_i)$. Stationary values in the window are now distinct modulo
the gauge action by simplicity. Since
$|\dot\alpha_i|\leq C_i v\leq C_i(\sup v)^{1/2}v^{1/2}$,
integration in \eqref{eq:fmonotone} gives
\begin{equation}\label{eq:fraytravel}
 |\alpha_i(t)-\alpha_i(s)|\leq C\big(\mathcal A(s)-\mathcal A(t)\big).
\end{equation}
Moreover $\norm{\dot a}_2^2+|\dot r|^2+\norm{\dot\phi}_2^2
\leq C(v^{1/2}+w^2)$, using $|\dot r|\leq v$ and
$\norm{\dot\phi}_2\leq w+Cv$. Thus the full squared speed is
integrable.

We give the trapping and decay estimates. Near a stationary orbit
over $X_i$ with value $q_i$,
\[
 |\mathcal A-\mathcal A_i|\leq C(v^{1/2}+w^2).
\]
In fact the increment of $H$ is bounded by $C|F-F_i|^{1/4}$.
At an irreducible $r$ is bounded below, so $|q|\leq v/r$.
At a reducible let $D_i=L(X_i)$ and $\lambda=q_i$. The downstairs
distance bound and interpolation with a uniform $H^3$ bound give
$\norm{L(x)-D_i}_{L^2\to L^2}\leq C v^{1/2}$.
Restrict to $|q-\lambda|$ less than a quarter of the spectral gap
about $\lambda$. For the component $\phi^\perp$ off its complex
eigenline the spectral estimate gives
\[
 \norm{\phi^\perp}_2+\norm{(D_i-\lambda)\phi^\perp}_2
       \leq C\norm{(D_i-q)\phi}_2\leq C(w+v^{1/2}).
\]
Hence
$|q-\lambda|\leq Cv^{1/2}+
|\langle(D_i-\lambda)\phi^\perp,\phi^\perp\rangle|
\leq C'(v^{1/2}+w^2)$ as asserted.

For clarity, every whole line satisfying the enclosures and
\eqref{eq:fmonotone} has stationary limits modulo phase. Indeed a
time translate going to either end has a locally convergent
subsequence. Its limit has constant $\mathcal A$, and separation
and \eqref{eq:fraytravel} fix the orbit and lift. Within the compact
enclosure choose two nested neighborhoods of this orbit in the
$L^2$ metric on $(a,r,\phi)$ modulo phase, with positive distance
between the boundaries. They can be taken inside the neighborhoods
of the preceding estimates by compactness and interpolation. On the
closed intervening annulus $v^{1/2}+w^2$ has a computable positive
lower bound by compact exclusion. With the uniform speed bound,
crossing the annulus costs a computable positive drop in $\mathcal A$.
Thus an end with specified limit is trapped as soon as its remaining
drop is sufficiently small.

On such an end, in the outward time variable $\tau$ from the anchor,
$e=|\mathcal A-\mathcal A_i|$ satisfies
$e(\tau)\leq e(0)\exp(-c_4\tau)$ by \eqref{eq:fmonotone} and the
local estimate. Equivalently one can apply the integral inequality
on successive unit intervals to obtain geometric decay.
The same decay bounds the remaining integral of $v^{1/2}+w^2$.
Cauchy--Schwarz on successive unit intervals and summation bound
the integral of the full speed on the tail by $C e^{-c_4\tau/2}$.
This proves exponential convergence in the fixed lift, including
a limiting phase. Interpolation on unit slabs with the uniform
higher derivative bounds gives an effective rate and bound in
every required finite order, hence a tail bound in every sufficiently
small exponential weight.

For local uniformity, first continue the downstairs list and fix
the lift box as in the proof of Theorem~\ref{thm:fnon}. The common
slab bounds and convergence of the moment derivatives give convergence
of $K$ with its derivatives on bounded sets by its integral formula,
including at $r=0$. The slice inverses remain bounded. The lower
speed bound off the critical neighborhoods persists by compactness.
The integrals bounding $\int v^{1/2}$ depend continuously on the
critical and endpoint values, by the explicit quarter-power
primitives. Thus one choice of $Q_*$ with slack suffices. Keep
this cutoff in a spectral gap and continue the finitely many simple eigenlines inside
by spectral projection. On each fixed slab the rescaling defining
$\chi$ and its inverse normalization are now bounded uniformly.
The interior estimates for $\chi$ therefore give common bounds
at every fixed order on the normalized fields.

Keep $\delta_0$ fixed with strict margins and recompute $H$ using
the moving $F_i$. The primitives converge uniformly on bounded
intervals since $s\mapsto\sgn(s)|s|^{1/4}$ is H\"older continuous.
Thus the drop identity and \eqref{eq:fmonotone} pass to a limit even
at a singular level. The lower bound on the trapping annuli also
persists. Otherwise the common compact enclosures would give a
limiting point there with $v=w=0$, hence a stationary orbit, contrary
to the choice of annuli. This makes the trapping and exponential
estimates uniform.
\end{proof}

\subsubsection*{Cylinder charts on the blow-up}

We give a direct test on the normalized fields. This allows both a
nonconstant connection on the reducible locus and variation of the
spinor direction above it. Fix actual lifts of the two generators
$X_-,X_+$, including unit spinors, with the relative harmonic
translation prescribed. Use the flat reference, the Coulomb coordinates
and the perturbing gradients $b,S_1$ of Subsection~\ref{sec:fmono},
including the harmonic part of $b$. Put $\psi=r\phi$, allowing
$r\in\R$, and set
\[
 \begin{split}
 W(a,r,\phi)&=(D_0+\rho(a))\phi+
        \int_0^1 D_\psi S_1(a,ur\phi)[\phi]\,du,\\
 n&=\norm{\phi}_{L^2(Y)}^2,\qquad
 \Lambda=n^{-1}\operatorname{Re}\langle W,\phi\rangle_{L^2(Y)} .
 \end{split}
\]
The spinor gradient vanishes at zero spinor, so the integral extends
the quotient $S_1(a,r\phi)/r$ smoothly to $r=0$. Use $c_t$ for the temporal component of
Subsection~\ref{sec:fmono}, evaluated at $(a,r\phi)$. On the unit
sphere $\Lambda$ is the function $q$ of Lemma~\ref{lem:fray}.

\begin{lemma}\label{lem:blowchart}
Suppose the specified critical ends are nondegenerate. For nonconstant
trajectories there are effective Newton and separation tests in each
of the following problems.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In the full problem count interior trajectories by requiring
positive radius at one time.
\item In the boundary problem set $r=0$ throughout and omit the radial
equation and variable.
\end{enumerate}
Write $g=\operatorname{gr}(X_-,X_+)$ and write $u(X)=1$ at a
boundary-unstable end and $0$ at a boundary-stable end. The respective
indices before time translation are
\begin{equation}\label{eq:blowindex}
         g,\qquad g-u(X_-)+u(X_+).
\end{equation}
Regularity in the indicated problem agrees with the corresponding
trajectory regularity in \cite[Section~14.5]{KMbook}. For index one,
every isolated regular trajectory admits arbitrarily small certificates.
Given local presentations and effective exponential estimates at the two
ends of an unbroken line, membership in their open neighborhoods is
semidecidable.
\end{lemma}

\begin{proof}
\emph{Equations and phase.}
For the moment work in the open set $1/2<n(t)<2$ on the whole line,
without imposing unit length. Use the equations
\begin{equation}\label{eq:blowfield}
 \begin{split}
 0&=\dot a+*da+P\big(Q(r\phi)+b(a,r\phi)\big),\\
 0&=\dot r+\Lambda r,\\
 0&=\dot\phi+W+c_t\phi-\Lambda\phi+(n-1)\phi.
 \end{split}
\end{equation}
The last summand gives a convenient extra positive direction. In fact
$z=n-1$ satisfies $z'+2nz=0$. The incoming limit forces $z=0$, and
the normal linearization there and along any unit solution is
$\partial_t+2$. On the unit sphere these are the blown-up equations,
by taking real radial and tangential parts of the spinor equation
and using smooth extension at zero. The mean-zero temporal component
is forced by differentiating $d^*a=0$. A gauge preserving spatial
Coulomb gauge acts by a fixed harmonic translation and a phase
depending only on time. The incoming lift fixes the translation.
Zero temporal mean leaves a constant phase, fixed uniquely by the
incoming unit spinor, even at a reducible. Any original trajectory
can be put in this form by the spatial Poisson solve and integration
of the temporal mean.

Allow the physical terminal spinor to be $e^{i\theta}\phi_+$.
Write the physical spinor as $e^{i\chi(t)\theta}\phi(t)$, where
$\chi$ is zero far left and one far right. The new unknown $\phi$
has exactly the prescribed ends. Equivariance adds just
$i\chi'\theta\phi$ to the last equation. Use local real intervals
of length less than $2\pi$ for $\theta$. The added term is supported
in a compact interval. The radial equation makes the sign condition
in (i) sufficient, and makes $r$ identically zero in (ii). The latter
problem has no positivity test.

\smallskip
\emph{Estimates and inverse certificates.}
Use deviations from a smooth path constant at its specified ends,
of order six on the cylinder for $a,\phi$ and of order six on
$\R$ for $r$, with target orders five. Multiply deviations and
residuals by $e^{\sigma}$, where $\sigma=\epsilon|t|$ off a compact
set. Choose $0<\epsilon<1$ below the available decay rates and the
absolute values of the nonzero end eigenvalues. The time-only
functions act by multiplication after pullback from $\R$.
Slice integration and projection are bounded in these norms. Products
with a decaying factor are estimated by putting the weight on that
factor. On bounded harmonic coordinate sets the cylinder moments and
the differentiated integral in $W$ have the bounds of
Subsection~\ref{sec:fmono}. For $n^{-1}$ use a strict lower bound on
$n$ throughout the ball and differentiate the reciprocal.

There is no derivative loss from the Rayleigh quotient in the
order-zero estimates. To estimate the $j$th time derivative of
$\operatorname{Re}\langle D_0\phi,\phi\rangle$ for $j\le m$, $m\ge6$,
put $D_0$ by self-adjointness on the factor with fewer time
derivatives. This factor has order at most $1+\lfloor m/2\rfloor$,
so one additional time derivative is available for the
$L^\infty_t L^2_Y$ bound. Put the other factor in $L^2_t L^2_Y$.
For terms with a stationary reference and one variation one may
put $D_0$ on the reference. Expansion about the reference and the
same bilinear estimate give bounds also for the differentiated map.
Thus the nonlinear order-zero terms preserve order $m$, with
computable bounds for two variations on the working balls. This
also gives higher regularity of zeros by the product elliptic
estimates and the scalar ordinary differential equation.

At a smooth eventually constant center the linearization apart from
the phase column is $\partial_t$ plus the fixed spatial principal
part $(*d,0,D_0)$ in block notation and order-zero terms. In the
boundary problem omit the middle summand. In particular the first
variation of the Dirac pairing uses a smooth test spinor after
integration by parts. At an endpoint the length, quotient tangent
and phase give a triangular decomposition. The length has eigenvalue
$2$ and the phase eigenvalue is zero. At an irreducible the quotient
block is conjugate by differentiation of $\psi=r\phi$ and projection
off the phase to $G^{-1}H$ on the metric normal space of the
unblown orbit. The inverse coordinate map divides the angular
variation by the fixed positive radius. At a reducible over $R$,
with $D_R\phi=\lambda\phi$ for the perturbed Dirac operator, the
quotient block is triangular with diagonal
\[
 H_R^{\rm conn},\qquad \lambda,\qquad
 (D_R-\lambda)|_{(\C\phi)^\perp}.
\]
Here $H_R^{\rm conn}$ is the connection Hessian and the scalar
$\lambda$ occurs only in the full problem. Indeed the connection
component is even in $r$, its angular derivative vanishes at zero,
and the angular equation at $r=0$ is the normalized Dirac flow.
Connection variations may enter that equation. These decompositions
are effective using the stationary inverse and spectral tests.
All the off-diagonal terms in this splitting are bounded at each
order, since pairings involving spatial derivatives can be transferred
to the smooth end vectors.

After conjugating by the weight the two limiting matrices acquire
$+\epsilon I$ and $-\epsilon I$ respectively. Thus all diagonal
models are invertible on the whole line by
Proposition~\ref{prop:fcylinder}, using also the scalar Fourier
inverse. Solve the triangular system by substitution, and its
adjoint in reverse order. This proves the same parametrix assertion
for these models. A time-only variable uses the one-dimensional
Fourier cutoff on a bounded interval in the two compact defects.
The phase column is a finite augmentation. These constructions
compute both indices and give the inverse tests of
Subsection~\ref{sec:inverse}.

\smallskip
\emph{Index comparison.}
Compute the index along a smooth unit path constant on its ends.
Such paths exist because the unit sphere is connected, and changing
the interior coefficients by order-zero terms supported in a finite
interval is compact between the indicated orders. Split off the
moving real directions $\phi,i\phi$ in the spinor variable. One
can identify their complex orthogonal complements along the path by
unitary transport. Explicitly, for the orthogonal projection $P_t$
onto the complex line use the skew generator $[\dot P_t,P_t]$ and
adjust the phase on the line to carry the chosen unit vector.
The generators have smooth finite rank, vanish outside a compact
interval and their commutators with $D_0$ are bounded by integration
by parts. The transport differs from the identity by a smoothing
operator, by integrating its equation. Thus the trivialization
changes only order-zero terms.

At the two ends the off-diagonal entries of the triangular matrices
can be scaled to zero through invertible weighted models. In the
interior remove the corresponding entries by compact perturbations.
The length block has index zero. The phase block
$\partial_t-\sigma'$ has index $-1$, since its kernel is zero and
the adjoint kernel is spanned by $e^{-\sigma}$. The free outgoing
phase column adds one. Remove the small weight on the quotient block
through hyperbolic limits. It is now the time derivative plus a
representative of the quotient Hessian family, up to compact terms.
Indeed projecting variations by the spatial Poisson solve and taking
the angular complement gives coordinates on the quotient tangent.
At a critical point the derivative of the quotient field is independent
of the chosen connection on that tangent bundle. Along the path the
derivatives of the projections contribute only order-zero terms,
and the two representatives with the same ends can be interpolated.
We compute the index by first deforming to self-adjoint endpoints.
This also specifies the use of the index--spectral-flow theorem
\cite[Proposition~14.2.1 and Section~14.4, p.~259]{KMbook} when a
quotient matrix is triangular.
To use the theorem on a bundle, complete the projected curl block
by the exact forms and mean-zero scalar block of the odd signature
operator. Give the constant scalar and the missing spinor direction
positive constant operators, using the radial coordinate for the
other real direction in the complex line. Splitting off the smooth
spinor line changes the Dirac block by bounded finite-rank terms.
The additional blocks have index zero. At an irreducible use
the deformation to $H_X+\epsilon I$ in the proof of
\eqref{eq:monodegrees}. At a reducible first turn off the triangular
couplings, retaining the same diagonal. With the extra positive
phase line the spinor block now has entries $\lambda,1$ on the
selected complex line in its radial and phase coordinates, and
$D_R-\lambda$ on the complex complement. Call the resulting
self-adjoint endpoint $B_X$. The operators at the ends can be
joined through the fixed principal part, since changing the
interpolation with the ends fixed is a compact perturbation of the
cylinder operator. The spectral flow from $B_X$ to $H_R$ is $2j$
at $s_{R,j}$ and $-2j-1$ at $u_{R,j}$. In the first case exactly
$j$ complex lines cross upwards. In the second, $j$ cross downwards
and the positive phase line ends negative. At an irreducible take
the correction to be zero, using the shifted Hessian. Add the
incoming correction and subtract the outgoing one from the flow
between the downstairs Hessians. The result is exactly the
ordinary degree difference \eqref{eq:fwindowgrades}.
The comparison at higher orders
follows by elliptic regularity, or by using the same smooth
stabilizing columns and kernel coordinates at all orders.
By \cite[Lemma~14.4.6]{KMbook} the grading is independent of the
harmonic winding for a torsion structure.

On a boundary path the radial summand separates at the linearized
level by evenness of the other equations. It is
$\partial_t+\Lambda$, of index $u(X_-)-u(X_+)$ by its scalar
integrating factor. This proves \eqref{eq:blowindex}. In particular
a stable-to-unstable boundary trajectory is tested with the radial
row and variable deleted, even though the full equation has a
normal cokernel. In the opposite direction, index one in the
boundary problem means index two in the full problem. These are
the two distinct counts discussed in \cite[Section~22.1, p.~415]{KMbook}.

\smallskip
\emph{Comparison of kernels.}
For completeness, changing from the four-dimensional gauge slice
to the present coordinates preserves the regularity test.
The extra length direction has zero kernel. A tangent solution with
terminal phase variation $\delta\theta$ gives an ordinary variation
of the unit equations in mean-zero temporal gauge. Subtract the
infinitesimal phase $i\chi\delta\theta$, including its temporal
connection term, to make the variation decay at both ends. This
gives a class in the kernel modulo gauge of
\cite[Proposition~14.4.3]{KMbook}. The map is injective, since a
pure gauge in the lifted Coulomb description with zero temporal
mean is a constant phase and its incoming value is fixed.

Conversely take a kernel representative in the four-dimensional
slice. Apply the mean-zero spatial Poisson solve and remove the
temporal mean by a phase primitive. The original variation is
bounded in every required order on the ends by interior regularity
of the homogeneous equation. The primitive need not initially be
bounded. Decompose the transformed variation into a real multiple
of the actual phase vector $(0,0,i\phi(t))$ and its orthogonal
complement, using physical fields. The complement is bounded since
the primitive enters only the removed direction. The phase vector
itself solves the variational equation. Projecting therefore leaves
an equation for the complement alone, and only the derivative of
the phase coefficient enters the other equation.

In the preceding end splitting the complement equation differs from
its constant hyperbolic model by exponentially decaying order-zero
coefficients. For a moving complement near an end use the short
unitary identification of its line with the limiting line, obtained
also by the projection transport along the normalized straight
segment. Its time derivative and commutator errors decay by the
same estimates. Applied to a bounded variation these errors are
exponentially decaying forcings. Integrate the positive spectral
part forward and the negative part from infinity in the outward
variable, solving triangular blocks successively. This gives
decay at any smaller rate than the coefficient rates and the gaps.
The phase coefficient derivative then decays by the projected
equation, so the coefficient has finite limits. The argument in
higher norms, or interior regularity on smaller slabs, gives the
weighted order-six bounds. Subtract the incoming constant and use
the outgoing limit as the phase parameter. This constructs the
inverse on kernel classes. To check the gauge norms, the spatial
mean-zero gauge has one additional Sobolev order by the Poisson
solve and the higher interior estimates for the original homogeneous
variation, summed on overlapping slabs. Write $p$ for the temporal
phase primitive, with sign chosen so the phase coefficient $b$ of
the transformed variation has $b-p$ in unweighted $H^k(\R)$ by
the original bounds. Subtract the interpolation
$b_-+\chi(b_+-b_-)$ from $b$. The remainder decays, so subtracting
the same interpolation from $p$ gives an $L^2$ function. Its
derivative is in $H^k$ by the temporal equation. Hence the based
remainder is an allowed $H^{k+1}$ gauge. The argument restricts to boundary
variations without change. Equality of indices and kernels now gives
equality of cokernel dimensions, with the boundary and normal
splitting of \cite[Lemma~14.5.4 and Definition~14.5.6]{KMbook}.
Thus generic regularity in that reference supplies precisely the
surjectivity needed here.

\smallskip
\emph{Recognition and continuation.}
For the physical fields use the density
\[
 e(t)=\norm{\dot a}_2^2+|\dot r|^2+\norm{\dot\phi}_2^2,
 \qquad M=\int_\R\tanh(t)e(t)\,dt .
\]
Omit the radial term on the boundary. This works also over a
stationary unblown solution. A nonconstant line has positive total
density, and $M$ on its translates by $t\mapsto t-s$ has derivative
$\int\operatorname{sech}^2(t+s)e(t)\,dt>0$ and limits of opposite sign.
The row is smooth in the chart, has the required computable derivative
bounds, and has compactly supported derivative at the trial paths.
The only remaining time action is thus removed exactly once. The
augmented derivative at a regular index-one line is invertible.

Use \eqref{eq:inverse} and the contraction inequalities of
Lemma~\ref{lem:newton}, requiring the length and phase chart margins
and, in (i), a strict positive lower bound for $r$ at one rational
time. Smooth eventually stationary deviations are dense in the
weighted chart. At a regular root one fixed finite-rank correction
to the limiting parametrix works with slack at all sufficiently
close centers, and the second derivative bounds remain locally
uniform. This gives arbitrarily small certificates.

The regular core test of Subsection~\ref{sec:fbreak} and the trapping
bounds of Lemma~\ref{lem:fray} give the two limiting phases by
approximation on late slices. Fix the incoming phase and take the
local argument of the outgoing one. Compute the centering shift by
strict bracketing, using exponential bounds to truncate the integral.
The speed bound following \eqref{eq:fraytravel} justifies this
application of \eqref{eq:ftime}. The end estimates at rates larger
than $\epsilon$ and summation of a geometric tail compute the weighted chart norm after centering.
Strict membership in a Newton ball is therefore relatively open
and recognizable. Within a fixed lift, two distinct centered
trajectories differ in their physical fields on some compact time
interval. Finite rational samples of smooth test pairings and strict
inequalities using the Sobolev bounds on the two balls separate them.
Different windings already separate the lifts with fixed incoming
representative.

Finally the critical representatives and the simple eigenlines
continue locally by the stationary inverse tests and the spectral
projections. Identify nearby chart origins by changing their end
constants with fixed cutoffs. The weighted equation and its first
derivative then vary continuously on small balls. On the tails this
follows by subtracting the stationary equation before applying the
weight and estimating the difference by the same first and second
variation bounds. Consequently each strict certificate persists,
including its interior positivity test when present. Local smooth
convergence together with uniform exponential bounds in the fixed
end neighborhoods implies convergence in these charts by cutting
off the tails first. Thus, whenever the compactness argument excludes
broken limits and changes of stratum, the isolated certified list
continues exhaustively.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ftorsion}]
Run the searches for finite perturbations in parallel. Require the
stationary list of Lemma~\ref{lem:monolattice}. With no reducible
one uses just the ordinary irreducible search of
Subsection~\ref{sec:fmorenon}, now with zero periods, including the
empty list case. Otherwise compute the finite degree range above,
certifying enough simple eigenvalues to give all its labels. First
compute $c_\pm$ using the reducibles and irreducibles alone. Then
\eqref{eq:fwindowgrades} tells how many eigenvalues of each sign to
isolate. The Dirac operator has infinitely many of both signs.
For example high frequency tests localized where a principal
symbol eigenvalue is positive or negative make the Rayleigh quotient
unbounded in the corresponding direction, and the resolvent is
compact. Use Lemma~\ref{lem:fray} to enlarge the spectral window
and require the additional finite simplicity tests.

For each ordered pair in the table choose the incoming harmonic lift.
Enumerate all possible outgoing lifts by Lemma~\ref{lem:harmtravel},
using the downstairs action range. Enlarge the box by a strict
margin throughout. Different lifts correspond exactly to the relative
classes, since the unit sphere in the infinite-dimensional spinor
space is simply connected and the remaining phase group is connected.
Use $\mathcal A$ from \eqref{eq:fmonotone} as the decreasing quantity.
For identical orbit labels its drop is zero even with different
lifts. For distinct labels the strict comparisons decide its sign.
Keep just the positive drops.

Construct the arrays of Lemma~\ref{lem:fgaps} using every stationary
level in the enlarged spectral window between the ends. Store
$(a,r,\phi)$, including the unit condition, with the slab bounds of
Lemma~\ref{lem:fray}. Impose $|q|\leq Q_*$, the equations,
\eqref{eq:fmonotone}, and \eqref{eq:fraytravel} also between samples
in different copies and with the prescribed endpoints for the travel
estimate. For an interior count impose $r\geq0$ throughout the array.
For a boundary count impose $r=0$. All these tests have open failure
sets. In particular, positive radius somewhere is imposed only at
the Newton stage of an interior count. The arrays for that count
must allow the entire line to approach the boundary.

We check that the covers of Proposition~\ref{prop:ftransfer} succeed
at fully admissible data. Each piece of an array has either $r>0$
everywhere or $r=0$ everywhere, by the radial equation. For a
boundary count every nonconstant piece has bar degree drop at least
one by regularity and translation. These drops add to one, so there
is a single piece. For an interior count the ordinary drop is one.
An interior piece starts at $o$ or $u$ and ends at $o$ or $s$,
by the radial equation at a nonzero limiting eigenvalue. It costs at
least one in ordinary degree. A run of $k$ boundary pieces from $X$
to $X'$ costs at least
\[
                         k+u(X)-u(X')
\]
in ordinary degree by \eqref{eq:blowindex}. Thus a run between two
interior pieces costs at least zero. A nonempty initial run before
an interior piece has type $u$ to $u$ and a terminal one has type
$s$ to $s$, each costing at least one. If any interior piece occurs
it is therefore the whole line. The only possible entirely boundary
line for this query has type $u$ to $s$ and total bar drop zero,
which is impossible. This excludes both breaking and loss of the
interior stratum in the entire array space.

Apply Lemma~\ref{lem:blowchart} with the appropriate equation in
each case. The preceding argument and Proposition~\ref{prop:ftransfer}
give finite separated regular lists at admissible data. To check
termination take finite approximations to such data in the perturbation
space of Subsection~\ref{sec:fmono}. Fix the strict bounds and spectral
window with slack at the limit. Lemmas~\ref{lem:fray}
and~\ref{lem:fjoint} give an array at the limiting datum from any
sequence of arrays at the approximants. For a subsequence with breaking we
can fix an intermediate critical label and the two markers on its
opposite sides. Their separation stays infinite in the limit.
An entirely boundary line also stays in the boundary by $r=0$.
Both possibilities were excluded above for an interior count, and
breaking was excluded for a boundary count. Otherwise the centered
fields converge in the corresponding chart of
Lemma~\ref{lem:blowchart}, where the continued solution is unique
and regular. Thus sufficiently close
finite approximants pass the searches.

Conversely, at any accepted datum, fully admissible data can be taken
arbitrarily close by the density argument of
Subsection~\ref{sec:fmono}. Keep the accepted $Q_*$ and $\delta_0$
by the strict margins in Lemma~\ref{lem:fray}.
Lemma~\ref{lem:fjoint} gives limiting arrays at the accepted datum.
If auxiliary bounds were enlarged, apply the original estimates to
the limiting pieces, summing the harmonic travel estimate and the
bound on the increase of $q$ across the chain. This gives a
presentation in the accepted array space. The covers force an
unbroken limit in the requested stratum. Local continuation and
chart convergence prove that the counts agree. This is why a test
on infinitely many eigenlines is unnecessary.

Sum the counts over the finite list of outgoing lifts modulo two.
Use the three displayed differentials, and compute kernels modulo
images by elimination. The degree range argument gives the specified
finite description of all three groups.
\end{proof}

\subsection{Integral coefficients}\label{sec:monosigns}

\begin{theorem}\label{thm:monosigns}
For a closed connected oriented three-manifold and any
$\operatorname{spin}^c$ structure, one can compute the check, hat
and bar monopole Floer groups over $\Z$, with their relative
gradings. In the torsion case the output includes the two-periodicity
rules on the tails.
\end{theorem}

\begin{proof}
We explain how to give the eight counts in
Subsection~\ref{sec:ftorsion} their integral signs. We use the
orientation sets of \cite[Chapter~20]{KMbook}. Two features matter
here. An orientation at a critical point is represented by a path
\emph{from} that point to a reference configuration. At a reducible
we need compatible orientations for two different operators.

For torsion structures use the normalized equations of
Subsection~\ref{sec:ftorsion}, also when $b_1=0$. In that case
there are no harmonic coordinates, and one may take the single
downstairs reducible of Subsection~\ref{sec:fmono}. For counts with
only irreducible ends and no reducibles use
Subsection~\ref{sec:fmorenon}. Each isolated line found there can
be normalized effectively. Its spinor norm has a positive lower
bound on both tails by convergence, and then on the remaining
compact interval by uniqueness and search. In all cases the Newton
tests give the actual line to arbitrary precision, with effective
tails. Use the chosen lifts at the two ends, making the limiting
phases agree by a cutoff gauge transformation and including its
time derivative in the temporal component.

\subsubsection*{The two determinants}
Use the operator $P_\gamma$ of \cite[(14.12)--(14.14), Section~20.4]{KMbook}
on the whole cylinder, in orders one and zero. Thus we linearize
the blown-up equations before imposing spatial Coulomb gauge, and
append the four-dimensional gauge-fixing row
$\mathbf d^{\tau,\dagger}_\gamma$. Along a reducible path use also
$P^\partial_\gamma$, the restriction to the boundary with the
normal equation omitted. There the splitting, in order, is
\[
 P_\gamma=N_\gamma\oplus P^\partial_\gamma,\qquad
 N_\gamma=\partial_t+\Lambda(t).
\]
For the tangential calculation one can put the invertible
$\partial_t+1$ in the vacant real summand. This gives both
calculations fixed Hilbert spaces, by sending a radial and angular
variation $(s,\eta)$ to $s\phi+\eta$, with
$\operatorname{Re}\langle\eta,\phi\rangle=0$.

Here are details on effectivity. In these coordinates the principal
part is $\partial_t$ plus the direct sum of the extended curl and
the reference Dirac operator. The other terms are bounded on $L^2$.
For example, the derivative of the moving radial projection differentiates
$\phi$, and in the differentiated Rayleigh quotient the spatial
Dirac operator can be moved onto $\phi$. The estimates for the
moment derivatives and for $W$ in Lemma~\ref{lem:blowchart} apply
also before taking the Coulomb slice, by the scalar gauge solve.
They bound the errors on replacing the line by smooth approximants
stationary on the ends, in operator norm $H^1\to L^2$. The same
conclusion for the gauge row follows from its formula in
\cite[Section~14.4]{KMbook}, which adds only multiplication and
slice pairings to the divergence. Thus we can use a certified small
error in an inverse test.

At a nondegenerate critical point the extended Hessian $A$ is
hyperbolic by \cite[Lemmas~12.4.2--12.4.3 and Section~14.4]{KMbook}. To apply
Proposition~\ref{prop:fcylinder} one need not diagonalize its gauge
block. Write $A=B+K$ with $B$ the fixed self-adjoint principal
model and $K$ bounded. For $|\xi|>2\norm K+1$ use the Neumann
series about $i\xi+B$. On the remaining compact interval certify
inverses of $i\xi+A$ by factoring on the right by $B+i$.
The error from the identity is compact with effective finite-rank
approximations by the spectral truncation of $(B+i)^{-1}$.
A finite cover gives a uniform bound for the inverse into $H^1(Y)$
and for $|\xi|$ times the inverse on $L^2(Y)$. This applies also
to adjoints and supplies precisely the end estimates used in that
proposition.

Use $P_\gamma$ on interior lines and $P^\partial_\gamma$ on
boundary lines. In each count the operator so obtained is surjective
with one-dimensional kernel, by the slice comparison of
Lemma~\ref{lem:blowchart} and the gauge-fixing isomorphism of
\cite[Propositions~14.3.2, 14.4.3 and Section~20.4]{KMbook}. Equivalently the index is
one, the kernel modulo gauge is the space computed in the regular
chart, and elliptic regularity and the end gaps identify the
decaying kernels at the different orders. Orient this kernel by
translation $\gamma(t)\mapsto\gamma(t+s)$. We can recognize its
positive direction without solving for the infinitesimal gauge
correction. Project the spatial velocity orthogonally off the
infinitesimal spatial gauge directions on each slice and pair with
it, using a nonnegative smooth time cutoff. The projection uses
the scalar normal equation for the infinitesimal action on the
blow-up. Its kernel is zero since $\phi$ is a unit spinor.
A finite cover of the support of the cutoff by scalar inverse
certificates gives a uniform bound for this calculation.
Some compact interval gives a strictly positive pairing with the
velocity, since the projected path is nonconstant. The row kills
infinitesimal gauge changes and takes the same positive value on
the gauge-fixed translation vector. This works even on a line
projecting to a single downstairs point.

\subsubsection*{Composition}
We record why the linear gluing calculation of
Subsection~\ref{sec:fsign} gives the composition law in
\cite[(20.8)]{KMbook}. Use even-dimensional spaces of stabilizing
columns, and keep the two sets of kernel rows in path order.
In the determinant chart given by a column space $J$ the factors
are $\det P^{-1}J$ and $(\det J)^*$. With the exact sequence
convention of \cite[Section~20.2]{KMbook}, put kernel vectors before
lifts of image vectors, and cokernel representatives before image
vectors in $J$. In a direct sum, reordering these bases contributes
\[
 (-1)^{\dim(J_1\cap\im P_1)\,\ind P_2}
       =(-1)^{\dim\coker P_1\,\ind P_2},
\]
as in \cite[(20.3)]{KMbook}. One can always pad the columns in
the image and use common even enlargements on overlaps.

First cut off the tails to the stationary models, transporting the
orientations. The homotopy in \cite[(20.8)]{KMbook} changes the
separated boundary conditions to equality of the traces. At the
seam, in the notation of that construction, all the boundary
kernels are graphs from $H^+\oplus H^-$ to $H^-\oplus H^+$.
The latter is the space of traces of decaying homogeneous solutions
on the left and right half-lines. Thus the problem on those two
half-lines with this seam condition is invertible throughout the
homotopy. Indeed solve the inhomogeneous equations by restriction
of whole-line solutions, then correct the boundary values by
decaying solutions, using the graph description. The trace and
extension bounds of \cite[Section~17.3]{KMbook} are uniform on
this compact homotopy. This argument includes the scalar gauge
conditions at the two ends, which by themselves are not
complementary projections.

Insert long stationary collars. Patch the last inverse near the
seam with the augmented whole-line inverses on the two cores by a
squared partition of unity, keeping the columns and rows in their
cores. Both errors are $O(L^{-1})$ on collars of length $L$,
as in Proposition~\ref{prop:fcylinder}. Hence the ordered rows
trivialize the stabilized kernels throughout the matching homotopy.
The same argument with one cut identifies a truncated operator
with the whole-line determinant using the invertible end problems
of \cite[Section~20.4]{KMbook}. At equality of traces one obtains
the concatenated operator with precisely the rows of
Subsection~\ref{sec:fsign}. This proves the comparison. It also
works with the normal summand removed. In the computation the
rotation estimate there, or a search for a collar satisfying that
estimate, suffices. No boundary spectral projection in this
comparison has to be constructed.

\subsubsection*{References and changes of lift}
Fix a reducible reference $a_0=(B_0,0,\phi_0)$ with zero
perturbation and positive Dirac Rayleigh quotient. Such smooth
data can be found by the high frequency test used in
Subsection~\ref{sec:ftorsion}. For each generator $x$ choose a
path from its fixed lift to $a_0$, interpolating the perturbations
as well. For reducible $x$ stay in the boundary. Paths can be
chosen stationary off a compact interval by affine interpolation
and normalized arcs through an auxiliary unit spinor. Choose
either determinant orientation on an irreducible reference path.
On a reducible one first orient the tangential determinant
arbitrarily. Prepend the canonical orientation of the invertible
normal operator if $x$ is stable. If $x$ is unstable, prepend the
orientation of its kernel by a \emph{negative} solution of
$u'+\Lambda u=0$. This is exactly
\cite[Definition~20.6.3]{KMbook}. The choices are effective by
the augmented inverse tests, including the test of the sign of
the scalar solution on a compact interval.

We describe a minor technical point about the auxiliary end.
The convention of \cite[(20.6)]{KMbook} puts zero modes on the
negative side. We must avoid an unknown nullity at $a_0$.
The splitting in the proof of \cite[Lemma~20.3.3]{KMbook}
separates the radial line, the constant phase and scalar pair,
the exact form and mean-zero scalar pair, the co-closed forms
and the complex orthogonal complement of $\phi_0$. Use the positive radial
coefficient, the two fixed invertible gauge blocks there, and
$*d-\Pi_{\rm harm}$ on co-closed forms. On the last block use
the compression of $D_{B_0}$ with a scalar shift chosen in a
certified gap. To compute the compression before shifting, adjoin
a scalar operator on $\C\phi_0$. The resulting operator differs
from $D_{B_0}$ by a computable finite-rank term. Interpolate to
these models on a final collar.

To compare with the convention in the book, first deform to
the split boundary problems as in the proof of that lemma.
In \cite[(12.19)]{KMbook} the quotient block on co-closed forms
and the complex complement is triangular at zero perturbation.
Scaling the off-diagonal entry to zero preserves the small cut.
On harmonic forms move the small negative eigenvalue to $-1$,
removing the shift on the other real modes without a crossing.
On $(\C\phi_0)^\perp$ the original shifted diagonal is the
compression of $D_{B_0}-\Lambda_0-\epsilon$, with $\Lambda_0$
the Rayleigh quotient of $\phi_0$. Thus the remaining change of
cut is complex linear. Joining the two
cuts gives a cylinder with its complex orientation, even if
eigenvalues are crossed. Appending this same cylinder to every
reference identifies the two systems of orientations. Its reverse
cancels it under composition, by complex orientation and contraction
of the retraced path. This proves the assertion without finding
the small cut. In making this comparison one may use the finite
interval problems first and then attach the stationary ends, as
in the preceding paragraph.

For a line from $x$ to $h y$, with $h$ a lattice gauge
transformation, append the $h$-translate of the reference for
$y$, then a reducible path from $h a_0$ to $a_0$ with zero
perturbation. Orient the latter with the splitting just given.
The real blocks are constant invertible models and the remaining
block is complex linear, using projected differentiation along
the complex complements. Its orientation is computed by using
complex columns and rows, in real pairs. The real constant phase
coordinate is identified by $i\phi(t)$. This is the canonical
identification for a change of lift by
\cite[Lemma~20.3.3 and Proposition~20.3.4]{KMbook}. In particular
one must include this last identification even when only the
untwisted groups are wanted.

Compare the resulting orientation with the one chosen for $x$.
The lifted paths now have the same endpoints and are homotopic
relative to them, since the connection space is affine and the
unit spinor sphere is simply connected. After the fixed-coordinate
identification above we can use straight interpolation of the
operators with the prescribed ends. The differences are relatively
compact by Proposition~\ref{prop:fcylinder}, so the interpolation
is homotopic to the one induced by the paths. For the boundary
calculation use the padded operators. The sign is positive exactly
when the orientations agree, by \cite[(20.16)--(20.17)]{KMbook}.

For a barred count do this entire comparison on the tangential
determinants. By \cite[Lemma~20.6.4 and (22.5)--(22.6)]{KMbook}
this includes the minus sign for $u\to u$ in parametrized
dimension one. For $u\to s$ it uses the outward normal before
translation, and for $s\to u$ it removes the normal obstruction.
No further changes of sign are made in the entries. The
orientations persist under the local continuations used in the
termination proofs, since the reference paths and augmentations
continue and the translation pairing stays positive.

Sum over lifts with these signs and use \eqref{eq:monsigned}.
Changing the initial choices only changes generator signs. The
same finite ranges suffice since the coupled Morse shift of \cite[Lemma~33.3.9]{KMbook} is triangular
with diagonal units over $\Z$. Take Smith normal forms, expressing
the incoming columns in an integral basis of the outgoing kernel
in each degree. This retains torsion and proves the theorem.
\end{proof}

\subsection{The Pin(2)-equivariant theory}\label{sec:pinlin}

Write $G=\operatorname{Pin}(2)=S^1\cup jS^1\subset\mathbb H$,
where $j^2=-1$ and $ji=-ij$. We use coefficients
$\mathbb F=\mathbb F_2$ and put
\[
 \mathcal R=\mathbb F[Q,V]/(Q^3),\qquad |Q|=-1,\quad |V|=-4.
\]
As before we give the homogeneous groups and take direct sums.
References to the chapters of \cite{LinMB} use the numbering of
\textup{arXiv:1404.4561v2}.

\begin{theorem}\label{thm:pinlin}
Given a triangulation of a closed connected oriented three-manifold
$Y$ and a self-conjugate $\operatorname{spin}^c$ structure
$\mathfrak s$, one can compute Lin's groups
$\check{\mathrm{HS}}_*$, $\widehat{\mathrm{HS}}_*$ and
$\overline{\mathrm{HS}}_*$ as relatively $\Z$-graded vector spaces
over $\mathbb F$. The output consists of a finite table and
four-periodicity and vanishing rules.
\end{theorem}

The point of the proof is to reduce the Morse--Bott complex to
counts with finitely many incidence conditions. Replacing each
critical manifold by its homology and keeping only the maps of
single trajectories would in general miss higher differentials.
For rational homology spheres a shorter algorithm, giving also the
$\mathcal R$-action and absolute gradings, is given in
Subsection~\ref{sec:pinspec}.

\subsubsection*{Critical manifolds and gradings}
In twist coordinates relative to a spin structure the condition
is $2t=0$. Find a spin lift by solving the Bockstein equation
$\beta z=t$ for $z\in H^1(Y;\Z/2)$. Indeed changing spin lifts
by signs twists the complex spinors by the corresponding flat
line, and $\im\beta=\ker 2$. With the resulting spin connection
as origin, $j$ acts by negation on forms and by the quaternionic
structure on spinors. It conjugates $T_\ell$ to $T_{-\ell}$.
After division by the circle and the lattice the involution on
the blow-up is free. Indeed even after multiplication by a gauge
function the antilinear transformation squares to $-1$ on spinors.

Use exact invariant cylinder functions as in
\cite[Chapter~4, Sections~2--3]{LinMB}. In the moment list of
Subsection~\ref{sec:fmorenon} pair each spinor test with its
quaternionic transform at $-\alpha$. This gives the quaternionic
moments of \cite[Chapter~4, Definition~2.1]{LinMB}, up to the
choice of complex coordinates on $\mathbb H$. Average the test
functions first over the circle and then over the two cosets.
The support, approximation and subtraction at zero spinor in
Subsection~\ref{sec:fmono} are preserved by these operations,
using balls in $\R^n\times\mathbb H^m$ and the whole torus.
Thus the weighted space there is large in the equivariant sense.
In particular \cite[Chapter~4, Proposition~2.4 and
Theorem~2.6]{LinMB} apply in the small open ball. They give
Morse--Bott critical manifolds and regularity of the trajectory
spaces, including transversality of successive endpoint evaluations
as in \cite[Chapter~2, Definition~3.14]{LinMB}.

Require the downstairs stationary tests, separating the values
only for distinct $G$-orbits. The fixed connections are precisely
the spin connections, represented by the half-lattice points
modulo the lattice with zero coexact part. They are automatically
critical by invariance. Include these explicitly and certify
disjoint pairs for the remaining orbits. Invariant moments separate
distinct compact orbits, so the same first variation argument
separates their critical values. Require invertible spinor blocks at
reducibles. In a finite spectral window require complex rank two
at a fixed connection and rank one elsewhere for each isolated
cluster. At a fixed connection the symmetry on the chosen lift
is $j$ followed by a known lattice translation. It squares to $-1$.
Consequently a rank two cluster is a single quaternionic eigenline.
Frames are effective by Subsection~\ref{sec:flinear}, adjoining
the quaternionic partner to the first vector.

A critical manifold together with its translate will be denoted
by $\widetilde X$, and its quotient by the involution by $X$.
An isolated pair gives a point $X$. At a spin connection we get
\[
             \widetilde X=\mathbb{CP}^1=S^2,\qquad
             X=\mathbb{RP}^2,
\]
since the quaternionic structure induces the antipodal map.
These identifications and their local lifts are effective, for
example by the traceless part of the Hermitian line projector.

Write $g(X)$ for the ordinary degree of a point of $X$. For
irreducibles use $\mu$ as in \eqref{eq:fwindowgrades}. For an
eigenspace of complex dimension $k$ at $R$, let $m$ count with
complex multiplicity the eigenvalues strictly between its
eigenvalue $\lambda$ and zero. Then
\begin{equation}\label{eq:pinlevel}
 g(X)=
 \begin{cases}
 \mu(R)+2m&\lambda>0,\\
 \mu(R)+1-2(m+k)&\lambda<0.
 \end{cases}
\end{equation}
To see this, in the endpoint calculation of
Lemma~\ref{lem:blowchart} put the tangent zero modes on the
positive side to compute the degree of a point. With this
convention a free incoming end adds $\dim X$ and a free outgoing
end adds zero to the index relative to these cuts. By $\dot r=-qr$, positive eigenvalues
give stable ends and negative eigenvalues unstable ends. At a negative
eigenvalue the extra $k-1$ complex tangent directions and the
phase line all cross downwards in the deformation to $H_R$.
This gives \eqref{eq:pinlevel}, in agreement with
\cite[Chapter~2, Lemma~3.16 and Chapter~3, Section~2]{LinMB}.
The degrees agree on conjugate points, as is also seen by using
a spin connection as reference. Put $\bar g(X)=g(X)-u(X)$,
where $u$ is one at an unstable reducible and zero otherwise.
A chain of dimension $a$ has degree $g(X)+a$, or $\bar g(X)+a$
in bar.

\subsubsection*{Reducing the local chain complexes}
Use Lin's transverse $\delta$-chains, with boundary denoted by
$b$. Briefly, these are maps of compact stratified spaces with
the local data specified in \cite[Chapter~3, Section~1]{LinMB}.
One adds by disjoint union and takes the sum of codimension one
faces for the boundary. A chain is small if its image lies in
the image of a transverse chain of smaller dimension. Chains
which are small with small boundary are set equal to zero.
Transverse fiber products are again such chains and satisfy the
boundary formula. We use these results also for compactified
trajectory spaces, with both endpoint maps.

It is convenient to do the fiber products on the quotients $X$.
Here is the comparison with the invariant subcomplex in
\cite[Chapter~4, Definition~3.3]{LinMB}. Divide the union of the
trajectory spaces for conjugate data by the simultaneous involution,
including all relative classes. A lift of one endpoint determines
a lift of the entire trajectory, also on every broken stratum.
Thus these quotients have the same local chain data, inherited
in covering charts. In particular no two distinct incident
faces at a broken trajectory are identified. A coface specifies
which breaks are retained and the types of the pieces, with
relative classes determined by concatenation. Distinct breaks
have distinct ordered labels, preserved by the involution. Thus
the two intermediate faces at a codimension two incidence remain
distinct. Pulling a chain back by
$\widetilde X\to X$ gives an invariant chain. This commutes with
boundary and with the trajectory operations by the unique lifting
just described, and smallness witnesses pull back as well. On
local homology it is the identification
\[
        H_*(X;\mathbb F)\longrightarrow
        H_*(C_*(\widetilde X)^{j},b)
\]
of \cite[Chapter~4, Lemma~3.1]{LinMB}. Indeed it suffices to
subdivide the projective subspaces representing the local homology
basis transversely into evenly covered sets by the prism argument in
\cite[Chapter~3, Proposition~1.12]{LinMB}. The lifted prism is
invariant, and on each small piece the map is the sum of the
two lifts. This also explains why one counts each orbit just once
in a zero-dimensional product. The filtration argument below
then gives the comparison for the Floer complexes.

On a point keep its unique generator. On $X=\mathbb{RP}^2$
keep generators $e_i$ for $0\leq i\leq2$. Choose projective
subspaces $E_i,D_{2-i}$ of the indicated dimensions in general
position. Send $e_i$ by $I$ to $E_i$, and let $P$ on an
$i$-chain count intersections with $D_{2-i}$ modulo two as
coefficient of $e_i$, with $P=0$ in other dimensions.
Then $bI=Pb=0$, by the parity of the boundary of a
one-dimensional $\delta$-chain, and $PI=1$. We need a geometric
operator $H$ of degree one with
\begin{equation}\label{eq:pinhomotopy}
                    bH+Hb=1+IP .
\end{equation}
On a point take $H=0$ and use the fact that positive-dimensional
chains there are negligible.

For the projective plane choose a compact smooth three-manifold
$W$ with a smooth map $(f_-,f_+):W\to X\times X$ restricting on
the boundary to the disjoint union of the maps
\[
 \Delta_X,\qquad D_{2-i}\times E_i\quad(0\leq i\leq2),\qquad
           \mathbb{RP}^2\longrightarrow\{(p,q)\}.
\]
The last map is constant at a general pair. To verify existence,
recall that a closed surface mapping to a connected finite complex
$B$ bounds over $B$ if
its mod two fundamental class maps to zero and its Euler
characteristic is even. Indeed in the skeletal spectral sequence
for unoriented bordism the only terms of total degree two are
$H_2(B;\mathbb F)$ and $\Omega^O_2(*)=\mathbb F$, since
$\Omega^O_1(*)=0$. The edge map to the former is the fundamental
class and the latter splits off by the map to a point, detected
by Euler characteristic. The diagonal class equals the sum of
the three product classes by the intersection pairing. The
diagonal has odd Euler characteristic, while the three products
together have even Euler characteristic. The constant component
makes the total even. Smooth approximation
relative to a collar gives the required smooth map.

These auxiliary data can be found once for all. Enumerate closed
smooth algebraic three-manifolds as in Section~\ref{sec:fstart},
cut by a regular polynomial level and retain one side. Test for a
diffeomorphism of the boundary with the prescribed disjoint union
by projecting polynomial maps to tubular neighborhoods of fixed
algebraic models of the surfaces. Invertible derivative and
bijectivity are semialgebraic tests. Approximate a map to $X\times X$
in the same way, requiring its boundary values to be sufficiently
close to the desired ones to interpolate in a tube. Correct them
exactly by a cutoff on a small collar, obtained from the normalized
gradient of the cutting function. For existence apply the closed
model construction to the double of a bordism, approximate a
defining function for its separating surface in $C^1$, and then
approximate the boundary identification and a smooth extension.
Small changes of the level surface are absorbed by the collar.
After this search use small independent rotations of the
subspaces and motions of the constant values, extending them
in the collar. For interior variations use rational polynomial
maps multiplied by cutoffs and project back to $X\times X$.
Work in the space of variations flat at the boundary. Cutoffs
on shrinking boundary collars give density in this space, which
allows arbitrary bumps at every interior point.

Set $H\sigma$ equal to the fiber product of $\sigma$ with $f_-$,
mapped out by $f_+$. The diagonal face gives $\sigma$.
A product face gives $(\sigma\cap D_{2-i})\times E_i$. If the
intersection is positive dimensional this product is negligible.
Its image lies in $E_i$, and for a one-dimensional intersection the boundary
copies of $E_i$ cancel in pairs. For higher dimensions the boundary
is already small. The constant face is negligible by the same
dimension argument, since it has a whole surface as a factor.
This proves \eqref{eq:pinhomotopy} with the indicated boundary
components as actual faces.

\subsubsection*{The finite differential}
Write Lin's differential as $b+T$. In the matrices of
Subsection~\ref{sec:ftorsion}, reduced modulo two, replace every
entry counting trajectories by the correspondence of compactified
nonconstant unparametrized trajectories, using both evaluations.
In a barred entry use the reducible space. Products in the matrices
are fiber products over the intermediate critical manifold, with
no auxiliary condition there. This gives $T$, including the two-step
terms. In particular
\[
                    bT+Tb=T^2
\]
by \cite[Chapter~3, Lemma~2.3 and Proposition~2.4]{LinMB}.
The proof pairs faces with the same broken data. Since all these
identifications commute with the involution, the identity holds
on the quotients. The same argument applies with transverse
conditions already imposed at the incoming end.

Order the labels by the downstairs critical value and, over a
reducible, by eigenvalue. Each nonconstant trajectory strictly
decreases this lexicographic order. Indeed equality downstairs
forces the connection to be constant and the normalized Dirac
flow strictly decreases its Rayleigh quotient. Use a separate
copy of the auxiliary data at each quotient label. The required
formula on the finite generators in any one degree is
\begin{equation}\label{eq:pintransfer}
       Z=\sum_{l\geq0}(HT)^l I,\qquad d=PTZ .
\end{equation}
Thus for a coefficient of $d$ start on $E_i$, follow one or
more terms of $T$, insert $W$ between consecutive terms, and
end on the complementary projective subspace for the output.
Use the point itself for either condition at a point. The
coefficient counts the resulting zero-dimensional products.
To enumerate them, start with local dimension $a=i$. A trajectory
factor from $X$ to $X'$ changes $a$ by $g(X)-g(X')-1$, using
$\bar g$ in place of $g$ for a barred factor. Apply this rule
to each factor of a two-step term. Each insertion of $W$ adds
one. Discard strings requiring an insertion at a point, where
$H=0$. The final dimension must equal the index of the output
generator $e_j$, namely $j$.

We specify the chain and transversality details of this formula.
Include as tests on an input chain all the possible subsequent
strings of correspondences, with any of their faces and with
or without a terminal intersection test. A string means its fiber
product with the incoming evaluation, before imposing the input.
Include ordinary broken products as well. These give countably
many tests. To see simultaneous transversality, at a diagonal face
join the two adjacent strings of trajectories and use the
regularity in Definition~3.14 cited above. At a product
face the two incidence conditions vary independently. The
projective subspaces can be moved by rotations, and $p,q$ vary
independently. At an interior point of $W$ the pair of values
can be varied arbitrarily by a bump. No label is visited twice
along a decreasing string. Thus on each stratum the required
transversality follows by ordinary parametric transversality,
first on the faces and then in the interiors. One can use a
countable exhaustion by compact sets in the open strata. For the smooth extensions in the local
thickenings of \cite[Chapter~3, Definitions~1.6--1.7]{LinMB},
transversality on the embedded open strata gives transversality
on a neighborhood of each such pair of strata by openness. Include also the
conditions $D_r\pitchfork E_i$ for all $r,i$.

More precisely, at each label let $A$ be the local chain complex
with tests for all strings starting with a trajectory. Let $B$
require in addition the $D$ tests and tests starting with $W$,
including $W$ alone, $W$ followed by an $A$-test, and all their
faces. In both cases use the corresponding tests also for smallness
witnesses. There is a forgetful chain map $J:B\to A$. With $K$
the space on the $e_i$, the maps have domains
\[
 I:K\to A,\qquad T:A\to B,\qquad H:B\to A,\qquad P:B\to K,
\]
where we take sums over labels. The intersection calculation
$PI=1$ above uses only the $D$ tests on the $E_i$. It takes
place before forgetting those tests. Forgetting extra tests
induces an isomorphism on local homology, and so does $I$, by
\cite[Chapter~3, Propositions~1.12 and~1.17]{LinMB}.

Indeed prefixing an output test by the correspondence gives an
input test. A smallness witness gives a witness of the same dimension
deficit by fiber product. For the boundary use the boundary formula
and the tests for the faces, as in \cite[Chapter~3, Lemma~2.3]{LinMB}.
In this notation the identities, with domains made explicit, are
\[
            bH+Hb=J+IP,\qquad bT+Tb=TJT .
\]
For the second identity the proof by paired faces works with
the extra outgoing tests because every term starts with a
trajectory. In the first, the smaller witnesses for the discarded
products are the output subspaces or constant points, transverse
to the subsequent strings. Thus $H$ is never required to act
twice in succession at one label.

For a fixed total degree $n$, only local dimensions
$0\leq a\leq\dim X+1\leq3$ occur, by
\cite[Chapter~3, Remark~1.11]{LinMB}. Equation~\eqref{eq:pinlevel}
therefore leaves finitely many labels. Along $HT$ the total degree
returns to $n$. Inside a two-step term of $T$ the ordinary degree
including chain dimension is $n$ or $n-1$, by the drops in
Subsection~\ref{sec:ftorsion}. Thus the sums terminate. In
particular we can drop a term of excessive local dimension before
any further fiber products. In a rigid product the same conclusion
follows by dimension. A remaining string imposing more conditions
than the dimension of its incoming manifold is empty by
transversality. Explicitly, if a chain entering $X$ has dimension
$a>\dim X$ and the total dimension is zero, the remaining
product before matching at $X$ has dimension $\dim X-a<0$.

For clarity, $Z=I+HTZ$ gives, in characteristic two,
\[
       (b+JT)Z=I d+HT(b+JT)Z .
\]
Expansion in decreasing order gives $(b+JT)Z=Zd$. The leading
term $I$ is injective, so $d^2=0$. On each filtration quotient
$Z$ induces the local homology isomorphism by
\cite[Chapter~3, Proposition~1.12]{LinMB}. The same is true
after lifting to the invariant complex by the local comparison
above. To prove the quasi-isomorphism, in the mapping cone
remove the largest label of a cycle by a boundary and proceed
downwards. Only the labels in two neighboring degrees of the
cone are needed, a finite set. This argument also justifies
enlarging the transverse families. In particular we do not need
a triangulation of any compactified moduli space.

\subsubsection*{Matching the limiting points}
We explain the effective compactness test for a coefficient of
\eqref{eq:pintransfer}. Apply Lemmas~\ref{lem:harmtravel}
and~\ref{lem:fray} to each trajectory factor with the indicated
external labels. In the latter lemma replace a simple eigenline
by its full eigenspace. Indeed the bound on $\phi^\perp$ uses
only the gap to the complementary spectrum. The estimate
$|\mathcal A-\mathcal A_i|\leq C(v^{1/2}+w^2)$ holds uniformly
near the whole stationary sphere with value $\mathcal A_i$.
All the other slab and spectral estimates are unchanged. In
particular one can require just the finite rank tests above in
the enlarged window. The function $\mathcal A$ separates
stationary labels modulo the involution, but its value does not
specify a point of a sphere.

In the fixed Coulomb lift put $z=(a,r,\phi)$ with the product
$L^2$ norm. There is a computable constant $C$ such that
\begin{equation}\label{eq:pintravel}
       \norm{z(t)-z(s)}_2
          \leq C\sqrt{\mathcal A(s)-\mathcal A(t)}
                         \qquad(s<t).
\end{equation}
In fact put $D=v^{1/2}+w^2$. We have
$\norm{\dot z}_2\leq C\sqrt D$, $-d\mathcal A\geq cD\,dt$,
and $D$ is bounded below away from the critical neighborhoods
by compact exclusion. In a critical neighborhood
$D\geq c|\mathcal A-\mathcal A_i|$. Hence the length is bounded
by a constant times
\[
 \int_{\mathcal A(t)}^{\mathcal A(s)}
              \left(1+\sum_i |x-\mathcal A_i|^{-1/2}\right)\,dx .
\]
One can first truncate the integrand at the singular levels and
use monotone convergence, since a nonconstant line spends zero
time at each such level. The action range is bounded, proving
\eqref{eq:pintravel}. The constants persist for nearby data by
the proof of Lemma~\ref{lem:fray}, using spectral projections
of constant rank. In particular an end converges to a single
point, and the exponential estimate for the remaining drop gives
effective exponential tails about that point by interpolation.
Trapping here uses neighborhoods of the full stationary set at
the limiting level.

For each factor take the arrays of Lemma~\ref{lem:fgaps}, with
all the conditions of Subsection~\ref{sec:ftorsion}. In addition
record its two limiting points, with phases in the lift, and
impose \eqref{eq:pintravel} between ordered samples in different
copies and with these endpoints. All these inequalities are
closed with open failure tests. For successive infinite gaps,
the adjacent limiting values agree by the tiling argument,
so \eqref{eq:pintravel} forces agreement of the actual points.
The same argument gives the prescribed outer evaluations.
Only equality of the scalars $\mathcal A$ at a break is used
before applying \eqref{eq:pintravel}.
On the product of the arrays impose the matching, subspace and
$W$ conditions as closed equalities on the quotients, including
the boundary of $W$. For the individual lifts it suffices to fix
the incoming harmonic representative, enumerate outgoing lifts
in the travel box, and retain both members of a conjugate pair.
For a projective line store unit spinors in its Hopf bundle. In a local chart
the incoming phase fixes the representative as in
Lemma~\ref{lem:blowchart}.
Identify the two representatives of a trajectory under $j$,
resetting the incoming lift. There is no extra factor of two
at a match, since the lift of the second trajectory is fixed
by the first endpoint there. Equivalently work throughout in
local covering charts for each quotient trajectory. Distinct
solutions are separated by finite observations after all these
finite identifications.

\subsubsection*{Regularity and exclusion of breaks}
For a trajectory from $X$ to $Y'$ the dimension before dividing
by translation is
\[
             g(X)-g(Y')+\dim X
\]
for the interior problem, and the same formula with $\bar g$
for the boundary problem, by \cite[Chapter~2, Proposition~3.12
and Section~4]{LinMB}. Take the charts of
Lemma~\ref{lem:blowchart}, allowing both endpoints to move in
local charts of their critical manifolds. Choose local smooth
unit representatives and retain the free outgoing phase. Add
the two changes of limiting vectors with cutoffs on the ends.
The residual and its derivatives are in the weighted target
since the limiting vectors solve the stationary equation for
all values of the parameters. Their derivatives give finite
columns. The only new zero modes in the quotient are tangent
to the projective line. Indeed, in the triangular matrix of
Lemma~\ref{lem:blowchart} the other diagonal blocks are invertible,
and the angular block has this kernel with an invertible
orthogonal complement. The weight shifts its zeros to opposite
sides. The fixed-end index loses $\dim Y'$ relative to the
positive cuts in \eqref{eq:pinlevel}, and the two sets of
columns restore $\dim X+\dim Y'$. The kernel comparison there
applies after subtracting the limiting tangent vectors. The
new inhomogeneous terms decay exponentially, and on a zero
mode one integrates from its prescribed limit. More explicitly,
after projection to the constant end splitting the error on a
bounded variation is exponentially small. Integrating the
center component gives a constant plus an exponentially small
remainder, and the hyperbolic components have the estimates
used in that lemma. This identifies the kernels and their
evaluation maps with the free-end problem of
\cite[Chapter~2, Section~3]{LinMB}.

Take the product of these charts and add one row
\eqref{eq:ftime} per line, the incidence variables and the
matching equations in local coordinates. Each matching subtracts
the dimension of the common manifold. The preceding index
calculation makes the problem square for an entry of $d$.
At transverse data its linearization is surjective by first
solving the individual rows for the equations and then using
their kernels for the evaluation constraints and translations.
The inverse and nonlinear tests of Lemma~\ref{lem:blowchart}
work for this finite product with the additional rows and
columns. The variables on $W$ are restricted to the interior
for Newton's method.

We check that at regular data the compact arrays have no
additional points. Replacing a boundary factor by $k$ successive
boundary pieces lowers dimension by $k-1$, since the intermediate
dimensions cancel. For an interior factor replaced by $h$ interior
pieces and runs of boundary pieces, each run of length $k$ from
$A$ to $B$ contributes the loss
\[
                  k+u(A)-u(B)
\]
in addition to $h-1$. This follows by summing the barred
indices in the run and subtracting one translation per piece.
A run between interior pieces has type $s\to u$ and thus costs
$k-1$. Initial and final runs when $h>0$ cost $k$ each, by the
sign of the radial equation. Hence there is a strict loss in
every genuine breaking, including two adjacent interior pieces.
If $h=0$ the only possibility is $u\to s$, with total loss
$-1+k+1=k$. Each boundary face of $W$ costs one further
dimension. All these products are transverse by the choices
above, including the matched products at a diagonal face.
At a reducible $u\to s$ trajectory the additional normal kernel
in the full problem has zero endpoint differentials, by the
radial splitting. Thus restricting the evaluations to the reducible
stratum preserves their transversality, also in iterated products.
Negative-dimensional products are empty. This calculation is
made separately on the factors of a two-step term, whose
prescribed match is already part of the original dimension.

Now run the finite cover and separation searches of
Proposition~\ref{prop:ftransfer} on these compact products.
A recognition open requires the full drop on a core of each
factor up to less than a critical gap, strict positivity of the
radius at some time on every interior factor, and interior
auxiliary parameters. The endpoint and weighted estimates just
proved give convergence in the product charts. Thus at generic
data every required list is finite, regular and exhaustive.
Dovetail over finite invariant perturbations and the auxiliary
smooth data above. For finite approximants converging to good
data, Lemma~\ref{lem:fjoint} and \eqref{eq:pintravel} give
limiting arrays with matching endpoints. No broken factor,
change of stratum or auxiliary boundary face is possible there.
Consequently the lists continue exhaustively to close finite
approximants. Conversely the same compactness at accepted data
identifies the lists with those at nearby fully regular choices.
In this direction apply the estimates with the accepted bounds
to the limiting pieces, as in Subsection~\ref{sec:ftorsion}.
For \eqref{eq:pintravel} add the length integrals on adjacent
action intervals before taking the square-root bound.
This proves that one need never certify regularity of all the
higher-dimensional correspondences.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:pinlin}]
It remains to bound the degrees needed. In the bar theory $V$
is an isomorphism. Here is a useful deduction from the Gysin
sequence \cite[Chapter~4, Proposition~3.10]{LinMB},
\cite[pp.~321--322, 324]{LinQ}. Write $S=\overline{\mathrm{HS}}_*$
and $M=\overline{\mathrm{HM}}_*(Y,\mathfrak s;\mathbb F)$.
The exact sequence repeats
\[
       S\xrightarrow{Q}S\xrightarrow{\iota}M
                     \xrightarrow{\pi}S\xrightarrow{Q}S ,
\]
with $V$ acting by $U^2$ on $M$, an isomorphism by
Subsection~\ref{sec:ftorsion} and \cite[p.~683]{KMbook},
also for a zero-dimensional flat torus. If $Vx=0$ then $\iota x=0$,
so $x=Qy$ and $Vy=\pi z$. Subtract $\pi U^{-2}z$ from $y$.
Thus $\ker V=Q\ker V=0$ by $Q^3=0$. Now
$\pi U^{-2}\iota x=0$ by injectivity of $V$, so $x$ is in
$VS+QS$. Iterating gives $S=VS$. These arguments take place
in individual degrees and apply equally to the graded pieces
of the completions.

Let $a_-,a_+$ be the extremes of the irreducible degrees and
the degrees of the first stable and first unstable labels over
each reducible, enlarged by three in each direction. Check
vanishes below $a_-$ and hat above $a_+$. The exact sequence
\cite[Chapter~4, Proposition~3.9]{LinMB} gives check in degree
$n>a_+$ from bar in degree $n$, and hat in degree $n<a_-$
from bar in degree $n-1$. Compute check and hat on the intervening
interval and bar in four consecutive degrees starting at $a_-$.
For example it suffices to list the labels with
$a_--6\leq g(X)\leq a_++8$, allowing for neighboring degrees,
the local dimension and the unstable shift. Compute
\eqref{eq:pintransfer} and take homology over $\mathbb F$.
For a pair of distinct conjugate structures, Lin's additional
summand is the ordinary group of either member over $\mathbb F$,
by \cite[Chapter~4, Section~3]{LinMB}. Thus these summands can
also be included.
\end{proof}

\section{The Floer spectrum and monopole Floer modules}\label{sec:fconley}

We give a second algorithm for rational homology spheres. It uses
spectral approximation of the unperturbed equations. The two searches
in the proof have different purposes. The first certifies one spectral
window by a test valid for every larger window. The second finds
polynomial inequalities defining an index pair, with the flow transverse
to the entrance and exit faces.

\begin{theorem}\label{thm:fmodules}
From a compatible finite triangulation of an oriented rational homology
three-sphere $Y$, one can compute, for each $\operatorname{spin}^c$
structure $\mathfrak s$, a representative
$(X,d_{\R},d_{\C})$ of $\operatorname{SWF}(Y,\mathfrak s)$ in the
graded suspension category of \cite[Section~6]{ManSWF}. Here
$d_{\R}\in\Z$ and $d_{\C}\in\mathbb Q$ are the formal desuspensions
in the trivial real and weight-one complex representations,
respectively. The pointed space $X$ is the quotient $N/E$ of
a pair of compact invariant semialgebraic sets
\[
                   E\subset N\subset\R^a\oplus\C^b.
\]
The circle acts trivially on $\R^a$ and by scalar multiplication
on $\C^b$. The algorithm gives polynomial inequalities with
rational coefficients in the real coordinates defining both sets.

One can also compute the uncompleted groups
$\check{\mathrm{HM}}_*$, $\widehat{\mathrm{HM}}_*$,
$\overline{\mathrm{HM}}_*$ and the reduced monopole group as
absolutely $\mathbb Q$-graded $\Z[U]$-modules. The output gives
presentations and $U$-matrices in a finite range and a rule for
continuing the groups and maps at either end. One can also compute
Bloom's $\widetilde{\mathrm{HM}}_*$ as an absolutely graded abelian group.
\end{theorem}

\subsection{A radius for the unperturbed equations}
Use the labels, flat determinant connection and Coulomb slice $V$ of
Subsection~\ref{sec:fmono}. Suppress the structure from the notation.
In the absence of perturbations write
\[
 \dot x+Lx=-f(x),\qquad L=(*d,D_0),\qquad
 f(a,\psi)=\big(PQ(\psi),\rho(a)\psi+c\psi\big),\quad
 c=\Delta^{-1}d^*Q(\psi).
\]
The circle acts by scalar multiplication on the spinor alone. Use
$\norm{x}_k^2=\sum_{i=0}^k\norm{L^i x}_{L^2}^2$ with $k\geq5$.
The odd signature operator
\[
 B=\begin{pmatrix}*d&-d\\-d^*&0\end{pmatrix}
\]
on one-forms and functions has square the Hodge Laplacian. Thus
elliptic estimates for $B,D_0$ compare this norm effectively with
the ordinary $H^k$ norm. The polynomial $f$ maps $H^k$ to itself,
with computable bounds for its norm and derivative on balls.

We need an effective upper bound for all bounded entire trajectories,
with no assumption on their limits. By \cite[Proposition~1 and
Section~3]{ManSWF}, every finite-type trajectory is bounded in
$\norm{\cdot}_k$. Conversely a bounded trajectory has bounded
Chern--Simons--Dirac functional and bounded spinor, so is of finite
type. For a path continuous in $H^k$ satisfying the integral equation
in $H^{k-1}$ the equation itself gives one and two time derivatives
in $H^{k-1}$ and $H^{k-2}$. This suffices to use the cylinder
Weitzenb\"ock inequality with the nonnegative spatial Laplacian,
\[
 (-\partial_t^2+\Delta)|\psi|^2\leq C|\psi|^2-\kappa|\psi|^4,
 \qquad \kappa>0.
\]
Here $C$ bounds the scalar curvature term and $\kappa$ is the fixed
algebraic constant in the curvature equation. At a maximum of
$|\psi|^2-\epsilon t^2$ the left side is at least $-2\epsilon$.
The values of $|\psi|^2$ there approach its supremum as
$\epsilon\downarrow0$, by comparison with each fixed point. This
bounds $\norm{\psi}_\infty$ effectively.

Here is an integer-order bootstrap giving the radius. All constants
in it are computable from the geometric estimates. Write
$M=1+\sup_t\norm{\psi(t)}_k$. We use
\[
 \norm{uv}_{H^k}\leq C\big(\norm{u}_\infty\norm{v}_{H^k}
                    +\norm{u}_{H^k}\norm{v}_\infty\big).
\]
Indeed for $a_j=\norm{\nabla^ju}_{L^{2k/j}}$, $a_0=\norm{u}_\infty$,
integrate one derivative by parts in the integral of
$|\nabla^ju|^{2k/j}$. H\"older gives $a_j^2\leq C_j a_{j-1}a_{j+1}$
for $0<j<k$, with $C_j$ bounded by the exponent times a tensor
contraction bound. Interpolating this finite set of inequalities gives
$a_j\leq C a_0^{1-j/k}a_k^{j/k}$. Apply this at each order in the
product rule and use weighted arithmetic-geometric mean. Thus $Q$
has $L^2$ bound $C$ and $H^k$ bound $CM$.

For a bounded solution of $\dot v+Tv=g$ with self-adjoint $T$,
integrate the positive modes from $-\infty$ and the negative ones
from $+\infty$. Above $|T|\geq j$ this bounds the solution by $2/j$
times the uniform bound of the projected source in any graph norm,
since both exponential kernels have norm at most $e^{-js}$ for $s>0$.
Denote bands $j\leq |T|<2j$, $j=1,2,4,\ldots$, by subscripts $j$.
For $a$ use $T=*d$, for $\psi$ use $D_0$, and for $c$ use
$\sqrt{\Delta}$. The integral estimate and $dc=(1-P)Q$ give
\[
 \norm{a_j}_{L^2}+\norm{c_j}_{L^2}
 \leq C j^{-1}\min(1,M j^{-k}).
\]
Here $d$ intertwines the Hodge Laplacians. Low modes of $a,c$ are
bounded using the curl and mean-zero scalar gaps. In each band
$\norm{u_j}_\infty\leq C j^{3/2}\norm{u_j}_{L^2}$, by splitting the
Fourier integrals on coordinate cutoffs at $j$ and bounding the high
part by $Cj^{-1/2}\norm{u_j}_{H^2}$. Summation gives
\[
 \norm{a}_{H^k}+\norm{c}_{H^k}\leq CM,\qquad
 \norm{a}_\infty+\norm{c}_\infty\leq CM^{1/(2k)},
\]
splitting the second sum at $M^{1/k}$. The product estimate bounds
the spinor source in $H^k$ by $CM^{1+1/(2k)}$. The spinor $L^2$
bound and the integral estimate now give
\[
 \norm{\psi_j}_k\leq C\min\big(j^k,M^{1+1/(2k)}j^{-1}\big).
\]
Low spinor modes, including the kernel, use the $L^2$ bound alone.
Sum the geometric series on either side of
$M^{(1+1/(2k))/(k+1)}$. This gives
$M\leq C'M^{(k+1/2)/(k+1)}$, hence $M\leq(C')^{2(k+1)}$.
Choose a rational $r$ strictly above the resulting bound for
$\norm{x}_k$ and put $R=2r$.

\subsection{Certifying the spectral window}\label{sec:swfwindow}
Choose increasing rational gap radii $A_j\to\infty$ for $|L|$, and
write $P_j$ for the spectral projection to $|L|<A_j$ and $V_j$ for
its image.
Use real and complex orthonormal frames for the two summands in
the graph norm. These projections and finite matrices are computable
by the spectral window construction. In particular, choosing
orthonormal frames for whole windows avoids resolving multiple
eigenvalues. For clarity, the projection to $|T|<A_j$ for $T=B,D_0$
is a continuous function on the spectrum of $K=(1+T^2)^{-1}$ cut at
the gap $(1+A_j^2)^{-1}$. One may factor it as $K^l g(K)$ with
computable continuous $g$ for arbitrarily large $l$, since the
projection vanishes near zero in the $K$-spectrum. This gives the
projected vectors in every needed Sobolev order. On the finite
$B$-window restrict to co-closed forms by the commuting Hodge
projection, whose rank is its rounded trace.

Let $C_R,K_R$ bound $f,Df$ on the closed $R$-ball.
Consider the equation with $f$ replaced by $Q'f$, where $Q'$ is any
spectral multiplier with values in $[0,1]$. Every whole solution
in that ball satisfies
\[
 \norm{(1-P_j)x(t)}_k\leq e_j=2C_R/A_j,\qquad
 \operatorname{Lip}(P_jx)\leq b_j=A_jR+C_R
\]
by the same two half-line integrals.

For a candidate $m$ consider a product of closed coordinate boxes
$[-R,R]$ recording $y_j(t)\in V_j$ at rational times for every $j$.
Impose at these times the closed constraints
\[
 \begin{gathered}
 \norm{y_j(t)}_k\leq R,\qquad
 P_i y_j(t)=y_i(t),\qquad \norm{y_j(t)-y_i(t)}_k\leq e_i
 \quad(i\leq j),\\
 \norm{y_j(t)-y_j(s)}_k\leq b_j|t-s|,\qquad
 \norm{y_j(0)}_k\geq r-e_j .
 \end{gathered}
\]
The paths extend by continuity and converge uniformly to an $H^k$
path $x$ with $P_jx=y_j$. Require just the projected equation
$\dot y_m+Ly_m=-P_m f(x)$. To impose this by closed finite-coordinate
conditions, take every rational interval $[s,t]$, $s<t$, every
$j\geq m$ and every uniform left Riemann sum $S_h$ of mesh $h$
on this interval. Require
\[
 \norm{y_m(t)-y_m(s)+S_h[Ly_m+P_m f(y_j)]}_k
 \leq (t-s)\big(K_R e_j+h(A_m b_m+K_R b_j)\big).
\]
These inequalities follow from the integral equation. Sending $h$ to
zero and then $j$ to infinity proves the converse.

Violations enumerate open cylinders. Emptiness is semidecidable by
searching for a finite subcover of the product, a finite box test.
The closed sets decrease with $m$, since the projected equations
are compatible. A common element would satisfy the full integral
equation in $H^{k-1}$, by passage to the limit, with
$\norm{x(0)}_k\geq r$. This contradicts the radius bound.
Compactness therefore guarantees success for some $m$ in a parallel
search.

For every $n>m$ and $0\leq u\leq1$, use
$Q'=P_m+u(P_n-P_m)$ on $V_n$. Every entire trajectory in the
closed $R$-ball stays in the open $r$-ball, since otherwise a time
translate would pass all the preceding tests. At $u=0$ the
complement of $V_m$ solves a homogeneous hyperbolic equation and
vanishes on each such trajectory. We may thus deform $P_m f(x)$
linearly to $P_m f(P_m x)$ with the same isolation. Cut off the
fields equivariantly outside a neighborhood of the closed ball to
make the flows complete. Continuation and the product rule for the
equivariant Conley index now give suspension by precisely the negative
eigenspace in $V_n\ominus V_m$. Indeed, for the product field we can
use a slightly smaller low-mode ball times a small complementary disk.
This compares the sharp projection at $m$ to arbitrarily large sharp
windows. The smoothed projections in \cite[Section~4]{ManSWF} also
agree with the identity on $V_m$ for sufficiently large windows, so
linear interpolation to them there has the same isolation.

The Sobolev norm on the slice in \cite[p.~899]{ManSWF} is precisely
our graph norm at the same order. We may take the radius in
\cite[Proposition~3]{ManSWF} to be $r$, since all finite-type
trajectories lie in $B_r$. The cutoff of \cite[Section~6]{ManSWF} is one
on $B_{3r}$, and every whole trajectory in $\overline B_{2r}$ lies in $B_r$ by
the preceding argument. Thus $B_{2r}$ and $\overline B_R$ give the
same maximal invariant set. The index at $m$ with its prescribed
desuspension therefore computes the Floer spectrum by
\cite[Theorem~1 and Sections~5--7]{ManSWF}, see also
\cite[Sections~3.4--3.5, especially Remark~3.5.2]{LM}.

\subsection{Transverse exit faces}\label{sec:swfexit}
Write $\xi$ for the complete vector field just obtained on $V_m$,
$\Phi$ for its flow, and $S$ for the maximal invariant subset of
$\overline B_R$. Let $h$ be smooth, invariant under the circle, zero
on $\overline B_r$ and positive outside it. Put
\[
 p_\pm(x)=\int_0^T e^{-t}h(\Phi_{\pm t}x)\,dt.
\]
Every point of the closed shell $r\leq\norm{x}_k\leq R$ leaves
$\overline B_R$ in at least one time direction. A finite open
subcover gives a common $T$ for which $\max(p_+,p_-)$ has positive
minimum on the shell. Both functions vanish on $S$. On $\overline B_r$
integration by parts gives
\[
 \pm \xi p_\pm=p_\pm+e^{-T}h(\Phi_{\pm T}x)\geq p_\pm.
\]
Choose a rational $\delta>0$ smaller than the shell minimum. Approximate
$p_\pm$ in $C^1$ by invariant rational polynomials $F_\pm$. Indeed,
approximate on a surrounding box by Bernstein polynomials, round
coefficients, then average over the circle on the ball. Averaging
retains exactly the monomials of weight zero in complex coordinates
and their conjugates. Sufficient accuracy gives the conditions
\[
 \begin{gathered}
 N=\{x\in\overline B_R:F_+(x)\leq\delta,\ F_-(x)\leq\delta\}
       \subset B_r,\qquad S\subset\{\max(F_+,F_-)<\delta\},\\
 \pm \xi F_\pm>0\quad\text{on } N\cap\{F_\pm=\delta\}.
 \end{gathered}
\]

Search directly for these polynomials and $\delta$. The first inclusion
uses real quantifier elimination. For the face inequalities use
rational intervals for the computable polynomial coefficients of $\xi$
on the ball and require the inequalities for all coefficients in
the intervals. Strictness on compact faces guarantees eventual success.
For the inclusion of $S$, cover the compact set
$\{x\in\overline B_R:\max(F_+,F_-)\geq\delta\}$ by strict exits
$\norm{\Phi_t x}_k>R$ at rational times of either sign. Such open
sets can be enumerated in rational boxes by finite-time ODE estimates
for the smooth cutoff field. A finite cover exists precisely when
the inclusion holds.

Set $E=N\cap\{F_+=\delta\}$. Every point of $E$ leaves $N$ immediately
in positive time, giving positive invariance relative to $N$.
The inward derivative on the other face forces every forward exit
to meet $E$, also at a corner. The maximal invariant set of
$\overline{N\setminus E}$ equals $S$ and lies in the interior of
$N\setminus E$. Thus $(N,E)$ is an equivariant index pair.
Write $I_Y=N/E$, adding a disjoint basepoint if $E$ is empty.

\subsection{The absolute grading shift}
Let $A=A_m$. For a self-adjoint operator $T$ write $V_J(T)$ for
its spectral space on the interval $J$. Write $\eta_T$ for the value
at zero of the continuation of
$\sum_{\lambda\ne0}\sgn(\lambda)|\lambda|^{-s}$, with multiplicities.
Put $h_0=\dim_{\C}\ker D_0$. We use the outward normal and the
signature operator $B$ displayed above. In the convention of
\cite[pp.~909--910, equations (6)--(8)]{ManSWF}, the shift to
subtract from the homological grading of $I_Y$ is
\[
 d_Y=\dim_{\R}V_{(-A,0]}(L)+2n,\qquad
 2n=\eta_{D_0}-h_0-\tfrac14\eta_B,\qquad
 n\in\frac{1}{8|H_1(Y;\Z)|}\Z.
\]
The sign of the Dirac contribution comes from using $-D_0$ for the
inward tangential operator. In \cite[Section~3.5 and (233)]{LM}
the interval is $(-A,0)$ and the boundary condition kills the
projection onto the negative modes. Allowing the boundary kernel
enlarges the Atiyah--Patodi--Singer domain by $h_0$ complex dimensions
and increases the index by $h_0$. Thus the total shift is the same.

A test for $\ker D_0$ is unnecessary. Choose a gap radius
$0<\epsilon<A$, and put $F=V_{(-\epsilon,\epsilon)}(D_0)$.
Every eigenvalue in $F$ contributes one to the sum of the real
spinor dimension term, the eta invariant and $-h_0$, including a
zero eigenvalue. Consequently
\begin{equation}\label{eq:fshift}
 \begin{aligned}
 d_Y={}&\dim_{\R} V_{(-A,0)}(*d)
     +2\dim_{\C} V_{(-A,-\epsilon)}(D_0)\\
     &+\dim_{\C}F+\eta_{D_0|F^\perp}-\tfrac14\eta_B.
 \end{aligned}
\end{equation}
The curl space here is co-closed. For $B$ shrink a gap window until
its rank is one, the known dimension of the constant functions.
After approximation round \eqref{eq:fshift} to the lattice
$(4|H_1(Y;\Z)|)^{-1}\Z$.

We give the error control needed for this approximation. For
$T=D_0$ or $B$ let $F_T$ be the removed cluster just described.
For $\operatorname{Re}s>3$, summing the elementary Gaussian integrals
gives
\[
 \eta_{T|F_T^\perp}(s)=
 \frac{1}{\Gamma((s+1)/2)}
 \int_0^\infty t^{(s-1)/2}
 \operatorname{Tr}_{F_T^\perp}(T e^{-tT^2})\,dt.
\]
At zero the contribution from $t\geq\tau>0$ is the sum of
$\sgn(\lambda)\operatorname{erfc}(\sqrt\tau|\lambda|)$ on the
retained modes. Spectral windows compute this with an effective
Gaussian tail. Indeed the rank on $|T|\leq b$ is at most $C(1+b)^3$.
Coordinate Fourier truncation through frequency $J$ has rank at
most $C'(1+J)^3$ and $L^2$ error at most
$C''J^{-1}\norm{u}_{H^1}$. On this spectral space ellipticity
bounds the latter norm by $C'''(1+b)\norm{u}_{L^2}$, so a truncation
of size a computable multiple of $1+b$ is injective. For $0<t<\tau$
we can subtract the finite-cluster contribution separately, using
$t=v^2$ at $s=0$ and the finite matrix of $T$ on $F_T$.

For the full trace on this last interval take the following local
heat kernel approximation. For $x=\exp_y v$, let $J(v)$ be the volume
Jacobian and $P(v)$ parallel transport for the connection of the
Laplace-type operator $T^2$. Write
\[
 u_0(v)=J(v)^{-1/2}P(v),\qquad
 u_j(v)=-u_0(v)\int_0^1 z^{j-1}
      (u_0^{-1}T_x^2u_{j-1})(zv)\,dz .
\]
Use a smooth radial cutoff $\chi$ supported in a uniform normal ball
and equal to one on a smaller ball. For $l=6$ put
\[
 K(t,x,y)=(4\pi t)^{-3/2}e^{-|v|^2/(4t)}
            \chi(v)\sum_{j=0}^l t^j u_j(v).
\]
A uniform radius is found on finitely many compact coordinate cores
by bounding the geodesic ODE inside slightly larger charts and
requiring $\norm{\partial_v\exp_y-I}<1/2$ in coordinate velocities.
This implies injectivity there and bounds derivatives of the inverse.
A small common radius succeeds by continuity. Parallel transport,
ODE differentiation and the nonsingular integrals defining $u_j$
give effective bounds through every required order.

Applying $\partial_t+T_x^2$ away from the cutoff derivatives gives
only the prefactor times $\chi t^l T_x^2u_l$. Indeed, after division
by the Gaussian prefactor, the coefficient from the $j$-th term at
order $t^{j-1}$ is
$u_0(j+v\cdot\partial_v)(u_0^{-1}u_j)$, which cancels
$T_x^2u_{j-1}$ for $j>0$ and vanishes for $j=0$. On the cutoff
annulus the Gaussian absorbs any fixed inverse power with a computable
constant. Allowing a factor $t^{-1}$ per spatial derivative gives
\[
 \norm{(\partial_t+T_x^2)K(t,\cdot,y)}_{H^3}
       \leq C t^{l-3/2-3}\qquad (0<t\leq1).
\]
The kernel tends to the identity in distributions by Gaussian
rescaling. Integrate the residual against each eigenvector and solve
the resulting scalar equation with this initial condition.
Contraction of $e^{-tT^2}$ in the spectral $H^3$ norm bounds the
kernel error in $H^3$ by $C't^{l-7/2}$ uniformly in $y$. Since
$H^3\subset C^1$, this also bounds the error in the trace after
applying $T_x$, up to a computable factor.

The Gaussian derivative vanishes on the diagonal. The trace of
$T_x K$ is $\sum_{j=0}^l b_j t^{j-3/2}$ with computable
$b_j$. For $0<\tau\leq1$ integrate each term first in its half-plane
of convergence and continue it as
$b_j\tau^{s/2+j-1}/(s/2+j-1)$ before division by the gamma factor.
The only possible pole at zero has $j=1$ and its coefficient vanishes
by regularity of the eta invariants in
\cite[Section~6]{ManSWF}. The integrated residual at zero is bounded
by $C''\tau^{l-3}$. Taking $\tau$ sufficiently small and then
evaluating the finite terms and the large-time sum proves the
required computability.

\subsection{Recovering the spectrum and the groups}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:fmodules}]
In the orthonormal frames of Subsection~\ref{sec:swfwindow} write
$V_m=\R^a\oplus\C^b$. To output $X=I_Y$, give the inequalities
\[
 \sum_{i=1}^a u_i^2+\sum_{j=1}^b |z_j|^2\leq R^2,\qquad
 F_+(u,z)\leq\delta,\qquad F_-(u,z)\leq\delta
\]
for $N$, and impose also $F_+(u,z)\geq\delta$ for $E$.
All coefficients are rational by Subsection~\ref{sec:swfexit}.
The frames themselves need not be part of the output.

It remains to separate the two desuspensions. Put
\[
 d_{\R}=\dim_{\R}V_{(-A,0)}(*d),\qquad
 d_{\C}=\tfrac12(d_Y-d_{\R}).
\]
The first rank is computable since curl on co-closed forms has
zero kernel. Equation~\eqref{eq:fshift} then gives $d_{\C}$ exactly.
By the definition of $d_Y$ we have
$d_{\C}=\dim_{\C}V_{(-A,0]}(D_0)+n$, even though we have not
computed the two summands separately. If the negative eigenspace
gains a summand $W=\R^p\oplus\C^q$ on enlarging the window, the
continuation in Subsection~\ref{sec:swfwindow} identifies the new
index with $\Sigma^W X$. Thus the new triple is
\[
       (\Sigma^W X,d_{\R}+p,d_{\C}+q)\cong (X,d_{\R},d_{\C})
\]
in the graded suspension category. Comparing with a sufficiently
large window gives the assertion by \cite[Theorem~1]{ManSWF}.

We now compute the groups with integral coefficients. The ordinary reduced homology of
$I_Y$ is $H_*(N,E)$, since the compact semialgebraic pair admits a
compatible triangulation. To compute reduced Borel homology and
cohomology through degree $2q$, use the pair
\[
 (S^{2q+1}\times_{S^1}N,\ S^{2q+1}\times_{S^1}E)
       \longrightarrow \mathbb{CP}^q .
\]
Indeed, collapsing the exit set fiberwise gives the associated
bundle of $I_Y$ with its basepoint section. The map of pairs induces
an isomorphism on relative homology and cohomology on each fiber,
hence on the total pairs by filtration over the base cells. When
$E$ is empty use the disjoint section. The remaining cells of
$\mathbb{CP}^\infty$ start in dimension $2q+2$, giving the asserted
range by the same filtration.

For a concrete semialgebraic model use the diagonal action and write
$(b,z)$ for fixed and weight-one coordinates on $V_m$. The map
$(w,b,z)\mapsto(b,(w,z)(w,z)^*)$ separates the orbits, so by
compactness the quotient is homeomorphic to the image. Projection
to the base is given by the block $ww^*$. Triangulate this pair and
the base by the semialgebraic search of Section~\ref{sec:preprocessing}.
A simplicial approximation to the projection is obtained by subdivision
and open-star containment tests. Pull back a generator of degree two
on the base and compute cap and cup products on the relative complexes.
Smith normal form gives the induced maps including torsion. Either
choice of generator gives isomorphic abstract graded modules, by
alternating signs down each progression of step two.

Put $D=\dim_{\R} V_m$. For the full Borel pair the total space of
the principal circle bundle is homotopy equivalent as a pair to
$(N,E)$. Its relative groups vanish above $D$. The relative Gysin
sequence therefore makes cap product from degree $i$ to $i-2$ and
cup product from $i-2$ to $i$ isomorphisms whenever $i>D+1$.
Computing through $D+4$ suffices to specify every group and map.

Perform the construction also on $-Y$ with Clifford multiplication
$-\rho$. In the grading of \cite[Theorem~1.2.1 and
Corollary~1.2.2]{LM} we obtain
\[
 \begin{aligned}
 \check{\mathrm{HM}}_j(Y)&\cong
       \widetilde H^{S^1}_{j+d_Y}(I_Y),&
 \widetilde{\mathrm{HM}}_j(Y)&\cong \widetilde H_{j+d_Y}(I_Y),\\
 \widehat{\mathrm{HM}}_j(Y)&\cong
       \widetilde H^{-1-j+d_{-Y}}_{S^1}(I_{-Y}).
 \end{aligned}
\]
For the last formula, duality identifies the left side with
$\check{\mathrm{HM}}^{-1-j}(-Y)$ by
\cite[Corollaries~22.5.10 and 25.5.4, Proposition~28.3.4]{KMbook},
see also \cite[(3.9)]{Beh}. The sign in the module comparison is
positive since $U$ has even degree. Apply the integral cohomological
comparison \cite[Theorem~7.1, (7.2)]{Beh}, which uses the chain
comparison in \cite[Chapter~14]{LM}. This step retains the integral
cup action even when homology has torsion.

Finally $\overline{\mathrm{HM}}_*$ is a Laurent tower
$\Z[U,U^{-1}]$ by \cite[Proposition~35.3.1]{KMbook}. The map
$i_*$ from this tower to $\check{\mathrm{HM}}_*$ is an isomorphism
in high degrees by the exact sequence
\cite[Proposition~22.2.1 and Lemma~22.3.1]{KMbook} and the computed upper vanishing
bound for $\widehat{\mathrm{HM}}_*$. Choose a generator of a nonzero
high group of $\check{\mathrm{HM}}_*$ there. Its grading fixes the
tower's degree progression. Its successive $U$-images determine
$\im i_*$ in all lower degrees by \cite[Corollary~25.5.2]{KMbook}.
The reduced group is $\coker i_*$ by exactness. This concludes the
finite description of all the claimed modules.
\end{proof}

\subsection{Pin(2)-equivariant modules for rational homology spheres}\label{sec:pinspec}

\begin{theorem}\label{thm:pinspec}
For a triangulated oriented rational homology three-sphere and a
self-conjugate $\operatorname{spin}^c$ structure one can compute
the absolutely $\mathbb Q$-graded $\mathcal R$-modules
$\check{\mathrm{HS}}_*$, $\widehat{\mathrm{HS}}_*$ and
$\overline{\mathrm{HS}}_*$, the image of
$i_*:\overline{\mathrm{HS}}_*\to\check{\mathrm{HS}}_*$ and its
cokernel. In particular one can compute the
$\operatorname{Pin}(2)$-equivariant Seiberg--Witten Floer homology
of \cite{ManPin} and the correction terms $\alpha,\beta,\gamma$.
\end{theorem}

\begin{proof}
Choose a spin lift as in Subsection~\ref{sec:pinlin}. In the
unperturbed equations $j$ negates the form coordinate and acts
quaternionically on spinors. Both $L$ and $f$ commute with this
action. Indeed the quadratic form in the connection equation
satisfies $Q(j\psi)=-Q(\psi)$, and the imaginary scalar $c$ also
changes sign. All spectral projections, balls, radial cutoffs and
continuations used above are therefore $G$-equivariant. Use
quaternionic orthonormal frames on the spinor windows by adjoining
partners and projecting off pairs. After the circle average,
average each polynomial defining the index pair with its transform
by $j$. This preserves rationality in these frames. The existence
argument uses an invariant $h$, so the search still terminates.
Thus the pair $(N,E)$ in Theorem~\ref{thm:fmodules} can be taken
to be $G$-invariant.

With $d_Y$ as in \eqref{eq:fshift}, the required identification is
\begin{equation}\label{eq:pinborel}
 \check{\mathrm{HS}}_r(Y,\mathfrak s)
   \cong \widetilde H^G_{r+d_Y}(I_Y;\mathbb F).
\end{equation}
Indeed the right side is the definition in
\cite[(28), Section~3]{ManPin}. Suspension by a negative spectral
summand shifts mod two Borel homology by its real dimension by
the Thom isomorphism. Thus the equivariant continuation above
gives the same answer in the certified window. Pandit's comparison
\cite[Theorem~1 and Section~7, (7.3)]{Pandit} identifies this
module with Lin's check group, respecting both $Q$ and $V$.
The open negative interval in that comparison uses the other
kernel convention described after the definition of $d_Y$, so
the total shift agrees. The computation of the spectrum's Borel
homology itself is independent of this comparison.

To compute through degree $4k+2$ use the relative homology of
\[
 \big(S(\mathbb H^{k+1})\times_G N,\,
      S(\mathbb H^{k+1})\times_G E\big)
                \longrightarrow S(\mathbb H^{k+1})/G .
\]
Indeed the action on the unit sphere is free. Inserting this sphere
as an extra factor in the full Borel pair gives a sphere bundle with
fiber $S^{4k+3}$, so projection induces an isomorphism through the
stated degree by the relative Serre spectral sequence. Forgetting
$EG$ in the enlarged pair has contractible fibers. The same
comparison applies on the base and respects cap products.

First take the circle quotient by the Gram matrix construction
above, using complex coordinates of weight one. In these real
matrix and form coordinates the residual involution $J$ is
linear. For a vector of coordinates $x$ take
\[
            \big(x+Jx,\ (x-Jx)(x-Jx)^t\big).
\]
It determines the difference up to sign and hence separates
the two-element orbits. This gives compact semialgebraic models
of both pairs and a semialgebraic projection, by elimination of
the original coordinates. Triangulate and approximate the
projection simplicially as above. By \cite[(4)]{ManPin},
$H^*(BG;\mathbb F)=\mathbb F[Q,V]/(Q^3)$ with cohomological
degrees one and four. Find the unique nonzero classes in these
degrees on the finite base, for $k\geq1$. Pull back cocycles
and compute cap products on relative simplicial chains.

Here is a stopping bound for the two actions together. Put
$D=\dim_{\R}V_m$ for the certified spectral window. The sphere
bundle of the real four-plane bundle associated to $\mathbb H$
over $BG$ has the homotopy type of $S^3/G=\mathbb{RP}^2$.
The Gysin sequence therefore makes multiplication by its Euler
class surjective from degree zero to degree four, so this class
is $V$.
Over the Borel pair its sphere bundle is homotopy equivalent
as a pair to $S^3\times_G(N,E)$, a bundle of pairs over
$\mathbb{RP}^2$. Its relative homology vanishes above $D+2$.
Consequently
\[
 V:\widetilde H^G_l(I_Y;\mathbb F)\longrightarrow
          \widetilde H^G_{l-4}(I_Y;\mathbb F)
      \quad\text{is an isomorphism for }l>D+3 .
\]
Indeed the two adjacent terms for the sphere bundle have degrees
$l$ and $l-1$. Compute through $D+8$. In higher degrees use
these isomorphisms to choose bases, and transport $Q$ by $QV=VQ$.
Negative unshifted degrees vanish. This proves finiteness of the
answer including all the maps across the start of the periodic
range.

Repeat for $-Y$. The perfect intersection pairing and the grading
under reversal in \cite[Chapter~4, Propositions~3.11 and~4.3]{LinMB}
give
\[
  \widehat{\mathrm{HS}}_r(Y)\cong
        \operatorname{Hom}_{\mathbb F}
              (\check{\mathrm{HS}}_{-1-r}(-Y),\mathbb F).
\]
Take the transposes of the two actions in complementary degrees.
Indeed the pairing intersects the endpoint chains in the quotient.
Pairing after the operation on a punctured product cylinder counts
the same fiber product as first reversing the roles of its two
$Y$-ends and applying the operation to the other argument. The
incoming sphere and its class are unchanged. More explicitly,
the stable and unstable labels switch at the two $Y$-ends.
In \cite[Chapter~3, (3.6)]{LinMB} transposition exchanges the
two terms involving a boundary trajectory before or after the
cobordism. This gives adjointness for the two operations of
\cite[Chapter~4, Section~3]{LinMB}.

By \cite[Chapter~4, Propositions~3.9 and~4.6]{LinMB} the graded
bar group is a shift of $\mathbb F[V,V^{-1},Q]/(Q^3)$ and $i_*$
is an isomorphism in high degrees. The computed upper bound for
hat tells us where to start. In that range choose a nonzero $x$
with $Q^2x\ne0$, keeping the three degrees in the isomorphism
range. Its degree specifies the shift by choosing its preimage
as Laurent generator. The images of $x,Qx,Q^2x$ under successive
powers of $V$ determine $\im i_*$ down to the lower vanishing
bound for check. Take the quotient to obtain the cokernel with
its two actions. In particular, if $l_0,l_1,l_2$ are the lowest
degrees reached from $Q^2x,Qx,x$, respectively, then
\[
       \alpha=l_0/2,\qquad \beta=(l_1-1)/2,\qquad
       \gamma=(l_2-2)/2
\]
by \cite[Chapter~4, Definitions~5.1--5.2]{LinMB} and
\cite[(31)--(33)]{ManPin}. For instance the check group of
$S^3$ has a copy of $\mathbb F$ in degrees $4k,4k+1,4k+2$
for $k\geq0$, with $Q$ mapping each triple down successively.
The three correction terms are zero.
\end{proof}

\section{Computational complexity}\label{sec:complexity}

Let $n$ count all simplices of the input complex. In fixed dimension
one can equivalently count just the top simplices of a triangulation.
Use consecutive vertex labels, so the incidence data have length
$O(n\log(n+1))$ bits. We distinguish two questions. How many
calculations of individual invariants are needed for the entire
answer on a manifold? How long do those calculations take?

\begin{theorem}\label{thm:series}
For the triangulated manifolds of the theorems above the following
bounds hold.
\begin{enumerate}[leftmargin=*,label=\textup{(\roman*)}]
\item There is a list of at most $2^{O(n^2)}$ structures containing
the support of both the Bauer--Furuta and Seiberg--Witten invariants.
The same bound holds in dimension three for a list containing the
support of the ordinary and $\operatorname{Pin}(2)$-equivariant
monopole Floer groups. In both cases
the lists, in integral cohomology coordinates, can be constructed
in $2^{O(n^2)}$ bit operations.
\item The entire Donaldson invariant, for all integral determinant
lifts, can be given by finite recurrences and initial values.
At most $2^{O(n^2)}$ calls to Theorem~\ref{thm:donaldson} on
monomials of weighted degree at most $2^{O(n)}$ suffice.
Reconstruction takes at most $2^{O(n^2)}$ further arithmetic
operations over $\mathbb Q(i)$. If each returned rational has
at most $B_*$ bits, the bit cost outside the calls is at most
$2^{O(n^2)}(1+B_*)^{O(1)}$.
\item With the finite output conventions above, the running times
in bit operations for the full computations, including all the
Floer algorithms, are bounded by a total recursive function of $n$.
For separately supplied markings and polynomial queries of total
bit length $L$ one can instead use a total recursive function of
$(n,L)$.
\end{enumerate}
\end{theorem}

Parts (i) and (ii) give bounds independent of the smooth model and
the analytic searches. In particular part (ii) bounds the number
of calls even if no bound for the order of finite type is supplied.
The last assertion is considerably weaker as a growth estimate.
We explain the distinction at the end of the proof.

\subsection{Small integral classes of positive square}

Use the simplex bases with their Euclidean metrics. In degree $j$
let
\[
 \mathcal H=\ker\delta_j\cap\ker\delta_{j-1}^{\,t},\qquad
 U=\text{a maximal independent set of columns of }
                 [\,\delta_{j-1}\ \ \delta_j^{\,t}\,].
\]
Regard $U$ as a matrix and put $D=\det(U^tU)$, with empty determinant
one. Orthogonal projection $P$ onto $\mathcal H$ identifies cocycles
modulo real coboundaries with $\mathcal H$. The integral cocycles
\[
       a_i=DP e_i,\qquad P=1-U(U^tU)^{-1}U^t
\]
span real cohomology and have norm at most $D$. We have
$D\leq 2^{O(n)}$. Indeed the total absolute sum of entries of $U$
is $O(n)$. By Hadamard's inequality every minor is bounded by the
product of the nonzero row sums of absolute values, hence by
$2^{O(n)}$. Apply Cauchy--Binet, with at most $2^n$ summands.
The same minor bound applied to the differentials bounds the
order of the torsion subgroup of any cohomology group by
$2^{O(n)}$, by Smith normal form.

In dimension four take $j=2$. Let $F$ be the matrix of the
Alexander--Whitney cup product evaluated on the fundamental cycle.
Its total absolute sum of entries is at most $n$, since each oriented
four-simplex contributes one signed entry. The operator
$Q_0=PF|_{\mathcal H}$ is symmetric and nonsingular by Poincar\'e duality.
The bordered matrix
\[
              \begin{pmatrix}F&U\\ U^t&0\end{pmatrix}
\]
is nonsingular. Indeed a vector in its kernel has first component
in $\mathcal H$, annihilated by $Q_0$, and $U$ is injective.
The upper left block of the inverse restricts to $Q_0^{-1}$ on
$\mathcal H$. The minor estimate and integrality of the determinant
now give $\norm{Q_0^{-1}}\leq 2^{O(n)}$. This avoids raising a
denominator of size $D$ to a power of order $n$.

Choose a unit positive eigenvector $v$ of $Q_0$, with eigenvalue
at least $2^{-O(n)}$. There exists an integral cocycle $z$ of
norm at most $2^{O(n)}$ such that
\begin{equation}\label{eq:positivefamily}
                    z,\quad z+a_i\quad\text{for every }i
\end{equation}
all have positive square. Indeed take $z=DP\,\operatorname{round}(Nv)$.
After division by $D$ the vectors in \eqref{eq:positivefamily} are
within $\sqrt n+1$ of $Nv$. The error in the square is bounded by
$n(2N(\sqrt n+1)+(\sqrt n+1)^2)$, smaller than
$N^2/\norm{Q_0^{-1}}$ for some $N\leq2^{O(n)}$.
One can simply search integer boxes of doubling size for $z$,
testing the cocycle condition and the squares. This costs
$2^{O(n^2)}$ bit operations, since the matrices and all integers in
the tests can be computed by rational elimination with polynomial
bit length. Choose from the Poincar\'e duals of
\eqref{eq:positivefamily} a basis $H_1,\ldots,H_s$ of
$H_2(X;\mathbb Q)$, where $s=b_2(X)$. It need not be a lattice
basis.

\begin{lemma}\label{lem:genusbound}
An integral two-cocycle on a closed connected oriented triangulated
four-manifold, with entries bounded by $M$ in absolute value,
has Poincar\'e dual represented by a connected smoothly embedded
oriented surface of genus at least one and at most
$10^4 n(1+M)^2$ in the compatible smoothing.
\end{lemma}

\begin{proof}
Place the indicated number of points in the interior of each
triangle, with sign given by the cocycle. Write $Z_F$ for this
zero-chain on $F$. In each oriented tetrahedron $T$ the zero-chain
$\sum_{F\subset T}[T:F]Z_F$ has total coefficient zero.
Realize it as the boundary of disjoint oriented polygonal arcs $A_T$
through the interior. Two straight segments per arc suffice, by
choosing the intermediate points successively in general position.
On the boundary of an oriented four-simplex $\Delta$ we get an
oriented link $\sum_T[\Delta:T]A_T$, by $\partial^2=0$.
The two induced orientations on a common tetrahedron are opposite.

Here is a uniform bound on the cost of filling each link. Each
tetrahedron contains at most $4M$ segments. In one facet $F_0$
remove a small open homothetic tetrahedron about an interior
point off the link. The remaining boundary ball maps piecewise
linearly to a tetrahedron in $\R^3$. Map the other four facets,
which cone off $\partial F_0$, to $F_0$ by sending the cone vertex
to the chosen center. Map the shell left in $F_0$ to the shell
between $F_0$ and its double, fixing the common boundary and sending
the small inner tetrahedron's boundary to the outer one. Cut each
of the four triangular frusta into three tetrahedra using an ordering
of the three rays consistent on shared faces, matching the layers
in reverse order in the image. Thus each segment in $F_0$ is cut
into at most twelve pieces. The link has at most $64M$ segments in
the chart. A generic planar projection has at most
$\binom{64M}{2}$ crossings.

Seifert's disk and band construction gives an oriented PL surface
without closed components and of Euler characteristic at least
$-\binom{64M}{2}$. It can be kept in the chart by compressing an
outer shell while fixing a smaller tetrahedron containing the link.
Push the interior into the four-simplex in a collar, taking a
short straight cone collar on the link towards the barycenter.
For example first take that collar, then place a copy of the
Seifert surface on the inner boundary of the collar.

These fillings fit together locally flatly. Along a tetrahedral
arc the two collars are on opposite sides, also at a bend where
one can choose a coordinate increasing along both segments.
At a point on a triangle, normal coordinates in a four-simplex
are the two barycentric coordinates complementary to the triangle.
The quadrants glue to the cone on its circular link. The incident
segments project onto the two boundary rays and the radial collar
direction projects into the interior. The two sectors of the collar
therefore form a PL graph over the quadrant near its vertex.
Together these give a graph over the normal disk. The signed
intersections with the triangles recover the prescribed cocycle,
reversing all orientations if necessary to match the duality convention.

There are at most $20nM$ link segments before passage to the charts,
so at most that many surface components. Gluing the pieces
identifies at most $20nM$ pairs of boundary edges and their endpoints.
The Euler characteristic decreases by at most twice that number,
as is seen by counting vertices and edges before and after gluing.
Consequently the sum of the genera, equal to the component count
minus half the Euler characteristic, satisfies the asserted bound
even with room for one extra handle. Join components by oriented
tubes along disjoint arcs in the complement, which preserves the
sum of the genera. Add a trivial handle if necessary, or use a
small null-homologous torus for the empty surface. Wall's smoothing
theorem \cite[Theorem~2]{WallPL} for locally flat PL submanifolds
of codimension two gives the claim.
\end{proof}

\subsection{Bounding the support}

Let $M$ be the largest absolute entry in \eqref{eq:positivefamily}
and put $G=10^4 n(1+M)^2\leq2^{O(n)}$. For each structure with
nonzero Bauer--Furuta class the adjunction inequality
\cite[Corollary~2.21]{KKNY} implies
\[
        |c\cdot H|+H^2\leq 2G-2
\]
for every dual class $H$ in that family. This includes the ordinary
Seiberg--Witten support by \eqref{eq:bfnumber}. The $s$ evaluations
on the basis give at most $(4G+1)^s$ tuples. They determine $c$
because $H^2(X;\Z)$ is torsion free, and $c$ determines the structure.

Even the representatives can be taken small. Write $c_0=Pc$ for
the discrete harmonic representative of an integral cocycle $c$.
Taking differences in \eqref{eq:positivefamily} bounds
$|c\cdot\operatorname{PD}(a_i)|$ by $4G$ for every $i$. These
numbers with signs are the entries of $D Q_0 c_0$, so
$\norm{c_0}\leq 4G\sqrt n\,\norm{Q_0^{-1}}/D$. Write
$c=c_0+\delta u$ over the reals and subtract the integral
coboundary $\delta\operatorname{round}(u)$. The result has
entries bounded by the preceding norm bound plus two. A rational
upper bound of the same order follows from the row and column
sums of the bordered inverse. One can enumerate this box, remove
duplicates, and test the characteristic condition by integral
cohomology and the intersection form. Keep just the candidates
satisfying the pairing bounds. This procedure involves no test
for a nonzero gauge invariant.

In dimension three use $j=1$. Each $a_i$ determines a map to
$\R/\Z$ by assigning integral heights to vertices separately on
each tetrahedron with the prescribed edge differences, then
interpolating affinely. On a shared face the heights differ by an
integral constant. The inverse image of $1/2$ modulo one represents
$\operatorname{PD}(a_i)$ and consists of at most $n(D+1)$ normal
triangles and quadrilaterals altogether. In particular the sum of
the negative parts of the Euler characteristics of its components
is at most $4n(D+1)$. Apply the monopole adjunction inequality
\cite[Corollary~40.1.2]{KMbook} in both orientations to each
component, adding a trivial handle to a sphere. For nontorsion
structures the ordinary bar group vanishes and the other two
groups agree up to grading shift by the exact sequence. For torsion
structures all these pairings vanish. Hence the support of all
three groups satisfies
\[
      |\langle c_1(\mathfrak s),\operatorname{PD}(a_i)\rangle|
                                      \leq 4n(D+1).
\]
Fix a spin structure as origin. In the integral twist coordinate $t$
we have $c_1=2t$. Enumerate the bounded pairing tuples on a rational
basis selected from the $a_i$, solve for $t$ modulo torsion by
rational linear algebra and test integrality. Include all torsion
twists of each solution, at most $2^{O(n)}$ choices. An empty basis
requires only the torsion list. For the self-conjugate structures
just take the kernel of multiplication by two in this list of
torsion twists. It has at most $2^{O(n)}$ elements. Distinct
conjugate pairs use the ordinary support bound by
Theorem~\ref{thm:pinlin}.

For the bit estimate use polynomial-time Smith and Hermite
algorithms with transformations \cite{KB} on the simplicial
matrices. This gives bases, torsion generators and maps to and
from cohomology coordinates of polynomial bit size. There are
only a fixed number of successive changes of presentation in
fixed dimension. Cup products, rational basis selection and the
integrality and parity tests therefore take polynomial time per
candidate. In particular the characteristic test only has to be
made on an integral basis, by additivity modulo two. The four-dimensional
cochain box has at most $n$ coordinates of $O(n)$ bits each,
and in dimension three the same is true of the tuple of pairings.
Even pairwise duplicate removal stays within $2^{O(n^2)}$ bit
operations. The three-dimensional list uses twist coordinates
relative to one spin origin. Realizing the origin geometrically
belongs to the analytic calculation. This proves (i).

For comparison the admissible instanton calculation requires at
most $2^{b_2(Y;\mathbb F_2)}$ determinant choices. Tensoring a
rank-two bundle by a line changes the lift by twice the class of
the line and identifies the adjoint equations and determinant-one
gauge groups. The relative grading is preserved. Lifts and the
odd-pairing test are computed by integral chain algebra. The framed
calculation uses one prescribed auxiliary bundle.

\subsection{Finite determination of the Donaldson series}

Suppose $b^+$ is odd, as the series vanishes for even $b^+$ by
Subsection~\ref{sec:donaldson}. Suppress $o$ and write
\[
   h=\sum_{j=1}^s t_jH_j,\qquad Q(h)=h\cdot h,\qquad
   \mathcal D^w(t,\lambda)=D_X^w(e^{h+\lambda x}).
\]
The derivatives at zero are exactly the monomial evaluations,
with $x$ the point class. For clarity we give the bounds on
the polynomial factors in the structure theorem. The higher type
adjunction inequality of Mu\~noz \cite[Theorem~1.7]{MunAdj} gives
for every Donaldson basic class $K$
\[
 |K\cdot H_j|+H_j^2+2d(K)\leq 2G-2 .
\]
Here $d(K)$ is the order of the basic class in the notation of
\cite{MunStr,MunAdj}. In particular $|K\cdot H_j|\leq 2G$ and
$d(K)\leq G$. By \cite[Theorem~5]{MunStr} the series is of the form
\begin{equation}\label{eq:expseries}
 \begin{split}
 \mathcal D^w(t,\lambda)={}&e^{2\lambda+Q(h)/2}
              \sum_K e^{K\cdot h}p_K^+(t,\lambda)\\
        &+e^{-2\lambda-Q(h)/2}
              \sum_K e^{iK\cdot h}p_K^-(t,\lambda),
 \end{split}
\end{equation}
where the polynomials have $\lambda$-degree at most $G$ and total
$t$-degree at most $2G$. To see the latter assertion, the first
branch of the theorem applies
\[
       \exp\big(B(\partial_\lambda)Q(h)/2+
                        A(\partial_\lambda)K\cdot h\big)
\]
to a polynomial of degree $d(K)/2$ in $\lambda$, up to scalar
factors. Both $A$ and $B$ have constant term one. After removing
the scalar exponential in \eqref{eq:expseries}, each factor in
the expansion of the remaining exponential differentiates at
least once in $\lambda$ and contributes at most two powers of $t$.
At most $G$ such factors contribute. The second branch has the
same bounds by substitution. This argument requires no evaluation
of the universal series $A$ and $B$.

It suffices to choose one lift for each residue modulo $2H^2(X;\Z)$.
Indeed replacing $w$ by $w+2a$ multiplies both branches by
$(-1)^{a^2}$. In the formula of \cite{MunStr} the change in
$(K\cdot w+w^2)/2$ has parity $K\cdot a\equiv a^2\bmod 2$,
since $K$ is characteristic, and the change in $-w^2$ is a
multiple of four. There are $2^s$ choices.

Put $J=(4G+1)(2G+1)$. For each lift request the values
\begin{equation}\label{eq:jetbox}
 D_X^w(H_1^{\beta_1}\cdots H_s^{\beta_s}x^r),\qquad
       0\leq\beta_j<J,\qquad 0\leq r<2(G+1).
\end{equation}
The following interpolation recovers \eqref{eq:expseries}.
First, for each $\beta$ separate the two exponentials in $\lambda$
and recover their polynomial coefficients. The $2(G+1)$ functions
$e^{\pm2\lambda}\lambda^a$, $0\leq a\leq G$, have independent
jets of these orders. Indeed they solve the monic equation
$(\partial_\lambda^2-4)^{G+1}u=0$, whose solutions are determined
by those jets, and the two generalized eigenspaces of the derivative
are disjoint. Thus a square rational system gives the separation.

For each polynomial coefficient on each branch multiply its
truncated $t$-series by $e^{\mp Q(h)/2}$, respectively. This can
be done in the quotient by $(t_1^J,\ldots,t_s^J)$, so no unknown
coefficient is needed. Here we
divide derivative values by the multi-index factorials to obtain
Taylor coefficients and undo this conversion for the recurrences.
The entries obtained are the initial coefficients of full series
satisfying, for every $j$,
\[
       \prod_{k=-2G}^{2G}
             (\partial_{t_j}-\xi k)^{2G+1} u=0,\qquad
      \xi=1\ \text{on the first branch},\quad
      \xi=i\ \text{on the second}.
\]
Each operator is monic of order $J$. By differentiating at zero
we can recover every mixed derivative from the box, reducing the
order in one variable at a time. These recurrences, their initial
values, and the removed elementary factors are a finite description
of the answer. They also work when some frequencies do not occur.
To evaluate on arbitrary insertions use rational change of basis
and the fundamental-class rule in Subsection~\ref{sec:donaldson}.

There were at most $2^s\cdot 2(G+1)J^s=2^{O(n^2)}$ calls of
weighted degree at most $2s(J-1)+4(2G+1)=2^{O(n)}$. Dense
linear algebra and truncated series multiplication have arithmetic
cost polynomial in the size of this box and the order of the
operators.

For a bit estimate put $P_*=2^s\cdot 2(G+1)J^s$.
One can prepare the list of inputs in time polynomial in $n$
and $P_*$, by the same integral chain algorithms. In the
$\lambda$-system the entries are zero or
$r!(\pm 2)^{r-a}/(r-a)!$ with $r\geq a$. They have polynomial
bit length in $P_*$. After clearing denominators, the determinant
bound and fraction-free elimination give polynomial bit cost in
$n,P_*,B_*+1$, also for the solutions. For the truncated
quadratic exponentials it suffices to sum powers through
$s(J-1)$ with denominators dividing
$2^{s(J-1)}(s(J-1))!$. The coefficients of the powers have
polynomial bit length, by bounding the sum of their absolute
values by the corresponding power of the sum for $Q$.
The monic recurrence polynomials have the same bit property by
their factorizations. For the remaining products and sums one
can take a common denominator given by the product of all
denominators of the solved entries, the factorials in the
conversion to Taylor coefficients, and the exponential denominator.
Its bit length is still polynomial in $n,P_*,B_*+1$.
This proves the bit bound in (ii) for producing the finite
description. Expanding a further requested coefficient of
unbounded degree is a separate query.

\subsection{The size of an approximation}

We give two more quantitative estimates to indicate where the
running time enters. In this paragraph constants may depend on the
effective smooth presentation and the specified bundles. They are
computable from the estimates in Section~\ref{sec:preprocessing}.

For the cutoff $T$ in Section~\ref{sec:bf} one has
\[
       m_T=\dim_\R E_V+\dim_\R V\leq C(1+T)^4.
\]
Indeed on the spectral subspace of the self-adjoint block the
$H^1$ norm is bounded by $C_1(1+T)$ times the $L^2$ norm.
The Fourier truncation of Lemma~\ref{lem:nets} in orders one and
zero with $N>2C_1C_2(1+T)$ has error less than half the $L^2$
norm there, where $C_2/N$ is the truncation bound. The truncation
is injective there and has rank at most $C_3(2N+1)^4$. Choose
the next integer for $N$ and allow for the two possible extra
real dimensions. Moreover one can take $T$ in
$(4B+2,4B+3)$ since that interval contains gaps. A dense array
for the quadratic map has $O(m_T^3)$ entries. For instance in
real coordinates, rounding each coefficient to within
$1/(32(1+m_T)^3(1+R)^2)$ and averaging over the circle costs
less than $1/4$ in uniform error on the ball. These estimates
bound the size of the array and required accuracy. Finding a
certified spectral gap and inverting the stable group isomorphism
also take time.

For comparison let $N_R(\epsilon)$ denote the smallest cardinality
of an $H^6$ net of radius $\epsilon$ for the $H^7$ ball $K_R$
in Lemma~\ref{lem:nets}. For $u=R/\epsilon$ sufficiently large,
\begin{equation}\label{eq:netcost}
        \exp(cu^4)\leq N_R(\epsilon)
               \leq \exp(Cu^4).
\end{equation}
To prove the upper bound, work at several frequency scales. Use truncations $J_j$ at frequencies $2^j$, for $0\le j\le k$,
where $k$ is the first integer with $C_4\,2^{-k}R\le\epsilon/8$
for the truncation error constant $C_4>0$. Write $J_{-1}=0$.
The difference $J_j-J_{j-1}$ has rank at most $C_5\,2^{4j}$ and
takes the ball into a ball of radius $C_6R\,2^{-j}$, by the
two tail estimates and boundedness at $j=0$. Cover this image to
accuracy $\epsilon_j=2^{j-k}\epsilon/16$. By taking a maximal
separated subset and comparing the volumes of disjoint balls of
half the separation, one needs at most
\[
       (1+4C_6R\,2^{-j}/\epsilon_j)^{C_5\,2^{4j}}
\]
points, allowing a factor two for approximation. Add points of
these successive nets in all combinations. The sum of the
errors, including the tail, is at most $\epsilon/4$ and the
logarithm of the cardinality is bounded by
\[
       C_7\sum_{j=0}^k 2^{4j}(1+k-j)\leq C_8\,2^{4k}
                                               \leq C_9u^4 .
\]
The volume argument need not be implemented. Using this bound,
search for tuples of smooth centers of cardinality up to the
bound which cover $K_R$ with open $\epsilon$-balls and each
lie at distance less than $\epsilon$ from $K_R$. The combinations
whose $\epsilon/3$-balls meet $K_R$ suffice after arbitrarily
small approximation by smooth centers. Both strict tests are
semidecidable by the original nets of Lemma~\ref{lem:nets}, which
give two-sided distance approximations. This proves effectiveness
of the cardinality bound without a comparable time estimate.

For the lower bound put disjoint copies of a fixed smooth nonzero
bump of scale $\rho$ inside a bundle chart. Their span has dimension
at least $c_2\rho^{-4}$. On that span
$\norm v_7\leq C_6\rho^{-1}\norm v_6$ by scaling, disjointness,
and comparison with the chart norms. Take
$\rho=3C_6/u$. Then $K_R$ contains the radius $3\epsilon$ ball
in this subspace for the $H^6$ norm. Orthogonal projection of any
net to the span and comparison of volumes prove the lower bound.
This is a cost of covering the whole ball. An algorithm that can
discard regions early need not construct such a net.

\subsection{Bit complexity and termination}

For an explicit table with a record per nonzero structure even
the number of output records can be exponential in $n$. For example
the connected sum of $k$ copies of $\mathbb {RP}^3$ has a
triangulation with $O(k)$ simplices, obtained using fixed punctured
pieces. There are $2^k$ structures, and each has a nonzero bar
tower by Subsection~\ref{sec:fmono}. This lower bound concerns the
table format. On the other hand, for arbitrary queries one must
charge for their length. A polynomial with rational coefficients
can have arbitrarily long input even on a fixed triangulation.

We finish by constructing a recursive upper bound. Fix machine
implementations and orders for the enumerations and dovetailing,
including the algorithms used in the cited effective results. For
the full outputs choose markings by chain algebra, taking both
homology orientations if desired. A subtlety in taking a maximum
over triangulations is that one must know which runs to wait for.
We avoid a test for simple connectivity.

First test that the complex is a closed connected orientable
combinatorial manifold. Vertex links suffice, using recognition
of the two-sphere in dimension three and recognition of the
three-sphere in dimension four \cite{Schl}. Take the compatible
smoothing as in Section~\ref{sec:preprocessing}. All the
three-dimensional hypotheses and the algebraic conditions on
markings are decidable. In dimension four use the decidable tests
\[
                 H_1(X;\Z)=0,\qquad b^+(X)>1.
\]
We need termination on this enlarged set. Here are the details
of why the searches still terminate.
\begin{itemize}[leftmargin=*]
\item $H^1(X;\R)$ and $H^1(X;\Z/2)$ vanish and $H^2(X;\Z)$ is
free with unimodular form. The Coulomb gauge, determinant labeling,
Fredholm splittings and orientation calculations are unchanged.
In particular there are no harmonic one-form parameters or large
abelian gauge transformations modulo constants.
\item On the blowup there is still no flat adjoint connection at any
level. Its restriction to the exceptional sphere would be flat on
a simply connected sphere with nonzero $w_2$. The vanishing of
$H^1(-;\Z/2)$ persists under the blowup and deletion of finitely
many disjoint open balls by Mayer--Vietoris. Thus the gauge lifts
and the lifts on the punctured core in Subsection~\ref{sec:ideal}
exist. A parallel real line is orientable, hence has a parallel unit
section. This excludes twisted reducibles and gives the same
endomorphism test in Subsection~\ref{sec:asdchart}.
\item The generic metric argument of Subsection~\ref{sec:donaldson}
uses the absence of flat connections, the reducible wall calculation
and the irreducible regularity theorem \cite[Corollary~2.5]{KM}.
Local reducibility of a nonflat solution would give a parallel
line by unique continuation, which has just been treated. The
suitable neighborhoods use $H_1(-;\Z/2)=0$. Thus the compactness,
incidence and regularity arguments giving successful certificates
still apply. The finite index ranges of calls above use only
cohomology and the triangulation. One can execute the entire box
\eqref{eq:jetbox} without testing its sufficiency.
\end{itemize}
This argument concerns halting. We need no recognition algorithm
for the original promise and no comparison theorem on additional
four-manifolds.

Enumerate all canonical encodings with at most $n$ simplices,
of which there are $2^{O(n\log(n+1))}$, and apply the tests.
For separate queries also enumerate legal input strings of length
at most $L$ for the extra data. Run the indicated machines on all
surviving inputs and return the largest step count, taking zero
for the empty set. This is an algorithm for functions $F(n)$ and
$F(n,L)$ bounding the respective bit complexities, proving (iii).
For example, writing $T_D(n)$ for this maximum restricted to
individual calls generated by \eqref{eq:jetbox}, the analytic
calls together take at most $2^{O(n^2)}T_D(n)$ steps.

The construction of $F$ uses the computations themselves. It gives
no elementary time estimate in $n$. Among the missing quantitative
bounds are the size of a successful marked smooth model, the first
successful regular perturbation and inverse estimates, and the
resolution at which exclusion of all unwanted solutions or broken
configurations succeeds. Even in \eqref{eq:netcost} the required
ratio $R/\epsilon$ is not estimated in terms of $n$. The call
bounds of Theorem~\ref{thm:series} therefore do not imply an
exponential time bound for the gauge theory algorithms.

\begingroup
\interlinepenalty=10000

\endgroup
\end{document}